\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=26mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{titlesec}
\usepackage{needspace,amscd,booktabs}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Quantization and Gluing of Higgs Branches via Ramond Twisted Zhu Algebras},
  pdfauthor={Yutaka Yoshida},
  pdfsubject={Ramond Zhu quotients and quantum Hamiltonian reduction},pdfdisplaydoctitle=true,bookmarksnumbered=true,linktoc=all}
\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}

\newtheorem{mainconjecture}{Conjecture}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\titleformat{\part}[block]{\normalfont\Large\bfseries}{Part \thepart.}{.5em}{}
\titlespacing*{\part}{0pt}{1.4ex}{.6ex}
\titleformat{\section}{\normalfont\Large\bfseries\raggedright\hyphenpenalty=10000}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\raggedright\hyphenpenalty=10000}{\thesubsection}{.7em}{}
\title{Quantization and Gluing of Higgs Branches\\ via Ramond Twisted Zhu Algebras}
\author{Yutaka Yoshida\\[0.7em]
  {\small Department of Current Legal Studies, Faculty of Law, Meiji Gakuin University,}\\
  {\small 1-2-37 Shirokanedai, Minato-ku, Tokyo 108-8636, Japan}\\[0.35em]
  {\small Institute for Mathematical Informatics, Meiji Gakuin University,}\\
  {\small 1518 Kamikurata-cho, Totsuka-ku, Yokohama, Kanagawa 244-8539, Japan}}
\date{}
\AddToHook{cmd/thebibliography/after}{\addtolength{\itemsep}{-1.3pt}}
\begin{document}
\maketitle
\begin{abstract}
We study filtered quantizations of Higgs branches via vertex algebras associated with 4d \(\mathcal N=2\) SCFTs.
For a vertex algebra \(V\), we define \(\mathcal Q(V)\) as the quotient of its Ramond twisted Zhu algebra by setting the class of the conformal vector equal to the minimum of the lowest conformal weights of simple positive-energy Ramond modules and by killing the odd classes.
For untwisted class~\(\mathcal S\) theories, we conjecture that, whenever this minimum exists, there is a canonical isomorphism
\[
 \operatorname{gr}\mathcal Q(V)\simeq (V/C_2(V))_{\rm red}.
\]
We establish this identification for families of admissible affine vertex algebras and \(W\)-algebras obtained by Drinfeld--Sokolov reduction.
We also conjecture that gluing two distinct stable spheres of untwisted class~\(\mathcal S\) with all punctures full and regular adds their minima and gives a filtered isomorphism
\[
 \mathcal Q(V_1\star_G V_2)\simeq
 \bigl(\mathcal Q(V_1)\otimes\mathcal Q(V_2)\bigr)///_qG,
\]
whenever both minima exist. Here \(V_1\star_G V_2\) denotes gluing the two vertex algebras along a specified pair of punctures, and \(///_qG\) denotes quantum Hamiltonian reduction by the common flavor group \(G\).
We prove both conjectures for spheres of type \(A_1\) with full regular punctures.
We also study Argyres--Seiberg duality and the vertex algebra proposed for the rank-one \(\mathbb Z_3\) S-fold, obtaining \(D(\mathbb C)^{\mathbb Z_3}\) for the latter.
Two examples of fixed-point vertex algebras illustrate the limitations of our construction.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\bookmarksetup{startatroot}
\section{Introduction}\label{sec:introduction}

The Schur operators of a four-dimensional \(\mathcal N=2\) superconformal
field theory form a conformal vertex superalgebra \(V\) \cite{BLL}.
Its \(C_2\)-algebra \(R_V=V/C_2(V)\) has a Poisson bracket, where \(C_2(V)\)
is the span of \(a_{(-2)}b\). Write \((R_V)_{\rm red}\) for the ring
obtained by dividing out the odd elements and then the nilradical.
Beem and Rastelli conjectured that this ring is the coordinate ring of the
Higgs branch \(\mathcal M_H\), or equivalently that the associated variety
\(X_V=\operatorname{Spec}((R_V)_{\rm red})\) recovers the Higgs branch
with its Poisson structure \cite[Conjecture~2]{BR}.

Which relations among Ramond zero modes quantize the coordinate ring of \(X_V\)? For theories of class~\(\mathcal S\), gluing two punctures gauges their common flavor symmetry. We therefore ask whether these relations turn gluing into quantum Hamiltonian reduction. Theorem~\ref{thm:intro-C} answers both questions for stable spheres of type \(A_1\) with full regular punctures.

\subsection{Choosing a quantization}\label{subsec:intro-choice}

Fix the Schur conformal vector \(\omega\), its Hamiltonian \(L_0\) and
the twist \(s=\exp(2\pi\mathrm iL_0)\). The Hamiltonian Ramond twisted Zhu algebra
\(A_s(V)=\operatorname{Zhu}_{s,L_0}(V)\) acts on the degree-zero
space of a positive-energy Ramond module \cite{DSK}. For the modules
of Definition~\ref{def:ramond-minimum} the central class \(t=[\omega]\)
acts there by the lowest \(L_0\)-eigenvalue, before the cylinder shift
by \(-c/24\).
Let \(\mathcal E_{\rm R}(V)\) be the set of these weights on the simple parity-graded modules of Definition~\ref{def:ramond-minimum}.
Write \(h_{\min}(V)\) for its minimum when it is a nonempty subset of \(\mathbb R\) with a least element.
The lowest-energy space may be infinite-dimensional, as in Section~\ref{subsec:free-examples}.

Let \(I_{\rm odd}(V)\) be the two-sided ideal of \(A_s(V)\) generated by
its vertex-odd classes. Vertex parity and the Hamiltonian twist enter
separately. For instance, \(s\) acts by \(-1\) on an even field of weight
\(1/2\). When this minimum exists, set
\[
 \mathcal Q(V)=A_s(V)\big/\bigl(I_{\rm odd}(V)+(t-h_{\min}(V)\mathbf1)\bigr).
\]
Give this quotient the filtration induced by twice the conformal weight.
Taking the symbol of each Zhu class in its assigned degree gives a
canonical surjection \(\pi_H:R_V\twoheadrightarrow\operatorname{gr}\mathcal Q(V)\).

By an untwisted theory of class~\(\mathcal S\) we mean a four-dimensional
SCFT obtained from the six-dimensional \((2,0)\) theory of ADE type on a
Riemann surface with no outer automorphism twist. The surface may carry
regular punctures with specified labels or irregular singularities
compatible with a conformal theory \cite{GaiottoN2,SXY}. For a partial closure we specify the resulting four-dimensional
theory. If it includes decoupled free multiplets, we take the tensor
product Schur algebra with the sum conformal vector. For the
interacting factor alone we use its own Schur algebra and stress
tensor. Section~\ref{subsec:free-examples} explains how the minimum
quotient and its symbols change on adjoining free multiplets.

\begin{mainconjecture}[The symbol of the minimum Ramond quotient]\label{conj:class-s-symbol}
Let \(V\) be the Schur vertex superalgebra of an untwisted theory of
class~\(\mathcal S\). Suppose that \(h_{\min}(V)\) exists in the sense of
Definition~\ref{def:ramond-minimum}. Then the canonical symbol map
induces a graded Poisson isomorphism
\begin{equation}\label{eq:intro-reduced-symbol}
 (R_V)_{\rm red}\xrightarrow[\overline{\pi}_H]{\ \sim\ }\operatorname{gr}\mathcal Q(V).
\end{equation}
\end{mainconjecture}

Equivalently, \(\ker\pi_H=\ker(R_V\to(R_V)_{\rm red})\). In particular,
the conjecture predicts that the quotient survives the odd ideal and
has the full associated variety as its classical limit. Under the
Beem--Rastelli identification it gives a filtered quantization of
\(\mathbb C[\mathcal M_H]\). The existence of \(h_{\min}(V)\) is a
separate problem in Ramond representation theory.

The affine algebra \(L_{-8/5}(\mathfrak{sl}_2)\) illustrates what the
minimum selects. Two projections of its Zhu algebra agree on every
current symbol and quantize the same nilpotent cone. In the normalization
of Section~\ref{subsec:two-central-characters}, their Casimir values are
\(-8/25\) and \(-12/25\), with ground-state weights \(-2/5\) and
\(-3/5\), respectively. The latter weight is the minimum and singles
out the second projection.

Dedushenko obtains a quotient of the twisted Zhu algebra from the radical
of a twisted trace pairing in the high-temperature limit and relates its
symbols to the reduced \(C_2\)-algebra \cite[\S\S5--6]{Ded}. Ground spaces
of minimal weight already enter his modular-channel calculation. Here
vertex parity and the minimum in Definition~\ref{def:ramond-minimum}
specify a two-sided ideal before any trace is chosen. In the affine
example the selected Casimir agrees with the value obtained from torus
correlators and three-dimensional localization, including the effect of
\(R\)-symmetry mixing \cite[\S5.2]{PanPeelaers}, \cite[\S3]{DW}.
Identifying the two ideals in general would also require control of the
trace pairing on the entire quotient.

\subsection{Admissible levels and the rank-one S-fold}\label{subsec:intro-quantization}

In the affine and Drinfeld--Sokolov families below, the minimum selects a primitive factor of the Zhu algebra or a central character of a finite \(W\)-algebra. We compute the associated graded ideal to identify the kernel of \(\pi_H\). Applications of these vertex algebra results to theories with irregular punctures and to their
partial closures use the particular Schur algebra identifications in
Section~\ref{sec:admissible-quantization}.

For a simple Lie algebra \(\mathfrak g\), let \(\rho\) be the half-sum
of the positive roots and \(J_\lambda\) the annihilator in
\(U(\mathfrak g)\) of the simple highest-weight module of weight \(\lambda\).
Write \(\mathcal N\) for the nilpotent cone.

\begin{introtheorem}[Admissible quantizations]\label{thm:intro-A}
\textup{(i)} Let \(n=2m+1\ge3\), \(V=L_{-n/2}(\mathfrak{sl}_n)\), and
let \(Y_m\) be the orbit closure of Jordan type \((2^m,1)\). Then
\(h_{\min}(V)=-m(m+1)/4\), and there are filtered isomorphisms
\[
 \mathcal Q(V)\simeq U(\mathfrak{sl}_n)/J_{-\rho/2}
 \simeq\Gamma\bigl(\operatorname{Gr}(m+1,n),\mathscr D_{K^{1/2}}\bigr).
\]
PBW degree and differential-operator order \(d\) both correspond to doubled conformal filtration degree \(2d\).
One has \(\operatorname{gr}_{\rm PBW}J_{-\rho/2}=I(Y_m)\).
The canonical symbol map induces the first of the graded Poisson isomorphisms
\[
 (R_V)_{\rm red}\xrightarrow[\overline\pi_H]{\sim}
 \operatorname{gr}\mathcal Q(V)\simeq\mathbb C[Y_m].
\]

\smallskip
\noindent\textup{(ii)} Suppose that \(\mathfrak g\) is simply laced, with
Coxeter and dual Coxeter numbers \(h,h^\vee\). Let
\(k+h^\vee=r/q\) with coprime positive integers \(r,q\),
\(r\ge h^\vee\) and \(q\ge h\). For any nilpotent \(f\), take the
Dynkin conformal vector \(\omega_x\) of Section~\ref{subsec:dynkin-ramond} on \(D_f=H^0_{\mathrm{DS},f}(L_k(\mathfrak g))\).
Let \(U_f=U(\mathfrak g,f)\) be the finite \(W\)-algebra and let
\(\chi_{\rho/q}\) be the central character of the Verma module of highest weight \(\rho/q-\rho\). We use the shifted weight \(\lambda+\rho\) as Harish--Chandra parameter. Identify \(Z(U(\mathfrak g))\)
with \(Z(U_f)\), so \(U_f\ker\chi_{\rho/q}\) is the two-sided ideal
generated by the central ideal \(\ker\chi_{\rho/q}\). Then
\[
 \mathcal Q(D_f)\simeq U_f/U_f\ker\chi_{\rho/q},\qquad
 (R_{D_f})_{\rm red}\xrightarrow[\overline\pi_H]{\sim}
 \operatorname{gr}\mathcal Q(D_f)\simeq\mathbb C[\mathcal S_f\cap\mathcal N],
\]
where \(\mathcal S_f\) is the Slodowy slice through \(f\) and the intersection is scheme-theoretic.
The first isomorphism is filtered for the doubled conformal and Kazhdan filtrations, and the symbol isomorphisms are graded Poisson.
The same conclusions hold for the simple quotient \(W_k(\mathfrak g,f)\)
when \(f\) admits an even good grading, when \(f\) is minimal, or more
generally when the kernel of \(A_s(D_f)\to A_s(W_k(\mathfrak g,f))\) projects to zero
in the factor of \(A_s(D_f)\) on which \([\omega_x]=h_{\min}(D_f)\) (Corollary~\ref{cor:ndw-descent}).
\end{introtheorem}

In (i), \(K\) denotes the canonical bundle on the Grassmannian of
\((m+1)\)-planes, and \(\mathscr D_{K^{1/2}}\) denotes the twist by
\(\tfrac12c_1(K)\). Since \(K=\mathcal O(-n)\) with \(n\) odd, this twist does not arise from a line bundle on the Grassmannian (Proposition~\ref{prop:half}).
The product decomposition of the admissible Zhu algebra and the
minimum-norm criterion, which minimizes \(\|\lambda+\rho\|^2\), select the primitive factor
\cite{AvE,AvEM}. Identifying its PBW ideal with the defining ideal of
\(Y_m\) identifies the associated graded quotient with its coordinate ring. In (ii), the quantization of
a slice by a finite \(W\)-algebra and its central reductions is known
\cite{GG,Pre,ACET}. Theorem~\ref{thm:ndw} identifies the central
character selected by the Dynkin Virasoro class and computes the
kernel of the indicated symbol map. Corollary~\ref{cor:ndw-descent}
gives the stated conditions for passage to the simple quotient.

At simply-laced boundary levels the full commutative \(C_2\)-algebras
are known \cite[Theorems~1 and~2]{AYPeriods}. In the subregular family
\(\mathcal B_p\) of \(\mathfrak{sl}_{p-1}\) at level \(-(p-1)^2/p\),
\(p\ge3\), Theorem~\ref{thm:bp-min} determines both ordered
products of the charged generators as polynomials in the charge current.
Their lower coefficients record the central character even though the
classical Kleinian surface retains only the leading term.

In the next example, products of odd generators determine the value of the even central element \([\omega]\). Let \(\mathcal W_{\mathbb Z_3}\) be the free-field vertex superalgebra
of Section~\ref{sec:n3odd}, proposed as the Schur vertex superalgebra of the
rank-one \(\mathcal N=3\) S-fold \cite{N3NT,BMR}.
Write \(D(\mathbb C^d)\)
for the Weyl algebra of polynomial differential operators with the
Bernstein filtration.

\begin{introtheorem}[The free-field algebra of the rank-one S-fold]\label{thm:intro-B}
For \(V=\mathcal W_{\mathbb Z_3}\) one has
\[
 \mathcal E_{\rm R}(V)=\{-5/8,-7/24\},\qquad
 0\ne I_{\rm odd}(V)\subsetneq A_s(V),\qquad
 [\omega]+\tfrac58\mathbf1\in I_{\rm odd}(V).
\]
Consequently \(\mathcal Q(V)=A_s(V)/I_{\rm odd}(V)\) is filtered
isomorphic to \(D(\mathbb C)^{\mathbb Z_3}\), equivalently to the
spherical rational Cherednik algebra \(eH_{1,0}(\mathbb Z_3)e\), at parameters \((\hbar,c)=(1,0)\), where
\(e\) is the averaging idempotent. The canonical symbol map induces
the first of the graded Poisson isomorphisms
\[
 (R_V)_{\rm red}\xrightarrow[\overline\pi_H]{\sim}
 \operatorname{gr}\mathcal Q(V)\simeq\mathbb C[\mathbb C^2/\mathbb Z_3].
\]
\end{introtheorem}

The free-field realization gives the equality \(\ker\pi_H=\ker(R_V\to(R_V)_{\rm red})\) independently of any construction from a punctured surface.

The two fixed-point examples give different obstructions to extending the conjecture. In Proposition~\ref{prop:diag-counter} the quotient at the absolute minimum is \(\mathbb C\), although the associated variety is an \(A_1\) surface. In Proposition~\ref{prop:full-minimum} two nonisomorphic quotients have the same current symbols and reduced classical limit at the lowest weight admitting a quotient with full support.
A four-dimensional finite-gauging interpretation of either example requires anomaly-free gauging and the invariant projection on local Schur operators. An untwisted class~\(\mathcal S\) realization is unknown in both cases. The computations leave open the Beem--Rastelli identification for a physical realization and the radical of its twisted trace.

\subsection{Quantization under conformal gauging}\label{subsec:intro-gluing}

The classical Moore--Tachikawa gluing law identifies the Higgs branch
of the surface obtained by gluing with the zero-level Hamiltonian reduction of the
product of the two Higgs branches \cite{MTAone}. Braverman, Finkelberg and Nakajima (BFN) prove the classical gluing law for their genus-zero varieties under their finite-generation hypothesis. Their Theorem~5.1 identifies the varieties of Ginzburg and Kazhdan for flavor group \(\mathrm{SL}_N\) with Coulomb branches of star-shaped quivers. Remark~5.22 gives the loop-rotation quantization and states its quantum Hamiltonian reduction formula \cite[Theorem~5.1, Proposition~5.20, Remarks~5.21--5.22 and Erratum]{BFNClass}. On the chiral side,
Arakawa constructs the genus-zero vertex algebras, proves their gluing
law by relative affine cohomology and identifies their associated
varieties \cite[Theorems~10.11 and~10.14]{AraClass}. Yanagida relates
derived chiral gluing to derived Poisson reduction
\cite[Theorem~6.3.3]{YanClass}. We ask whether projecting relative chiral cocycles realizes gluing on the particular Ramond Zhu quotients \(\mathcal Q\). An identification of these algebras or their quantization periods with those of BFN would require a further comparison.

Write \(G\) for the complex flavor group being gauged and \(\mathfrak g\)
for its Lie algebra. In the Satake convention of \cite{BFNClass} the
group indexing the construction is its Langlands dual \(G^\vee\).
For matter algebras \(V_1,V_2\), fix the identification \(\sigma\) of
the flavor groups at the two punctures being glued. With two outgoing
punctures we incorporate opposition into the second action, using the
pinned automorphism inducing \(-w_0\) on the root datum, where \(w_0\)
is the longest Weyl group element
\cite[Proposition~5.20, Remark~5.22 and Erratum]{BFNClass}. Thus \(G\)
acts through \(g\mapsto(g,\sigma(g))\). For \(\mathcal A=\mathcal Q(V_1)\otimes\mathcal Q(V_2)\)
and \(x\in\mathfrak g\), the classes \(\widehat\mu_i(x)=[J_i^x]\) of the flavor currents define the quantum moments
\[
 \widehat\mu(x)=\widehat\mu_1(x)\otimes1+
  1\otimes\widehat\mu_2(d\sigma(x)),\qquad
 \mathcal A///_qG=\bigl(\mathcal A/\mathcal A\widehat\mu(\mathfrak g)\bigr)^G .
\]
We take the quotient by the left moment ideal at zero, with the
filtration induced from the total tensor product filtration.
Use the same current embeddings in \(V_1\star_G V_2\), the
ghost-number-zero relative BRST cohomology. The two full punctures have
total matter level \(-2h^\vee\), which cancels the current anomaly in the BRST differential.

\begin{mainconjecture}[Gluing two full punctures]\label{conj:class-s-sewing}
Let \(G\) be a simply connected complex simple group of type ADE.
For \(i=1,2\), let \(V_i=V^{\mathcal S}_{G,b_i}\) be the untwisted
class~\(\mathcal S\) vertex algebra of a sphere with \(b_i\ge3\)
labeled punctures, all full and regular. Glue the two distinct spheres along
one specified puncture on each with the flavor identification
fixed above. Suppose that \(h_i=h_{\min}(V_i)\) exist in the sense of
Definition~\ref{def:ramond-minimum}. Then \(h_{\min}(V_1\star_G V_2)\)
exists and equals \(h_1+h_2\). The finite reduction is nonzero, and
projection of relative cocycles induces a strict filtered isomorphism
\[
 \rho_G:\mathcal Q(V_1\star_G V_2)\xrightarrow{\ \sim\ }
        \bigl(\mathcal Q(V_1)\otimes\mathcal Q(V_2)\bigr)///_qG .
\]
It intertwines the residual quantum moment maps. Under the canonical
symbol maps its associated graded is the classical gluing isomorphism
\[
 \mathbb C[W_G^{b_1+b_2-2}]\xrightarrow{\ \sim\ }
 \mathbb C[(W_G^{b_1}\times W_G^{b_2})///G],
\]
where \(W_G^b\) is the genus-zero Moore--Tachikawa variety in flavor
group notation.
\end{mainconjecture}

Before specializing the algebra obtained by gluing, the cocycle projection sends its
Virasoro class to \((h_1+h_2)\mathbf1\), since the ghost stress has zero
image (Section~\ref{subsec:gluing-cocycles}). A nonzero reduction thus
detects the weight \(h_1+h_2\). A lower weight on another simple module would prevent the projection from factoring through the minimum quotient. In type \(A_1\) we exclude every such weight and identify the induced map.
\begin{introtheorem}[Punctured spheres of type \(A_1\)]\label{thm:intro-C}
Let \(V_b=V^{\mathcal S}_{\mathrm{SL}_2,b}\) be Arakawa's algebra for the untwisted genus-zero surface with \(b\ge3\) labeled regular full punctures. In a linear chain of trinions with labeled external legs and fixed identifications at its seams (Section~\ref{subsec:gluing-problem}), let \(\rho_b\) denote the relative cocycle projection. Then
\[
 h_{\min}(V_b)=-\frac{b-2}{2},\qquad
 \mathcal Q(V_b)\ \xrightarrow[\rho_b]{\ \sim\ }\ D(\mathbb C^{4(b-2)})///_q \mathrm{SL}_2^{\,b-3}.
\]
The minimum ranges over simple Ramond modules with lowest-energy spaces of arbitrary dimension. The isomorphism is strict filtered, preserves the external quantum moments, and identifies the canonical symbols with \(\mathbb C[W_{\mathrm{SL}_2}^{b}]\). For two chains joined along designated end legs, the independently defined seam projection \(\rho_{\mathrm{SL}_2}\) identifies the quotient after gluing with diagonal quantum Hamiltonian reduction of the two minimum quotients. At four and five punctures the comparisons also intertwine the marked elementary changes of decomposition, with the normalized tensors of \eqref{eq:a1-qmark} and \eqref{eq:a1-xmark}; at five punctures both successive reduction orders agree.
\end{introtheorem}

Each trinion contributes four Weyl pairs. Corollary~\ref{cor:sphere-seam} identifies the map of Conjecture~\ref{conj:class-s-sewing} for any specified pair of punctures on distinct stable spheres, by placing the two labels at the ends of the chains. The marked elementary moves of Theorem~\ref{thm:a1-marked} concern four and five punctures.

The Argyres--Seiberg theory comes from the six-dimensional theory of type \(A_2\) on a sphere with two simple and two full punctures. Its two dual frames give a test of Question~\ref{qu:quantum-gluing} beyond the full-puncture hypotheses of Conjecture~\ref{conj:class-s-sewing}. They gauge different groups
\cite{ASOrig}. The left frame gauges \(SU(3)\) with six fundamental
hypermultiplets. The right frame gauges an \(SU(2)\) subgroup of the \(E_6\) flavor symmetry of the rank-one Minahan--Nemeschansky theory \cite{MN}, coupled to one doublet hypermultiplet. Let \(V_L,V_R\) be the corresponding relative BRST vertex algebras, let \(J_{\rm Jos}\) be
the Joseph ideal of \(U(\mathfrak e_6)\), and set
\[
 B_L\coloneqq D(\mathbb C^{18})///_qSL_3,\qquad
 B_R\coloneqq \bigl((U(\mathfrak e_6)/J_{\rm Jos})\otimes D(\mathbb C^2)\bigr)///_q\mathrm{SL}_2 .
\]
Here \(\Phi_{\rm AS}:V_L\to V_R\) is the conformal isomorphism, \(\mathcal Q(\Phi_{\rm AS})\) its induced map, \(\phi_{\rm AS}:B_L\to B_R\) the filtered lift of the marked classical map, and \(\rho_L,\rho_R\) the respective projections of relative cocycles.

\begin{introtheorem}[Argyres--Seiberg duality for quantized Higgs branches]\label{thm:intro-D}
The two frames have the same set of lowest Ramond conformal weights,
\(\mathcal E_{\rm R}(V_L)=\mathcal E_{\rm R}(V_R)=\{-9/4,-5/4,-1/4\}\).
At the common minimum \(-9/4\) the diagram
\[
\begin{CD}
 \mathcal Q(V_L) @>{\mathcal Q(\Phi_{\rm AS})}>> \mathcal Q(V_R)\\
 @V{\rho_L}VV @VV{\rho_R}V\\
 B_L @>{\phi_{\rm AS}}>> B_R
\end{CD}
\]
commutes, and all four arrows are strict filtered isomorphisms.
In each frame \(i=L,R\) the canonical map \(\pi_H^{(i)}:R_{V_i}\to\operatorname{gr}\mathcal Q(V_i)\) has kernel
\((\bar\omega_i)=\operatorname{Nil}(R_{V_i})\), where \(\bar\omega_i\) is the \(C_2\)-class of the stress tensor and \(\operatorname{Nil}\) denotes the nilradical.
\end{introtheorem}

Gaiotto, Neitzke and Tachikawa identify the classical Higgs branches \cite{ASGNT}. Beem, Peelaers, Rastelli and van Rees compare singular products of mesons and baryons in the chiral algebras \cite[\S3.3.2 and Appendix~A.1]{ASCh}. Our upper arrow uses vertex products and equality of the vacuum characters in every degree (Theorem~\ref{thm:as-minimum}). Independently, equality of periods gives a filtered lift of the marked Poisson isomorphism by Losev's classification \cite{ASLo}. The normalized generators determine this lift uniquely (Theorem~\ref{thm:as-qhr}). Theorem~\ref{thm:as-square} identifies the two constructions after projection, including the phases of the baryons and the scalar in their mixed commutator.

The three-full-puncture sphere of type \(A_2\) gives the four-dimensional rank-one \(T_3\) theory. Its vertex algebra is \(L_{-3}(\mathfrak e_6)\) \cite[Theorem~A.3]{AraClass}. Equation~\eqref{eq:as-exceptional} selects the Joseph quotient at \(h_{\min}=-2\), and the following symbol calculation proves Conjecture~\ref{conj:class-s-symbol} for this trinion. The four-punctured sphere gives a single four-dimensional theory of Coulomb branch rank two. Theorem~\ref{thm:as-minimum} proves the same symbol assertion in its two frames at \(h_{\min}=-9/4\).

\smallskip\noindent\textit{Organization.}
Part~I defines the minimum Ramond quotient and computes its symbols in free-field, fixed-point, affine and Drinfeld--Sokolov examples (Sections~\ref{sec:framework}--\ref{sec:n3odd}). Part~II constructs the cocycle projection and applies it to \(A_1\) spheres and Argyres--Seiberg duality (Sections~\ref{sec:quantum-gluing}--\ref{sec:as}).
Appendices~A--F give the ideal, normalization and product computations.

\part{Ramond Zhu Quotients and Quantization of Associated Varieties}

\section{Ramond Twisted Zhu Algebras and the Minimum Quotient}\label{sec:framework}

Ramond zero modes act on lowest-energy spaces. Filtering their algebra by doubled conformal weight gives a map from \(R_V\) to its associated graded. Composing with the projection to the minimum quotient gives the map \(\pi_H\) in Conjecture~\ref{conj:class-s-symbol}.

\subsection{Ramond twisted Zhu algebras}\label{subsec:ramond-zhu}

Let \(V=\bigoplus_{\Delta\in\frac12\mathbb Z_{\geq0}}V_\Delta\) be a complex
conformal vertex superalgebra with conformal vector \(\omega\) and
finite-dimensional \(L_0\)-eigenspaces \(V_\Delta\). We use the Hamiltonian
\(L_0\) and the twist \(s\coloneqq \exp(2\pi\mathrm iL_0)\). For a homogeneous state \(a\),
write \(\Delta_a\) for its conformal weight and \(p(a)\) for its vertex
parity. The twist acts on \(a\) by \(e^{2\pi i\Delta_a}\), whereas vertex
parity acts by \((-1)^{p(a)}\). In particular, an even state of weight
in \(\tfrac12+\mathbb Z\) has twist eigenvalue \(-1\).
When \(V\) is the Schur vertex superalgebra of a four-dimensional theory, the \emph{Schur conformal vector} is the conformal vector whose stress tensor comes from the four-dimensional stress-tensor multiplet \cite[\S3]{BLL}.
We write \({:}ab{:}\coloneqq a_{(-1)}b\) for the vertex normally ordered product.

Write \(Y(a,z)=\sum_{n\in\mathbb Z}a_{(n)}z^{-n-1}\). For the Hamiltonian
twist the Ramond twisted Zhu algebra \(A_s(V)\coloneqq \operatorname{Zhu}_{s,L_0}(V)\)
is a quotient of the full space \(V\). With the deformation parameter
set to one, the Zhu product and the circle product take the form
\cite[Example~2.12 and Theorem~2.13]{DSK}
\begin{equation}\label{eq:products}
 a*b\coloneqq \sum_{j\geq0}\binom{\Delta_a}{j}a_{(j-1)}b,\qquad
 a\circ b\coloneqq \sum_{j\geq0}\binom{\Delta_a}{j}a_{(j-2)}b .
\end{equation}
The span of the circle products is the defining ideal. On the quotient,
the first product induces associative multiplication with unit
\(\mathbf1=[\mathbf1_V]\). Write \([a]\) for the class of \(a\),
\(\partial\coloneqq L_{-1}\) for translation and
\([x,y]_{\rm s}\coloneqq xy-(-1)^{p(x)p(y)}yx\) for the supercommutator. Then
\begin{equation}\label{eq:bracket}
 [\partial a]=-\Delta_a[a],\qquad
 [[a],[b]]_{\rm s}=\sum_{j\geq0}\binom{\Delta_a-1}{j}[a_{(j)}b].
\end{equation}
In particular \(t\coloneqq [\omega]\) is even and central, since its commutator
with \([a]\) is \([\partial a]+[L_0a]=0\).

\subsection{Lowest conformal weights}\label{subsec:lowest-conformal-weights}

On an \(s\)-twisted module \(M\), the physical modes
\(a^M_n\coloneqq a^M_{(n+\Delta_a-1)}\) have integral index \(n\) and satisfy
\([L_0^M,a^M_n]=-n a^M_n\). We consider simple positive-energy Hamiltonian
Ramond modules with a decomposition \(M=\bigoplus_{n\geq0}M_{h+n}\) into
plane \(L_0^M\)-eigenspaces and \(M_h\ne0\). Thus \(h=h(M)\) is the
lowest conformal weight, measured before the cylinder shift by \(-c/24\),
where \(c\) is the central charge. We allow \(M_h\) to have arbitrary dimension, with no highest-weight condition for a horizontal Lie algebra. Throughout, modules on both sides of the Zhu correspondence
are parity graded. A nonzero module is simple if its only submodules
compatible with the vertex parity grading are zero and the whole module.

Positive physical modes annihilate \(M_h\). The zero modes give the
\(A_s(V)\)-action \([a]\mapsto o_s(a)\coloneqq a^M_0|_{M_h}\), with \(t\) acting by
\(h\). Conversely, for each \(h\in\mathbb C\), simple modules over
\(A_s(V)/(t-h\mathbf1)\) correspond to the simple Ramond modules just
described with lowest conformal weight \(h\). Indeed, the lowest-energy
space and the simple quotient of Zhu induction are inverse on simple
modules \cite[Definitions~2.19 and~2.21, Lemma~2.22 and Theorem~2.30]{DSK}.
In the induced simple module the mode commutator with \(L_0^M\) gives
eigenvalue \(h+n\) in relative degree \(n\). Thus \(h\) occurs precisely
when this central quotient is nonzero, since any nonzero unital
superalgebra has a simple graded module.

\begin{definition}\label{def:ramond-minimum}
Let \(\mathcal E_{\rm R}(V)\) be the set of \(h(M)\) for these simple
modules. If it is a nonempty subset of \(\mathbb R\) with a least element,
write \(h_{\min}(V)\coloneqq \min\mathcal E_{\rm R}(V)\).
\end{definition}
\subsection{Filtration and the canonical symbol map}\label{subsec:conformal-symbols}

Give \(V_\Delta\) degree \(2\Delta\), so that the filtration has integral
indices also for half-integral weights. Put
\(F_d A_s(V)\coloneqq \operatorname{im}(\bigoplus_{2\Delta\leq d}V_\Delta\to A_s(V))\),
with \(F_d=0\) for \(d<0\). For a two-sided parity-graded ideal \(J\) in
\(A=A_s(V)\), use \(F_dJ\coloneqq J\cap F_dA\) and
\(F_d(A/J)\coloneqq (F_dA+J)/J\). Thus
\(\operatorname{gr}(A/J)=(\operatorname{gr}A)/\operatorname{gr}J\).
A filtered map \(f:A\to B\) is \emph{strict} if \(f(F_dA)=f(A)\cap F_dB\) for every \(d\).
A filtered isomorphism has a filtered inverse. Equivalently, it is
a bijective strict filtered homomorphism.
For a subset \(X\) of an associative algebra, \((X)\) denotes the two-sided ideal generated by \(X\).

Let \(C_2(V)\coloneqq \operatorname{span}\{a_{(-2)}b:a,b\in V\}\) and
\(R_V\coloneqq V/C_2(V)\). Writing \(\bar a\) for the class of \(a\), the supercommutative product and Poisson bracket of \(R_V\) are
\(\bar a\bar b\coloneqq \overline{a_{(-1)}b}\) and
\(\{\bar a,\bar b\}\coloneqq \overline{a_{(0)}b}\).

For \(x\in F_dA\), write \(\sigma_d(x)\coloneqq x+F_{d-1}A\in F_dA/F_{d-1}A\).
For nonzero \(x\), its \emph{principal symbol} is \(\sigma(x)\coloneqq\sigma_d(x)\) at the least such \(d\).
By \eqref{eq:bracket}, \([F_dA,F_eA]_{\rm s}\subseteq F_{d+e-2}A\) for \(A=A_s(V)\).
Thus \(\operatorname{gr}A\) is supercommutative, with bracket
\(\{\sigma_d(x),\sigma_e(y)\}\coloneqq \sigma_{d+e-2}([x,y]_{\rm s})\).

\begin{lemma}\label{lem:ramond-symbol}
Sending \(\bar a\) to the symbol of \([a]\) in degree \(2\Delta_a\)
defines a surjective graded super-Poisson homomorphism
\(\eta:R_V\twoheadrightarrow\operatorname{gr}A_s(V)\).
The bracket has degree \(-2\) in the doubled grading.
\end{lemma}
\begin{proof}
The \(j=0\) term of \(a\circ b\) is \(a_{(-2)}b\), and the other terms
have degree lower by \(2j\). Its class therefore has zero symbol in its
assigned degree. The same degree count in \eqref{eq:products} identifies
the symbol of the Zhu product with that of \(a_{(-1)}b\).
By \eqref{eq:bracket} the supercommutator lowers total degree by at least
two, and its term in degree \(2\Delta_a+2\Delta_b-2\) is the symbol of
\(a_{(0)}b\). This is the induced bracket on \(\operatorname{gr}A_s(V)\).
Surjectivity follows from the definition of \(F_dA_s(V)\).
\end{proof}

For a supercommutative algebra \(R\), form \(R/(R_{\bar1})\)
and then divide this commutative algebra by its nilradical. Denote the
result by \(R_{\rm red}\). The associated variety of \(V\) is
\(X_V\coloneqq \operatorname{Spec}((R_V)_{\rm red})\). For a Poisson
superalgebra the bracket of two odd elements can have nonzero image modulo \((R_{\bar1})\). Descent of the bracket to \(R_{\rm red}\) requires the
full reduction kernel to be a Poisson ideal.

\subsection{The minimum quotient and its symbols}\label{subsec:minimum-ramond-quotient}

\begin{definition}\label{def:minimum-ramond-quotient}
In \(A=A_s(V)\) let \(I_{\rm odd}(V)\coloneqq A A_{\bar1}A\) be the two-sided
ideal generated by its vertex-odd classes. When \(h_{\min}(V)\) exists,
set
\begin{equation}\label{eq:minimum-ramond-quotient}
 I_H(V)\coloneqq I_{\rm odd}(V)+(t-h_{\min}(V)\mathbf1),\qquad
 \boxed{\mathcal Q(V)\coloneqq A_s(V)/I_H(V)} .
\end{equation}
We call \(\mathcal Q(V)\) the \emph{minimum Ramond quotient} of \(V\), or simply the \emph{minimum quotient}.
\end{definition}
When \(I_{\rm odd}(V)=0\), the
quotient specializes only the Virasoro class. When it is nonzero,
killing the odd classes also kills their products, which can impose
relations among even classes. In both cases the quotient is purely even.
Its image filtration gives the canonical symbol map
\begin{equation}\label{eq:higgs-symbol-map}
 \pi_H:\ R_V\overset{\eta}{\twoheadrightarrow}
 \operatorname{gr}A_s(V)\twoheadrightarrow\operatorname{gr}\mathcal Q(V),
\end{equation}
whose second arrow is induced by the quotient \(A_s(V)\to\mathcal Q(V)\).

For a graded Poisson algebra \(R\) with bracket of degree \(-2\), a \emph{filtered quantization} is a filtered algebra \(D\) satisfying \([F_iD,F_jD]\subseteq F_{i+j-2}D\), together with a specified graded Poisson isomorphism \(\operatorname{gr}D\simeq R\). On the purely even minimum quotient this is the ordinary commutator. The supercommutator above gives the analogous convention for the Zhu superalgebra.

\begin{question}[The symbol of the minimum quotient]\label{qu:higgs-symbol}
For which Schur vertex superalgebras with \(h_{\min}(V)\) defined does
\[
 \ker\pi_H=\ker\bigl(R_V\longrightarrow(R_V)_{\rm red}\bigr)
\]
hold? Equivalently, when does \(\pi_H\) induce a graded Poisson isomorphism
\begin{equation}\label{eq:reduced-higgs-symbol}
 \overline\pi_H:(R_V)_{\rm red}\xrightarrow{\ \sim\ }\operatorname{gr}\mathcal Q(V)?
\end{equation}
\end{question}
Conjecture~\ref{conj:class-s-symbol} proposes an answer for untwisted
class~\(\mathcal S\). Existence of the least weight ensures that the
corresponding central fiber is nonzero. The further quotient by the
odd ideal can in principle be zero. Proposition~\ref{prop:diag-counter}
gives a nonzero quotient for which the kernel equality fails.
If the equality holds and the Beem--Rastelli identification gives \((R_V)_{\rm red}=\mathbb C[\mathcal M_H]\) for the four-dimensional Higgs branch
\cite[Conjecture~2]{BR}, then
\begin{equation}\label{eq:higgs-branch-coordinate-ring}
 \operatorname{gr}\mathcal Q(V)\simeq\mathbb C[\mathcal M_H].
\end{equation}
Since \(\pi_H\) is a Poisson map, the kernel equality
makes the full reduction kernel a Poisson ideal. The bracket on
\(R_V\) then descends to the reduced algebra.
The equality is a statement about \(V\) alone and can be proved for vertex algebras defined without reference to a four-dimensional theory. An identification
of reduced varieties alone determines neither the kernel in
\eqref{eq:higgs-symbol-map} nor the filtered algebra \(\mathcal Q(V)\).
We write \(\overline{\pi}_H\) for the map induced on \((R_V)_{\rm red}\)
whenever \(\pi_H\) factors through reduction.

\subsection{A diagonal fixed-point algebra}\label{subsec:diagonal-sign}
Consider the simultaneous sign change of the two symplectic bosons of a free hypermultiplet acting together with charge conjugation on two free vector multiplets. If this symmetry admits anomaly-free gauging, the gauge group is \(U(1)^2\rtimes\mathbb Z_2\), the hypermultiplet is neutral under the identity component and the Higgs branch is \(\mathbb C^2/\{\pm1\}\). The free-multiplet dictionary \cite[\S3]{BLL} gives the parent Schur algebra. Its fixed-point algebra describes the gauged local Schur operators under the invariant projection. A finite bundle on the linking \(S^3\) is trivial, so there is no local twisted sector there. Cancellation of any global gauge anomaly is a separate assumption. With \(\mathrm{SF}(r)\) the weight-one symplectic fermions on \(r\) pairs and \(\mathrm{Sb}\) one symplectic boson pair, the fixed algebra is
\[
 V^{\rm diag}=(\mathrm{Sb}\otimes\mathrm{SF}(2))^{\langle g\rangle},
\]
where \(g\) changes the sign of all six fields. In this subsection a superscript \(+\) denotes invariants under the sign on the indicated factor; the boson fields themselves have even vertex parity.

\begin{proposition}\label{prop:diag-counter}
The least weight among all simple positive-energy Hamiltonian Ramond modules of \(V^{\rm diag}\) is \(-1/4\). Its minimum quotient is \(\mathbb C\), whereas \((R_{V^{\rm diag}})_{\rm red}=\mathbb C[\mathbb C^2/\{\pm1\}]\).
\end{proposition}
\begin{proof}
Write \(u\) for the boson stress class and \(v_i\) for the stress of fermion pair \(i\). These operators commute with one another. On the fixed subalgebra of each factor the internal and total conformal gradings agree. The sign-invariant boson algebra is \(L_{-1/2}(\mathfrak{sl}_2)\) \cite{RidGhost}. Its stress is semisimple with roots \(-1/8,0,1/2\), and its zero block is \(\mathbb C\): the admissible horizontal highest weights are \(0,1,-1/2,-3/2\), with stress \(m(m+2)/6\) \cite[Theorem~3.4]{AvE}. For a single fermion pair the even algebra is the triplet at \(c=-2\); its stress satisfies \(v^2(v-1)(v+1/8)(v-3/8)=0\) \cite[Theorem~3.5]{AMTriplet}. These are algebra identities on arbitrary Zhu modules.

First take one pair of each kind and their diagonal sign invariant algebra. Its stress \(u+v\) is central. The only possible value below \(-1/8\) is \(-1/4\). In that fiber the two polynomials and the semisimplicity of \(u\) give \(u=v=-1/8\). For any of its four odd currents \(G={:}\phi\psi{:}\), a boson times a fermion, the fermion Virasoro modes satisfy \((L^F_{-1})^2G=2L^F_{-2}G\). Indeed \(\psi_{-1}L^F_{-2}\mathbf1=0\) and both sides on the fermion factor equal \(2\psi_{-3}\mathbf1\). For a fermion-weight \(\delta\) state \(w\), the Zhu commutator and product give
\[
 [L^F_{-1}w]=(v_L-v_R-\delta)[w],\qquad
 [L^F_{-2}w]=v_L[w]-2[L^F_{-1}w]-\delta[w],
\]
where \(L,R\) denote multiplication on the left and right. Applying the derivative formula first at \(\delta=1\) and then at \(\delta=2\) gives \(((v_L-v_R)^2-v_L-v_R)[G]=0\), so all four classes vanish in that fiber. The one-pair free fields contain the \(c=-3\) superconformal currents: for symplectic bases take \(G^+\) proportional to \({:}\phi^+\psi^+{:}\) and \(G^-\) to \({:}\phi^-\psi^-{:}\). Their Wick contractions, normalized to simple-pole stress coefficient \(2\), give the Ramond anticommutator \(\{G^+_0,G^-_0\}=2(u+v+1/8)\). This excludes the fiber. Since \(u+v\) is algebraic, exclusion of its central fiber removes this root even on generalized eigenspaces.

Now \(t=(u+v_1)+v_2\) is a sum of commuting algebraic elements; the relations in the one-pair fixed algebra apply by inclusion. All its possible eigenvalues are real and at least \(-1/4\). The parent's \(s_R g\)-twisted sector restricts to the required twist on invariants. It has the ordinary boson vacuum and the sign-twisted fermion vacuum, whose one-dimensional ground line has total weight \(-1/4\) \cite[\S3.3]{ACFerm}. Its character and Zhu induction attain the bound.

The vertex-even part is \(E=\mathrm{Sb}^+\otimes\mathrm{SF}(2)^+\); killing odd classes makes the ordinary Zhu algebra of \(E\) surject. In that quotient both pairs of odd zero modes vanish, so \(u+v_i=-1/8\) for each \(i\). At \(t=-1/4\) this forces \(u=0\) and \(v_1+v_2=-1/4\). The boson zero block is scalar. In \(A(\mathrm{SF}(2)^+)\) the block at \(-1/4\) is also scalar \cite[Theorem~1.1 and \S3.3]{ACFerm}. The ground line shows that the resulting quotient is nonzero.

Finally \(R_E\) surjects after reduction onto \((R_{V^{\rm diag}})_{\rm red}\), since odd classes vanish there. The fermion factor is \(C_2\)-cofinite \cite{ACFerm}; the reduced boson factor is the nilpotent cone by the admissible affine associated variety theorem \cite[Theorem~5.7.1]{AraAV}. In the parent free-field symbols the three moment coordinates map, up to normalization, to \(x^2,xy,y^2\). These generate a faithful copy of the cone coordinate ring. Thus the intermediate reduced ring equals that ring.
\end{proof}
The associated variety of the fixed-point algebra is the surface \(\mathbb C^2/\{\pm1\}\). Its minimum stress value selects the point quotient. Under the finite-gauging assumptions above, this surface is also the Higgs branch.
\section{Basic Examples and the Choice of Quantization}\label{sec:basic-examples}

The free fields separate the effects of vertex parity and conformal
weight. The affine examples then show how the Virasoro class can
distinguish projections that agree on every current symbol.
Section~\ref{subsec:equal-full} tests what remains of this distinction
when one asks only for the least weight admitting full support.

\subsection{Free-field examples}\label{subsec:free-examples}

For a free hypermultiplet the Schur vertex algebra is generated by two even
symplectic bosons \(p,q\) of weight \(1/2\), with
\(p(z)q(w)\sim(z-w)^{-1}\) \cite[\S3.3.1]{BLL}. Their Hamiltonian twist is
\(-1\). Their Zhu classes generate \(A_s(V)\) by strong generation and
\eqref{eq:products}, and \eqref{eq:bracket} gives \([p][q]-[q][p]=1\).
This presents the Weyl algebra
\(D(\mathbb C)\) of polynomial differential operators on the line.
Indeed, inducing a Ramond oscillator module from \(\mathbb C[x]\), with
positive modes acting by zero, realizes \([q]=x,\ [p]=\partial_x\) on its
lowest-energy space. This action of \(D(\mathbb C)\) is faithful.
With \(\omega=\tfrac12(:p\partial q:-:(\partial p)q:)\),
\eqref{eq:products} gives
\[
 [ :p\partial q: ]=-\tfrac12 [p][q]+\tfrac18,\qquad
 [ :(\partial p)q: ]=-\tfrac12 [p][q]+\tfrac38 .
\]
Thus \(t=-1/8\) in the full algebra and \(\mathcal E_{\rm R}(V)=\{-1/8\}\).
Here \(I_H=0\). The doubled filtration is the Bernstein filtration, in
which \([p],[q]\) both have degree one. The classes \(\bar p,\bar q\)
generate \(R_V\), and \(\pi_H\) sends them to the two polynomial
generators of \(\operatorname{gr}D(\mathbb C)\). Hence \(\pi_H\) is an
isomorphism, with \(\{\bar p,\bar q\}=1\).

For a free vector multiplet the Schur vertex superalgebra is the small \(bc\) system
\cite[(3.41)--(3.45)]{BLL}. Its odd generators \(b,d=\partial c\)
both have weight one, and \(b(z)d(w)\sim(z-w)^{-2}\). The field \(c\)
belongs to the full ghost system. In the small algebra the modes satisfy
\(\{b_m,d_n\}=m\delta_{m+n,0}\), with vanishing same-field
anticommutators. In particular the classes \(u=[b]\), \(v=[d]\)
anticommute and square to zero. To see that their product survives,
induce an oscillator module from the regular module of \(\Lambda(u,v)\)
with positive modes acting by zero. The free-field mode relations give a
module for the small algebra, and its relative degree-zero space carries
the faithful exterior action \cite[Lemma~2.22]{DSK}.
Indeed the symplectic fermion algebra is the vacuum algebra of the
central mode anticommutators. Its exterior Fock vacuum module is
simple by contraction with the positive nonzero modes, so the
universal vacuum algebra imposes no further relations. The displayed
restricted mode module therefore defines a module for this vertex
superalgebra \cite[Lemmas~2.22 and 2.28]{DSK}. This argument uses
the relative oscillator grading even when \(L_0\) acts nonsemisimply on
that space. This module serves only to establish faithfulness of the exterior action. The lowest weights are determined on the simple modules of Section~\ref{subsec:lowest-conformal-weights}. The Clifford relation \(\{b_0,c_0\}=1\) of the full system
involves a mode absent from this construction.

It follows that \(A_s(V)=\Lambda(u,v)\). Since \(\omega=-:bd:\) and
the operator product expansion (OPE) has no simple pole, \(t=-uv\). This nonzero nilpotent acts by
zero on every simple lowest-energy space, and \(h_{\min}=0\) is attained
on the vacuum. Specialization at \(t=0\) leaves the three classes
\(1,u,v\). Killing the odd ideal gives \(I_H=I_{\rm odd}=(u,v)\) and
\(\mathcal Q(V)=\mathbb C\). The exterior generators of \(R_V\) map to
those of \(\operatorname{gr}A_s(V)=\Lambda(u,v)\), both in degree two,
so this first symbol map is an isomorphism. Their Poisson bracket
vanishes. The composite \(\pi_H\) is the exterior augmentation, precisely
the reduction map.

Let \(F\) be a tensor product of \(r\) free hypermultiplet algebras
and \(s\) free vector multiplet algebras. The compatible Hamiltonian
Zhu algebra of \(V\otimes F\) is the super tensor product of the two
Zhu algebras, with the total filtration, by the argument of
Section~\ref{subsec:gluing-cocycles}. In the free factor the stress
is \(-r/8-\sum_{i=1}^s u_i v_i\) in
\(D(\mathbb C^r)\otimes\Lambda(u_1,v_1,\ldots,u_s,v_s)\).
The positive exterior-degree ideal remains nilpotent after tensoring
and annihilates every simple graded module. Thus a nonzero total
central fiber at \(a-r/8\) gives a nonzero \(V\)-fiber at \(a\);
conversely that \(V\)-fiber tensored with \(D(\mathbb C^r)\) is a
nonzero quotient of the indicated total fiber. Thus
\[
 \mathcal E_{\rm R}(V\otimes F)=\mathcal E_{\rm R}(V)-r/8.
\]
A minimum exists on either side precisely when it exists on the other, and then \(h_{\min}(V\otimes F)=h_{\min}(V)-r/8\). The central-fiber argument allows infinite-dimensional simple modules.

The odd ideal of the product is the sum of the extended odd ideals
of the factors, since its odd elements have one odd and one even
factor in each homogeneous tensor summand. Modulo this ideal the
free stress is the scalar \(-r/8\). Consequently, when the minimum
exists,
\[
 \mathcal Q(V\otimes F)\simeq\mathcal Q(V)\otimes D(\mathbb C^r)
\]
with the total filtration. Also \(R_{V\otimes F}=R_V\otimes R_F\):
in a tensor \((-2)\)-product the two mode indices sum to \(-3\),
and the reverse inclusion for the two factor \(C_2\) spaces follows
by using fields from one factor at a time. After reduction the
free factor contributes the polynomial Poisson algebra on \(r\)
symplectic pairs, giving
\[
 (R_{V\otimes F})_{\rm red}\simeq (R_V)_{\rm red}\otimes\mathbb C[T^*\mathbb C^r].
\]
The canonical symbol map is the tensor product
on homogeneous pure tensors. Faithfulness of tensoring with that
polynomial algebra gives the equivalence of the symbol assertion
for \(V\) and \(V\otimes F\).

\subsection{The Yang--Lee model}\label{subsec:yang-lee}

The Yang--Lee vertex algebra \(\operatorname{Vir}_{2,5}\) is the proposed Schur vertex algebra of the
\((A_1,A_2)\) Argyres--Douglas theory \cite[\S5.1, (5.2)]{BR}. For this
Virasoro minimal model of central
charge \(-22/5\), the vacuum null vector
\((L_{-2}^2-\tfrac35 L_{-4})\mathbf1_V\) has Zhu image
\((t^2+2t)-\tfrac35(3t)=t(t+1/5)\) by \eqref{eq:products}
and \eqref{eq:bracket}. Both roots occur on the two minimal-model
modules \cite[\S5.1, (5.2)--(5.7)]{BR}. Since \(\omega\) strongly
generates \(V\), this gives the full algebra. With \(z=\bar\omega\),
\[
 A_s(V)=\mathbb C[t]/(t(t+1/5)),\qquad
 R_V=\operatorname{gr}A_s(V)=\mathbb C[z]/(z^2),\qquad \deg z=4 .
\]
Indeed the null vector gives \(z^2=0\) in \(R_V\), and \(t\) has nonzero
symbol in degree four since states of smaller weight give only scalars.
The evaluations at \(0\) and \(-1/5\) both have target \(\mathbb C\)
and graded kernel \((z)\). The lowest conformal weight selects evaluation
at \(-1/5\). This specifies a quotient map even for a Higgs branch
consisting of a single point.

The torus-correlator construction also gives the scalar algebra for this series of Virasoro models \cite[\S5.1]{PanPeelaers}.

\subsection{Quantization of minimal nilpotent orbit closures}\label{subsec:three-affine}

Let \(V=L_k(\mathfrak g)\) be a simple affine vertex algebra with its
Sugawara conformal vector. All current generators are even of weight one,
so \(s=1\) and \(I_{\rm odd}=0\). Put \(U=U(\mathfrak g)\),
\(S=S(\mathfrak g)=\mathbb C[\mathfrak g^*]\). Normalize the invariant
form so that long roots have squared length two. Write \(\varpi_i\) for
the fundamental weights relative to the chosen simple roots. Let \(h^\vee\) be the
dual Coxeter number, \(\rho\) the half-sum of positive roots and
\(\theta\) the highest root. For dual bases \(X_a,X^a\) the quadratic
Casimir and its eigenvalue on a highest-weight module of weight \(\lambda\)
are
\begin{equation}\label{eq:basic-sugawara}
 \Omega\coloneqq \sum_a X_aX^a,\qquad c_\lambda=(\lambda,\lambda+2\rho),
 \qquad t=\frac{\Omega}{2(k+h^\vee)}\quad\text{in }A_s(V).
\end{equation}
Write \(Q\in S^2(\mathfrak g)\) for the principal symbol of \(\Omega\)
in the Poincar\'e--Birkhoff--Witt (PBW) filtration.
The current map \(U\to A_s(V)\) gives the quotient PBW filtration
with degrees doubled. Indeed \(S\to R_V\to\operatorname{gr}A_s(V)\)
is surjective by strong generation and Lemma~\ref{lem:ramond-symbol}.
Lifting homogeneous polynomials in the current symbols gives each
filtration piece by induction. This applies also to the quotient filtration
on \(\mathcal Q(V)\).

In each of the three examples of \eqref{eq:basic-affine-blocks} below, \(A_s(V)\simeq\mathbb C\times B\), with the first
projection given by the action on the vacuum line. The first two rows of \eqref{eq:basic-affine-blocks} give the proposed affine Schur vertex algebras of
\((A_1,A_3)=(A_1,D_3)\) and \((A_1,D_4)\)
\cite[(5.12)]{BR}, \cite[\S5, (5.38)]{SXY}.
The third row describes the four-punctured \(A_1\) sphere, which gives conformal
\(SU(2)\) gauge theory with four fundamental hypermultiplets (\(N_f=4\)).
Its relative BRST vertex algebra is \(L_{-2}(\mathfrak{so}_8)\)
\cite[\S5.1]{BLL}, \cite[Theorem~A.2]{AraClass}.
In type \(A_2\) let \(W\subset S^2(\mathfrak
{sl}_3)\) be the adjoint summand and put
\(J_3=(\operatorname{sym}W,\Omega+3/2)\), where \(\operatorname{sym}:S\to U\)
is PBW symmetrization and parentheses generate a two-sided ideal.
In type \(D_4\) let \(J_{\rm Jos}\) be the Joseph ideal.
Write \(Y_{\mathfrak g}\subset\mathfrak g^*\) for the closure of the
minimal nonzero nilpotent orbit, using the invariant form to identify
\(\mathfrak g^*\) with \(\mathfrak g\).
\begin{equation}\label{eq:basic-affine-blocks}
\begin{array}{c|c|c|c|c}
 \text{4d theory}& V & B=\mathcal Q(V)& h_{\min}&\operatorname{gr}\mathcal Q(V)\\ \hline
 (A_1,A_3)&L_{-4/3}(\mathfrak{sl}_2)& U/(\Omega+4/9)&-1/3&S/(Q)\\
 (A_1,D_4)&L_{-3/2}(\mathfrak{sl}_3)& U/J_3&-1/2&\mathbb C[Y_{\mathfrak{sl}_3}]\\
 SU(2),\ N_f=4&L_{-2}(\mathfrak{so}_8)& U/J_{\rm Jos}&-1&\mathbb C[Y_{\mathfrak{so}_8}]
\end{array}
\end{equation}
The column \(B\) describes the second factor as an associative algebra. In the filtration
induced by the currents, degree zero is the diagonal copy of \(\mathbb C\).

At the two admissible levels the decomposition into simple factors follows
from the product theorem of Arakawa and van Ekeren
\cite[Lemma~3.3 and Theorem~3.4]{AvE}. In the first row, the allowed
\(\mathfrak{sl}_2\) highest weights, in units of the fundamental weight,
are \(0,-2/3,-4/3\) \cite[Proposition~3.5 and Theorem~3.4]{AdM}. The
last two have \(c_\lambda=-4/9\). In the second row, the finite parts
in Dynkin coordinates (coefficients of the fundamental weights) are
\((0,0),(-3/2,0),(0,-3/2),(-1/2,-1/2)\)
\cite[Proposition~4.4 and Theorem~5.4]{Per}.
The three nonvacuum values of \(\lambda+\rho\) form part of one Weyl
orbit, so they give a single factor with \(c_\lambda=-3/2\).
The minimum-norm criterion also singles out the admissible
annihilator and its orbit support \cite[Theorem~1.1 and Proposition~1.2]{AvEM}.
Appendix~\ref{app:basic-affine} identifies the defining ideals and proves
the PBW assertion for the rank-one traceless matrix variety \(Y_{\mathfrak{sl}_3}\).
The second row of \eqref{eq:basic-affine-blocks} is the case \(n=3\) of Theorem~\ref{thm:odd}, with \(J_3=J_{-\rho/2}\) and \(Y_{\mathfrak{sl}_3}=Y_1\).

For the nonadmissible third row, Arakawa and Moreau give the decomposition
and describe the PBW ideal of the Joseph quotient
\cite[\S2, Proposition~2.2, Theorem~3.1 and Table~1]{AMor}.
In Bourbaki numbering the weight \(-\varpi_2=-\theta\) belongs to the Joseph factor. Since \((\rho,\theta)=5\), it gives \(c_{-\theta}=2-10=-8\).
With \(h^\vee=2,3,6\) in the three rows, \eqref{eq:basic-sugawara}
gives the nonvacuum values \(-1/3,-1/2,-1\), respectively. Both factors
are nonzero in each row. By Section~\ref{subsec:lowest-conformal-weights}
the two scalar values of \(t\) exhaust the lowest conformal weights
and both are attained. The negative value is therefore \(h_{\min}\),
and projection onto \(B\) gives \(\mathcal Q(V)\).

\begin{theorem}\label{thm:selection}
For each of the three vertex algebras in \eqref{eq:basic-affine-blocks},
the ideal \(I_H=(t-h_{\min}\mathbf1)\) is the largest finite-dimensional
two-sided ideal of \(A_s(V)\) and the kernel of its unique primitive
quotient of maximal Gelfand--Kirillov dimension. It is the annihilator
of the lowest-energy space of every simple Ramond module attaining the
minimum, in particular of any such highest-weight module in affine
category \(\mathcal O\). Moreover,
\[
 \operatorname{gr}I_H=\operatorname{Nil}(\operatorname{gr}A_s(V)),
 \qquad
 (R_V)_{\rm red}\ \xrightarrow[\ \overline{\pi}_H\ ]{\ \sim\ }\ 
       \operatorname{gr}\mathcal Q(V)=\mathbb C[Y_{\mathfrak g}] .
\]
Here \(\operatorname{Nil}\) denotes the nilradical. In each of these
three algebras \(I_H\) is the unique two-sided ideal with this associated
graded ideal.
\end{theorem}
\begin{proof}
Put \(h=h_{\min}\) and \(A=A_s(V)\). The central idempotent
\(e_{\rm vac}=\mathbf1-t/h=(1,0)\) spans \(I_H\). The factor \(B\) is simple by the admissible product theorem
\cite[Theorem~3.4]{AvE} in types \(A_1,A_2\), and by maximality of the
Joseph ideal \cite[\S2 and Theorem~3.1]{AMor} in type \(D_4\).
Its associated graded in \eqref{eq:basic-affine-blocks} is infinite-dimensional. These facts give the assertion
about finite-dimensional ideals, and any nonzero \(B\)-module is faithful.
The two primitive quotients have Gelfand--Kirillov dimensions \(0\)
and \(\dim Y_{\mathfrak g}=2,4,10\), respectively, in the three cases
(the latter dimension is \(2h^\vee-2\)).

The idempotent has doubled filtration degree four (PBW degree two). An element of lower
degree is a scalar plus a linear current. Its image in \(B\) could vanish
only if both terms vanished, since \(\mathfrak g\) is simple and acts
nontrivially, with zero intersection with the scalars. Thus
\(\operatorname{gr}I_H\) is the line spanned by the image of \(Q\), and
its square vanishes by idempotence. The quotient of \(\operatorname{gr}A\)
by this line is the reduced ring \(\operatorname{gr}B\) in the table.
This proves the nilradical equality. The other three ideals of
\(\mathbb C\times B\) have dimension zero or infinite dimension,
so none has this graded line.

Finally \(Y_{\mathfrak{sl}_2}\) is the quadric \(Q=0\), and in all three
cases \(X_V=Y_{\mathfrak g}\) inside \(\mathfrak g^*\)
\cite[Theorem~1.1(1)]{AMor}. The composite \(S\to R_V\to\operatorname{gr}B\)
sends \(x\in\mathfrak g\) to the restriction of the linear function \(x\)
to \(Y_{\mathfrak g}\). Its kernel is the defining ideal of this orbit
closure, also the kernel of \(S\to(R_V)_{\rm red}\). Since \(S\to R_V\)
is onto, this proves the claimed isomorphism through the canonical symbol map.
\end{proof}
Corollary~\ref{cor:basic-full-symbols} gives a presentation of the full
graded Zhu algebra in each case.

These central values also occur in the physical current products. For long roots of square length two and deformation parameter one, the scalar term in the product of two orthonormal currents is \(\mu\delta^{AB}/2\) in the convention of Dedushenko and Wang. The normal product is orthogonal to lower degrees and its invariant contraction has zero symbol on the nilpotent cone. Contracting the scalar term therefore gives \(\Omega=(\dim\mathfrak g)\mu/2\). Their values \(\mu=-8/27,-3/8,-4/7\) thus give \(\Omega=-4/9,-3/2,-8\), respectively \cite[(2.19), (3.9), (3.11), (3.14)]{DW}. See also the first two products in \cite[(5.9) and (5.19)]{PanPeelaers} and the \(SO(8)\) product in \cite[\S4 and Tables~1 and~5]{Min3d}. These orbit quantizations, including the Joseph quotient in type \(D_4\), are discussed in \cite[\S3.1]{DW}. Theorem~\ref{thm:selection} identifies the projection from each full Zhu algebra, its graded kernel and the induced map on symbols.

\subsection{Different central characters for the same associated variety}
\label{subsec:two-central-characters}

For the \((A_1,D_5)\) theory the proposed Schur vertex algebra is
\(V=L_{-8/5}(\mathfrak{sl}_2)\) \cite[(5.12), \(n=2\)]{BR}. At a boundary level
\(k=-2+2/q\) with odd \(q\ge3\), the finite highest weights in the
admissible list are \(m_j=-2j/q\), \(0\le j<q\)
\cite[Proposition~3.5]{AdM}. The nonzero labels pair under the
shifted Weyl reflection \(m\mapsto-m-2\). Thus \(j\) and \(q-j\)
give one simple factor with
\[
 c_j=\tfrac12 m_j(m_j+2)=-\frac{2j(q-j)}{q^2},\qquad
 h_j=\frac{c_j}{2(k+2)}=-\frac{j(q-j)}{2q}.
\]
By the product theorem and the rank-one PBW calculation in
Lemma~\ref{lem:rank-one-pbw}, at \(q=5\) the full algebra is
\begin{equation}\label{eq:basic-q5}
 A_s(V)=\mathbb C\times U/(\Omega+8/25)\times U/(\Omega+12/25).
\end{equation}
The two nonvacuum projections evaluate \(t\) at \(-2/5\) and \(-3/5\),
respectively. Both give the same map on current symbols
\(S\twoheadrightarrow S/(Q)\), the coordinate ring of the nilpotent
cone in \(\mathfrak{sl}_2^*\). This cone is \(X_V\)
\cite[Theorem~9.3]{AraW}. Hence both projections induce the reduction
map \(R_V\twoheadrightarrow (R_V)_{\rm red}=S/(Q)\) on \(C_2\)-classes.

Write \(\mathfrak m=\ker\epsilon\) for the kernel of the augmentation \(\epsilon:U\to\mathbb C\), and set
\(g=(\Omega+8/25)(\Omega+12/25)\). By \eqref{eq:basic-q5} the
kernel \(K\) of the current map is the intersection of \(\mathfrak m\)
with the two central principal ideals. Their generators differ by
\(4/25\), so their intersection is \(gU\). Since
\(\epsilon(g)=96/625\ne0\), \(gU+\mathfrak m=U\) and
\(gu\in\mathfrak m\) exactly when \(u\in\mathfrak m\).
Thus \(K=g\mathfrak m=(\Omega+8/25)(\Omega+12/25)\mathfrak m\).
The current map carries the PBW filtration, with degrees doubled,
onto the conformal filtration, as in Section~\ref{subsec:three-affine}.
Since \(S\) is a domain, each nonzero \(gu\) has principal symbol
\(Q^2\sigma(u)\). As \(\operatorname{gr}\mathfrak m=S_+\), the
positive-degree ideal, this gives
\[
 \operatorname{gr}K=Q^2 S_+,\qquad
 \operatorname{gr}A_s(V)=S/(Q^2 S_+).
\]
Both nonvacuum projections induce \(S/(Q^2 S_+)\to S/(Q)\).
The target is a domain, since \(Q\) is the irreducible
quadratic equation of the nilpotent cone. The common kernel
\(N=(\bar Q)\) satisfies \(N^2=\mathbb C\bar Q^2\ne0\) and
\(N^3=0\). Indeed \(S_+\bar Q^2=0\), and \(Q^2\) has PBW
degree four while \(Q^2 S_+\) starts in degree five. Thus \(N\)
is the nilradical.
Removing the finite-dimensional vacuum summand alone retains both
infinite-dimensional factors.

In fact the full symbol map \(\eta:R_V\to\operatorname{gr}A_s(V)\) is an isomorphism here. Arakawa and Dai give a surjection \(S/(Q^2S_+)\twoheadrightarrow R_V\) by sending \(e,h,f\) to the corresponding current classes \cite[(2.1)--(2.2), \(m=2\)]{ADFree}. Their quadratic polynomial \(h^2+4ef\) equals \(2Q\). Composing this surjection with \(\eta\) and the PBW identification above fixes all three generators of \(S/(Q^2S_+)\). Both maps are therefore isomorphisms, and \(\eta\) preserves the Poisson bracket. In particular the nonzero class \(\bar Q^2\) survives in the full Zhu symbols.

There is also a module-theoretic way to choose a projection. Spectral
flow of the vacuum by the dominant minuscule coweight \(\nu\) shifts
its conformal weight to \(k(\nu,\nu)/2=k/4\). The vacuum attains the lowest
energy in the flowed module, as shown in Lemma~\ref{lem:basic-vacuum-flow}.
In the three cases of Theorem~\ref{thm:selection} such a flow realizes
the minimum. At \(k=-8/5\) it gives \(-2/5\) and its lowest-energy space
is faithful for the middle factor of \eqref{eq:basic-q5}. The minimum over
all simple Ramond modules is \(-3/5\), attained on the last factor,
so \(\mathcal Q(V)=U/(\Omega+12/25)\). The two kernels are already
distinguished by \(t+(2/5)\mathbf1\), which maps to zero in the quotient acting on the flowed vacuum module and to \(-\tfrac15\mathbf1\) in the minimum quotient.

In the star product of \cite[(5.8)--(5.9), (5.14)--(5.17)]{PanPeelaers}, write \(\zeta\ne0\) for the deformation parameter. The generators \(e=X/\zeta,\ f=-Y/\zeta,\ h=2Z/\zeta\) satisfy the relations of Lemma~\ref{lem:rank-one-pbw}, with \(h\) corresponding to \(H_1\). Thus
\[
 \Omega=\frac{2Z\star Z-X\star Y-Y\star X}{\zeta^2}
        =-\tfrac12(1+\xi^2)=-\tfrac{12}{25}
 \qquad(\xi=\mathrm i/5).
\]
Equivalently, for \((A_1,D_{2n+1})\) Dedushenko and Wang obtain \(\mu=-4n(n+1)/(3(2n+1)^2)\) with the FI parameter fixed by \(R\)-symmetry mixing \cite[(3.22)--(3.25)]{DW}. At \(n=2\) this gives \(\Omega=3\mu/2=-12/25\).
The effective central charge in the torus calculation of Pan and Peelaers is \(12/5\), so \((c_{\rm 2d}-c_{\rm eff})/24=-3/5\) with \(c_{\rm 2d}=-12\). Here the torus calculation gives the central value of the minimum projection. The minimum over our Ramond category follows independently from the admissible factors.

\subsection{Two quantizations at the lowest weight admitting full support}\label{subsec:equal-full}
For a nonzero unital quotient \(Q\) of \(A_s(V)/I_{\rm odd}(V)\) on which
\(t=h\mathbf1\), use the quotient filtration and the canonical surjection
\(\pi_Q:R_V\twoheadrightarrow\operatorname{gr}Q\). We say that \(Q\) has
\emph{full reduced support} if the closed immersion
\((\operatorname{Spec}\operatorname{gr}Q)_{\rm red}\hookrightarrow X_V\)
induced by \(\pi_Q\) is an isomorphism. Write \(h_{\rm full}\) for the
least real \(h\) admitting such a quotient, when this least value exists.
The stronger condition requires \(\pi_Q\) itself to induce a graded Poisson
isomorphism \((R_V)_{\rm red}\xrightarrow{\sim}\operatorname{gr}Q\).
The absolute minimum \(h_{\min}(V)\) in Definition~\ref{def:ramond-minimum}
ranges over all simple Ramond modules.

Let \(Y\) be the simple small \(\mathcal N=4\) algebra of central charge \(-9\),
and let \(F_1,F_2\) be single symplectic fermion pairs. For
\((g_1,g_2)\in\{\pm1\}^2\), let \(g_i\) act by the sign on \(F_i\) and let
\(g_1g_2\) act by the flavor center on \(Y\). The superscripts \(+,-\)
denote the vertex parity eigenspaces in each factor. In four dimensions the
two signs act by charge conjugation on their respective free vectors, and
their product acts on the adjoint hypermultiplet of \(\mathcal N=4\)
\(SU(2)\) Yang--Mills. Under the gauging and local-projection assumptions
of Section~\ref{subsec:diagonal-sign}, the fixed-point algebra below is
the Schur algebra of that theory. The sign acts trivially on the commuting
Cartan pair modulo its Weyl group, so the Higgs branch in that interpretation
is the nilpotent cone \(\mathcal N\) of \(\mathfrak{sl}_2\).
Write \(H_{\rm C}\) for the horizontal Cartan element and
\(Q_c=U(\mathfrak{sl}_2)/(\Omega-c)\), with \(\Omega=ef+fe+H_{\rm C}^2/2\).

\begin{proposition}[Nonuniqueness at the minimum full-support weight]\label{prop:full-minimum}
Let \(V=(Y\otimes F_1\otimes F_2)^{\{\pm1\}^2}\), so that
\[
 E=Y^+\otimes F_1^+\otimes F_2^+,\qquad
 V=E\oplus(Y^-\otimes F_1^-\otimes F_2^-).
\]
Then \(h_{\rm full}=-5/8\). At this value there are two quotients
\(Q_{-3/8}\) and \(Q_{-1/2}\) with distinct kernels in \(A_s(V)\).
For each, the canonical symbol map identifies \((R_V)_{\rm red}\) with
\(\operatorname{gr}Q_c=\mathbb C[\mathcal N]\) on the same current symbols.
Consequently \(-5/8\) is also the least weight for the stronger condition.
The two quotients are nonisomorphic as associative algebras.
\end{proposition}
\begin{proof}
Two parent sectors restrict to the Ramond twist of \(V\). For the two negative signs, take the half-flowed vacuum of \(Y\) and the two sign-twisted fermion vacua. The flowed energy is \(L_0-(H_{\rm C})_0/2+k/4\), \(k=-3/2\); the bottom is spanned by \((J^e_{-1})^m\mathbf1\). Indeed only this creation mode has zero improved energy, and application of \((J^f_1)^m\) gives \(m!\prod_{i=0}^{m-1}(k-i)\ne0\). For one negative sign use the untwisted \(Y\)-module with horizontal highest weight \(-1\) \cite[Propositions~6.1--6.3]{AdamNfour}, one twisted fermion vacuum and one ordinary vacuum. On both ground spaces the odd operators of \(V\) vanish by parity. At this level the Sugawara formula gives \(t_Y=\Omega\). The two total energies and the resulting quotients are
\[
 -3/8-1/8-1/8=-5/8,\quad Q_{-3/8};
 \qquad -1/2-1/8+0=-5/8,\quad Q_{-1/2}.
\]
The zero-mode images on the \(Y\) tops are generated by currents: use strong generation by currents and supercurrents in the flowed sector (odd zero modes vanish), and the ordinary Zhu current presentation in the untwisted sector \cite{AdamNfour}. The even tensor factors act on the tensor of tops by their individual zero modes. Each resulting image is a nonzero quotient of \(Q_c\). Its PBW symbols are \(\mathbb C[\mathcal N]\) before taking this quotient. A nonzero proper ideal has symbols supported, in the quotient, on a proper invariant subset, hence at the origin. The resulting finite-dimensional representation would have Casimir \(m(m+2)/2\) for some \(m\ge0\), impossible here. Thus both images are the indicated algebras. Distinct kernels already follow from the two different images of the same Casimir. Flavor spin is at most conformal weight on the strong generators of \(Y\), hence on their products. Spin \(j\) occurs once in \(Q_c\), in PBW degree \(j\), by the harmonic decomposition of the cone. This bounds the induced filtration above by doubled PBW; current products give the reverse inclusion.

For completeness, the reduced symbols of \(V\) are precisely the cone. At the principal slice the moment map for \(Y^+\) has reduced inverse image a point: principal DS sends \(Y\) to one symplectic fermion pair \(F_0\) \cite[Theorem~14, \(p=2\)]{ACGY}, intertwines the flavor center with fermion parity on the two surviving supercurrents, and gives the classical slice by \cite[Theorem~6.1(ii)]{AraClass}. The point maps to the nilpotent element by the contracting grading.
Here \(\mathcal V^{(2)}=Y\), and the \(p=2\) doublet
\(\mathcal A^{(2)}\) consists of one symplectic fermion pair \cite[\S2]{AMDoubletCheck}.
Its even weight-two line fixes the reduced Virasoro vector by its
translation action. On the open chart of matrices \(\left(\begin{smallmatrix}a&b\\u&-a\end{smallmatrix}\right)\) with \(u\ne0\), upper unipotent and diagonal conjugations give coordinates \(a,u\) and the slice parameter \(a^2+bu\). The conjugations are algebraic in \(PGL_2\), which acts on \(Y^+\); their translates identify the inverse image of the nonzero locus with the nonzero nilpotent orbit. Put \(A=(R_{Y^+})_{\rm red}\) and \(I=(\bar J^e,\bar J^h,\bar J^f)A\).
In \(A/I\) only the horizontal tops can remain, in degrees
\(2\ell(\ell+1)\), \(\ell\ge0\), by \cite[Theorem~2.5]{CGLNfour}.
Their successive gaps grow without bound, so some power of any
homogeneous element of positive degree vanishes modulo \(I\).
If such an element \(w\) vanishes on the three principal opens of
the current coordinates, \(I^M w=0\) for some \(M\), since \(I\)
has three generators. From \(w^n\in I\) we obtain \(w^{nM+1}=0\).
In particular the quadratic cone equation, which vanishes on these
opens by the slice calculation, vanishes in \(A\). Each positive-degree
homogeneous element of \(A\) now restricts to a function on the
punctured cone. Normality extends it, homogeneously, to the cone.
Subtract the pullback of that extension and apply the preceding
argument to the difference. This proves surjectivity of the cone
coordinate ring onto \(A\); restriction to the punctured cone proves
injectivity. This gives \((R_{Y^+})_{\rm red}=\mathbb C[\mathcal N]\). The two even fermion factors are \(C_2\)-cofinite. The maps from \((R_E)_{\rm red}\) onto \((R_V)_{\rm red}\) and then onto either \(\operatorname{gr}Q_c\) fix all moment symbols in the composite. Both therefore identify the standard symbols.

Let \(Q\) be a full-support quotient at real scalar stress \(h\).
The canonical symbol of \(e\) is nonnilpotent, since its restriction to
the reduced cone is a nonzero linear function. The horizontal adjoint
action is locally finite, so \(\operatorname{ad}e\) is locally nilpotent
on \(Q/Q(e-1)\). If
\(\operatorname{Wh}(Q)=(Q/Q(e-1))^{\operatorname{ad}e}\) were zero,
this quotient module would vanish. Writing \(1=y(e-1)\) and comparing
the finitely many \(H_{\rm C}\)-weight components from the lowest upwards
would then give \(y_{2j}=-e^j\) for every \(j\ge0\). This contradicts
finite weight support, since no \(e^j\) vanishes. Thus \(\operatorname{Wh}(Q)\ne0\).

For \(H=L_0\), the inclusion of \(E\) followed by projection gives \(A_H(E)\to Q\).
The principal reduction of the even algebra is
\(F_0^+\otimes F_1^+\otimes F_2^+\) by exactness, parity equivariance
and the doublet reduction \cite[Theorem~14]{ACGY}. For the improved
Hamiltonian, projection of a cocycle \(v\) to its Zhu class is a chain
map: the BRST differential there is the supercommutator with
\(c([J^e]-1)\). Closed representatives multiply by the star product;
boundaries map to boundaries, circle products to zero, and the vacuum
to the unit. Taking zeroth cohomology, using the rank-one finite
Whittaker identification \cite[Proposition~3.4]{AraW}, and transporting
to \(H\) as below gives the unital algebra homomorphism
\[
 \Psi:\bigotimes_{i=0}^2 A(F_i^+)\longrightarrow\operatorname{Wh}(Q).
\]
Put \(x=H_{\rm C}/2\), \(j=J^x\), \(H'=H-j_0\) and
\(\kappa_x=k(x,x)=-3/4\). Li transport uses the positive exponential
\[
 U=\exp\Bigl(\sum_{r\ge1}\frac{(-1)^{r+1}}r\,j_{(r)}\Bigr),
 \qquad U:A_{H'}\longrightarrow A_H ,
\]
where each Hamiltonian is paired with its Hamiltonian twist on \(V\) and the same transport restricts to \(E\). As in
Lemma~\ref{sphere:leg}, \(U\omega=\omega+j+\kappa_x/2\),
\(U(\partial j)=\partial j-\kappa_x\) and \([\partial j]_H=-[j]_H\).
The charged ghost stress contributes zero. The improved stress therefore
acts by \(h-\kappa_x/2=h+3/8\). Each of the three commuting stresses has
possible values \(-1/8,0,3/8,1\) \cite[Theorem~1.1 and \S3.3]{ACFerm}.
If \(h<-5/8\), their sum is below \(-1/4\), leaving only \(-3/8\).
Its entire central block is the tensor product of three one-dimensional
\(-1/8\) blocks.

Choose the two highest components \(B,D\) of the small \(\mathcal N=4\)
supercurrents. Normalize their order and one scalar so that
\(B_{(1)}D=J^e\). Their simple pole is proportional to \(\partial J^e\).
Affine primarity and the highest-weight condition give
\(J^e_{(n)}B=J^e_{(n)}D=0\) for \(n\ge0\) and
\(j_{(n)}B=j_{(n)}D=0\) for \(n>0\); both have \(j_0\)-charge \(1/2\)
\cite[\S5]{AdamNfour}. With \(b_i,d_i\) the ordered generators of \(F_i\)
of double pole \(+1\), set \(O=B b_1 b_2\) and \(P=d_2 d_1 D\).
These vertex-odd fields are invariant under the two signs. Both have
weight \(7/2\) for \(H\) and weight \(3\) for \(H'\). The vanishing
\(J^e\)-modes make them closed in the DS complex of the extension.
Their improved product representative
\[
 C=\operatorname*{Res}_{z=0}\frac{(1+z)^3}{z}Y(O,z)P
\]
is even and lies in \(E\), so it is a closed representative in the DS
complex of \(E\). The positive \(j\)-modes kill both \(O\) and \(P\).
Thus \(UP=P\), and Li's field identity contributes the factor
\((1+z)^{1/2}\) from the charge of \(O\). As an equality of states this gives
\begin{equation}\label{eq:full-odd-transport}
 \boxed{\displaystyle
 UC=\operatorname*{Res}_{z=0}\frac{(1+z)^{7/2}}{z}Y(O,z)P=O*_H P}.
\end{equation}
In \(A_s(V)\) the class on the right of \eqref{eq:full-odd-transport} is a product of odd classes, so
\([UC]_H\) maps to zero in \(Q\). The comparison on representatives
therefore sends the chiral reduction of \(C\) to zero in
\(\operatorname{Wh}(Q)\).

In chiral cohomology \(J^e\) represents \(1\) and \(\partial J^e\)
represents zero. The images of \(B,D\) give the fermion pair \(b_0,d_0\)
in \(F_0\) with double pole \(+1\). On each sign-twisted ground line the
two-point contraction at \(1+z,1\) is
\[
 \sum_{r\in1/2+\mathbb Z_{\ge0}} r(1+z)^{-r-1}
 =\frac{1+z/2}{z^2\sqrt{1+z}} .
\]
Twisted associativity identifies the local expansion of the product with
the matrix elements of its coefficient states inserted at \(1\); projection
to the ground line gives their zero modes. In the order
\(b_0 b_1 b_2 d_2 d_1 d_0\) the three contractions are nested and have
total sign \(+1\). Thus \(C\) acts on the triple ground line by
\[
 [z^6](1+z)^{3/2}(1+z/2)^3=-\frac{1}{1024}.
\]
Let \(\varepsilon\) denote the central idempotent of the triple \(-1/8\) block in the source of \(\Psi\).
On every other block the sum of the three stresses plus \(3/8\)
is invertible, while its image under \(\Psi\) is zero at the candidate
\(h=-3/4\). Hence \(\Psi(\varepsilon)=1\). The computed class of \(C\)
on this one-dimensional block is \(-\varepsilon/1024\). Since its
image vanishes by \eqref{eq:full-odd-transport}, this contradicts
\(\operatorname{Wh}(Q)\ne0\). This excludes \(h=-3/4\), the only
candidate below \(-5/8\). The two quotients already constructed attain
\(-5/8\) with the same standard symbols, proving minimality for both conditions.

Finally, \(z=H_{\rm C}/2\) gives the translation generalized Weyl algebra with \(fe=p_c(z)=c/2-z(z+1)\). The two roots of \(p_c\) are distinct for \(c=-3/8\) and coincide for \(c=-1/2\). The dimensions of \(HH^3(Q_c,Q_c)\) are respectively zero and one by \cite[Theorem~1.2]{FSSWeyl}. Thus the algebras are nonisomorphic even after forgetting the filtration.
\end{proof}
Choosing between these quantizations by a physical twisted trace would require its pairing on the Zhu algebra of the specified four-dimensional realization.
\section{Ramond Zhu Quotients of Affine and
  \texorpdfstring{\(W\)}{W}-Algebras}
\label{sec:admissible-quantization}

In an affine vertex algebra the Virasoro class can select a primitive
quotient of \(U(\mathfrak g)\). Identifying its entire PBW ideal is
what determines whether its symbols give the reduced orbit closure.
After Drinfeld--Sokolov reduction the analogous calculation takes
place on a Slodowy slice. In the subregular series the two ordered
products of charged fields retain the central character in their
lower coefficients.

\subsection{Square-zero nilpotent orbit closures}\label{subsec:odd-square-zero}

Let \(n=2m+1\ge3\), \(\mathfrak g=\mathfrak{sl}_n\), and
\(V=L_{-n/2}(\mathfrak g)\). In the four-dimensional correspondence
this is the proposed Schur vertex algebra of the \(D_2[SU(2m+1)]\)
Argyres--Douglas theory, obtained from a full puncture and an irregular
singularity of type \(A_{2m}\) \cite[\S~III, preceding (21)]{XYY}.
Use \(U,S,\rho,\Omega,t\) as in
Section~\ref{subsec:three-affine}. For a finite highest weight
\(\lambda\), put \(J_\lambda=\operatorname{Ann}_U L_{\mathfrak g}(\lambda)\),
where \(L_{\mathfrak g}(\lambda)\) is the simple highest-weight module
for the upper triangular Borel. Write \(Y_m\) for the nilpotent orbit
closure of Jordan type \((2^m,1)\). In terms of the matrix units
\(E_{ij}\in\mathfrak{gl}_n\), define
\[
 \mathbf E_{ij}=E_{ij}-\delta_{ij}I_n/n\in\mathfrak{sl}_n\subset U,
 \qquad \mathbf E=(\mathbf E_{ij})_{i,j=1}^n .
\]
In the definition of an entry, \(I_n\) is the identity matrix in
\(\mathfrak{gl}_n\). In a matrix identity over \(U\) or its quotient,
\(I_n\) denotes the scalar identity matrix over that algebra.
Matrix products use the displayed order. Let
\(X=(\sigma_{\rm PBW}\mathbf E_{ij})\) be the commutative
symbol matrix. Under the trace pairing its entries are the transposed
coordinate functions on traceless matrices.

\begin{theorem}\label{thm:odd}
The lowest conformal weight is \(h_{\min}=-m(m+1)/4\), and the current
map identifies \(\mathcal Q(V)\) with \(U/J_{-\rho/2}\), with PBW degree \(d\) corresponding to doubled conformal degree \(2d\). Its defining
relations in \(U\) are the entries of
\begin{equation}\label{eq:quantumsquare}
 \mathbf E^2-\tfrac n2\mathbf E+\tfrac{n^2-1}{16}I_n=0
 \qquad\text{in }\operatorname{Mat}_n(\mathcal Q(V)).
\end{equation}
In the PBW filtration,
\[
 \operatorname{gr}_{\rm PBW}J_{-\rho/2}
   =\big((X^2)_{ij}:1\le i,j\le n\big)=I(Y_m).
\]
With linear functions in degree two the canonical symbol map induces
\((R_V)_{\rm red}\simeq\operatorname{gr}\mathcal Q(V)=\mathbb C[Y_m]\)
as graded Poisson algebras.
\end{theorem}
\begin{proof}
Here \(k+h^\vee=n/2\) in lowest terms. The admissible affine Zhu algebra
is a product of the simple rings \(U/J_\lambda\), indexed once per
shifted Weyl orbit \cite[Lemma~3.3 and Theorem~3.4]{AvE}.
The minimum of \(\|\lambda+\rho\|^2\) occurs at
\(\lambda=-\rho/2\), and every minimizer gives the same ideal
\cite[Theorem~1.1 and Proposition~1.2]{AvEM}. Since \(t=\Omega/n\),
\[
 c_*=\|\rho/2\|^2-\|\rho\|^2=-n(n^2-1)/16,\qquad
 h_{\min}=c_*/n .
\]
Each factor has a simple module, so its scalar is attained. These scalars
exhaust \(\mathcal E_{\rm R}(V)\) by Section~\ref{subsec:lowest-conformal-weights}.
The component of \(t-h_{\min}\mathbf1\) on this factor is zero and all
its other components are invertible. Projection therefore gives the
asserted quotient, since the algebra is purely even.

To compute the initial ideal (the associated graded ideal for the PBW filtration), symmetrize each entry of \(X^2\).
The resulting matrix \(D\) has \(D=\mathbf E^2-(n/2)\mathbf E\) and
\(\operatorname{tr}D=\Omega\), since
\(\sum_l[\mathbf E_{il},\mathbf E_{lj}]=n\mathbf E_{ij}\).
Per\v se's generator of the kernel of \(U\to A_s(V)\) is
\((-1)^{n-2}D_{1n}\) \cite[Proposition~4.4]{Per}. In fact \cite[\S3, Proposition~4.4]{Per} uses
\(e_{\epsilon_i-\epsilon_j}=[e_{j-1},e_{\epsilon_i-\epsilon_{j-1}}]\)
for \(j>i+1\). Thus \(e_{\epsilon_i-\epsilon_j}=(-1)^{j-i-1}E_{ij}\).
The Cartan combination is \(\sum_{i=1}^{n-1}(n-2i)h_i/n
=\mathbf E_{11}+\mathbf E_{nn}\); all the interior ordered products
have the common sign after the minus in \(v'\), and their \(n-2\)
half-commutators give the linear term of Proposition~4.4. The traceless entries of \(D\) span the adjoint translates of this generator, by equivariance and the simplicity of the adjoint representation. Imposing \(\Omega=c_*\) therefore gives
exactly \eqref{eq:quantumsquare}.

Let \(P=((X^2)_{ij})\) in \(S\). Over \(\mathbb C\), Weyman's Theorem~1 gives the entries of \(X^2\)
and \(T_1=\operatorname{tr}X\) as generators of the orbit-closure
ideal at exponent two \cite[Theorem~1]{Wey}. Equivalently all higher
characteristic coefficients vanish modulo these generators by Newton's
identities. In dimension \(2m+1\) the maximal square-zero orbit has
type \((2^m,1)\); its closure is irreducible. Restriction to
\(\mathfrak{sl}_n\) therefore gives \(P=I(Y_m)\), a prime ideal. The matrix relations
give \(P\subseteq\operatorname{gr}_{\rm PBW}J_{-\rho/2}\). The
associated variety of this primitive ideal is the denominator-two
orbit closure \(Y_m\) \cite[Theorem~1.1]{AvEM}, so the initial ideal is contained in its radical \(P\).
Together the two inclusions give equality of ideals.
The affine associated variety is the same embedded \(Y_m\)
\cite[Theorems~9.3 and~9.5]{AraW}. Both \(S\to(R_V)_{\rm red}\) and
\(S\to\operatorname{gr}\mathcal Q(V)\) restrict linear functions to
\(Y_m\). Surjectivity of \(S\to R_V\) now identifies the kernel of
\(\pi_H\) with \(\operatorname{Nil}(R_V)\). For \(\mathcal K=\ker(U\to A_s(V))\), the surjections
\(R_V\to\operatorname{gr}A_s(V)=S/\operatorname{gr}\mathcal K\to S/P\)
then give \(\sqrt{\operatorname{gr}\mathcal K}=P\). In particular
\(\operatorname{gr}I_H=P/\operatorname{gr}\mathcal K=\operatorname{Nil}(\operatorname{gr}A_s(V))\).
All these quotient filtrations are induced by the currents.
\end{proof}

The same filtered algebra has a differential-operator realization.
Let \(G_0=\operatorname{Gr}(m+1,n)\), the Grassmannian of subspaces,
and let \(K_{G_0}\) be its canonical bundle. Write
\(\mathscr D_{K^{1/2}}\) for the sheaf of twisted differential
operators with class \(\tfrac12c_1(K_{G_0})\). Local operators glue
using half the logarithmic derivative of the canonical transition
functions. In the Pl\"ucker normalization \(K_{G_0}=\mathcal O(-n)\)
and \(\operatorname{Pic}(G_0)=\mathbb Z[\mathcal O(1)]\), so at these
odd values of \(n\) the half-canonical twist has no square-root line
bundle.
The realization by global twisted differential operators belongs to the localization framework of Beilinson--Bernstein and Borho--Brylinski \cite{BorhoBrylinskiII}. The following calculation fixes the twist and filtration of the factor selected here.

\begin{proposition}\label{prop:half}
The infinitesimal action induces a filtered isomorphism
\[
 U/J_{-\rho/2}\ \xrightarrow{\ \sim\ }\
 \Gamma(G_0,\mathscr D_{K^{1/2}}).
\]
For each \(d\), the image of \(F_d^{\rm PBW}U\) is the full space of
global operators of order at most \(d\). This is filtration piece
\(F_{2d}\) on the Zhu quotient.
\end{proposition}
\begin{proof}
On the open graph chart the module of distributions supported at the
origin realizes a simple scalar generalized Verma module. Its highest
weight is \(-n\varpi_{m+1}/2\), and its annihilator equals
\(J_{-\rho/2}\) by the minimum-norm criterion.
Lemma~\ref{lem:half-chart} gives the local calculation and identifies
the kernel on global operators. For surjectivity, the cotangent moment
map resolves \(Y_m\). Indeed its points are \((L,A)\) with
\(\operatorname{im}A\subset L\subset\ker A\), where inclusions allow
equality, and the inverse over rank \(m\) takes \(L=\ker A\).
The projection is proper and \(Y_m\) is normal \cite{KP}. Hence its
pullback identifies \(\mathbb C[Y_m]\) with
\(\Gamma(T^*G_0,\mathcal O)\), with linear functions of fiber degree one.
Principal symbols embed the associated graded of the global operators
in the latter ring. The composite from \(S\) is moment-map pullback for
the infinitesimal action, hence is onto. Lifting a symbol and then
subtracting its lift proves surjectivity at each order by induction.
For the symbol algebra of half-form operators see also
\cite[Proposition~5.1(ii) and \S5]{Bry}.
\end{proof}

For \(n=3\) the selected Casimir is \(-3/2\), and \eqref{eq:quantumsquare}
recovers the adjoint relation and the Euler specialization of
Lemma~\ref{lem:basic-a2}. For \(n=5\) the orbit has type \((2,2,1)\)
and dimension \(12\), and the minimum quotient is the half-canonical
algebra on \(\operatorname{Gr}(3,5)\). Per\v se's admissible list has
three shifted Weyl orbits in this case, with \(t=0,-1,-3/2\)
\cite[Proposition~5.3, Theorem~5.4 and Corollary~5.5]{Per}.
Thus the minimum projector is \(\tfrac43 t(t+1)\). Its complementary
ideal contains the infinite-dimensional factor of weight \(-1\), so
the finite-dimensional ideal in Theorem~\ref{thm:selection} no longer
describes the choice of quotient.

\subsection{Nondegenerate admissible levels and the Dynkin Hamiltonian}
\label{subsec:dynkin-ramond}

To determine which finite \(W\)-algebra quotient a Virasoro class
selects, we first compute its scalar on each factor. Let \(\mathfrak g\)
be complex simple of type \(A,D,E\), with Coxeter number \(h\) and dual
Coxeter number \(h^\vee=h\). Keep the form of
Section~\ref{subsec:three-affine} and identify the Cartan subalgebra
with its dual. For this choice of \(\mathfrak g\), take \(U=U(\mathfrak g)\),
\(S=S(\mathfrak g)\), and let \(J_\lambda\) denote the annihilator of the
simple highest-weight module for the positive roots fixed below. For the
remainder of this section assume
\begin{equation}\label{eq:nondegenerate-level}
 \kappa\coloneqq k+h^\vee=r/q,\qquad r,q\in\mathbb Z_{>0},\quad
 \gcd(r,q)=1,\quad r\ge h^\vee,\quad q\ge h .
\end{equation}
The numerator bound is admissibility. For these Lie types the
denominator bound is equivalent to nondegeneracy, that is,
\(X_{L_k(\mathfrak g)}=\mathcal N\), the full nilpotent cone
\cite[Theorem~9.3 and \S10]{AraW}.

For a nilpotent \(f\in\mathfrak g\) choose an \(\mathfrak{sl}_2\)-triple
\((e,h_f,f)\), put \(x=h_f/2\) and choose positive roots with \(x\)
dominant. At \(f=0\) take \(e=h_f=x=0\). Set
\(\mathfrak g_j\coloneqq \{u:[x,u]=ju\}\) and \(d_x\coloneqq \dim\mathfrak g_{1/2}\).
Let \(G\) be the adjoint group, \(\mathcal S_f\coloneqq f+\ker(\operatorname{ad}e)\)
the Slodowy slice. We use the scheme-theoretic intersection
\(\mathcal S_f\cap\mathcal N\coloneqq \mathcal S_f\times_{\mathfrak g/\!/G}\{0\}\),
the fiber over the origin of the adjoint quotient. Write
\(H^0_{\mathrm{DS},f}\) for degree-zero chiral Drinfeld--Sokolov
reduction. The universal affine vertex algebra \(V^k(\mathfrak g)\)
and its simple quotient \(L_k(\mathfrak g)\) give the maps
\[
 W^k(\mathfrak g,f)\coloneqq H^0_{\mathrm{DS},f}(V^k(\mathfrak g))
 \ \twoheadrightarrow\ D_f\coloneqq H^0_{\mathrm{DS},f}(L_k(\mathfrak g))
 \ \twoheadrightarrow\ W_k(\mathfrak g,f).
\]
The last algebra is the unique simple graded quotient. Exactness on
affine modules with locally finite horizontal action gives the first
surjection, and \(f\in X_{L_k}\) gives \(D_f\ne0\) and
\(X_{D_f}=(\mathcal S_f\cap\mathcal N)_{\rm red}\) \cite[Theorem~4.3]{Coll}, \cite[(39)]{AraW}.

When \(r=h^\vee\), Arakawa and Yan prove the potential presentation proposed by Kang, Lawrie and Song \cite{KLSPotential,AYPeriods}. For \(\gcd(q,h^\vee)=1\) and \(q\ge2\), the affine \(C_2\)-ideal is the gradient ideal of an invariant polynomial \(P\) of degree \(q+1\). For \(f\) in its critical locus the ideal on the slice is generated by the derivatives of \(P|_{\mathcal S_f}\) along the slice \cite[Theorems~1, 2 and~4]{AYPeriods}.

Use the Dynkin conformal vector \(\omega_x\) and its Hamiltonian twist
on all three algebras, and write \(t=[\omega_x]\). The vector \(\omega_x\) is represented by the Sugawara vector improved by \(\partial x\), together with the charged and neutral ghost stress vectors (see \S\ref{app:dynkin-constant}). In the universal algebra, a generator attached to \(u\in\mathfrak g^f\cap\mathfrak g_{-j}\) has weight \(1+j\). The generators of the three algebras
inherit even vertex parity
from \(\mathfrak g^f\), including those of nonintegral conformal
weight. In particular \(I_{\rm odd}=0\).

Denote degree-zero finite Hamiltonian reduction on Harish--Chandra
bimodules by \(H_f\), and put \(U_f=U(\mathfrak g,f)=H_f(U)\). Its
center is identified with \(Z(U)\). The Hamiltonian Zhu algebra of \(W^k(\mathfrak g,f)\) is \(U_f\) \cite[\S5]{DSK}.

Genra extends this identification to automorphism twists compatible with the reduction data \cite[Theorem~8.4]{GenraTwisted}. Taking the twist to be the Hamiltonian twist recovers \(U_f\).

The affine vacuum quotient \(L_k(\mathfrak g)\) belongs to \(\mathrm{KL}_k\): its horizontal \(\mathfrak g\)-action is locally finite and its affine grading has positive energy. Arakawa's bimodule comparison applies to this object \cite[Theorem~8.1]{AraW}, and the comparison for vertex algebra quotients respects multiplication \cite[Theorem~8.5]{AraW}.
Combining this comparison with the affine product theorem gives
\begin{equation}\label{eq:ndw-prod}
 A_s(D_f)\simeq
 \prod_{[\lambda]:\,f\in\operatorname{AV}(U/J_\lambda)}
 B_\lambda,\qquad B_\lambda=H_f(U/J_\lambda).
\end{equation}
Here \([\lambda]\) runs once per admissible primitive factor and
\(\operatorname{AV}(U/J_\lambda)\) is its PBW associated variety.
Finite reduction preserves the product projections, and the support
condition in the index is exactly nonvanishing of the reduced factor
\cite[Theorems~8.1 and~8.5]{AraW}, \cite[Theorem~3.4]{AvE}, \cite[Theorem~4.7, (23) and Corollary~4.8]{Coll}.

\begin{proposition}\label{prop:dynkin-class}
Let \(\Omega_f\) be the image of the Casimir \(\Omega\) of \eqref{eq:basic-sugawara} in \(Z(U_f)\).
In the universal Hamiltonian Zhu algebra,
\begin{equation}\label{eq:ndw-stress}
 [\omega_x]=\frac{\Omega_f}{2\kappa}+\delta_x\mathbf1,\qquad
 \delta_x=-\frac{\kappa}{2}\|x\|^2+(\rho,x)-\frac{d_x}{16}.
\end{equation}
Consequently on the whole factor \(B_\lambda\) the conformal class is
the scalar \(h_{\lambda,x}=(\|\lambda+\rho\|^2-\|\rho\|^2)/(2\kappa)+\delta_x\).
\end{proposition}
\begin{proof}
In the finite BRST complex the improved affine stress tensor gives
\(\Omega/(2\kappa)-k\|x\|^2/2\). The charged ghosts for a root of positive
grade \(j\) contribute \(j(1-j)/2\). The neutral fields form \(d_x/2\)
even symplectic pairs of weight \(1/2\), each contributing \(-1/8\) to \([\omega_x]\) as in Section~\ref{subsec:free-examples}. The zero-mode
identifications and contractions are given in
\S\ref{app:dynkin-constant}. Summing over positive roots uses
\(\sum_{\alpha>0}\alpha(x)=2(\rho,x)\) and
\(\sum_{\alpha>0}\alpha(x)^2=h^\vee\|x\|^2\).
Taking cohomology gives \eqref{eq:ndw-stress}. Central elements in
\eqref{eq:ndw-prod} act by the affine infinitesimal character of each
factor, giving the stated scalar.
\end{proof}

An even good grading has integral grades in the convention
\(\deg f=-1\). When the Dynkin grading itself is even, \(d_x=0\)
and the scalar agrees with \cite[(24) and Theorem~4.11(1)]{Coll}.
An even good grading different from the Dynkin grading can be used to prove
simplicity of \(D_f\). The conformal class in
\eqref{eq:ndw-stress} is still computed with the specified Dynkin
Hamiltonian. For example, for subregular \(\mathfrak{sl}_3\) at
\(k=-9/4\) the two neutral fields contribute \(-1/8\) to the minimum
\(-9/16\).

\subsection{Central reductions of finite \texorpdfstring{\(W\)}{W}-algebras}
\label{subsec:minimum-finite-w}

On the factor where \([\omega_x]\) takes its least value, \(Z(U)\) acts through a single character. This character determines the action
of every element of the center of the finite \(W\)-algebra. Put
\(\xi=\rho/q\) and let \(\chi_\xi:Z(U)\to\mathbb C\) be the
central character of the Verma module of highest weight \(\xi-\rho\), with shifted Harish--Chandra parameter \(\xi\).

\begin{theorem}\label{thm:ndw}
For every nilpotent \(f\) at the levels \eqref{eq:nondegenerate-level},
the minimum on simple positive-energy Hamiltonian Ramond modules for
\(D_f\), allowing arbitrary-dimensional lowest-energy spaces, is
\begin{equation}\label{eq:ndw-min}
 h_{\min}(D_f)=h_*=\frac{\|\xi\|^2-\|\rho\|^2}{2\kappa}+\delta_x .
\end{equation}
The first isomorphism below identifies the doubled conformal filtration with the quotient Kazhdan filtration on the finite \(W\)-algebra; \(\delta_x\) is given in \eqref{eq:ndw-stress}. The second is the graded
Poisson isomorphism induced by the canonical symbol map.
\begin{align}
 \mathcal Q(D_f)&\simeq U_f/U_f\ker\chi_\xi,\label{eq:ndw-quant}\\
 (R_{D_f})_{\rm red}
   &\xrightarrow[\ \overline{\pi}_H\ ]{\ \sim\ }
       \operatorname{gr}\mathcal Q(D_f)\simeq\mathbb C[\mathcal S_f\cap\mathcal N].
       \label{eq:ndw-poisson}
\end{align}
\end{theorem}
\begin{proof}
The admissible representative \(\lambda_*=\xi-\rho\) has
\(\operatorname{AV}(U/J_{\lambda_*})=\mathcal N\). Among the admissible
finite parts, \(\|\lambda+\rho\|\ge\|\xi\|\), with equality only for the
same primitive ideal \cite[Theorem~1.1 and Proposition~1.2]{AvEM}.
Thus its factor in \eqref{eq:ndw-prod} survives for every \(f\).
All other factors have strictly larger \(h_{\lambda,x}\), since
\(\kappa>0\). Each surviving factor has a simple module. Restriction to the
lowest-energy space and simple Zhu induction give all possible lowest
conformal weights \cite[Lemma~2.22 and Theorem~2.30]{DSK}.
In particular the least value is attained, independently of the
dimension of that space.

On the minimum factor \(B_*=B_{\lambda_*}\) the element
\(t-h_*\mathbf1\) vanishes identically, and on each other factor it
is an invertible scalar. Its ideal is the product of all other factors.
For every \(z\in Z(U)\), the image of \(z-\chi_\xi(z)\) belongs to
this ideal. For each positive root \(\alpha\),
\[
 0<\langle\xi,\alpha^\vee\rangle
   =\operatorname{ht}(\alpha)/q\le(h-1)/q<1 .
\]
Thus the finite Verma module of highest weight \(\lambda_*\) is irreducible.
Its annihilator is generated by the kernel of its central character, giving
\(J_{\lambda_*}=U\ker\chi_\xi\) by Duflo's theorem on Verma module annihilators
\cite[\S~III, Theorems III.1--III.2]{DufloPrim}.
Choose polynomial central generators \(z_1,\dots,z_\ell\), where
\(\ell=\operatorname{rank}\mathfrak g\). Multiplications by
\(z_i-\chi_\xi(z_i)\) present \(U/J_{\lambda_*}\) as a cokernel of
\(U^{\oplus\ell}\to U\) in Harish--Chandra bimodules.
Exactness and \(Z(U)\)-linearity of \(H_f\) identify its reduction
with the cokernel of the same multiplications on \(U_f\)
\cite[Theorem~3.2 and \S8]{AraW}. This proves \eqref{eq:ndw-quant}
as an algebra map from the universal Zhu algebra.

To identify the filtration, a universal PBW generator indexed by
\(u\in\mathfrak g^f\cap\mathfrak g_{-j}\) has conformal weight \(1+j\)
and Kazhdan degree \(2+2j\). Its symbol under the Zhu comparison is the
corresponding slice coordinate. The universal comparison is strict
by generation of the polynomial symbol algebra
\cite[Theorem~5.10 and Example~6.12]{DSK}, \cite[Theorem~4.1]{GG}. A homogeneous state in a
conformal quotient lifts in the same weight. Thus \(\mathcal Q(D_f)\)
carries exactly the quotient Kazhdan filtration of \(U_f\), with no
filtration assumption on the product idempotents.

The PBW theorem identifies \(\operatorname{gr}U_f=\mathbb C[\mathcal S_f]\).
Choose the \(z_i\) to lift basic homogeneous invariants \(p_i\in S^G\).
Under finite reduction their symbols restrict to \(p_i|_{\mathcal S_f}\)
in Kazhdan degree \(2\deg p_i\) \cite[\S\S5--7]{Pre}, \cite{GG}.
The restricted adjoint quotient is faithfully flat, and its central
fiber is an irreducible normal complete intersection \cite[\S3]{LNS}.
Flat base change makes the restrictions a regular sequence. If a
central filtered element has regular symbol, multiplication by it adds
its degree to the degree of every nonzero element. Consequently the
initial ideal of its principal ideal is generated by that symbol.
Applying this successively proves
\[
 \operatorname{gr}B_*=
 \mathbb C[\mathcal S_f]/(p_i|_{\mathcal S_f}:1\le i\le\ell)
 =\mathbb C[\mathcal S_f\cap\mathcal N]
\]
with the transverse Poisson bracket in degree \(-2\). This ring is
itself reduced. This filtered central specialization is also furnished
by \cite[Lemma~3.4(2)]{ACET}.

The canonical symbol map \(R_{D_f}\to\operatorname{gr}B_*\) now
factors through \((R_{D_f})_{\rm red}\). By the identification of \(X_{D_f}\) in Section~\ref{subsec:dynkin-ramond},
this source is an affine domain of dimension
\(\dim\mathfrak g^f-\ell\), the dimension of the target.
A nonzero prime kernel in an affine domain would lower the dimension.
The induced map is thus injective, proving \eqref{eq:ndw-poisson} and
\(\ker\pi_H=\operatorname{Nil}(R_{D_f})\).
\end{proof}

\begin{corollary}\label{cor:ndw-descent}
Theorem~\ref{thm:ndw} holds for the simple algebra
\(T=W_k(\mathfrak g,f)\) if \(f\) admits an even good grading, or if
\(f\) is minimal. More generally its conclusions descend through
\(D_f\twoheadrightarrow T\) whenever
\[
 I_*=\operatorname{pr}_*\ker(A_s(D_f)\longrightarrow A_s(T))=0 ,
\]
where \(\operatorname{pr}_*\) is projection onto the minimum factor.
\end{corollary}
\begin{proof}
By admissibility and \(q\ge h\), \(X_{L_k(\mathfrak g)}=\mathcal N\);
in particular it contains \(f\). For an even good grading the reduction of
the simple affine algebra is nonzero and simple
\cite[Theorem~10.1]{Urod}, \cite[Theorems~4.3 and 4.5]{Coll}.
The underlying vertex algebra \(H^0_{\mathrm{DS},f}(L_k(\mathfrak g))\)
is independent of the good grading \cite[Remark~8.5]{Coll}.
Consequently the Dynkin reduction is simple, and its canonical conformal
surjection onto its simple quotient is an isomorphism. In type \(A\)
a left-aligned pyramid supplies an even good grading for every partition
\cite[\S4]{EK}.
For minimal \(f\), the vacuum pairing with the affine simple coroot
\(\alpha_0^\vee\) is \(k\notin\mathbb Z_{\ge0}\) by
\eqref{eq:nondegenerate-level}. The minimal-reduction irreducibility
theorem gives the same simplicity conclusion
\cite[Theorem~6.7.4]{AraMin}.

In general the central idempotents of \eqref{eq:ndw-prod} give
\(A_s(T)/(t-h_*\mathbf1)=B_*/I_*\) with the image filtration.
If \(I_*=0\), \(h_*\) is still realized and no smaller value can appear.
The surjections \((R_{D_f})_{\rm red}\to(R_T)_{\rm red}\to
\operatorname{gr}B_*\) then have isomorphic composite by
\eqref{eq:ndw-poisson}. If \(I_*=B_*\), the energy \(h_*\) disappears.
A proper nonzero \(I_*\) preserves that energy but changes the quotient
map. Outside the stated simplicity cases, passage to \(T\) thus requires
control of this ideal.
\end{proof}

For \(f=0\), \(x=0\), the result gives \(U/U\ker\chi_{\rho/q}\) with
symbols \(\mathbb C[\mathcal N]\). For principal \(f\), the slice fiber
is a reduced point and \(U_f=Z(U)\), so the minimum quotient is
\(\mathbb C\). As an example between these extremes, in
\(\mathfrak{sl}_4\) take the partition \((2,2)\) and \(k=-16/5\).
The even Dynkin grading has \(x=\operatorname{diag}(1,1,-1,-1)/2\).
Here \(\kappa=4/5\), \(\|\rho\|^2=5,\ \|x\|^2=1,\ (\rho,x)=2\), giving
\(h_*=-7/5\) in the simple algebra. Its minimum quotient has character
\(\rho/5\) and the spectrum of its associated graded algebra is the four-dimensional nilpotent
fiber. In the proposed correspondence for irregular punctures
\cite[Conjecture~1]{SXY}, \cite[\S2.3, (2.22)--(2.23)]{JiangIndices}, this
example is the \([2,2]\) partial closure of the full puncture of
\(D_5[SU(4)]\).

The minimal case of Corollary~\ref{cor:ndw-descent} also treats an
example without an even good grading. Take the minimal orbit
\((2,2,1^4)\) of \(\mathfrak{so}_8\) at \(k=-36/7\).
In orthonormal Cartan coordinates \(\rho=(3,2,1,0)\) and
\(x=(1/2,1/2,0,0)\), so \(d_x=8\). The triple centralizer has Lie
algebra \(\mathfrak{sp}_2\oplus\mathfrak{so}_4\), from the
multiplicities of the two-dimensional and trivial triple modules.
Its center is zero, so the good-grading classification leaves only
the Dynkin grading up to conjugacy \cite{EK}. The minimum in the
simple algebra is \(-8-3/14+5/2-1/2=-87/14\). Its quotient has
character \(\rho/7\) and a fourteen-dimensional nilpotent fiber. In the same correspondence
this example is the minimal partial closure of the full puncture of the
\(D_7\) theory of type \(D_4\).

\subsection{Subregular \texorpdfstring{\(W\)}{W}-algebras and Kleinian singularities}
\label{subsec:subregular-kleinian}

For the subregular family the central character can be read as a
polynomial in a specified current, including the constant term in its normalization. Fix \(p\ge3,\ N=p-1\) and \(k=-N^2/p\). Take
\(\mathfrak g=\mathfrak{sl}_N\) and \(f\) of partition \((N-1,1)\)
(\(f=0\) if \(N=2\)). We use the simple conformal vertex algebra
\(\mathcal B_p\simeq W_k(\mathfrak{sl}_N,f)\)
\cite[Theorem~12]{ACGY}. Its application to the \((A_1,A_{2p-3})\)
Argyres--Douglas theory uses the Schur vertex algebra identification with the
assumptions in \cite[Remark~5 and Theorem~13]{ACGY}. In the notation of Dedushenko and Wang this is the \((A_1,A_{2n-1})\) family with \(n=N=p-1\). They identify the FI parameters induced by \(R\)-symmetry mixing and match correlators of the \(U(1)\) moment map, including its two-point function \cite[(6.13)--(6.16), (6.20)--(6.23)]{DW}. The ordered products in \eqref{eq:bp-gwa} below also involve the two charged generators.

Use the conformal vector given by the Dynkin grading, for which \(G^\pm\) both have weight \(N/2\) (the symmetric choice). They have charges \(\pm1\) under the weight-one current \(J(z)\). The other neutral generators have weights
\(2,\ldots,N-1\). With Fehily's field normalizations
\cite[\S2 and Appendix~A]{Feh}, set \(E=[G^+]\) and \(F=-[G^-]\).
We use \(J\) for both the current and its Zhu class, with \(J(z)\)
denoting the field whenever the distinction matters. All three fields are vertex-even. The Hamiltonian twist
acts on \(G^\pm\) by \((-1)^N\), and their physical zero modes are
the twisted state modes of index \(N/2-1\).

\begin{theorem}\label{thm:bp-min}
The minimum for \(\mathcal B_p\) is \(-N^2/(4p)\). Its minimum Ramond quotient
is the generalized Weyl algebra generated by \(J,E,F\) with relations
\begin{align}
 [J,E]&=E,& [J,F]&=-F,\notag\\
 EF&=P_N(J),& FE&=P_N(J+1),&
 P_N(J)&=\prod_{i=1}^N(J-i/p).\label{eq:bp-gwa}
\end{align}
In the doubled filtration \((\deg J,\deg E,\deg F)=(2,N,N)\).
For \(X=\sigma(E),Y=\sigma(F),Z=\sigma(J)\), the canonical symbol map induces
\begin{equation}\label{eq:bp-canonical}
 (R_{\mathcal B_p})_{\rm red}\ \xrightarrow[\overline\pi_H]{\ \sim\ }\
 \operatorname{gr}\mathcal Q(\mathcal B_p)
 =\mathbb C[X,Y,Z]/(XY-Z^N).
\end{equation}
\end{theorem}
\begin{proof}
Here \(\kappa=N/p\) and \(\xi=\rho/p\). Theorem~\ref{thm:ndw} identifies the least fiber for \(D_f\) with the
central quotient at \(\chi_\xi\), with graded ring
\(\mathbb C[\mathcal S_f\cap\mathcal N]\).
To evaluate the minimum,
write \(d=N-1\). On the defining module the Dynkin eigenvalues are
\((d+1-2i)/2\) for \(1\le i\le d\), together with one zero. Ordering
them gives
\[
 \|x\|^2=d(d^2-1)/12,\qquad
 (\rho,x)=\|x\|^2+\tfrac12\lfloor d^2/4\rfloor,\qquad
 d_x=\begin{cases}2&d\text{ even},\\0&d\text{ odd}.\end{cases}
\]
Substituting in \eqref{eq:ndw-min} with
\(\|\rho\|^2=N(N^2-1)/12\) gives \(-N^2/(4p)\) in both parities.
The subregular fiber is the type \(A_{N-1}\) Kleinian surface. Its
degree-two diagonal coordinate has charge zero and its two off-diagonal
coordinates have degrees \(N,N\) and charges \(1,-1\)
\cite[\S7]{Pre}. For \(N=2\) these are the Cartan and root coordinates.

The conformal quotient \(D_f\twoheadrightarrow\mathcal B_p\) gives a
strict surjection on fibers at \(h_*=-N^2/(4p)\): every homogeneous state
lifts in its own weight. Every simple Ramond module of the quotient is
a simple Ramond module of the source by inflation. The flowed vacuum
calculation in Lemma~\ref{lem:bp-ladder} realizes \(h_*\) for the quotient
by a lower bound on generator energies and equality on the vacuum, so
this is also its minimum. On this space \(E^iJ^a\), \(i,a\ge0\), are
linearly independent: different \(i\)'s shift to different basis
vectors, and a polynomial vanishing on all \(j+N/p\) is zero.
Their word growth gives GK dimension at least two. A nonzero kernel
in the strict surjection from the least fiber of \(D_f\) would lower the
dimension of its graded affine surface domain to at most one, in
contradiction with this growth. The fiber map is thus a strict
isomorphism. The composite canonical symbol map from
\((R_{D_f})_{\rm red}\) through \((R_{\mathcal B_p})_{\rm red}\) to the
graded target is the isomorphism of Theorem~\ref{thm:ndw}; both arrows
are surjective, hence isomorphisms.

The nonzero charged \(E,F\) have degree at most \(N\) and charges
\(\pm1\). The classical surface has no smaller degree at either charge,
and each first such space is a line. The nonscalar \(J\) similarly
spans the neutral degree-two line on symbols. These three symbols
generate, so their lifts generate by filtered induction. In charge
zero the same induction gives \(\mathbb C[J]\). Consequently both
ordered products are polynomials of degree at most \(N\) in \(J\).
On the ladder their values at \(j+N/p\) are respectively
\(P_N(j+N/p)\) and \(P_N(j+N/p+1)\), also at \(j=0\).
This proves \eqref{eq:bp-gwa}. Moving \(J\) to the left and removing
opposite letters reduces words within their degree bound. For each
fixed nonzero shift the resulting normal forms act by polynomials in
\(j\) times a common nonzero factor for all sufficiently large \(j\);
different shifts are independent. The neutral normal forms are independent
by the same polynomial test. This proves the filtered presentation.
\end{proof}

With these coordinates the Poisson brackets are
\(\{Z,X\}=X,\ \{Z,Y\}=-Y,\ \{X,Y\}=-NZ^{N-1}\).
A central element is a polynomial in \(J\), and commuting with \(E\)
makes it periodic of period one. Thus the center is \(\mathbb C\).
In a nonzero finite-dimensional module, take a maximal consecutive
string \(u,u+1,\ldots,u+d\) of generalized \(J\)-eigenvalues.
The operator \(F\) kills the generalized eigenspace at \(u\), and
\(E\) kills the one at \(u+d\).
The two product relations force \(P_N(u)=P_N(u+d+1)=0\), whereas
all roots lie strictly between zero and one. Hence no such module
exists. In particular every simple Ramond module attaining the minimum
in this family has an infinite-dimensional lowest-energy space.

\section{The Free-Field Algebra Proposed for the Rank-One \texorpdfstring{\(\mathbb Z_3\)}{Z3} S-Fold}
\label{sec:n3odd}

For a choice of \(\mathcal N=2\) subalgebra of the \(\mathcal N=3\) superconformal algebra, the rank-one
four-dimensional \(\mathcal N=3\) S-fold with group \(\mathbb Z_3\) has Higgs branch \(\mathbb C^2/\mathbb Z_3\)
\cite[\S4, in particular \S4.3.3]{N3NT}. Let \(V=\mathcal W_{\mathbb Z_3}\) be the
conformal vertex superalgebra of central charge \(-15\) generated
by the eight fields of \S\ref{app:sf-image} inside one free \(\beta\gamma bc\) system (the \emph{free-field image}) \cite[\S5.1]{BMR}. Appendix~\ref{app:sf-free} proves that it is simple. The application to the four-dimensional
theory assumes that its full Schur vertex superalgebra is isomorphic to \(V\)
by a parity-preserving isomorphism carrying its stress tensor to
the conformal vector of the free-field image.

For the order-three algebra the reduced surface can also be read from
the free-field null relations studied by Annamalai et al.\
\cite[\S5, (5.8)--(5.10)]{SuperPoint}. To recover an algebra of
differential operators one must determine the products of zero modes.
Products of odd classes already put
\([\omega]+5/8\) in the two-sided odd ideal.

\subsection{The odd ideal and the Ramond conformal spectrum}\label{subsec:sf-odd}

We use the component fields of \cite[\S3.3, Tables~2--3]{N3GNPZ}.
The current is \(J\), \(T\) is the stress tensor, and \(P_+,P_-\) denote
the fields \(G_W,\widetilde G_{\widetilde W}\) of that reference. Their
operator products close on differential normal products of the eight
fields. Their weights, charges and parities are
\[
\begin{array}{c|rrrrrrrr}
 &J&T&G&\widetilde G&W&\widetilde W&P_+&P_-\\ \hline
 \text{conformal weight }\Delta&1&2&3/2&3/2&3/2&3/2&2&2\\
 J_0\text{-charge}&0&0&-1&1&3&-3&2&-2\\
 \text{vertex parity}&0&0&1&1&0&0&1&1
\end{array}
\]
Thus the Hamiltonian twist \(s=\exp(2\pi\mathrm iL_0)=(-1)^{J_0}\) negates the
even fields \(W,\widetilde W\) and fixes the odd fields \(P_\pm\).
Set \(A=A_s(V)\), \(I=I_{\rm odd}(V)\), \(B=A/I\), and write
\[
 t=[T],\quad j=[J],\quad a=[G],\quad \tilde a=[\widetilde G],
 \quad p_+=[P_+],\quad x=[W],\quad y=[\widetilde W].
\]
The following calculation takes place in \(A\). Parentheses \((ab)\) also denote \(a_{(-1)}b\).
In the component normalization of \cite[v1 PDF (3.30)--(3.31)]{N3GNPZ}, the singular parts of \(G(z)\widetilde G(w)\) and \(W(z)\widetilde W(w)\) have the following coefficients:
\[
\begin{array}{c|ccc}
 & (z-w)^{-3}&(z-w)^{-2}&(z-w)^{-1}\\ \hline
 G,\widetilde G &5&J&-T+\partial J/2\\
 W,\widetilde W &-20/9&4J/3&2T/3-(JJ)/3+2\partial J/3
\end{array}
\]
The pair \(G,W\) has only the simple pole \(P_+\), and
\(\widetilde G,W\), \(G,G\), and \(\widetilde G,\widetilde G\) are
regular. The \(J\) simple poles give the charges in the table.
In \eqref{eq:bracket} the coefficients for a field of weight \(3/2\)
are \(1,1/2,-1/8\) through pole order three. Since \([\partial J]=-j\)
and \([(JJ)]=j^2\), the brackets in \(A\) are
\begin{equation}\label{eq:sf-brackets}
 [a,\tilde a]_{\rm s}=C,\quad C=-t-\tfrac58,\qquad
 [x,y]=\tfrac23t-\tfrac13 j^2+\tfrac5{18}.
\end{equation}
On odd pairs the supercommutator is the anticommutator. In
particular \(t+5/8\in I\), and \(C\) is central since \(t\) is.

The charged identity \((JP_+)-3(GW)+\partial P_+=0\) follows by Wick
multiplication: \((JP_+)=3\beta\gamma b+2\partial b\) and
\((GW)=\beta\gamma b+\partial b\). Its three ordered terms have Zhu images
\(jp_+-2p_+\), \(ax-3p_+/2\), and \(-2p_+\) before their coefficients
are applied. Hence \((j+1/2)p_+=3ax\). We have
\([a,x]=p_+\), \([\tilde a,x]=0\), and \(a^2=\tilde a^2=0\).
Thus \([a,p_+]_{\rm s}=[\tilde a,p_+]_{\rm s}=0\) by \eqref{eq:sf-brackets}.
Anticommuting the charged identity with \(\tilde a\) and using
\([\tilde a,j]=-\tilde a\) gives \(-\tilde a p_+=3Cx\).
Commuting this with \(a\) gives \(-Cp_+=3Cp_+\). Consequently
\(Cp_+=0\) and \(C^2x=0\). Commuting first with \(y\) gives
\(C^2(j^2-d)=0\), where \(d=2t+5/6\). Commuting the latter equation
with \(\tilde a\) gives \(C^2\tilde a(2j+1)=0\).
Multiply on the right by \(2j-1\) and use \(C^2\tilde a(j^2-d)=0\).
The result is \(C^2(4d-1)\tilde a=0\). Its anticommutator with \(a\)
is \(C^3(4d-1)=0\), or
\begin{equation}\label{eq:sf-central}
                  (t+5/8)^3(t+7/24)=0\qquad\text{in }A.
\end{equation}

\subsection{Realization of the lowest conformal weights}\label{subsec:sf-spectrum}

To determine \(\mathcal E_{\rm R}(V)\) of Definition~\ref{def:ramond-minimum},
we realize both roots of \eqref{eq:sf-central}.

\begin{proposition}\label{prop:sf-spectrum}
For \(V=\mathcal W_{\mathbb Z_3}\) one has
\[
 \mathcal E_{\rm R}(V)=\{-5/8,-7/24\},\qquad
 0\ne I\subsetneq A,\qquad \mathcal Q(V)=A/I .
\]
\end{proposition}
\begin{proof}
On any lowest-energy space \(t\) acts by the lowest conformal weight,
so \eqref{eq:sf-central} leaves two possible values. For the first,
apply spectral flow by Li's \(\Delta\)-operator \cite{ASLi,LLY} with parameter \(-J/2\) to the vacuum. Since
\(J_{(1)}J=-5\mathbf1\), it gives
\[
 J_0^{\rm R}=J_0+5/2,\qquad L_0^{\rm R}=L_0-J_0/2-5/8.
\]
Lemma~\ref{lem:sf-flow} identifies the lowest-energy space with
\(U=\mathbb C[\beta]\) at \(-5/8\), where \(W=\beta\) is the even free field.
Its simplicity as an \(A\)-module
realizes this energy on a simple Ramond module by the Zhu correspondence
\cite[Theorem~2.30]{DSK}. On the purely even space \(U\) the unit acts
as the identity and all odd classes act by zero. Thus \(I\) is proper. Applying the same
flow to the ambient free system gives the larger lowest-energy space
\(\mathbb C[\beta]\otimes\Lambda(c_{\rm gh})\). There \(o_s(P_+)c_{\rm gh}
=\mathbf1\), proving \(I\ne0\) upon restriction to \(V\).

For the second value, Lemma~\ref{lem:sf-momenta} constructs a simple
Ramond module with a \(1|1\)-dimensional lowest-energy space of weight
\(-7/24\). Its two charge lines are exchanged by odd zero modes, and
\(t+5/8\) acts there by \(1/3\). This realizes the other root in the
original algebra. The minimum already follows from \eqref{eq:sf-central}
and the realization on \(U\). Since \(h_{\min}=-5/8\) and \(t-h_{\min}\in I\),
Definition~\ref{def:minimum-ramond-quotient} gives \(\mathcal Q(V)=B\).
\end{proof}

\subsection{The invariant Weyl algebra and its symbols}\label{subsec:sf-weyl}

Write \(X,Y,Z\) for the images of \(x,y,j/3\) in \(B\). Here \(H_{1,0}(\mathbb Z_3)\) denotes the rank-one rational Cherednik
algebra \(H_{\hbar,c}(\mathbb Z_3)\) with \(\hbar=1\) and \(c=0\) on both nontrivial conjugacy classes.
Write \(e\) for the group-averaging idempotent. The ordered product \(XY\) determines the three roots of the cubic \(P\) in the current coordinate \(Z\).
\begin{theorem}\label{thm:sf-weyl}
The filtered algebra \(\mathcal Q(V)\) is generated by \(X,Y,Z\), of
doubled degrees \(3,3,2\), with the complete set of defining relations
\begin{equation}\label{eq:sf-products}
 \begin{gathered}
 [Z,X]=X,\qquad [Z,Y]=-Y,\qquad XY=P(Z),\qquad YX=P(Z+1),\\
 P(z)=(z-1/6)(z-1/2)(z-5/6).
 \end{gathered}
\end{equation}
It is isomorphic to \(D(\mathbb C)^{\mathbb Z_3}\) with its Bernstein
filtration and hence to the spherical rational Cherednik algebra
\(eH_{1,0}(\mathbb Z_3)e\).
\end{theorem}
\begin{proof}
Strong generation spans each filtration piece of \(A\) by words of the
specified total degree because replacing a normal product by a Zhu product
introduces only lower-weight terms, by \eqref{eq:products}. In \(B\)
the four odd classes vanish and \(t=-5/8\), leaving \(X,Y,Z\).
The neutral null vector in \cite[v1 PDF (3.34)]{N3GNPZ} is
\[
 (W\widetilde W)-\tfrac1{27}(J(JJ))+\tfrac49(TJ)+\tfrac13((\partial J)J)
 -\tfrac29\partial T-\tfrac{13}{27}\partial^2J+\tfrac29(G\widetilde G)=0 .
\]
In \(B\) retain \(t,j\) temporarily for their images. Solving the Zhu
product formula for each normal product gives
\begin{align*}
 [(W\widetilde W)]&=XY-t+j^2/2+j/2-5/36,&
 [(G\widetilde G)]&=3t/2+3j/8+5/16,\\
 [(J(JJ))]&=j^3,&[(TJ)]&=tj+j,\\
 [((\partial J)J)]&=-j^2,&
 [\partial T]&=-2t,\qquad [\partial^2J]=2j .
\end{align*}
In particular, solving for \([(G\widetilde G)]\) subtracts the three
pole corrections with coefficients \(3/2,3/8,-1/16\) from the zero
product of the odd classes. Substitution of \(t=-5/8\) yields
\[
 XY=j^3/27-j^2/6+23j/108-5/72=P(j/3).
\]
Equation~\eqref{eq:sf-brackets} now gives
\([X,Y]=-3Z^2-5/36=P(Z)-P(Z+1)\). The \(J\)-charges give the other
two relations. These identities define a strict filtered surjection
from the presented algebra to \(B\).

On \(v_n=\beta^n\) in \(U\), let \(\lambda_n=n+5/6\). Then
\[
 Zv_n=\lambda_n v_n,\quad Xv_n=v_{n+1},\quad
 Yv_n=n(n+1/3)(n+2/3)v_{n-1}\ (n>0),\quad Yv_0=0 .
\]
Moving \(Z\) to the right and eliminating adjacent opposite letters
reduces any word to a sum of \(X^i f_i(Z)\) for \(i\ge0\) and
\(Y^i g_i(Z)\) for \(i>0\), within its original degree bound.
If the sum kills \(U\), apply it to \(v_n\) for all \(n\) larger than
the shifts occurring. The output lines are distinct, and every lowering
coefficient is nonzero. Each \(f_i\) and \(g_i\) vanishes at infinitely
many \(\lambda_n\), hence is zero. This proves completeness, strictness
and faithfulness on \(U\).

Let \(u\) and \(\partial_u\) have Bernstein degree one, with
\([\partial_u,u]=1\). Under \(v_n\mapsto u^{3n+2}\) the operators are
\begin{equation}\label{eq:sf-invariants}
 X=u^3,\qquad Y=\partial_u^3/27,\qquad Z=u\partial_u/3+1/6 .
\end{equation}
These identities define a homomorphism into \(D(\mathbb C)\) since
\(u^3\partial_u^3=\mathrm{Eu}(\mathrm{Eu}-1)(\mathrm{Eu}-2)\) for \(\mathrm{Eu}=u\partial_u\). Its restriction
to \(u^2\mathbb C[u^3]\) is faithful by the preceding argument. A group
generator \(g\) acts by \((u,\partial_u)\mapsto(\zeta u,\zeta^{-1}\partial_u)\),
where \(\zeta\) is a primitive cube root of unity. Every invariant PBW
monomial \(u^i\partial_u^j\) has \(3\mid i-j\) and factors into a power
of \(u^3\) or \(\partial_u^3\) and a falling factorial in \(\mathrm{Eu}\), within
Bernstein degree \(i+j\). This proves filtered surjectivity. In our parameter convention,
\(H_{1,0}=D(\mathbb C)\rtimes\mathbb Z_3\) with the group in degree zero.
With \(e=(1+g+g^2)/3\), the map \(d\mapsto de\) identifies the
invariants with \(eH_{1,0}e\), since \(ede=(\sum_{i=0}^2g^idg^{-i}/3)e\).
\end{proof}

\begin{corollary}\label{cor:sf-kernel}
The kernel of the canonical symbol map \(\pi_H\) is the reduction ideal
\[
 N=(\bar T,\bar G,\overline{\widetilde G},\bar P_+,\bar P_-)\subset R_V .
\]
It is a super-Poisson ideal. For \((\mathsf x,\mathsf y,\mathsf z)=
(\sigma X,\sigma Y,\sigma Z)\), the induced graded Poisson isomorphism is
\[
 (R_V)_{\rm red}\ \xrightarrow{\ \sim\ }\operatorname{gr}\mathcal Q(V)
 =\mathbb C[\mathsf x,\mathsf y,\mathsf z]/(\mathsf x\mathsf y-\mathsf z^3).
\]
\end{corollary}
\begin{proof}
The normal forms of Theorem~\ref{thm:sf-weyl} give a homogeneous basis
after taking symbols, with sole defining relation
\(\mathsf x\mathsf y=\mathsf z^3\). Their brackets are
\(\{\mathsf z,\mathsf x\}=\mathsf x,\ \{\mathsf z,\mathsf y\}=-\mathsf y,\
\{\mathsf x,\mathsf y\}=-3\mathsf z^2\).
Each generator of \(N\) maps to zero under \(\pi_H\). Modulo \(N\) the
neutral null gives \(\bar W\,\overline{\widetilde W}=(\bar J/3)^3\).
Strong generation therefore gives two surjections
\[
 \mathbb C[\mathsf x,\mathsf y,\mathsf z]/(\mathsf x\mathsf y-\mathsf z^3)
 \longrightarrow R_V/N\longrightarrow\operatorname{gr}B .
\]
Their composite sends the variables through
\(\bar W,\overline{\widetilde W},\bar J/3\) to the three specified
symbols, hence is the PBW isomorphism. Thus \(\ker\pi_H=N\).
Lemma~\ref{lem:sf-nil} gives \(N^8=0\). Since the quotient is a
domain, \(N\) is exactly the reduction ideal of Section~\ref{subsec:conformal-symbols}.
It is super-Poisson by Lemma~\ref{lem:ramond-symbol}. The smaller ideal
generated by the odd symbols fails bracket closure since
\(\{\bar G,\overline{\widetilde G}\}=-\bar T\), and
Lemma~\ref{lem:sf-nil} shows that \(\bar T\) lies outside that ideal.
\end{proof}

Thus \(\ker\pi_H=\ker(R_V\to(R_V)_{\rm red})\) for \(V=\mathcal W_{\mathbb Z_3}\), as in Question~\ref{qu:higgs-symbol}.

\part{Moore--Tachikawa Gluing and Quantum Hamiltonian Reduction}
\section{Conformal Gauging and the Cocycle Projection}\label{sec:quantum-gluing}

The map used in Conjecture~\ref{conj:class-s-sewing} can be defined
on relative cocycles before imposing the gauged minimum. We first
describe its finite target and then compute the image of the gauged
Virasoro class. This separates the construction of the map from
the question whether the sum of the matter minima is the minimum after gauging.

\subsection{Classical and quantum Hamiltonian reduction}\label{subsec:gluing-reduction}

Gauging a common flavor symmetry imposes the vanishing of the sum of
the two moment maps and takes invariants for the diagonal group action.
For Higgs branches of class~\(\mathcal S\), this is the gluing law
proposed by Moore and Tachikawa \cite[\S\S3--4]{MTAone}.
BFN glue along the flavor group, the Langlands dual of the group indexing their Satake category. The second leg carries the opposition action. Proposition~5.20 proves the classical assertion for the genus-zero varieties, and Remark~5.21 extends the argument to suitable ring objects. Remark~5.22 states the analogous quantum reduction for the loop-rotation equivariant algebras \cite[\S5 and Erratum]{BFNClass}. In that formula both factors use the same rotation parameter, so we write their tensor product over \(\mathbb C[\hbar]\). Here we use the filtered algebras of Definition~\ref{def:minimum-ramond-quotient} and construct a map from relative cocycles.
For inverse Hamiltonian reduction on quantizations of Moore--Tachikawa varieties in type \(A\), see Butson and Nair \cite{BNInverse}.

For three-dimensional Lagrangian theories, Dedushenko, Pufu and Yacoby localize Higgs branch correlators to a one-dimensional Gaussian theory coupled to a matrix integral. This gauge-fixed topological quantum mechanics computes the ordered operator products that deform the Higgs chiral ring \cite[\S\S5.3, 6.2 and~6.5]{DPY}. The comparison in Question~\ref{qu:quantum-gluing} concerns the maps from relative cocycles to finite Hamiltonian reduction.

Let \(G\) be a complex reductive group with Lie algebra \(\mathfrak g\).
On an affine Poisson variety \(X\) with Hamiltonian \(G\)-action, write
\(\mu:X\to\mathfrak g^*\) for the equivariant moment map and
\(\mu_x\coloneqq \langle\mu,x\rangle\) for \(x\in\mathfrak g\), with
\(\{\mu_x,-\}=x\cdot(-)\). At level zero put
\[
 \mathbb C[X///G]\coloneqq \bigl(\mathbb C[X]/(\mu_x:x\in\mathfrak g)\bigr)^G .
\]
The ideal in this formula defines the scheme-theoretic zero fiber, which we call the \emph{shell}. Its radical defines the reduced fiber.

Let \(\mathcal A\) be a filtered unital algebra with a rational \(G\)-action by
filtration-preserving automorphisms. In a superalgebra we take the
action and moments to be even. A quantum moment map is a \(G\)-equivariant
linear map \(\widehat\mu:\mathfrak g\to F_2\mathcal A\) satisfying
\[
 [\widehat\mu(x),d]=x\cdot d,\qquad
 [\widehat\mu(x),\widehat\mu(y)]=\widehat\mu([x,y]).
\]
Degree two is the doubled degree of a weight-one current. With
\(I\coloneqq \mathcal A\widehat\mu(\mathfrak g)\), our zero-level reduction is
\[
 \mathcal A///_qG\coloneqq (\mathcal A/I)^G=\mathcal A^G/(I\cap \mathcal A^G).
\]
Here \(I\) is a left ideal and need not be two-sided. Exactness of
invariants on rational \(G\)-modules gives invariant representatives,
also in each quotient filtration piece. Each such representative
commutes with all moments, so right multiplication by it preserves \(I\).
Multiplication of representatives therefore defines the displayed algebra.
Its filtration is \(F_n(\mathcal A///_qG)\coloneqq ((F_n\mathcal A+I)/I)^G\).

On \(\mathcal A_1\otimes \mathcal A_2\) use the total filtration and the diagonal moment
\(\widehat\mu(x)\coloneqq \widehat\mu_1(x)\otimes\mathbf1+
\mathbf1\otimes\widehat\mu_2(d\sigma(x))\), with the chosen identification of the second flavor group as in Section~\ref{subsec:intro-gluing}. The classical moment on a product
is the corresponding sum. For the classical limit, assume in addition that
\([F_i\mathcal A,F_j\mathcal A]_{\rm s}\subseteq F_{i+j-2}\mathcal A\). This holds for Weyl algebras with the Bernstein filtration and enveloping-algebra quotients with doubled PBW degrees, by their generator relations. It holds for the matter Zhu quotients by Lemma~\ref{lem:ramond-symbol} and passes to tensor products and induced filtrations on reductions. If \(\operatorname{gr}\mathcal A=\mathbb C[X]\)
as Poisson algebras and
the degree-two symbols of the moments are the \(\mu_x\), then
\((\mu_x:x\in\mathfrak g)\subseteq\operatorname{gr}I\). We say the reduction has the \emph{PBW property} when equality holds. This gives
a PBW identification of \(\operatorname{gr}(\mathcal A///_qG)\) with the
scheme-theoretic reduction by exactness of invariants. One way to prove
equality is to filter the Lie algebra homology complex for right
multiplication by the moments, assigning each exterior generator degree
two. Its symbol complex is Koszul, and a regular sequence of moment coordinates eliminates higher
Koszul homology. Reducedness of the resulting fiber is a further question.

\subsection{Conformal gauging and the comparison problem}\label{subsec:gluing-problem}

Let \(V_1,V_2\) satisfy the conformal grading of Section~\ref{sec:framework}.
For a single matter algebra take \(V_2=\mathbb C\mathbf1\).
Take \(G\) connected and reductive, acting rationally by conformal
automorphisms, with infinitesimal action given by the zero modes of even
primary flavor currents \(J_i^x\) of weight one. The simple pole of
\(J_i^x,J_i^y\) is \(J_i^{[x,y]}\). By \eqref{eq:bracket},
\([[J_i^x],[v]]_{\rm s}=[(J_i^x)_{(0)}v]\). Thus \(x\mapsto[J_i^x]\)
is a quantum moment map in \(A_s(V_i)\). Both parity and the Virasoro
class are preserved by \(G\), so the quotient to \(\mathcal Q(V_i)\),
when defined, is equivariant and carries the same moment map to the quotient.

Choose a basis \(x_a\) with \([x_a,x_b]=f_{ab}{}^d x_d\), and write
\(J_a^{\rm mat}\coloneqq J_1^{x_a}+J_2^{x_a}\) in the tensor product. Adjoin the
full odd ghost system \(\operatorname{Gh}(\mathfrak g)\) on \(b_a,c^a\),
of weights \(1,0\) and ghost numbers \(-1,+1\), respectively. Their
singular OPE is \(b_a(z)c^j(w)\sim\delta_a^j/(z-w)\), with regular
\(bb\) and \(cc\) products. In
\(P\coloneqq V_1\otimes V_2\otimes\operatorname{Gh}(\mathfrak g)\) put
\[
 j_{\rm BRST}\coloneqq \sum_a:c^aJ_a^{\rm mat}:
       -\tfrac12\sum_{a,b,d} f_{ab}{}^d:c^ac^bb_d:,\qquad
 d_{\rm BRST}\coloneqq (j_{\rm BRST})_{(0)} .
\]
The total gauge current is \(J_a^{\rm tot}\coloneqq d_{\rm BRST}b_a
=J_a^{\rm mat}-\sum_{j,k}f_{aj}{}^k:c^jb_k:\).
The anomaly cancels when the double-pole form of the matter currents
plus the adjoint trace form of the ghosts vanishes. Then \(d_{\rm BRST}^2=0\).
With long roots of squared length two, the diagonal matter level on
each simple factor is \(-2h^\vee\), including embedding indices.
The adjoint form vanishes on the central torus, so the total abelian matter level form must vanish there. For its moment map we fix the lift given by the currents and reduce at zero. This is the chiral BRST prescription
for conformal gauging \cite[\S3]{BLL}.

The relative complex and its conformal vertex superalgebra are
\[
 C_{\rm rel}\coloneqq \bigcap_a\bigl(\ker b_{a,(0)}\cap\ker J^{\rm tot}_{a,(0)}\bigr)
 \ \subset P,\qquad
 V_{\rm gl}\coloneqq V_1\star_G V_2\coloneqq H^0(C_{\rm rel},d_{\rm BRST}),
\]
where the cohomological degree is ghost number and the matter has degree zero.
The antighost kernels remove the undifferentiated \(c\) states, leaving
the small ghost system generated by \(b_a,\partial c^a\) before total
invariants. The relative conformal vector is represented by
\(\omega_1+\omega_2+\omega_{\rm gh}\), where
\(\omega_{\rm gh}=-\sum_a:b_a\partial c^a:\). We use its Hamiltonian
twist \(s=\exp(2\pi\mathrm iL_0)\). In Arakawa's genus-zero construction,
gluing punctures uses this relative diagonal affine cohomology.
The construction from caps uses differences of Feigin--Frenkel central
actions \cite[\S10, (101)--(103) and Theorem~10.11]{AraClass}.

For the genus-zero gluing of Section~\ref{sec:a1-gluing}, Theorem~10.11 of \cite{AraClass} gives vanishing in every nonzero relative degree. For other gaugings \(V_{\rm gl}\) here denotes the degree-zero object; its physical interpretation requires the cohomological input for that theory.
For graded-unitary vertex algebras, Beem and Garner give a cohomological description of conformal gauging and a quasi-isomorphism for successive commuting gaugings \cite[Theorem~4.9 and Proposition~4.16]{BGUnitary}.

A \emph{presentation} specifies the matter algebras, the gauged group and its current embeddings as above.
A \emph{marking} consists of the labels of the external flavor factors, their moment maps, and the chosen tensor generators with their orientations and normalizations. A marked map carries these specified data to their counterparts.
For successive gaugings, compatibility requires commuting gauge actions, with the remaining currents descending at the prescribed levels after each step. We compare the simultaneous and iterated constructions under the corresponding stage identifications, keeping the external data fixed.

A parity-preserving conformal isomorphism \(\Phi:V_{\rm gl}\to V'_{\rm gl}\) carries the conformal vector to the conformal vector and intertwines the Hamiltonian twists. Pullback and its inverse preserve the lowest weights of all simple positive-energy Ramond modules, including those with infinite-dimensional lowest-energy spaces. The induced Zhu isomorphism therefore preserves the minimum, the odd ideal and the doubled conformal filtration in both directions. Whenever the minimum quotients are defined it induces a strict filtered isomorphism \(\mathcal Q(\Phi)\).

\begin{question}[Compatibility with connected conformal gauging]\label{qu:quantum-gluing}
Suppose the levels cancel and the three minimum quotients exist. Under what conditions does the cocycle projection descend through the gauged minimum and give a strict filtered isomorphism preserving the residual flavor quantum moments,
\[
 \rho_G:\mathcal Q(V_{\rm gl})\xrightarrow{\ \sim\ }
       \bigl(\mathcal Q(V_1)\otimes\mathcal Q(V_2)\bigr)///_qG\,?
\]
For commuting actions, when do the simultaneous and successive projections agree under reduction in stages?
Consider two presentations \(V_{\rm gl}=V_1\star_G V_2\) and
\(V'_{\rm gl}=V'_1\star_{G'}V'_2\) satisfying these hypotheses, with all six
minimum Ramond quotients defined. Write
\[
 B_G\coloneqq\bigl(\mathcal Q(V_1)\otimes\mathcal Q(V_2)\bigr)///_qG,\qquad
 B_{G'}\coloneqq\bigl(\mathcal Q(V'_1)\otimes\mathcal Q(V'_2)\bigr)///_qG'.
\]
Fix the external flavor labels, quantum moment maps and normalized, oriented
tensor generators in both presentations. Given a parity-preserving conformal
duality isomorphism \(\Phi:V_{\rm gl}\to V'_{\rm gl}\) and an independently
constructed filtered algebra isomorphism \(\phi:B_G\to B_{G'}\) implementing
the same marking, when do the independently defined arrows make the following diagram commute?
\[
\begin{CD}
 \mathcal Q(V_{\rm gl})
 @>{\mathcal Q(\Phi)}>>
 \mathcal Q(V'_{\rm gl})\\
 @V{\rho_G}VV @VV{\rho_{G'}}V\\
 B_G @>{\phi}>> B_{G'}
\end{CD}
\]
\end{question}
Conjecture~\ref{conj:class-s-sewing} singles out one gluing of distinct
spheres in this question. The question also concerns other connected
groups, reduction in stages and changes of presentation with specified
external operators.

\subsection{Projection of relative cocycles}\label{subsec:gluing-cocycles}

For the sum Hamiltonian on \(P\) and the product twist, one has
\[
 A_s(P)=A_s(V_1)\otimes A_s(V_2)\otimes\operatorname{Cl}(b_a,c^a),
 \qquad b_ac^j+c^jb_a=\delta_a^j .
\]
The tensor products are super tensor products. The factor maps
supercommute, and their Zhu products give all pure tensor classes
because the cross OPEs are regular. For injectivity induce a graded
twisted module from the regular Zhu module of each factor
\cite[\S2.3, Theorem~2.30]{DSK}. On the tensor product of their
degree-zero spaces the factor actions are their faithful regular
actions. The ghost classes generate by free-field PBW and also obey
\(\{b_a,b_j\}=\{c^a,c^j\}=0\). Induction from the regular Clifford
module with positive oscillators acting by zero excludes further relations.
Thus the full ghost factor differs
from the exterior Zhu algebra of the small system in
Section~\ref{subsec:free-examples}. The tensor identification preserves
filtrations in both directions by the weights of pure tensors, with
\(\deg b_a=2\) and \(\deg c^a=0\).

Let \(D^{\rm mat}\) denote the full matter Zhu algebra
\(A_s(V_1)\otimes A_s(V_2)\), or a parity-preserving, equivariant
filtered quotient carrying the chosen moments to \(m_a=\widehat\mu(x_a)\).
Use the image filtration for a quotient. Project only the matter
factors and denote the resulting ambient projection by
\(p:P\to E=D^{\rm mat}\otimes\operatorname{Cl}(b_a,c^a)\).
Order all \(c\)'s to the left of all \(b\)'s. In this order
\[
 q_{\rm BRST}\coloneqq p(j_{\rm BRST})
   =\sum_a c^a m_a-\tfrac12\sum_{a,b,d}f_{ab}{}^d c^ac^bb_d,\qquad
 p(d_{\rm BRST}v)=[q_{\rm BRST},p(v)]_{\rm s}.
\]
A contraction in reordering the cubic term pairs the single \(b\) with
one \(c\), leaving a linear term proportional to
\(\sum_b f_{ab}{}^b=\operatorname{tr}(\operatorname{ad}x_a)=0\)
for reductive \(\mathfrak g\). The differential identity is the weight-one
case of \eqref{eq:bracket}. Equivariance and preservation of the moment
maps give the same identity after matter projection.

\begin{lemma}\label{lem:gluing-basic}
The invariant horizontal subcomplex of \((E,[q_{\rm BRST},-]_{\rm s})\)
is \(C_{\rm bas}^\bullet=(D^{\rm mat}\otimes\bigwedge\mathfrak g)^G\),
with each exterior generator \(b_a\) in degree \(-1\). Its degree-zero
cohomology is \(D^{\rm mat}///_qG\), with the reduction filtration.
\end{lemma}
\begin{proof}
In Clifford normal form \([b_a,-]_{\rm s}\) contracts the \(c\)-variables.
Its common kernel is \(D^{\rm mat}\otimes\bigwedge(b)\).
The anticommutator of this contraction with the differential is the
total infinitesimal \(x_a\)-action, since
\([q_{\rm BRST},b_a]_{\rm s}=m_a-\sum_{j,k}f_{aj}{}^k c^j b_k\).
The differential is invariant and hence preserves the basic subspace.
Connectedness and rationality identify infinitesimal and group invariants.
There are no positive degrees, and
\[
 C_{\rm bas}^0=(D^{\rm mat})^G,\qquad
 C_{\rm bas}^{-1}=(D^{\rm mat}\otimes\mathfrak g)^G .
\]
For even coefficients, the differential of \(\sum_a d_a b_a\) is
\[
 \sum_a d_a m_a+
 \sum_j c^j\left(\sum_a[m_j,d_a]b_a+
                         \sum_{a,k} f_{ja}{}^k d_a b_k\right).
\]
The parentheses give the action of \(x_j\) on the chain, hence vanish
on invariants. For a homogeneous coefficient of parity \(\epsilon\) the
constant term acquires the Koszul sign \((-1)^\epsilon\). Using
\(d_a\otimes x_a\mapsto(-1)^\epsilon d_a b_a\) in degree \(-1\) again gives
the boundary \(\sum_a d_a m_a\). Exactness of invariants on the
surjection \(D^{\rm mat}\otimes\mathfrak g\to D^{\rm mat}\widehat\mu(\mathfrak g)\),
\(d\otimes x\mapsto d\widehat\mu(x)\), identifies the image with the
invariant part of this left ideal. The quotient of degree zero therefore
has the multiplication and the image filtration of
Section~\ref{subsec:gluing-reduction}.
\end{proof}

Genra proves that twisted Zhu algebras commute with BRST cohomology for freely generated complexes satisfying the grading and differential conditions of \cite[Theorem~7.1]{GenraTwisted}. Here we construct the map from degree-zero relative cocycles after projection to the chosen matter quotient.

\begin{lemma}\label{lem:gluing-projection}
Projection of relative representatives gives a unital filtered
homomorphism \(\widetilde\rho_{G,D^{\rm mat}}:A_s(V_{\rm gl})\to D^{\rm mat}///_qG\).
It sends each residual flavor current with regular OPE against the
gauged currents to its residual quantum moment.
\end{lemma}
\begin{proof}
The zero modes imposing the relative conditions act after \(p\) by the
antighost supercommutators and total gauge derivations. Thus a closed
relative representative \(v\) maps to a cocycle in the basic complex of
Lemma~\ref{lem:gluing-basic}. Replacing it by
\(v+d_{\rm BRST}u\) for relative \(u\) adds the basic boundary
\([q_{\rm BRST},p(u)]_{\rm s}\). For homogeneous closed representatives
\(v,w\), their star and circle products represent the corresponding
products of cohomology classes, since \(d_{\rm BRST}\) is a
weight-preserving derivation. Ambient Zhu projection gives \(p(v)p(w)\)
for the star product and zero for the circle product. The vacuum maps
to the unit. This proves descent to the asserted Zhu homomorphism.
A class of weight \(\Delta\) has a closed lift of that weight since
the relative differential preserves \(L_0\). Its projection lies in
\(F_{2\Delta}E\). In horizontal ghost number zero the Clifford monomial is \(1\),
so the class belongs to \(F_{2\Delta}(D^{\rm mat}///_qG)\).
A commuting residual current is a closed relative lift of weight one,
and \(p\) sends it to the image of its matter moment.
\end{proof}

In Lemma~\ref{lem:gluing-projection} take
\(D^{\rm mat}=\mathcal Q(V_1)\otimes\mathcal Q(V_2)\)
and denote this relative cocycle projection by \(\widetilde\rho_G\). By \eqref{eq:bracket},
\([\partial c^a]=0\) since \(c^a\) has weight zero.
Also \(b_{a,(0)}\partial c^j=0\), so the star product formula gives
\([:b_a\partial c^j:]=0\). For \(t=[\omega_{V_{\rm gl}}]\) and
\(h_\Sigma\coloneqq h_{\min}(V_1)+h_{\min}(V_2)\) we obtain
\[
 \widetilde\rho_G(t)=h_\Sigma\mathbf1,\qquad
 A_s(V_{\rm gl})/(t-h_\Sigma\mathbf1)
       \longrightarrow D^{\rm mat}///_qG .
\]
This target is purely even, so the parity-preserving map also kills
\(I_{\rm odd}(V_{\rm gl})\). With purely even matter, as in the \(A_1\) and
Argyres--Seiberg gaugings below, ghost parity equals ghost number
modulo two and \(V_{\rm gl}\) itself is purely even. When the target is nonzero,
Section~\ref{subsec:lowest-conformal-weights} shows that \(h_\Sigma\)
is attained. To identify this specialization with the quotient at the minimum
after killing the odd ideal, one must still show that all simple
Ramond modules have real lowest conformal weights at least \(h_\Sigma\),
including modules with infinite-dimensional lowest-energy space.

For all regular \(A_1\) spheres in
Section~\ref{sec:a1-gluing}, and for the two Argyres--Seiberg frames in Section~\ref{sec:as}, the
remaining algebraic questions are the PBW property of the finite
reduction, lifts of its symbol generators in the same filtration
degrees (giving strict surjectivity), and injectivity in every degree.
The minimum and commutativity with the independently normalized duality
maps in Question~\ref{qu:quantum-gluing} require separate proofs.
The construction on cocycles uses only
degree-zero cohomology and requires no general vanishing of higher
relative cohomology.

\section{Regular Punctured Spheres of Type \texorpdfstring{\(A_1\)}{A1}}\label{sec:a1-gluing}

In type \(A_1\), cutting a sphere along a separating seam produces
two shorter trinion chains when the seam is taken at the joining
ends. The equality of the minimum after gluing with the sum of the two
matter minima can therefore be tested for arbitrary chain length.
Comparing different decompositions also requires the images of the
external tensor generators, which we fix explicitly at four and five
punctures.

\subsection{Trinions and four punctures}\label{subsec:a1-four}

Let \(V_b^\Gamma\) be the genus-zero class \(\mathcal S\) vertex algebra
of type \(A_1\) with \(b\) labeled full punctures, constructed in the
pants decomposition \(\Gamma\). Each trivalent vertex contributes a
trinion, and each internal edge gauges its diagonal \(\mathrm{SL}_2\) by the
relative cohomology of Section~\ref{subsec:gluing-problem}
\cite[Theorem~10.11 and Appendix~A]{AraClass}. Write \(B_b^\Gamma\)
for the simultaneous quantum Hamiltonian reduction of the trinion
Weyl algebras and omit \(\Gamma\) when the decomposition is fixed.
The matter is vertex-even, so ghost number zero has even vertex parity.
Thus \(I_{\rm odd}(V_b^\Gamma)=0\) in these examples. The Hamiltonian
twist still acts by a minus sign on half-integral weights.

We call external marked points \emph{punctures} and boundary slots of a subsurface \emph{ports}. A leg denotes a tensor slot. An internal edge pairs two such slots for gauging.
For the \(T_2\) trinion \cite[\S2.1]{GaiottoN2} let \(F_i\) be two-dimensional symplectic spaces
with forms \(\epsilon_i\) and bases satisfying \(\epsilon_i(e_+,e_-)=1\). Here \(i\) labels a trinion doublet. In \(F_d A\), the subscript denotes a filtration degree.
The tensor product \(S_3=F_1\otimes F_2\otimes F_3\) has alternating form
\(\Omega_3=\epsilon_1\otimes\epsilon_2\otimes\epsilon_3\). Its symplectic
bosons generate \(V_3=\mathrm{Sb}(S_3)\) \cite[Theorem~A.1]{AraClass}.
The four Darboux pairs give, by Section~\ref{subsec:free-examples},
\[
 t_3=[\omega_3]=-\tfrac12\mathbf1,\qquad h_{\min}(V_3)=-\tfrac12,\qquad
 A_s(V_3)=\mathcal Q(V_3)=\operatorname{Weyl}(S_3)\simeq D(\mathbb C^4).
\]
The oscillator generators satisfy \([v,w]=\Omega_3(v,w)\) on \(S_3\) and have
Bernstein degree one. For \(x\in\mathfrak{sl}(F_i)\) acting in slot \(i\),
choose a basis \(v_j\) of \(S_3\) and its dual \(\Omega_3(v^j,v_k)=\delta^j_k\).
The three flavor actions have quantum moment maps
\begin{equation}\label{eq:glue-moment}
 \widehat\mu_i(x)=\tfrac12\sum_j (xv_j)\odot v^j,\qquad
 p\odot q=(pq+qp)/2 .
\end{equation}
Indeed the commutator of this symmetric quadratic with \(v\) is \(xv\).
The classical moment is its symbol. Each flavor current has level
\(-2\) in the form \(\operatorname{tr}_{F_i}(xy)\), since a double Wick
contraction gives \(-\operatorname{tr}_{S_3}(xy)/2\). Each internal
edge consequently has matter level \(-4\).

For a split \(\Gamma=(ab|cd)\) with four external ports, write
\(A=F_a\otimes F_b,\ B=F_c\otimes F_d,\ D=A\perp B\). Each block has
the symmetric form given by the product of its two alternating forms.
The matter space is \(H\otimes D\), with \(H\) the internal doublet.
Orient the edge from the side containing port 1 to the other side
and place the first block on the initial side. For \(u_i\in F_i\) set
\(x=u_a\otimes u_b,\ y=u_c\otimes u_d\), and write \(x_\pm=e_\pm\otimes x\)
and similarly for \(y\). The oriented cross term is
\begin{equation}\label{eq:a1-qmark}
 Q_\Gamma(u)=x_+y_- - x_-y_+ .
\end{equation}
The external arguments always retain their original labels. Write
\(E_{\alpha\beta}e_\gamma=\delta_{\beta\gamma}e_\alpha\). Taking
\(x=E_{+-},E_{-+},E_{++}-E_{--}\) in \eqref{eq:glue-moment} at each
of the four ports gives twelve moments. Taking \(u_i=e_+\) or \(e_-\)
independently in \eqref{eq:a1-qmark} gives sixteen cross terms.
Use \(J_i(x), Q_\Gamma^{\rm ch}(u)\) for their Wick-ordered fields.

\begin{theorem}[Four punctures]\label{thm:a1-four}
For every labeled split, \(h_{\min}(V_4^\Gamma)=-1\). The comparison
of Lemma~\ref{lem:gluing-projection} induces a strict filtered isomorphism
\[
 \rho_4^\Gamma:\mathcal Q(V_4^\Gamma)
   \xrightarrow{\sim} B_4^\Gamma=D(\mathbb C^8)///_qSL(H)
   \simeq U(\mathfrak{so}_8)/J_{\rm Jos}.
\]
It sends the twelve external currents and sixteen cross fields to the
quadratics \eqref{eq:glue-moment} and \eqref{eq:a1-qmark}, respectively.
\end{theorem}
\begin{proof}
Arakawa identifies \(V_4^\Gamma=V_3\star_{\mathrm{SL}_2}V_3\) with the simple
affine vertex algebra \(L_{-2}(\mathfrak{so}_8)\)
\cite[Theorems~10.11 and A.2]{AraClass}. Its full Zhu algebra, minimum
and Joseph quotient are given by Theorem~\ref{thm:selection}. On the
finite side \(Sp(H)\) and \(O(D)\) form a reductive dual pair.
Brylinski's oscillator comoment for \(\mathfrak{so}(D)\) induces the
Joseph quotient, with associated graded the minimal orbit closure
\cite[Theorem~6.3, Corollary~6.5 and Remark~6.6(ii)]{BryKP}.
For the rank-one symplectic group the central sign acts by Weyl parity,
so every invariant is even. Let \(G=Sp(H)\), \(\mathfrak g=\operatorname{Lie}(G)\), and let \(W\) be the even Weyl algebra. Put \(M=W\widehat\mu(\mathfrak g)\),
\(M'=\widehat\mu(\mathfrak g)W\).
Since \(M+M'=M+\mathfrak g W\), with \(\mathfrak g W\) denoting
the infinitesimal adjoint image, Reynolds projection gives
\((M+M')^G=M^G\). Thus Brylinski's coinvariants give the invariant
left-ideal quotient with its induced filtration. Her degree \(d\)
on even Weyl words corresponds to Bernstein degree \(2d\).
The quadratic orthogonal moments generate on symbols by the
\(\mathrm{SL}_2\) first fundamental theorem, hence also generate the
filtered quotient \cite[Definition~6.1, Theorem~6.3, Corollary~6.5,
Remark~6.6(ii)]{BryKP}.

The moment fields and cross fields are relative cocycles. The simple
gauge poles cancel by invariance. The mixed gauge--flavor trace vanishes,
and a gauge-current summand can meet only one factor of a cross term.
Their single and double poles give the normalized affine currents of
\(\mathfrak{so}(D)\), by \S\ref{app:a1-normalization}.
In the ambient Zhu algebra \eqref{eq:products} gives
\([:pq:]=[p][q]-\Omega_3(p,q)/2=p\odot q\). The two fields in a cross
term are from different trinions and have regular OPE. The image of
\(t_4\) is \(-1/2-1/2=-1\). Thus the relative comparison agrees with
Brylinski's filtered isomorphism on all twenty-eight generators.
\end{proof}

\subsection{Regular spheres with any number of punctures}\label{subsec:sphere-theorem}
Let \(W_{\mathrm{SL}_2}^{b}\) denote the genus-zero Moore--Tachikawa variety with \(b\) regular full punctures, indexed by the flavor group. Use the conformal vertex algebra \(V_b=V^{\mathcal S}_{\mathrm{SL}_2,b}\) of \cite{AraClass}, with its Schur conformal vector, \(H=L_0\), and \(s_b=\exp(2\pi\mathrm iH)\). For this twist all homogeneous states contribute to the Hamiltonian Zhu algebra \(A_b\). The operator on a module is the plane conformal zero mode. The positive-energy grading is relative to the lowest-energy space, so its origin does not impose reality on its conformal weight.

The star and circle products have kernels \((1+z)^{\Delta}/z\) and \((1+z)^{\Delta}/z^2\) under the residue, for a left input of weight \(\Delta\). Set \(t_b=[\omega_b]\), \(N_b(a)=A_b/(t_b-a)\), \(h_b=-(b-2)/2\), and \(R_b=V_b/C_2(V_b)\). Original Zhu filtrations below use doubled conformal degree.

We use the simple parity-graded Ramond modules of
Section~\ref{subsec:lowest-conformal-weights}, with arbitrary
dimension of the lowest-energy space. A simple graded module of the nonzero
fiber \(N_b(a)\) has \(t_b=a\) on its top. In its simple Zhu
induction, \([L_0^M,u_k^M]=-k u_k^M\) shows that the relative
degree \(j\) space is a plane \(L_0^M\)-eigenspace of weight \(a+j\).
Thus \(M=\bigoplus_{j\ge0}M_{a+j}\), without a highest-weight condition on the horizontal action. Conversely restriction of a simple module with lowest conformal weight \(a\)
factors through \(N_b(a)\) \cite[Lemma~2.22 and Theorem~2.30]{DSK}.
Thus \(N_b(a)\ne0\) is equivalent to the occurrence of \(a\)
in Definition~\ref{def:ramond-minimum}.

\begin{theorem}[Regular punctured spheres]\label{sphere:main}
For every \(b\ge3\) the following hold.
\begin{enumerate}
\item All lowest conformal weights of simple Ramond modules are real, and their minimum is \(h_{\min}(V_b)=h_b\).
\item For a marked linear chain of \(b-2\) trinions the map on relative cocycles induces a filtered isomorphism preserving the external quantum moment maps,
\[
 \mathcal Q(V_b)=N_b(h_b)\ \xrightarrow{\sim}\ B_b
 =D(\mathbb C^{4(b-2)})\,///_q\,\mathrm{SL}_2^{b-3}.
\]
Here \(D\) has the Bernstein filtration and reduction means invariants of the quotient by the left ideal of the symmetrized moments.
\item The canonical graded Poisson surjection \(R_b\to\operatorname{gr} N_b(h_b)\) has kernel \(\sqrt{0}\). Its target is \(\mathbb C[W_{\mathrm{SL}_2}^{b}]\) with the indicated Higgs generators and dimension \(2b+2\).
\end{enumerate}
\end{theorem}
The four-dimensional interpretation uses the trinion Schur algebra and genus-zero Schur gauging \cite[\S3]{BLL}, \cite[Theorem~10.11 and Appendix~A]{AraClass}. The theorem itself is about the specified vertex algebras. We first determine strong generators independently of the Zhu fibers, then prove Theorem~\ref{sphere:main} by strong induction.

\subsection{Proof of the regular sphere theorem}\label{subsec:sphere-proof}
\paragraph{The chain and its comparison map.}
Write \(U=(\mathbb C^2)^{\otimes3}\) with its symplectic tensor product form. Write the alternating form on each doublet as $\epsilon$, so that the form on $U$ is $\Omega=\epsilon^{\otimes3}$. A choice of polarization identifies each Weyl factor with $D(\mathbb C^4)$. Fix $[u,v]=\Omega(u,v)$ on the linear generators. For a flavor action $x$, the classical moment is $v\mapsto \Omega(xv,v)/2$ in the identification $u\mapsto \Omega(u,-)$. Its symmetrized lift satisfies $[\widehat\mu(x),u]=xu$. Internal moments are sums on the two incident legs. The commuting flavor action preserves each filtration, including when it changes the polarization.

By \cite[Theorems A.1, A.2, 10.11 and Proposition 10.7]{AraClass}, \(V_3=\mathrm{Sb}(U)\), \(V_4=L_{-2}(D_4)\), and gluing adjacent trinions computes \(V_b\) by relative cohomology concentrated in degree zero. In the simultaneous relative complex take horizontal invariants of matter and small ghosts \(b_e,\partial c_e\). At fixed conformal weight both the space and range of ghost degrees are finite. Successive cohomologies give the simultaneous answer by the double-complex spectral sequence and exactness of residual reductive invariants. Parity is ghost number modulo two, so \(V_b\) is vertex-even. The tensor parity under the conformal twist is $(-1)^{b-2}$.

For clarity about the conformal vector, the comparisons in (100), (105), (106) of \cite{AraClass} use the sum grading on the double complex; the degree-zero edge maps preserve it. The sum of matter and gluing ghost stresses is closed since the BRST current is primary of weight one (the possible anomalous trace is zero). It therefore gives the marked Hamiltonian.

At $b\ge3$ there is also a direct uniqueness test for the invariant stress with that Hamiltonian. The degree-one space has no $\mathrm{SL}_2^b$-invariants: at $b=3$ the trinion has a unique invariant bilinear form, which is alternating, so its symmetric square has no singlet, at $b=4$ use the 28-current decomposition, and for $b\ge5$ use \cite[Proposition 10.5]{AraClass}. If $v$ is the difference of the two invariant stresses, then $v_{(1)}=0$ and $L_1v=0$. Skew symmetry gives $v_{(1)}\omega=2v-\partial L_1v+\tfrac12\partial^2L_2v=2v$, since $L_2v$ is scalar. Hence $v=0$.

\begin{lemma}\label{sphere:chain}
The shell for the \(b-3\) moments is an integral complete intersection.
The chain comparison \(N_b(h_b)\to B_b\) is a strict filtered epimorphism.
\end{lemma}
\begin{proof}
At the end of the chain the moment is the Gram map of two rows in a four-dimensional nondegenerate quadratic space. For a prescribed symmetric matrix $Q$, use rows $u_i+\frac12\sum_j Q_{ij}v_j$ in a hyperbolic basis $(u_i,v_i)_{i=1,2}$. These rows are independent. At any point of the fiber with independent rows \(u_1,u_2\), nondegeneracy
of the ambient form gives \(v_j\) with \((u_i,v_j)=\delta_{ij}\). For
any symmetric matrix \(C\) put \(\delta u_i=\tfrac12\sum_j C_{ij}v_j\).
Then
\[
 (d\gamma)_u(\delta u)_{ij}=(\delta u_i,u_j)+(u_i,\delta u_j)=C_{ij}.
\]
The fiber is smooth of dimension \(8-3=5\) at every independent frame.
Dependent rows over zero form a locus of dimension at most four (a doublet
times a null vector modulo scaling), over rank one of dimension three,
and over rank two an empty locus. The three Gram equations give each
fiber component dimension at least five. Every component therefore meets
the smooth independent-row locus and has dimension five. All fibers are
pure of dimension five. The source is smooth and the base regular, so
miracle flatness gives flatness of \(\gamma\).
A nondegenerate Gram fiber is geometrically integral by transitivity of \(\mathrm{SO}_4\) on two-frames of that Gram. For a longer chain factor the moment map through $(U,y)\mapsto(\gamma(U)+\mu_{\rm adj}(y),y)\mapsto(\gamma(U)+\mu_{\rm adj}(y),\mu_{\rm rest}(y))$, with $y$ the remaining tensors. The first map is flat by base change and translation and the second by induction. On the zero shell projection to the shorter shell is flat and the generic Gram is nondegenerate: the tensors \(u^{\otimes3}+a_v v^{\otimes3}\) with nonzero alternating coefficients give a point with opposite adjacent moments. The nondegenerate Gram form at the generic point of the shorter shell
thus has geometrically integral fiber. Flatness over the integral shorter
shell embeds the coordinate ring of the longer zero shell in the ring of
this generic fiber. Pulling back coordinate parameters gives a regular sequence of length \(3(b-3)\). The shifted Chevalley--Eilenberg complex for the right moment action on the Weyl algebra has leading Koszul differential. The regular sequence kills positive homology, giving the classical shell as symbol ring of the left ideal quotient. Taking reductive invariants degree by degree gives its invariant ring as \(\operatorname{gr} B_b\). Use \cite[Theorem 5.1, \S5(iii), Proposition 5.20 and its Erratum]{BFNClass}, whose subscript group is dual to our flavor group. The trinion in that convention has subscript $\mathrm{PGL}_2$. The corrected gluing convention twists the second seam action by opposition. We may take $\tau(g)=(g^{-1})^t=wgw^{-1}$ with
\[
 w=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Acting by $w^{-1}$ on the second seam converts the twisted action to the ordinary diagonal one. It is symplectic, commutes with all remaining legs, and preserves the symmetrized quantum moments under change of basis. Thus the invariant ring is $\mathbb C[W_{\mathrm{SL}_2}^b]$. If gluing is performed in stages, the Koszul complex for all internal moments is exact in positive degree. Imposing a subset first gives the Koszul complex on the remaining regular sequence in the first shell. The first gauge group acts trivially on the remaining constraint indices, so exact invariants preserve this computation. The quotient variety has dimension \(2b+2\) \cite[Remark 10.8]{AraClass}.

The comparison itself is on representatives. Ambient Zhu of matter and full ghosts is \(\mathcal W\otimes\mathrm{Cl}(b,c)\), where \(\mathcal W\) is the Weyl algebra. Projection sends the differential to supercommutation with \(q=c^a\widehat\mu_a-\frac12f_{ab}{}^c c^ac^bb_c\); contraction terms linear in ghosts vanish by unimodularity. The basic subcomplex is \((\mathcal W\otimes\Lambda b)^G\): in \(c\)-left normal order commutation with \(b\) contracts \(c\). Its positive degrees vanish, degree zero is $\mathcal W^G$, and degree minus one is $(\mathcal W\otimes\mathfrak g_{\rm int})^G$. In $d(\sum w_a b_a)$ the terms containing $c$ are the infinitesimal action on the input and cancel by invariance. The result is $\sum w_a\widehat\mu_a$. Exactness of invariants on $\mathcal W\otimes\mathfrak g_{\rm int}\to\mathcal W\widehat\mu(\mathfrak g_{\rm int})$ therefore gives degree-zero cohomology $B_b$. Projection respects circle relations, star products and boundaries. A monomial maps to Bernstein degree at most twice its weight. Outside currents give the symmetrized moments. For a symplectic pair \(\beta_{(0)}\gamma=1\) the stress \((:\beta\partial\gamma:-:\partial\beta\,\gamma:)/2\) has Zhu class \(-1/8\): the product of \(\beta\) with \(\partial\gamma\) has the contraction \(\binom{1/2}{2}\), and that of \(\partial\beta\) with \(\gamma\) has \(-\binom{3/2}{2}\); use \([\partial\beta]=-[\beta]/2\), and likewise for \(\gamma\). The relative ghost stress has class zero since \([\partial c]=0\) and \(b_{(0)}\partial c=0\). Thus \(t_b\mapsto h_b\).

For strictness let \(J_i\) be the moment matrices and \(X_b\) the tensor formed by contracting one field from each trinion with the internal alternating forms. These are relative cocycles. Each seam current is a sum of two quadratic currents on separate trinions. Its OPE with the tensor has only single contractions, and their residues cancel by invariance. Their symbols are the corresponding polynomial observables. We prove they generate the invariant ring, starting with \(X_3\). In attaching a trinion to an existing sphere, the common leg carries a traceless matrix \(M\) and doublets from the tensor on either side. The moment equation makes the other matrix \(-M\). The first fundamental theorem for doublets \cite[Chapter~VI, \S1]{WeylClass}, \cite[\S10]{ProcesiFFT} and exact reductive invariants reduce contractions to traces of powers of \(M\) and paths \(\epsilon(Y,M^jY')\).
Apply the first fundamental theorem in the polynomial algebra
before imposing its equivariant relations and the moment equations:
exact rational reductive invariants pass the generators to the quotient. Cayley--Hamilton reduces \(j\) to 0 or 1. On a \(k\)-point side use dense regular semisimple data in eigenframes \(\epsilon(u_i,v_i)=1\):
\[
 J_i u_i=a u_i,\quad J_i v_i=-a v_i,\qquad
 Y=p\bigotimes_i u_i+C_k a^{k-2}p^{-1}\bigotimes_i v_i,\qquad C_k\ne0 .
\]
Choose the signs of the frames at the two ends of each internal edge oppositely as needed. This expression follows by contracting diagonal trinion tensors whose two coefficients have product proportional to \(\pm a\). For fixed \(a\ne0\) and frames the remaining product coefficient \(p\) varies in \(\mathbb C^*\). Varying \(a\), the \(k\) independent external conjugacy classes of frames modulo their tori, and \(p\) gives image dimension \(1+2k+1\): the moments recover the framed eigenlines up to scaling and finite signs, and after a local choice of scales \(Y\) recovers \(p\). Irreducibility and dimension give density. On this locus \(M\) on \(Y\) can be moved to any other leg, up to the chosen signs. A same-side contraction is proportional to \(a^{k-2}\) times the difference of the products of the \(k-1\) tensors \(u_i\otimes v_i\) and their transposes. In the difference only terms with an odd number \(r\) of alternating factors survive. The symmetric factors are proportional to \(J_i/a\) with one index raised, so the remaining exponent \(r-1\) is nonnegative and even. The common \(a^2\) is an external Casimir. All these are polynomial identities on the integral side; they extend across \(a=0\). Mixed contractions give the new tensor. This proves generation, including at the special fiber. Lifting homogeneous generators and descending in degree gives strict surjectivity.
For a direct dimension count on a free chart, see Proposition~\ref{prop:tree-pbw}.
\end{proof}

\paragraph{Strong generators and flavor charges.}
\begin{lemma}\label{sphere:gens}
For \(b\ge4\) the outside currents \(J_i\), the tensor \(X_b\) of weight \((b-2)/2\), and the conformal vector strongly generate \(V_b\). In particular \(A_b\) and its central fibers are left and right Noetherian with finite-dimensional original filtration pieces.
\end{lemma}
\begin{proof}
For \(b=4\), the \(28\) affine currents split into four adjoints and the fourfold doublet. For \(b\ge5\) first compute the subalgebra generated by the currents and stress. Write \(D=V^{-2}({\mathfrak{sl}_2})\), \(Z=\mathbb C[S_{-2},S_{-3},\ldots]\), with \(S=\frac12\sum J^a_{-1}J_{a,-1}\mathbf1\) and \(S(z)=\sum S_jz^{-j-2}\). The quadratic central field agrees on all legs \cite[(79), (104)]{AraClass}. The natural map \(D^{\otimes_Z b}\to V_b\) is injective. Indeed \(D\) is free over \(Z\) \cite[Theorem 5]{FGOpers} and \(L=D/Z_+D\) is the simple graded vacuum module \cite[(75)]{AraClass}. The \(Z_+\)-adic graded of the source is \(\operatorname{gr} Z\otimes L^{\otimes b}\) as a module for the current modes on the last factor. In \(L\), positive-loop invariants are the vacuum line: a homogeneous invariant above the top generates by affine PBW a proper graded submodule. Tensoring over the field and taking the invariants leg by leg leaves just the tensor vacuum. Thus any simultaneous invariant in the source can have its initial term removed by a central polynomial; in a fixed conformal degree the iteration terminates since central generators have weights at least two. A nonzero kernel would have a lowest vector in \(Z\mathbf1\). One leg is faithful on the vacuum since \(V_b\) is free over the negative loop enveloping algebra by \cite[Proposition 10.10]{AraClass}, and that enveloping algebra is a domain. This excludes such a kernel.
In particular, these two freeness statements concern different rings.
The vacuum Weyl module is free over its oper center
\cite[Theorem~5]{FGOpers}; freeness of \(V_b\) over the negative
nonconstant loops at each leg follows from
\cite[Proposition~10.10]{AraClass}.

Write \(F=D^{\otimes_Z b}\). Ordered monomials of \(L_{-j}\), \(j\ge2\), on \(F\) span the current-and-stress subalgebra by Virasoro and primary-current commutation; \(L_{-1}\) differentiates \(F\). They are linearly independent over a vector-space basis of \(F\). In fact \(S_rF=0\) for \(r\ge-1\). The current OPE gives \(L_1 S=0,\ L_2 S=\alpha\mathbf1\), \(\alpha=k\dim{\mathfrak{sl}_2}/2=-3\), hence
\[
 [S_m,L_{-j}]=(m+j)S_{m-j}+\alpha \binom{j+1}{3}\delta_{mj}\quad(m,j\ge2).
\]
Take a nontrivial relation of least maximal Virasoro length \(d\); represent its length-\(d\) term by a polynomial \(P\) in the commuting length symbols. For the largest index \(m\) in \(P\), applying \(S_m\) leaves in length \(d-1\) precisely \(\alpha \binom{m+1}{3}\partial_mP\ne0\). For \(j\le m\) the remaining \(S_{m-j}\) kills the coefficient unless another commutation decreases the length again. Lower-length terms contribute at most \(d-2\). This contradicts minimality.

Put \(p=\prod_{j\ge1}(1-q^j)^{-3}\), \(z=\prod_{j\ge2}(1-q^j)^{-1}\). The character of the current-and-stress subalgebra is \(p^b/z^{b-2}\). By \cite[Proposition 10.5]{AraClass} the unflavored character contribution of the horizontal label \(\ell\) is
\[
 (\ell+1)^b q^{\ell(b-2)/2}(1-q^{\ell+1})^{2-b}
 \prod_{j\ge1}(1-q^j)^{-2b-2}.
\]
Its center sign at any puncture is \((-1)^\ell\) by the flavored formula, and its leading representation is \(H_\ell^{\otimes b}\), \(H_\ell=\mathrm{Sym}^\ell\mathbb C^2\). The label-zero contribution equals the independently computed subalgebra character. Every state in that subalgebra has positive horizontal center sign. At any weight below the first strictly positive even label, its inclusion in the positive-sign space therefore has equal finite dimensions on the two sides. The next positive-sign label starts at weight \(b-2\). Thus every positive-sign state strictly below \(b-2\) is in that subalgebra.

For weak generation let \(U'\) be generated by the stated fields and close a terminal external leg. It is a vertex algebra object for the critical currents, since it contains them and is graded inside the ordinary vacuum algebra with finite-dimensional homogeneous pieces. Exactness in \cite[Theorem 6.1(i)]{AraClass} embeds \(\mathsf D U'\) in \(\mathsf D V_b=V_{b-1}\), with the remaining currents and the improved stress in the image. Number this closed leg first in its trinion. Its highest components
\(X_{+,\alpha}\) are cocycles since the nonnegative \(J^e\)-modes
annihilate them. Contract the two copies on every other exterior leg
with \(E=(\epsilon_{\alpha\beta})\), \(E_{+-}=1\). In the pole of order
\(b-3\), the end pair cannot contract since \(E_{++}=0\).
Each other trinion must contract, so only the constant Taylor term of
the two end fields enters. Each of the \(b-2\) contracted exterior
doublets contributes \(\sum E_{ab}^2=2\). Each of the \(b-4\) internal
edges between contracted pairs contributes the same factor because
\(EEE^t=E\). The first internal edge leaves \(E\). The end quadratic
with form \(E\otimes E\) is twice the symmetrized raising moment by
\eqref{eq:glue-moment}. The result is \(2^{2b-5}J^e\).
Using the inverse alternating matrix on a seam changes the two tensor
signs together. Under DS this pole is a nonzero scalar. By equivariance
the cocycles therefore give a copy of the exterior multiple doublet.
At improved weight \((b-3)/2\) its multiplicity in \(V_{b-1}\) is one
by the first odd label in \cite[Proposition~10.5]{AraClass}; the label
zero has positive center sign and all higher labels start later.
Thus the image contains the tensor generator and, by induction,
generates \(V_{b-1}\). In this situation the inclusion criterion of \cite[Remark 10.13(i)]{AraClass} can also be seen directly. A nonzero affine quotient \(V_b/U'\) has a lowest homogeneous component and a horizontal irreducible summand there. The affine submodule it generates surjects onto the simple graded critical quotient of the Weyl module with that top. By exactness and Proposition 8.3 of \cite{AraClass} its DS is nonzero, hence embeds nontrivially in the DS of the quotient. This contradicts surjectivity onto \(V_{b-1}\).

Finally, the singular products \(X_{(j)} X\), \(j\ge0\), have positive center sign and weight at most \(b-3\), so they are differential normally ordered polynomials in currents and stress. The other singular products are the primary, affine and Virasoro OPEs. The iterate and commutator identities therefore reorder products into normally ordered differential monomials, by induction on total generator weight (each contraction lowers it), then on the number of interchanges. This proves strong generation. The commutative associated graded Zhu algebra is a quotient of \(R_b\), generated by the finitely many symbols; the filtered Noetherian assertion follows.
\end{proof}

\paragraph{Finite and chiral puncture closure.}
Use \([h,e]=2e,\ x=h/2,\ (x,x)=1/2\). Set \(\operatorname{Wh}_i(P)=(P/P(e_i-1))^{\operatorname{ad} e_i}\). On that left module the induced adjoint action is left multiplication by \(e_i-1\). For algebras its invariants multiply via the right normalizer of the left ideal.

\begin{lemma}\label{sphere:leg}
For each leg \(i\) and \(b\ge4\) there is a surjective unital homomorphism
\[
 \eta:A_{b-1}\twoheadrightarrow\operatorname{Wh}_i(A_b),
 \qquad \eta(t_{b-1})=[t_b]+\tfrac12.
\]
For every \(a\in\mathbb C\) it induces a surjection
\(
 \eta_a:N_{b-1}(a+\tfrac12)\twoheadrightarrow\operatorname{Wh}_i(N_b(a)).
\)
\end{lemma}
\begin{proof}
Use \(x=h/2,\ j=J^x,\ H'=H-j_0\) and the principal character \(e=1\).
Principal reduction of the chosen leg gives \(V_{b-1}\) with its standard
stress \cite[Propositions~10.3 and 10.7]{AraClass}. All legs in type
\(A_1\) are interchangeable in the center complex: the differences
of the adjacent quadratic centers span the hyperplane of differences,
and a change of basis acts contragrediently on the dual ghosts.
Use the outer grading at the critical level. The original grades are
finite dimensional, the horizontal action is rational, and positive loops
lower degree. Thus restriction to the affine algebra of this leg is in
the graded Kazhdan--Lusztig category, separating grading cosets as needed.

Write \(A^{\rm rel}\) for the Frenkel--Zhu bimodule relative to this
universal affine algebra, and on the reduced side relative to its
principal affine \(W\)-algebra. In the improved grading the square is
\[
\begin{array}{ccc}
 A^{\rm rel}(H^0_{\rm DS}V_b)&\longrightarrow&H^0_f(A^{\rm rel}(V_b))\\
 \downarrow&&\downarrow\\
 A(H^0_{\rm DS}V_b)&\longrightarrow&H^0_f(A_{H'}(V_b)).
\end{array}
\]
All internal Zhu algebras use the twist paired with their Hamiltonian.
The top map sends the class of a closed \(v\) to the cohomology class
of its image in the quotient complex. It is an isomorphism of
bimodules by \cite[map before (31), Theorem~8.1 and Remark~8.2]{AraW}.
The relative circle relations use only fields of the acting algebra.
Imposing the relations for all fields gives surjections; the left and
right actions descend by the two residue formulas
\cite[(16)--(17)]{AraW} and skew symmetry. The right vertical arrow is
surjective by exactness of finite reduction on adjoint-locally-finite
Harish--Chandra bimodules \cite[Theorem~3.2 and Proposition~3.4]{AraW}.
Equivalently take unions of bimodules generated by finite horizontal
submodules. Filtered unions commute with the quotient and with the
single kernel defining rank-one Whittaker invariants. The affine
generators have integral improved weights; the relative residues use
the weights of these acting fields, including on matter of half-integral
weight. Both routes project the same closed representative. The bottom
map respects star products and the vacuum, and is therefore a
surjective algebra homomorphism. The rank-one finite complex has one Clifford
pair and BRST charge \(c(e-1)\). Its degree-zero cohomology is the
normalizer quotient \((P/P(e-1))^{\operatorname{ad}e}\) for these
Harish--Chandra coefficients.

Put \(\kappa_x=k(x,x)=-1\). Li's identity
\cite[(22), \S5]{AraW} gives
\[
 U=\exp\!\left(\sum_{r\ge1}(-1)^{r+1}j_{(r)}/r\right):
 A_{H'}(V_b)\longrightarrow A_H(V_b).
\]
On an input of charge \(\lambda\), the term losing \(r\) units of
weight acquires the factor \((1+z)^{\lambda-r}\); in either Zhu residue
it changes the exponent from \(\Delta-\lambda\) to \(\Delta-r\).
The inverse uses \(-x\). One has \(UJ^e=J^e\), \(U\omega=\omega+j+
\kappa_x/2\), \(U(\partial j)=\partial j-\kappa_x\), and
\([\partial j]_H=-[j]_H\). The improved stress is \(\omega+\partial j\)
plus the charged ghost stress. The latter has zero compatible Zhu class
(the derivative on the weight-zero member has zero class).
This transports the character unchanged and the reduced stress to
\([t_b]-\kappa_x/2\). Finally take the cokernel of multiplication by
\(t_b-a\) in Harish--Chandra bimodules. Exactness gives the quotient of
\(\operatorname{Wh}_i(A_b)\) by the image of this same multiplication;
the source relation is \(t_{b-1}-(a+1/2)\).
\end{proof}

\begin{lemma}\label{sphere:two}
If a simple positive-energy module at \(b\ge5\) has a finite-dimensional top \(E\) of weight \(a\), set \(d=\max\operatorname{Spec}_E(x_i+x_j)\) for two distinct legs. Then \(N_{b-2}(a-d)\ne0\), with \(d\in\frac12\mathbb Z_{\ge0}\).
\end{lemma}
\begin{proof}
The \(s_b\)-twist fixes the affine currents. By Lemma~\ref{sphere:gens} the module is spanned by words of strictly original-energy-raising strong-generator modes on \(E\). To see this, expand normal products by the twisted iterate identity on the given vector, using truncation. Commute modes of smaller energy shift to the right. Singular products in the error terms are polynomials of smaller total generator weight; induction on that weight and then on inversions terminates. In ordered words zero-shift modes preserve \(E\) and lowering modes kill it. At increment \(p\) each remaining word has length at most \(p\), with finitely many mode choices. Original weight spaces are finite. Horizontal \({\mathfrak{sl}_2}_i\oplus{\mathfrak{sl}_2}_j\) acts locally finitely, and arbitrary strings of enough positive loops kill any given vector by original degree. These conditions with the loop grading define \(\mathrm{KL}_{-2}\) in \cite[\S3, before (17)]{AraClass}.
This category allows infinite improved
graded pieces. The center signs at all legs agree on \(J,T,X\), so
two ordinary closures restore the Hamiltonian twist on the surviving
generators. 

After two closures use the Hamiltonian
\[
 H''=H-x_i-x_j+H_{\rm gh,i}+H_{\rm gh,j}.
\]
The charged ghosts have integer indices and vacuum weight zero for the improved weights \(0,1\); a weight-zero creation may enlarge the bottom, and all other creation energies are nonnegative. Each current has maximal two-leg charge \(1\), each tensor component has charge in \(\{-1,0,1\}\), and stress has charge zero. Original raising modes have integral shift \(r\ge1\), hence improved increment \(r-q\ge0\). Thus the complex has spectrum in \(a-d+\frac12\mathbb Z_{\ge0}\), an assertion about differences even for nonreal \(a\).

Choose \(H_\ell\boxtimes H_m\subset E\) attaining \(d=(\ell+m)/2\), and let \(P\) be the affine-pair module it generates. By PBW it is a graded quotient of the external product of the two critical induced Weyl modules, with irreducible grade-zero part intact. In that external product every proper graded submodule misses the top; their sum is proper. The external product \(L_\ell\boxtimes L_m\) of simple graded quotients is graded simple: the joint positive-loop invariants are the tensor of the tops (expand a tensor in a finite independent family in the spectator), and every nonzero graded submodule meets these invariants at its least grade. The top is irreducible and generates. Hence \(P\) surjects onto this product, with shift \(a\).

Apply \(\mathsf D_j\mathsf D_i\) to \(M\hookleftarrow P\twoheadrightarrow (L_\ell\boxtimes L_m)[a]\). In \cite[Theorem 6.1(i)]{AraClass} exactness is on KL. In the first complex the spectator acts on the original vectors and trivially on the first ghosts. Local finiteness of the horizontal action and local nilpotence of positive loops pass to its subquotients. The first improved Hamiltonian gives the spectator its loop grading. The second application needs KL, which does not require finite-dimensional improved pieces. Finite sums of tensors suffice throughout; equivalently use the filtered-colimit formulation. Both arrows keep their injective or surjective direction and preserve the indicated improved gradings. On the right the two reductions act separately. Proposition 8.3 and the grading following (76) in \cite{AraClass} give a line in degree \(-\ell/2\) and \(-m/2\) for the two simple graded factors. Thus the extreme degree \(a-d\) survives in \(M\).

On modules these are cohomologies of complexes carrying twisted fields of the reduced vertex algebra. Both BRST currents are fixed by the inherited twist. On each twisted module $[Q_{(0)}^M,Y_M(v,z)]_{\rm s}=Y_M(Q_{(0)}v,z)$, so boundaries act by zero in cohomology and the fields of closed representatives satisfy twisted Jacobi on cohomology. There is no Li transport of this module. For even \(b\) the original twist is trivial. For odd \(b\) it equals the center of any unclosed leg, by its action on \(J,T,X\). After one ordinary closure the inherited twist differs from the Hamiltonian Ramond choice on the remaining tensor. After two, \(b-2\) has the original parity, and the inherited twist agrees with \(s_{b-2}\) on all strong generators (on the free tensors if \(b-2=3\)). The nonzero extreme subspace is therefore a Zhu top of the correct twist. One may restrict to the integral grading coset of the extreme degree. It is a unital module at central value \(a-d\).
\end{proof}
\paragraph{Detection of ideals.}
\begin{lemma}\label{sphere:finite}
Let \(N=N_b(a)\), \(b\ge5\). If a nonzero two-sided ideal \(P\) (possibly \(N\)) satisfies \(\operatorname{Wh}_i(P)=0\) at every leg, then \(N\) has a nonzero finite-dimensional quotient.
\end{lemma}
\begin{proof}
The endomorphism \(\operatorname{ad} e\) on \(P/P(e-1)\) is locally nilpotent. A nonzero such space has nonzero kernel, hence \(P=P(e-1)\). Fix an \(\operatorname{ad} h\)-weight vector \(p\) of weight \(\lambda\); write \(p=y(e-1)\) and compare weights:
\(y_{k-2}e-y_k=\delta_{k\lambda}p\). The solution of finite support has \(y_{\lambda+2j}=-pe^j\) for \(j\ge0\), so \(pe^r=0\) for large \(r\). Choose finitely many left generators of \(P\) by Noetherianity, decompose into their finitely many weights in \(P\), and take the largest exponent. Then \(Pe^r=0\). The same holds for every horizontal conjugate of \(e\), since \(P\) is stable under the integrated action.

The right annihilator \(I=\{u:Pu=0\}\) is two-sided since \(PN\subset P\); \(1\notin I\). In the PBW graded of the flavor image \(U({\mathfrak{sl}_2})\to N'=N/I\), the symbols of all conjugates of \(e\) are nilpotent. These linear functions span \({\mathfrak{sl}_2}\), forcing support at the origin and finite-dimensional flavor image (a finitely generated commutative graded quotient supported at the origin is finite-dimensional). Every flavor Cartan is therefore algebraic. Its left and right multiplications on \(N'\) commute and satisfy a common polynomial, so their difference has finite spectrum. For a tensor component of nonzero weight \(q=\pm1\) for \(h\), its \(r\)-th power has weight \(rq\) or is zero. Thus each such component is nilpotent. In the original positive associated grading all flavor symbols are nilpotent as well, by algebraicity. The stress has been specialized to a scalar. Lemma~\ref{sphere:gens} now gives a commutative graded ring generated by finitely many nilpotents in positive degree, hence \(\dim N'<\infty\). The generator condition is essential. The first Weyl algebra with every flavor moment equal to zero has vanishing closures of its regular bimodule and admits no finite-dimensional quotient, since the trace of a commutator is zero.
\end{proof}

\begin{lemma}\label{sphere:slice}
For every external leg of a chain, \(\operatorname{Wh}_i(B_b)\) contains lifts of \(2b\) algebraically independent classical functions with linearly independent ordered monomials. In particular its GK dimension is at least \(2b\).
\end{lemma}
\begin{proof}
Write \(e,h\) for the quantum moments and \(E,H_c\) for their symbols. On a weight-\(\nu\) subspace for \(\operatorname{ad} h\), use degree \(d-\nu\) for old Bernstein degree \(d\). This is a filtration via the direct sum of the old filtered weight spaces, and its graded ring is the old ring with this regrading. Degree is nonnegative since the original linear trinion coordinates at the selected leg have weights \(\pm1\) and the others have weight zero. These properties pass to the equivariant quotients and invariants. The commutator has degree at most minus two relative to the sum of degrees. Thus \(e-1\) has degree zero and leading symbol \(E-1\), a nonzero divisor in the domain \(\mathbb C[W_{\mathrm{SL}_2}^b]\). The level \(E=1\) occurs by scaling and conjugating a tensor with a nonzero moment. Strict multiplication on the right by \(e-1\) gives
\[
 C=B_b/B_b(e-1),\qquad \operatorname{gr} C=\mathbb C[W_{\mathrm{SL}_2}^b]/(E-1).
\]
This is a left-module quotient; its classical symbol is a commutative ring.

On \(C\) put \(D=\operatorname{ad} e=L_e-1\), \(S=L_{-h/2}(1+D)^{-1}\), where \(L\) denotes left multiplication. Local nilpotence makes the inverse a finite geometric sum on each vector. Then
\[
 [D,L_{-h/2}]=1+D,\quad [D,S]=1,\qquad
 \Pi v=\sum_{j\ge0}(-1)^j S^jD^jv/j!.
\]
The sum terminates, \(D\Pi=0\) by cancellation, and \(\Pi\) fixes \(\ker D\). Here \(D\) lowers degree by at least two and \(S\) raises it by at most two. If the symbol of \(v\) is killed by \(\{E,-\}\), then \(Dv\) has degree at most \(\deg v-3\). Each correction in \(\Pi v-v\) has degree at most \(\deg v-1\). This proves surjectivity onto classical invariants, including in degree zero, without finite-dimensionality of the regraded pieces. Symbols of products of normalizer lifts multiply as the classical invariant representatives. Consequently
\[
 \operatorname{gr}\operatorname{Wh}_i(B_b)=\big(\mathbb C[W_{\mathrm{SL}_2}^b]/(E-1)\big)^{\{E,-\}}
       \cong\mathbb C[W_{\mathrm{SL}_2}^{b-1}].
\]
For the last identification the additive group has the slice \(-H_c/2\) with derivative \(1\) on \(E=1\); setting \(H_c=0\) is the principal Slodowy slice. Apply \cite[(108), proof of Theorem 10.14]{AraClass} to the Moore--Tachikawa coordinate ring. The grading on the left is the regraded one (the dimension argument needs only the underlying ring). Select a homogeneous transcendence basis subset of a finite homogeneous generating set. Ordered monomials in its lifts are linearly independent, by taking leading symbols in each degree. Their word growth gives the claimed lower bound even if degree-zero spaces are infinite-dimensional.
\end{proof}

\paragraph{The minimum, the comparison kernel and the canonical symbols.}
\begin{proof}[Proof of Theorem~\ref{sphere:main}]
For $b=3$, $R_3$ is the symmetric algebra of the trinion and its map to the Bernstein symbols is the identity on linear generators. At $b=3$ the free compatible Zhu algebra is the Weyl algebra on four pairs (free induction realizes arbitrary zero modes), and \(t_3=-1/2\) as an algebra identity. At \(b=4\), \cite[Proposition 2.2, Theorem 3.1 and Table 1]{AMor} gives \(A_4=\mathbb C\times U(\mathfrak{so}_8)/J_{\rm Jos}\). This is the full Zhu algebra since all weights are integral. With a long root of squared length two the nontrivial factor has quadratic Casimir \(-8\), from the horizontal weight \(-\theta\), and the Sugawara divisor is \(2(k+h^\vee)=8\). Thus the possible bottom weights are exactly \(0,-1\), attained in the two factors. The strict epimorphism of Lemma~\ref{sphere:chain} from the simple Joseph factor onto the nonzero \(B_4\) is injective (maximality of the Joseph ideal in this type, loc.\ cit.). These facts prove the base cases, including arbitrary bottom dimension.

First assume the bottom-weight assertion at \(b-1,b-2\). A hypothetical nonreal \(a\), or real \(a<h_b\), gives \(N_{b-1}(a+1/2)=0\) by the simple-top correspondence. The surjection of Lemma~\ref{sphere:leg} therefore gives zero for every one-leg closure of \(N=N_b(a)\). If \(N\ne0\), Lemma~\ref{sphere:finite} applied to \(P=N\) gives a finite-dimensional simple top. By Lemma~\ref{sphere:two} and the \(b-2\) induction, \(a-d\) is real and at least \(h_{b-2}=h_b+1\), a contradiction. On the other hand, the unital comparison to the nonzero algebra \(B_b\) gives a simple top at \(h_b\) and hence its Ramond realization. This proves (1).

For (2), assume the comparison at \(b-1\). Let \(\pi=\rho_b:N_b(h_b)\twoheadrightarrow B_b\) be the strict
epimorphism of Lemma~\ref{sphere:chain} and \(K=\ker\pi\).
At each leg the algebra homomorphism on normalizer representatives
\(\operatorname{Wh}_i(\pi)\) is onto by exactness. Since
\(h_b+1/2=h_{b-1}\), induction at \(b-1\) gives the surjective algebra map
\[
 \psi=\operatorname{Wh}_i(\pi)\eta_{h_b}\rho_{b-1}^{-1}
 :B_{b-1}\twoheadrightarrow\operatorname{Wh}_i(B_b).
\]
A nonzero kernel would have a nonzero initial ideal in the positive
Bernstein graded domain \(\mathbb C[W^{b-1}_{\mathrm{SL}_2}]\) of
dimension \(2b\). The quotient would have GK dimension at most \(2b-1\):
lifting homogeneous algebra generators compares the word and filtration
growth, and the graded pieces are finite dimensional. This contradicts
the lower bound \(2b\) in Lemma~\ref{sphere:slice}. Hence \(\psi\) is
bijective. Both epimorphisms in its factorization are isomorphisms, so
\(\operatorname{Wh}_i(K)=0\) by exactness. A nonzero \(K\) would give a
finite-dimensional simple top at \(h_b\) by Lemma~\ref{sphere:finite};
Lemma~\ref{sphere:two} would then give a top at \(h_b-d<h_{b-2}\),
where \(d\ge0\). Thus \(K=0\). Strictness of \(\pi\) gives (2), and
the fiber comparison \(\eta_{h_b}\) is an isomorphism at the minimum.

The canonical surjection \(R_b\to\operatorname{gr} N_b(h_b)\) comes from the leading terms of circle and star products. Its composite with \(\operatorname{gr}\rho_b\) lands in the reduced domain \(\mathbb C[W_{\mathrm{SL}_2}^b]\) and sends \(J_i,X_b\) to their specified Higgs symbols. It factors through \((R_b)_{\rm red}\), an integral domain of the same dimension by \cite[Theorem 10.14]{AraClass} and Lemma~\ref{sphere:chain}. A surjection of these finite-type domains has zero kernel. This argument already determines the kernel of the composite before (2); injectivity of \(\rho_b\) identifies it with the requested kernel. This proves (3).
\end{proof}

\begin{corollary}[An isolated minimum]\label{cor:sphere-gap}
For \(b\ge5\) all tops at the minimum are infinite-dimensional. No simple top has weight strictly between \(h_b\) and \(h_b+1\).
\end{corollary}
\begin{proof}
The first assertion follows from Lemma~\ref{sphere:two} and the lower bound at \(b-2\). For the open interval argue by induction, with the base spectra just computed. The shifted value on \(b-1\) lies in its open gap. All one-leg closures vanish by Lemma~\ref{sphere:leg} applied to the
zero source at \(a+1/2\), so a nonzero fiber would give a finite-dimensional top and violate the two-leg bound.
\end{proof}

\subsection{Quantum gluing along a marked seam}\label{subsec:sphere-sew}
\begin{corollary}[Gluing in compatible chain presentations]\label{cor:sphere-seam}
For \(n,m\ge3\), mark the seam at an end of each trinion chain. With \(\mathcal Q(V_b)=N_b(h_b)\) there is an isomorphism of filtered algebras respecting the remaining flavor moments and their classical symbols,
\[
 \mathcal Q(V_{n+m-2})\cong(\mathcal Q(V_n)\otimes\mathcal Q(V_m))///_q\mathrm{SL}_2 .
\]
\end{corollary}
\begin{proof}
In the single Weyl algebra first impose the two disjoint sets of internal moments for \({G_{\rm int}}=\mathrm{SL}_2^{n-3}\times\mathrm{SL}_2^{m-3}\), and then the seam moment for \(K=\mathrm{SL}_2\). The actions commute. In the quotient left module before taking invariants for the first group, the image of the residual moment left ideal is spanned by \(w\widehat\mu_K(x)\). The map from the tensor with \(\mathfrak k\) is \({G_{\rm int}}\)-equivariant, and \({G_{\rm int}}\) is trivial on \(\mathfrak k\); exact rational invariants identify its invariant image with the corresponding ideal in the first reduced algebra. Taking \(K\)-invariants gives the simultaneous reduction. Invariant lifts exist in each original Bernstein filtration piece, by reductivity, so the two quotient filtrations agree. More explicitly, for $I_{G_{\rm int}}=\mathcal W\widehat\mu_{G_{\rm int}}$ the residual right multiplications preserve $I_{G_{\rm int}}$. Rational ${G_{\rm int}}$-invariants send the image of $(\mathcal W/I_{G_{\rm int}})\otimes\mathfrak k$ to the image of $(\mathcal W/I_{G_{\rm int}})^{G_{\rm int}}\otimes\mathfrak k$. Applying the same exact functor to each finite filtered piece of the final quotient gives invariant lifts of that degree. The invariant alternating forms contract the two marked tensors to the concatenated tensor. The concatenation is a chain, the stress constants add to \(h_{n+m-2}\), and the two identifications of the theorem send external currents and tensor contractions to the same observables.

To identify this comparison with the projection of
Lemma~\ref{lem:gluing-projection}, set \(b=n+m-2\), and denote the
finite stage isomorphism just constructed by
\(\varphi:B_b\to(B_n\otimes B_m)///_qK\), \(K=\mathrm{SL}_2\).
Write \(C_n,C_m\) for the relative complexes of the two subchains,
with their seam currents retained, and put \(A=C_n\otimes C_m\).
Internal and seam differentials anticommute: the mixed current
brackets and mixed traces vanish on each shared trinion, and the edge
ghosts are independent. The internal cohomology of each subchain
is concentrated in degree zero by successive applications of
\cite[Theorem~10.11]{AraClass} starting from the trinion, as in
Section~\ref{subsec:sphere-proof}. At fixed conformal weight the
small ghosts have positive creation weights, so the spectral
sequences of these finite chains have bounded ghost degrees.

For the internal differential take \(A'\) to consist of all negative
degrees and the cycles in degree zero. Its inclusion in \(A\) and
projection to \(H^0(A)=V_n\otimes V_m\) are maps of differential
vertex algebras preserving the seam currents. Tensor both maps
with the small seam ghosts and take \(K\)-invariants. Exactness of
these operations and the bounded spectral sequence taking internal
cohomology first show that both maps induce isomorphisms on total
\(H^0\), as in Section~\ref{app:a1-stages}. Their zigzag gives
\(\Phi:V_b\to V_n\star_K V_m\). On bidegree \((0,0)\) representatives
closed for both differentials it takes the internal class and then
the seam class. This preserves the total stress, vertex parity and
external currents. In particular it transports the modules of
Definition~\ref{def:ramond-minimum} with their lowest conformal weights.

Independently, apply Lemma~\ref{lem:gluing-projection} at the seam
with matter projection to \(\mathcal Q(V_n)\otimes\mathcal Q(V_m)\).
The seam ghost stress projects to zero and the target is even. Since
\(h_b=h_n+h_m\) by Theorem~\ref{sphere:main}, the projection descends
to a map \(\rho_K\) on \(\mathcal Q(V_n\star_K V_m)\).
Write \(\theta=(\rho_n\otimes\rho_m)///_qK\), using the equivariant
strict isomorphisms of the two subchains and their inverses.
We claim
\[
 \theta\,\rho_K\,\mathcal Q(\Phi)=\varphi\,\rho_b .
\]
Orient the seam from the first chain to the second and use the same
alternating matrix \(\epsilon_{ac}\) on both sides, with
\(\epsilon_{+-}=1\), after the basis identification of
Lemma~\ref{sphere:chain}. With exterior arguments fixed, the full
tensor is represented by \(\sum_{a,c}\epsilon_{ac}:U_a V_c:\),
where \(U_a,V_c\) are the two subchain tensors with a seam index
left open. On an internal edge the two incident current terms have at most simple poles with this
product, and their residues cancel by invariance of the internal contraction. The two seam residues cancel
after the indicated contraction. The fields \(U_a,V_c\) lie in
distinct tensor factors, including after taking internal cohomology.
All their nonnegative cross products vanish. Thus their normal
product projects to the exact Zhu product, and both paths give the
same ordered contraction of the two Weyl tensors with coefficient
\(\epsilon_{ac}\). The external currents give the same symmetrized
moments, and both paths take the total stress to \(h_b\mathbf1\).
The classes of these strong generators generate the Zhu quotient
by Lemma~\ref{sphere:gens} and the star product formula. This proves
the identity and hence strict bijectivity of \(\rho_K\). On canonical
symbols the currents and tensor give the classical moment functions
and tensor contraction of Lemma~\ref{sphere:chain} and
Theorem~\ref{sphere:main}(3), which generate the ring of the surface obtained by
gluing.

Any chosen pair of labels can be placed at such ends when choosing the presentations. This statement concerns these marked comparisons. Coherence of changes of decomposition around mapping-class-group relations and equality of physical trace radicals require separate results.
\end{proof}

\subsection{Five-puncture generators, relations and spectrum}\label{subsec:a1-five}

The five-punctured sphere describes a conformal \(SU(2)\times SU(2)\) linear
quiver gauge theory with one bifundamental hypermultiplet linking the two
nodes and two fundamental hypermultiplets at each node
\cite[\S2.1, Figure~6]{GaiottoN2}.
Take internal doublets \(H,K\) and the chain \((12)-3-(45)\). Its
three matter summands, with the product symplectic form on each, are
\[
 L=F_1\otimes F_2\otimes H,\qquad M=H\otimes F_3\otimes K,\qquad
 R'=K\otimes F_4\otimes F_5 .
\]
In formulas for components write \(R'_{k,45}\) for a field from \(R'\).
Gauge \(G_H=SL(H)\) and \(G_K=SL(K)\). The diagonal moments are the
sums on \(L,M\) and on \(M,R'\), respectively. In the conventions of Lemma~\ref{sphere:chain} the five-puncture reduction has
\[
 B_5=D(\mathbb C^{12})///_q(G_H\times G_K),\qquad
 \operatorname{gr}B_5=\mathscr R\coloneqq \mathbb C[W_{\mathrm{SL}_2}^5],\qquad
 \dim W_{\mathrm{SL}_2}^5=12 .
\]
The fifteen external currents are the three components of
\eqref{eq:glue-moment} on each surviving leg. Choose both edge
orientations away from port 1. With \(\epsilon_{+-}=1\) and
\(\epsilon_{-+}=-1\), the thirty-two tensor components are
\begin{equation}\label{eq:a1-xmark}
 X_{12345}
  =\sum_{h,h',k,k'}\epsilon_{hh'}\epsilon_{kk'}L_{12,h}M_{h',3,k}R'_{k',45}
  =\sum_{k,k'}\epsilon_{kk'}Q^{(H)}_{123,k}R'_{k',45}.
\end{equation}
Here the numerals stand for the fixed external arguments \(u_i\in F_i\),
and \(Q^{(H)}_{123,k}\) is the contraction over \(H\) with the \(K\)
argument left open. For chiral fields use normal products. In each
term of \(X\) the fields come from distinct trinions. There is no double
contraction with a summand of a diagonal current, and the simple poles
give the infinitesimal gauge action, which annihilates \(X\).
The external moments are closed by the same mixed-trace calculation
as at four punctures. These representatives are horizontal for both edges.

Write \(A_5=A_s(V_5)\), \(t_5=[\omega_5]\), and \(\widetilde{\mathcal Q}_5=A_5/(t_5+3/2)\). The three matter stresses contribute \(-1/2\) each and the two ghost stresses contribute zero. The tensor \eqref{eq:a1-xmark} and the fifteen moments are the closed lifts of Lemma~\ref{sphere:chain}. Thus the specialization and the comparison \(\widetilde\rho_5\) give
\begin{equation}\label{eq:five-preliminary-surjection}
 R_{V_5}\twoheadrightarrow\operatorname{gr}A_5
 \twoheadrightarrow\operatorname{gr}\widetilde{\mathcal Q}_5
 \xrightarrow{\operatorname{gr}\widetilde\rho_5}\mathscr R .
\end{equation}
The stress symbol maps to zero because \(t_5\) specializes to a scalar.

\begin{proposition}\label{prop:a1-specialization}
The canonical symbols and the comparison give graded Poisson isomorphisms
\begin{equation}\label{eq:glue-symbol}
 R_{V_5}/(w)\ \xrightarrow{\sim}\ \operatorname{gr}\widetilde{\mathcal Q}_5
      \ \xrightarrow{\operatorname{gr}\widetilde\rho_5}\ \mathscr R,\qquad
 w=\bar\omega_5,\qquad \operatorname{Nil}(R_{V_5})=(w)\ne0 .
\end{equation}
The filtered map \(\widetilde\rho_5\) is an isomorphism.
\end{proposition}
\begin{proof}
Theorem~\ref{sphere:main} identifies the kernel of the composite on \(R_{V_5}\) with its nilradical. The stress symbol \(w\) lies in this kernel. It remains to identify the generator of the ideal.

By Lemma~\ref{lem:five-strong}, the fifteen currents, the thirty-two
fields \(X\) and the stress tensor strongly generate \(V_5\).
Let \(P\) be the polynomial algebra on the \(47\) current and tensor
coordinates. The images of its variables define surjections
\begin{equation}\label{eq:five-sandwich}
 P\longrightarrow R_{V_5}/(w)\longrightarrow
 \operatorname{gr}\widetilde{\mathcal Q}_5\longrightarrow\mathscr R .
\end{equation}
Proposition~\ref{prop:five-presentation} proves that the full defining
ideal of \(\mathscr R\) is generated in degrees \(4,5,6\) on the entire scheme, including the zero-Casimir fiber. In these degrees the dimensions of
\(\mathscr R\) are \(116,352,863\). Lemma~\ref{lem:five-bounds} gives
the same upper bounds for \(R_{V_5}/(w)\). Hence each defining relation
already vanishes there. The resulting map \(\mathscr R\to R_{V_5}/(w)\)
is inverse to the composite on every generator, so both arrows from
\(R_{V_5}/(w)\) are isomorphisms in all degrees. At weight two
\(C_2(V_5)\) consists of the fifteen derivatives of the currents,
with no flavor singlet. Thus \(w\ne0\), and the kernel of the composite
on \(R_{V_5}\) is exactly \((w)\). A nonzero filtered kernel would
give a nonzero leading symbol. This proves injectivity.
\end{proof}

\begin{theorem}[Five punctures]\label{thm:five-glue}
Among simple positive-energy Hamiltonian Ramond modules, with arbitrary
lowest-energy space, \(h_{\min}(V_5)=-3/2\). The minimum quotient satisfies
\[
 \begin{aligned}
 \mathcal Q(V_5)&\xrightarrow[\sim]{\ \rho_5\ } B_5
     =D(\mathbb C^{12})///_q \mathrm{SL}_2^2\\
 &\simeq\bigl(\mathcal Q(V_4)\otimes\mathcal Q(V_3)\bigr)///_q\mathrm{SL}_2 ,
 \end{aligned}
\]
with both identifications strict for the specified filtrations. The induced canonical symbol map \(\overline\pi_H:(R_{V_5})_{\rm red}\to\operatorname{gr}\mathcal Q(V_5)\)
is a graded Poisson isomorphism.
\end{theorem}
\begin{proof}
The nonzero algebra \(B_5\) has a simple module. Restriction along the
surjection and the Zhu correspondence of Section~\ref{subsec:lowest-conformal-weights}
realize \(-3/2\). The other distinguished value, \(-1/2\), occurs as
well. Take one trinion in its Ramond oscillator module and two in the
vacuum sector. The change of signs on the two untwisted trinions is a
product of internal gauge centers, so the twist on relative states is
the Hamiltonian twist. Polarizing the Ramond trinion along an external
leg gives a polynomial lowest-energy space whose constant is invariant
under the incident gauge groups (their infinitesimal traces vanish).
At the least energy the horizontal ghost space consists solely of its
vacuum in degree zero. The invariant constant survives in relative
cohomology. Restrict to the summand with energies congruent to \(-1/2\) modulo \(\mathbb Z\).
The surviving constant generates a nonzero cyclic Zhu module in its lowest-energy space. A maximal proper graded submodule omits this generator, so the simple quotient still has a nonzero space at \(-1/2\). The Zhu correspondence realizes it as the bottom of a simple Ramond module.

For every \(a\in\mathbb C\) outside these two values, a nonzero central
fiber \(A_5/(t_5-a)\) is finite-dimensional by Lemma~\ref{lem:five-support}.
Thus every simple lowest-energy space over such a fiber is finite-dimensional.
For any finite-dimensional lowest-energy space, close two distinct
punctures \(i,j\) by principal Drinfeld--Sokolov reduction. For \(r=i,j\)
let \(h_r\) be the Cartan element of the horizontal \(\mathfrak{sl}_2\),
normalized by \([h_r,e_r]=2e_r\) and acting by its zero mode. Let \(d\)
be the greatest eigenvalue of \((h_i+h_j)/2\) on this space. Lemma~\ref{lem:five-closure-bottom}
proves that the iterated reduction has a nonzero lowest-energy space at
\(a-d\), carrying the Hamiltonian Ramond action of the trinion.
Its stress class is the scalar \(-1/2\) in the entire Weyl algebra.
Hence a finite-dimensional lowest-energy space has
\(a=d-1/2\in-1/2+\tfrac12\mathbb Z_{\ge0}\). Combining this bound
with the two realized values gives
\[
 \{-3/2,-1/2\}\subseteq\mathcal E_{\rm R}(V_5)
 \subseteq\{-3/2\}\cup(-1/2+\tfrac12\mathbb Z_{\ge0}).
\]
The minimum and the finite-stage isomorphism follow from Theorem~\ref{sphere:main} and Corollary~\ref{cor:sphere-seam}. The normalized comparison of the two chiral reduction orders is given below.
\end{proof}

\subsection{Changes of pants decomposition and reduction in stages}\label{subsec:a1-marked}

Here the marking consists of the labeled external doublets \(F_i\), their quantum moment maps \eqref{eq:glue-moment}, and the oriented tensor generators \eqref{eq:a1-qmark} and \eqref{eq:a1-xmark}, with the external arguments in the specified order. On a four-port subsurface use the port leading to external
port 1 as the initial port when port 1 lies outside. This convention
specifies both internal contractions, also when the right-hand edge
is reduced first.

For affine \(W\)-algebras, Genra and Juillard prove reduction in stages for pairs of nilpotents satisfying compatibility conditions on their gradings \cite[Theorem~1]{GJStages}. The gauge actions here are the two diagonal current actions at the internal edges.

\begin{theorem}[Marked moves and reduction in stages at four and five punctures]\label{thm:a1-marked}
For four or five labeled punctures, an elementary change of pants
decomposition gives a commutative square of strict filtered
isomorphisms between the minimum Ramond quotients and the finite
reductions. The simultaneous and successive comparisons for five
punctures give a commutative square for either reduction order.
Each comparison preserves all external quantum moments and all
components of the oriented tensor given by \eqref{eq:a1-qmark} or \eqref{eq:a1-xmark}, and each square induces the
classical Poisson gluing square in these coordinates.
\end{theorem}
\begin{proof}
For four punctures put
\(\mathfrak d=\bigoplus_{i=1}^4\mathfrak{sl}(F_i)
\oplus\bigotimes_{i=1}^4F_i\). The bracket fixed by
\eqref{eq:a1-qq} identifies \(\mathfrak d\) with \(\mathfrak{so}(D)\)
in every split. Changing the split changes which of the three
eight-dimensional \(D_4\) modules is the vector representation.
Triality implements this change with the labels on the four external
Lie algebras fixed. The coefficient of the corresponding \(Q_{\Gamma'}\)
is \(+1\) by the oriented cross term \eqref{eq:a1-qmark}.
For a split \(ij|kl\) write \(A=F_i\otimes F_j,\ B=F_k\otimes F_l\)
with their symmetric tensor product forms. The decomposition
\(\mathfrak{so}(A\oplus B)=\bigwedge^2 A\oplus\bigwedge^2 B
\oplus(A\otimes B)\) gives the four labeled adjoints and the tensor.
The cross bracket is the sum of the two skew endomorphisms obtained
by contracting the opposite pair; expanding either skew endomorphism
in the two labeled adjoints gives \eqref{eq:a1-qq} for every split.
Write \(\pm\varepsilon_i\) for the two weights of \(F_i\). For each split the corresponding eight-dimensional module has weights
\(\{\pm\varepsilon_i\pm\varepsilon_j,\ \pm\varepsilon_k\pm\varepsilon_l\}\);
these three sets distinguish the modules for the fixed Cartan. The
oriented contraction fixes the sign. The internal diagonal central
element acts twice and fixes it; a central sign on one external
doublet reverses it.

Let \(\alpha_\Gamma:L_{-2}(\mathfrak d)\to V_4^\Gamma\) be the conformal
map given by the normalized Wick currents, and
\(\beta_\Gamma:U(\mathfrak d)/J_{\rm Jos}\to B_4^\Gamma\) the finite
oscillator comoment. \S\ref{app:a1-normalization} establishes the
current identifications. The Joseph ideal is preserved by triality by
uniqueness of the completely prime primitive ideal of the minimal
orbit in type \(D_4\) \cite[\S2]{AMor}. Thus
\(\Phi_4=\alpha_{\Gamma'}\alpha_\Gamma^{-1}\) and
\(\phi_4=\beta_{\Gamma'}\beta_\Gamma^{-1}\) are independently defined.
By Theorem~\ref{thm:a1-four} the two paths in
\begin{equation}\label{eq:a1-four-flip}
\begin{CD}
 \mathcal Q(V_4^\Gamma) @>{\mathcal Q(\Phi_4)}>> \mathcal Q(V_4^{\Gamma'})\\
 @V{\rho_4^\Gamma}VV @VV{\rho_4^{\Gamma'}}V\\
 B_4^\Gamma @>{\phi_4}>> B_4^{\Gamma'}
\end{CD}
\end{equation}
give the same primed moments and the same primed cross tensor on all
twenty-eight generators. Hence
\[
 \phi_4\rho_4^\Gamma=\rho_4^{\Gamma'}\mathcal Q(\Phi_4). 
\]

Write \(V_5^{\rm sim}=V_5\) for simultaneous gauging of \(G_H\times G_K\) and \(V_5^{\rm st}\) for gauging \(G_K\) after \(G_H\), with first stage \(V_4^{(H)}\). Similarly \(B_5^{\rm sim}=B_5\) and \(B_5^{\rm st}=(B_4^{(H)}\otimes\operatorname{Weyl}(R'))///_qG_K\), where \(B_4^{(H)}\) is the first finite reduction.
At five punctures let \(\Phi_{\rm st}:V_5^{\rm sim}\to V_5^{\rm st}\)
be the chiral isomorphism obtained by first taking \(H\)-cohomology
in the relative double complex. Let \(\phi_{\rm st}:B_5^{\rm sim}\to
B_5^{\rm st}\) take a joint invariant representative first to its
\(H\)-class and then to its \(K\)-class. \S\ref{app:a1-stages}
constructs both maps and the right vertical arrow in
\begin{equation}\label{eq:a1-five-stages}
\begin{CD}
 \mathcal Q(V_5^{\rm sim}) @>{\mathcal Q(\Phi_{\rm st})}>>
                 \mathcal Q(V_5^{\rm st})\\
 @V{\rho_5^{\rm sim}}VV @VV{\rho_5^{\rm st}}V\\
 B_5^{\rm sim} @>{\phi_{\rm st}}>> B_5^{\rm st}.
\end{CD}
\end{equation}
In the successive comparison the first matter factor is
\(V_4^{(H)}=L_{-2}(\mathfrak{so}_8)\). Its Joseph projection carries the
residual \(K\)-current to the oscillator moment from \(M\). Both paths
therefore preserve the second diagonal moment. On \(X\) the paths give
the two sides of \eqref{eq:a1-xmark}. Taking the \(H\)-class pairs \(L,M\),
then \(Q^{(H)}R'\) has regular cross OPE. The coefficient and the order
of the remaining contraction are unchanged. The fifteen moments have
their specified images, and the stress maps to \(-1-1/2\). The Zhu classes of strong generators generate the Zhu algebra, since replacing a normal product by a star product leaves terms of lower weight. This proves commutativity on the whole quotient and hence
strict bijectivity of the independently constructed \(\rho_5^{\rm st}\).
In the reverse order pair \(M,R'\) at \(K\) first and take the same
oriented \(H\)-contraction with \(L\). Both stage constructions apply
with \(H,K\) interchanged.

For the elementary move \((12)-3-(45)\to(13)-2-(45)\), use \(F_1,F_2,F_3,K\)
as the four local ports. The chiral map \(\Phi_4\) preserves the residual
affine \(K\)-currents. Extending it by the identity on the last trinion
and its ghosts intertwines the BRST current and the relative conditions.
This gives a map on successive cohomologies. On the finite side
\(\phi_4\otimes1\) preserves the diagonal \(K\)-moment, takes its left
ideal to the primed ideal, and descends on invariants. Transport each
of these two maps to the simultaneous presentations by its respective
stage isomorphisms. This defines \(\Phi_5\) and \(\phi_5\).
The four-point square intertwines the two first-stage matter
projections. The remaining cocycle projection is functorial on
representatives by Lemma~\ref{lem:gluing-projection}. Composing with
the two stage squares gives
\begin{equation}\label{eq:a1-five-flip}
\begin{CD}
 \mathcal Q(V_5^\Gamma) @>{\mathcal Q(\Phi_5)}>> \mathcal Q(V_5^{\Gamma'})\\
 @V{\rho_5^\Gamma}VV @VV{\rho_5^{\Gamma'}}V\\
 B_5^\Gamma @>{\phi_5}>> B_5^{\Gamma'} .
\end{CD}
\end{equation}
In particular both paths send \(X(u_1,\ldots,u_5)\) to
\(\sum_{k,k'}\epsilon_{kk'}Q'_{13\mid 2k}R'_{k',45}\) on the same
external arguments, with coefficient \(+1\). Every elementary move
on a five-leaf tree has such a four-port neighborhood. Interchanging
the two columns of the intermediate cross term contributes the same
minus sign to both paths by \eqref{eq:a1-qmark}. Thus
\[
 \phi_5\rho_5^\Gamma=\rho_5^{\Gamma'}\mathcal Q(\Phi_5)
\]
for every indicated move.

Finally write \(S_\Gamma,G_\Gamma\) for the direct sum of the matter
spaces and the product of the internal gauge groups. The vertical map
on classical rings is the composite \(r_\Gamma\) given by
\[
 (R_{V_b^\Gamma})_{\rm red}
 \xrightarrow{\overline\pi_H}\operatorname{gr}\mathcal Q(V_b^\Gamma)
 \xrightarrow{\operatorname{gr}\rho_b^\Gamma}
 \operatorname{gr}B_b^\Gamma
 \simeq\mathscr R_\Gamma\coloneqq (\mathbb C[S_\Gamma]/(\mu_\Gamma))^{G_\Gamma}.
\]
At four punctures the source is the minimal-orbit ring by
\cite[Theorem~10.14 and Appendix~A]{AraClass}. Its canonical map onto
the Joseph symbol ring is injective by Theorem~\ref{thm:selection}.
At five punctures this is \eqref{eq:glue-symbol}. To identify the
classical map at four punctures take the wedge of the two orthogonal isotropic rows in
\(D\). Its six block coordinates in each block and sixteen cross minors
are the marked generators of the minimal-orbit ring. Reading these coordinates in the other split gives the classical flip. At five punctures take this
four-port map and reduce at the last edge. Its image on \(X\) is the
same primed contraction. At either stage a homogeneous joint invariant
polynomial has an invariant symmetrized Weyl lift. Its two successive
symbols are the successive residue classes of that polynomial. Thus
the natural surjection from the staged classical ring to
\(\operatorname{gr} B_5^{\rm st}\), composed with classical reduction
in stages, is simultaneous PBW followed by \(\operatorname{gr}\phi_{\rm st}\).
The latter two maps are isomorphisms, as is classical reduction in
stages by exact invariants. This proves the graded identification also
on the staged ring. For a flip let \(\overline\Phi_b\) be the map
induced on reduced \(C_2\)-classes. Functoriality gives the Poisson square
\begin{equation}\label{eq:a1-classical-square}
\begin{CD}
 (R_{V_b^\Gamma})_{\rm red} @>{\overline\Phi_b}>>
       (R_{V_b^{\Gamma'}})_{\rm red}\\
 @V{r_\Gamma}VV @VV{r_{\Gamma'}}V\\
 \mathscr R_\Gamma @>{\operatorname{gr}\phi_b}>> \mathscr R_{\Gamma'} .
\end{CD}
\end{equation}
For the two stage maps the same formula applies with the simultaneous
and successive presentations. In each square the indicated coordinates
and the Poisson bracket of degree \(-2\) are preserved.
\end{proof}

The central element \(-1\) in one external doublet fixes all moments
and negates the tensor. Its sign is fixed by the marking. In fact an
equivariant filtered lift of the specified classical map is unique
here. Below degree two there are only scalars, and below degree three
in the five-puncture ring there are only scalars and external adjoints.
The difference of two lifts can therefore have no component of the
required flavor type on any generator. This uniqueness concerns the
specified classical identifications and oriented elementary moves.

\section{Argyres--Seiberg Duality and Ramond Zhu Quotients}\label{sec:as}

\subsection{The two quantum Hamiltonian reductions}\label{subsec:as-finite}

Argyres--Seiberg duality relates \(SU(3)\) gauge theory with six
fundamental hypermultiplets to an \(SU(2)\) gauging of the rank-one
\(E_6\) Minahan--Nemeschansky theory \cite{MN} coupled to one doublet
hypermultiplet. The class \(\mathcal S\) surface has type \(A_2\),
two full punctures and two simple punctures. In the left frame one
glues two free bifundamental trinions. In the right frame the two
simple punctures collide, and the exceptional matter is the \(T_3\)
theory \cite{ASOrig,ASCh}. To compare the two gaugings we identify
their finite reductions independently of the conformal isomorphism.
The images of the mesons and baryons can then be followed around
the square of Theorem~\ref{thm:intro-D}.

Write \(J_{\rm Jos}\subset U(\mathfrak e_6)\) for the Joseph ideal and
\(Y_{\mathfrak e_6}=\overline{\mathcal O}_{\min}(\mathfrak e_6)\) for the minimal
nilpotent orbit closure. The exceptional matter algebra
\(V_{E_6}=L_{-3}(\mathfrak e_6)\) has integral conformal weights and even
vertex parity. Take long roots
of square length two and write \(\Omega\) for the corresponding quadratic
Casimir. In \(\operatorname{Sym}^2\mathfrak e_6\) the complement of the
Cartan square is the invariant line and a \(650\)-dimensional summand
\(W_{650}\). Arakawa and Moreau identify the kernel of \(U(\mathfrak e_6)\to A_s(V_{E_6})\) with
\(J_W:=(\operatorname{sym} W_{650})=J_{\rm Jos}\cap\ker\epsilon\),
where \(\epsilon\) is the augmentation
\cite[Proposition~2.2, Theorems~1.1 and~3.1, Table~1]{AMor}.
Table~1 of \cite{AMor} gives the shifted Joseph parameter \(\rho-\varpi_4\) in Bourbaki numbering. The fourth diagonal entry and
fourth row sum of the inverse Cartan matrix are \(6\) and \(21\).
Hence \(\Omega\) is \(6-2\cdot21=-36\) on this factor and zero on
the augmentation. The exceptional value also follows from the \(E_6\) moment-map coefficient \(\mu_{\rm DW}=-12/13\) in \cite[Table~2]{DW}, since \(78\mu_{\rm DW}/2=-36\). The two ideals are comaximal. As in
Section~\ref{subsec:three-affine}, the full Zhu algebra and its
minimum Ramond quotient are therefore
\begin{equation}\label{eq:as-exceptional}
 A_s(V_{E_6})=\mathbb C\times U(\mathfrak e_6)/J_{\rm Jos},\qquad
 t=\Omega/18=(0,-2),\qquad
 \mathcal Q(V_{E_6})=U(\mathfrak e_6)/J_{\rm Jos}.
\end{equation}
With \(U=U(\mathfrak e_6)\), the two projections of \(U/J_W=\mathbb C\times U/J_{\rm Jos}\) have kernels
induced by the augmentation and by \(J_{\rm Jos}\), respectively
\cite[Proposition~2.2, Theorem~3.1]{AMor}.
Both factors admit simple modules, so \(h_{\min}(V_{E_6})=-2\). Each quotient
carries the image filtration with current degree two. The symbols of
\(W_{650}\) and \(\Omega+36\) generate the radical homogeneous ideal
of \(Y_{\mathfrak e_6}\), and the Joseph quotient has PBW support \(Y_{\mathfrak e_6}\)
\cite[\S2]{AMor}. Consequently its symbol ring is \(\mathbb C[Y_{\mathfrak e_6}]\).
The induced canonical symbol map from \((R_{V_{E_6}})_{\rm red}\) is the identity on the
restricted linear coordinates of \(Y_{\mathfrak e_6}\) by the identification of the associated variety in \cite[Theorem~1.1]{AMor}.

Equip the Weyl algebras with their Bernstein filtrations and take the left-ideal reduction at moment value zero as in Section~\ref{subsec:gluing-reduction}.
Our finite algebras are
\[
 B_L\coloneqq D(\mathbb C^{18})///_q SL_3,\qquad
 B_R\coloneqq \bigl((U(\mathfrak e_6)/J_{\rm Jos})\otimes D(\mathbb C^2)\bigr)///_q \mathrm{SL}_2 .
\]
Write \(G_L=SL_3\) and \(G_R=\mathrm{SL}_2\). The group on the right is the highest-root \(\mathrm{SL}_2\subset E_6\).
Its centralizer has Lie algebra \(\mathfrak{sl}_6\), and the hypermultiplet
supplies the abelian flavor action. The faithful residual group is a
finite central quotient of \(SL_6\times\mathbb C^\times\), specified
in \S\ref{app:as-period}. In both frames flavor labels refer
to the same ordered basis of \(\mathbb C^6\).
The marking fixes this basis and the phases of the baryon generators in \eqref{eq:as-field-mark}.

Color indices \(a,b,c\) run from one to three, flavor indices \(i,j,k\)
from one to six, and gauge doublet indices \(\alpha,\beta\) from one
to two. Use \(\epsilon^{123}=\epsilon_{123}=1\) for color and
\(\epsilon_{123456}=1\) for flavor. In two dimensions choose
\(\epsilon_{12}=1,\epsilon^{12}=-1\) and write
\((uv)=\epsilon^{\alpha\beta}u_\alpha v_\beta\). Repeated contraction
indices are summed. For associative products let \(u\odot v=(uv+vu)/2\).
For the left generators \([x_a^i,y_j^b]=\delta_a^b\delta^i_j\), the
moment of a traceless color matrix \(A\) and the flavor operators are
\begin{align*}
 \widehat\mu_L(A)&=\sum_{a,b,i} A^a{}_b(x_b^i\odot y_i^a),&
 N^i{}_j&=\sum_a x_a^i y_j^a,& M&=N-\tfrac32 I_6,\\
 T&=\operatorname{tr}M=\operatorname{tr}N-9,&
 H&=M-\tfrac16 T I_6 .
\end{align*}
For ordered triples \(I=(i,j,k)\) and \(J=(l,m,n)\), put
\(B^{ijk}=\epsilon^{abc}x_a^ix_b^jx_c^k\) and
\(\widetilde B_{lmn}=\epsilon_{abc}y_l^a y_m^b y_n^c\).
Physical baryon number is \(-\operatorname{ad}T\) and has charges
\(3,-3\) on the two families.

On restriction to \(\mathfrak{sl}_6\oplus\mathfrak{sl}_2\), the
exceptional adjoint decomposes as
\((\mathbf{35},\mathbf1)\oplus(\mathbf{20},\mathbf2)
 \oplus(\mathbf1,\mathbf3)\).
Write its generators as \(X^i{}_j,Y^{ijk}_\alpha,Z_{\alpha\beta}\),
respectively, with \(Z_{\alpha\beta}=Z_{\beta\alpha}\) and
\(Y_{lmn,\alpha}=\epsilon_{ijk lmn}Y^{ijk}_\alpha/3!\).
The hypermultiplet has \([v_\alpha,\widetilde v_\beta]=\epsilon_{\alpha\beta}\).
Set \(p^\alpha=\epsilon^{\alpha\beta}\widetilde v_\beta\), so
\([p^\alpha,v_\gamma]=\delta^\alpha_\gamma\). With parentheses on
indices denoting averaged symmetrization, put
\[
 \widehat\mu_{R,\alpha\beta}
 =Z_{\alpha\beta}+v_{(\alpha}\odot\widetilde v_{\beta)},\qquad
 E=\sum_\alpha v_\alpha\odot p^\alpha=\sum_\alpha v_\alpha p^\alpha+1,
 \qquad D^I=(Y^I v),\quad \widetilde D_J=(Y_J\widetilde v).
\]
The simple gauge groups have no character shifts. These moments
implement their infinitesimal actions by commutators.

\begin{theorem}[Finite reductions]\label{thm:as-qhr}
The marked Poisson isomorphism of Gaiotto, Neitzke and
Tachikawa lifts uniquely to a strict filtered algebra isomorphism
\(\phi_{\rm AS}:B_L\to B_R\). It intertwines the labeled flavor
actions and their symmetrically ordered quantum moments. The two
symbol rings are coordinate rings of the same twenty-dimensional
conical symplectic singularity \(\mathcal X\).
\end{theorem}
\begin{proof}
Let \(\mathcal X_i\) be the affine invariant quotient of the moment zero fiber
in frame \(i\). Lemma~\ref{lem:as-shell} proves that both fibers are
integral and that their moment coordinates form regular sequences.
Proposition~\ref{prop:as-pbw} then computes the associated graded of
the left-ideal quotient by the Koszul complex. Exactness of invariants
gives \(\operatorname{gr} B_i=\mathbb C[\mathcal X_i]\) with bracket of degree \(-2\).
The classical map on rings sends the symbols of
\((H,T,B,\widetilde B)\) to the symbols of
\(\bigl((X^i{}_j)_{ij},-3E,\mathrm i D,\mathrm i\widetilde D\bigr)\)
on the same external arguments \cite[\S6]{ASGNT}.

\S\ref{app:as-period} proves \(H^2(\mathcal X_{\rm reg},\mathbb C)=0\)
using the cotangent chart where the color matrix has full rank.
The complement of the two cotangent charts has codimension at least
four. There are consequently no codimension-two symplectic leaves
to contribute local periods. Losev's classification applies to the
two marked filtered quantizations and gives a lift of this specific
Poisson map \cite[Lemma~2.8 and Theorem~3.4]{ASLo}. A lift fixing the
symbols fixes the traceless currents by their brackets and the baryons
by their flavor types. The ordered quadratic relation for \(T\) fixes
its additive constant. The symmetrizing anti-automorphisms then fix
the normalization of the abelian moment in the inter-frame map.
The operator argument is given in \S\ref{app:as-period}.
\end{proof}

\subsection{The conformal isomorphism and the minimum Ramond quotients}\label{subsec:as-chiral}

For \(i=L,R\) let \(V_i=H^0_{\rm rel}\) be the relative BRST cohomology
of the corresponding matter algebra with the full adjoint \(bc\)
ghosts. On the left the matter consists of symplectic bosons on
\(T^*\operatorname{Hom}(\mathbb C^6,\mathbb C^3)\). On the right it
is \(L_{-3}(\mathfrak e_6)\otimes\mathrm{Sb}(\mathbb C^4)\).
We impose the antighost and total gauge zero-mode conditions of
Section~\ref{subsec:gluing-problem}. The gauge matter levels are
\(-6\) and \(-3-1=-4\), respectively, since the root \(A_1\) embedding
has index one. The ghost levels cancel them. Both total stress tensors
have central charge \(-34\). We use the symmetric conformal vector, for which all \(x_a^i,y_j^a\) and \(v_\alpha,\widetilde v_\alpha\) have weight \(1/2\). The asymmetric free-field convention on the left in \cite{ASADS} differs by a derivative of the trace current. All matter fields are vertex-even, so
ghost parity agrees with ghost number modulo two and \(V_i\) is even.
The Hamiltonian twist \(s_i=\exp(2\pi\mathrm iL_0^i)\) negates the
weight-\(3/2\) baryons.

For the left frame, Dedushenko and Wang recall the meson currents and baryon OPE of \cite{BLL} and compute the \(SU(6)\) and \(U(1)\) current star products by three-dimensional localization, comparing their scalar terms with torus correlators \cite[(5.6)--(5.9), (5.18)--(5.19) and Appendix~B]{DW}. Arakawa, Dai and Song also present the quotient of the current invariant algebra by explicit vertex relations \cite[Theorem~6.6]{ASADS}. We use this presentation with the symmetric conformal vector.

Use sans serif for the matter fields. The meson is
\(\mathsf M^i{}_j=\sum_a:x_a^i y_j^a:\), with trace \(\mathsf T\)
and traceless part \(\mathsf H\). The fields
\(\mathsf B^I,\widetilde{\mathsf B}_J\) are the corresponding normal
determinants. In the right complex take
\[
 X^i{}_j,\qquad \mathsf e=\sum_\alpha:v_\alpha p^\alpha:,\qquad
 \mathsf D^I=\epsilon^{\alpha\beta}:Y^I_\alpha v_\beta:,\qquad
 \widetilde{\mathsf D}_J=\epsilon^{\alpha\beta}:Y_{J,\alpha}\widetilde v_\beta:.
\]
These are relative closed representatives. Their gauge simple poles
cancel by invariance. A possible meson double pole is a trace of a
traceless gauge matrix. The exceptional \(Y\)'s are orthogonal to the
gauge currents, and the other field in each dressed baryon belongs to
the independent hypermultiplet. This excludes double gauge poles there.

Write \(A_i=A_{s_i}(V_i),\ t_i=[\omega_i]\), and for the moment put
\(\widetilde{\mathcal Q}_i\coloneqq A_i/(t_i+9/4)\).
Apply Lemmas~\ref{lem:gluing-basic} and~\ref{lem:gluing-projection} on
these representatives. On the right the Joseph projection
\eqref{eq:as-exceptional} is \(\mathrm{SL}_2\)-equivariant and sends the
affine gauge current to \(Z_{\alpha\beta}\) in the Joseph factor.
Thus the projected differential uses \(\widehat\mu_R\).
In the ambient projection the ghost stress term contributes zero,
each Weyl pair contributes \(-1/8\), and the exceptional factor
contributes \(-2\). Evaluating the closed total stress tensors
therefore gives \(t_L\mapsto-18/8\) and \(t_R\mapsto-2-2/8\). Write \(\widetilde\rho_i\)
for the induced map on the central specialization,
\[
 \widetilde\rho_i:\widetilde{\mathcal Q}_i\twoheadrightarrow B_i .
\]
Indeed the moment and dressed tensor symbols generate the classical
rings by Appendix~\ref{app:as-geometry}. Their closed representatives
have the same doubled degrees, two and three. Subtraction of a lift of
the leading symbol and induction on degree give surjectivity on every
filtration piece, independently in the two frames.

\begin{theorem}[Conformal isomorphism and minimum quotients]\label{thm:as-minimum}
There is a unique conformal isomorphism \(\Phi_{\rm AS}:V_L\to V_R\) acting on generators by
\begin{equation}\label{eq:as-field-mark}
 (\mathsf H,\mathsf T,\mathsf B^I,\widetilde{\mathsf B}_J)
 \longmapsto (X,-3\mathsf e,\mathrm i\mathsf D^I,
                      \mathrm i\widetilde{\mathsf D}_J).
\end{equation}
In either frame the set of lowest conformal weights of simple
positive-energy Hamiltonian Ramond modules, allowing arbitrary
lowest-energy spaces, is \(\{-9/4,-5/4,-1/4\}\). At its minimum
the relative comparison \(\rho_i:\mathcal Q(V_i)\to B_i\) is a
strict filtered isomorphism, and
\(\ker\pi_H^{(i)}=(\bar\omega_i)=\operatorname{Nil}(R_{V_i})\).
\end{theorem}
\begin{proof}
We first construct \(\Phi_{\rm AS}\) on vertex algebras.
Write \(W=\operatorname{Hom}(\mathbb C^6,\mathbb C^3)\),
\(C=\mathrm{Sb}(T^*W)^{\mathfrak{sl}_3[t]}\), and
\(P=\mathbb C[T^*W]^{SL_3}\). The left projection \(C\to V_L\) is onto and \(V_L\) is simple \cite[Theorems~5.4 and~5.6]{ASADS}. The mesons and determinants strongly generate \(C\), and \(R_C\simeq P\) by inclusion \cite[Theorem~4.1 and Corollary~4.2]{ASLS}.
\S\ref{sec:as-characters} checks the hypotheses for these identifications and for concentration of the right relative complex in degree zero (semijectivity for the gauge action, \cite[Proposition~10.10]{AraClass}). It also proves equality of the ordinary vacuum characters in every degree.

The \(\mathfrak{sl}_6\) and number currents have levels \(-3,-18\) in
both frames in the normalization \eqref{eq:as-field-mark}. They act
in the same way on the two three-forms. In the \(123,123\) component
the mixed baryon triple poles are \(6\) and \(-6\) before the phases
are inserted. The right coefficient follows directly from the
normalized \(E_6\) invariant form and the free doublet contraction.
Thus the product of the phases is \(-1\), and the chosen flavor marking
fixes both as \(\mathrm i\). For the two lower poles, applying positive
flavor modes gives Ward identities with these same triple-pole
coefficients. Lemma~\ref{lem:as-weight-two} shows that the vacuum
coefficients of \(j_{(2)}\) and \(j_{(1)}j'_{(1)}\) distinguish all
weight-two states. Hence the identities determine the actual right
residues for every flavor component. \S\ref{sec:as-direct-ope}
proves the resulting common OPE \eqref{eq:as-explicit-poles}.

The paired generators now have common singular products. Their subalgebra in \(V_L\times V_R\) has a unique simple graded quotient, namely its left image \(V_L\). The right image thus surjects onto \(V_L\); equality of the vacuum characters forces that image to be all of \(V_R\) and the surjection to be an isomorphism. The inverse gives the indicated map from left to right. Primarity of the generators makes the difference of the two stress vectors central, and hence zero in positive weight. \S\ref{sec:as-direct-ope} gives the graph argument in detail.

For the left comparison put \(w_L=\bar\omega_L\) and
\(m_V=(\overline{\mathsf M^i{}_j})_{ij}\in\operatorname{Mat}_6(R_{V_L})\).
Write \(m=\sigma(M)\) for the classical meson matrix. The meson matrix
in the ambient invariant ring \(P\simeq R_C\) maps to \(m_V\) under
\(R_C\twoheadrightarrow R_{V_L}\), so its determinant and incidence
relations pass to \(R_{V_L}\). The invariant moment ideal in \(P\)
has one matrix family and two charged families
\cite[Proposition~6.2, (6.2)--(6.4)]{ASADS}. In the \(C_2\)-algebra
their chiral lifts in \cite[Proposition~6.3]{ASADS} give
\[
 m_V\bigl(m_V-\tfrac13\operatorname{tr}(m_V)I_6\bigr)=w_L I_6
\]
and zero for both charged families. All derivative terms disappear,
including the derivative relating the two stress conventions.
\S\ref{app:as-relations} gives the defining relations on the
whole shell. This gives surjections
\begin{equation}\label{eq:as-symbol}
 \mathbb C[\mathcal X_L]\longrightarrow R_{V_L}/(w_L)\longrightarrow
 \operatorname{gr}\widetilde{\mathcal Q}_L
 \xrightarrow{\operatorname{gr}\widetilde\rho_L}\mathbb C[\mathcal X_L].
\end{equation}
Their composite fixes every meson and determinant coordinate.
All three maps are therefore isomorphisms. The ambient meson in \(P\)
factors through the three-dimensional color space. Its determinant
vanishes in \(P\), hence \(\det m_V=0\) in \(R_{V_L}\). Taking
determinants of the displayed matrix relation in this commutative ring
gives \(w_L^6=\det(m_V)\det(m_V-\tfrac13\operatorname{tr}(m_V)I_6)=0\).
Reducedness of the shell
quotient now gives \(\ker(R_{V_L}\to\operatorname{gr}\widetilde{\mathcal Q}_L)
=(w_L)=\operatorname{Nil}(R_{V_L})\). A filtered kernel element of
\(\widetilde\rho_L\) of least filtration degree would give a nonzero
graded kernel element. This proves left injectivity in all degrees.

To determine which central value is least, work in the full \(A_L\).
\S\ref{app:as-cubic} applies the Perelomov--Popov identity \cite{ASJLM} to the
transpose of the meson matrix and uses the rank-three color space to obtain
\begin{equation}\label{eq:as-cubic}
 \tau(\tau-1)(\tau-2)=0,\qquad \tau=t_L+\tfrac94\mathbf1 .
\end{equation}
The polynomial projections onto these roots are defined on every
lowest-energy space. The three Li flows in \S\ref{app:as-cubic}
realize all three roots, including one realization of the lowest value
on an infinite-dimensional space. The Zhu correspondence of
Section~\ref{subsec:lowest-conformal-weights} and conformal transport
along \(\Phi_{\rm AS}\) give the stated spectrum on both sides.
Thus \(h_{\min}(V_L)=h_{\min}(V_R)=-9/4\), and now
\(\widetilde{\mathcal Q}_i=\mathcal Q(V_i)\).

Conformal transport also identifies \(\operatorname{gr}\mathcal Q(V_R)\)
with \(\operatorname{gr}\mathcal Q(V_L)=\mathbb C[\mathcal X_L]\).
The strict surjection \(\rho_R\) induces a graded surjection from this
affine domain to \(\mathbb C[\mathcal X_R]\), another domain of dimension
twenty. A nonzero prime kernel in an affine domain would strictly
lower the dimension. Thus \(\operatorname{gr}\rho_R\) and \(\rho_R\)
are injective. Naturality of the canonical symbol map under the
conformal isomorphism transports its kernel to \((\bar\omega_R)\).
The left projection, simplicity and left vanishing use
\cite[Theorems~5.4 and 5.6]{ASADS}, and the full matrix relation
uses \cite[Theorem~6.6, (6.13)]{ASADS}. Right vanishing uses
\cite[Propositions~3.4 and 10.10]{AraClass}. The independent
finite marked lift is constructed in Theorem~\ref{thm:as-qhr}.
\end{proof}

\subsection{Compatibility on mesons and baryons}\label{subsec:as-compatibility}

\begin{theorem}[Marked Argyres--Seiberg duality]\label{thm:as-square}
With the ordered flavor bases and phases above, the diagram
\begin{equation}\label{eq:as-square}
\begin{CD}
 \mathcal Q(V_L) @>{\mathcal Q(\Phi_{\rm AS})}>> \mathcal Q(V_R)\\
 @V{\rho_L}VV @VV{\rho_R}V\\
 B_L @>{\phi_{\rm AS}}>> B_R
\end{CD}
\end{equation}
commutes and all four arrows are strict filtered algebra isomorphisms.
On associated graded rings it gives the specified Gaiotto--Neitzke--Tachikawa
Poisson map under the canonical reduced \(C_2\) identifications.
\end{theorem}
\begin{proof}
The upper arrow is induced by the conformal map
\eqref{eq:as-field-mark}, the lower arrow by the marked finite
quantizations of Theorem~\ref{thm:as-qhr}. On the vertical arrows
compute the ambient Zhu projection on cocycle representatives. For two
weight-\(1/2\) bosons, the Zhu class of their Wick product is their
symmetric product by \eqref{eq:products}. The contractions
\(x_a^i{}_{(0)}y_j^b=\delta_a^b\delta^i_j\) and
\(v_\alpha{}_{(0)}p^\beta=-\delta_\alpha^\beta\) give
\[
 \rho_L([\mathsf M])=N-\tfrac32 I_6,\qquad
 \rho_L([\mathsf T])=\operatorname{tr}N-9,\qquad
 \rho_R([\mathsf e])=\sum_\alpha v_\alpha p^\alpha+1=E .
\]
The exceptional current maps to its Lie generator. The factors
within each determinant, and the exceptional and free fields in
each dressed baryon, have regular mutual OPEs. Thus the two paths
in \eqref{eq:as-square} send \([\mathsf H],[\mathsf T],
[\mathsf B^I],[\widetilde{\mathsf B}_J]\) to
\(X,-3E,\mathrm iD^I,\mathrm i\widetilde D_J\), respectively.
In particular the finite map on the unsymmetrized and symmetrized mesons \(N\) and \(M\) is
\begin{equation}\label{eq:as-ordered-mark}
 \begin{aligned}
 \phi_{\rm AS}(M^i{}_j)&=X^i{}_j-\tfrac12E\delta^i_j,\\
 \phi_{\rm AS}(N^i{}_j)&=X^i{}_j+(\tfrac32-\tfrac12E)\delta^i_j,\qquad
 \phi_{\rm AS}(\operatorname{tr}N)=9-3E .
 \end{aligned}
\end{equation}
The symbols of the \(36+20+20\) mesons and determinants generate
\(\mathbb C[\mathcal X_L]\). By \eqref{eq:as-symbol} and induction on the
bounded-below filtration their lifts generate the entire source
algebra. Agreement on these operators therefore gives
\[
 \phi_{\rm AS}\circ\rho_L=\rho_R\circ\mathcal Q(\Phi_{\rm AS}).
\]
Explicitly let \(r_i=(\operatorname{gr}\rho_i)\overline\pi_H^{(i)}
:(R_{V_i})_{\rm red}\to\mathbb C[\mathcal X_i]\) using PBW. Then
\((\operatorname{gr}\phi_{\rm AS})r_L=r_R\overline\Phi_{\rm AS}\),
where \(\overline\Phi_{\rm AS}\) acts on reduced \(C_2\)-classes.
The graded lower arrow sends the meson to the symbol of \(X-EI_6/2\)
and the determinants to the phase-normalized contractions. Write \(b^I=\sigma(B^I)\) and \(\tilde b_J=\sigma(\widetilde B_J)\). Thus the
classical relation \(b^I\tilde b_J=\det(m^I{}_J)\) goes to
\(-d^I\tilde d_J=\det(m_R^I{}_J)\), with \(d^I=\sigma(D^I)\), \(\tilde d_J=\sigma(\widetilde D_J)\) the unscaled right symbols and \(m_R=\sigma(X-EI_6/2)\). For \(I=J=123\)
the left minor takes the value one at the shell point
\(x_a^i=\delta_a^i,\ y_j^a=\delta_j^a\) for
\(1\le a\le3,\ 1\le i,j\le6\). Thus the two phases have a nonzero
classical coordinate on which their product can be read off.
\end{proof}

Reversing the order of a baryon and an antibaryon changes the lower filtration terms.
Write \(\mathrm N(\det(m^I{}_J))\) for the classical minor with all the
\(x\)'s placed to the left of all the \(y\)'s. Its value in \(B_L\)
is \(B^I\widetilde B_J\). Both paths send the corresponding Zhu
product to \(-D^I\widetilde D_J\) in this order. To compare with the
reverse product, use the vertex fields
\[
 (u^I,v_J,\mathcal M)\coloneqq
 \begin{cases}
  (\mathsf B^I,\widetilde{\mathsf B}_J,\mathsf M),& L,\\
  (\mathrm i\mathsf D^I,\mathrm i\widetilde{\mathsf D}_J,
                  X-\tfrac12\mathsf e I_6),& R .
 \end{cases}
\]
Let \(\operatorname{Alt}_{I,J}\) alternate the upper and lower triples
separately with factor \(1/(3!)^2\), let
\(\Delta_{IJ}\coloneqq \det(\delta^{I_a}_{J_b})_{a,b=1}^3\), and write \(\operatorname{cl}\) for the Zhu class to distinguish it from a commutator. Set
\(\widehat M\coloneqq \operatorname{cl}(\mathcal M)\). In the \emph{full} Ramond twisted Zhu
algebra of each frame one has
\begin{equation}\label{eq:as-zhu-commutator}
 [\operatorname{cl}(u^I),\operatorname{cl}(v_J)]
   =18\operatorname{Alt}_{I,J}\!
       \left(\delta^i_l\,\widehat M^j{}_m\odot\widehat M^k{}_n\right)
      -\tfrac34\Delta_{IJ}\mathbf1 .
\end{equation}
Indeed the weight-\(3/2\) Zhu commutator takes the three OPE
coefficients with weights \(1,1/2,-1/8\) in increasing pole order.
The derivative in the simple pole cancels the double-pole contribution.
Alternation symmetrizes the two current orders, and the triple pole
leaves \(-6\Delta_{IJ}/8\). The formula descends to the minimum
quotients. \S\ref{app:as-ordered} also computes both finite
commutators from their defining relations. On the left ordinary
Weyl ordering produces the shift \(-3I_6/2\). On the right the
quadratic Joseph relation and the ordered doublet Casimir give the
same scalar \(-3\Delta_{IJ}/4\) at \(\widehat M=X-EI_6/2\).

\bookmarksetup{startatroot}
\section{Discussion}\label{sec:discussion}

For Conjecture~\ref{conj:class-s-symbol}, Theorem~\ref{thm:intro-A} computes both the factor selected by the conformal vector and its associated graded ideal. Passage from a Drinfeld--Sokolov reduction to its simple quotient requires the descent condition of Corollary~\ref{cor:ndw-descent}. The \(A_1\) spheres, the \(A_2\) trinion and the Argyres--Seiberg surface give class~\(\mathcal S\) examples. For a general Schur algebra in the conjecture the existence of the minimum is a separate question.

The free-field algebra proposed for the rank-one \(\mathbb Z_3\) S-fold has the invariant Weyl algebra as its minimum quotient. For the fixed-point algebra of Proposition~\ref{prop:diag-counter}, nonnilpotent symbols disappear at the minimum. In Proposition~\ref{prop:full-minimum}, even fixing the lowest weight admitting full support and the classical generator map leaves two nonisomorphic quotients. The finite-gauging interpretations assume anomaly-free gauging and the invariant projection on local Schur operators.

Conjecture~\ref{conj:class-s-sewing} holds for a specified separating seam between two stable \(A_1\) spheres with full regular punctures. Corollary~\ref{cor:sphere-seam} identifies the relative projection on the external currents and the tensor crossing that seam. Theorem~\ref{thm:a1-marked} also compares the marked elementary moves at four and five punctures and the two reduction orders at five. In Argyres--Seiberg duality the conformal map induces the independently constructed lift between the finite reductions, including the scalar in the mixed baryon commutator.

In higher rank a general proof for two full-puncture spheres would have to control the minimum after gauging and the kernel of the cocycle projection. Coherence for arbitrary changes of decomposition and nonseparating gluing in higher genus remain open here. A comparison with the loop-rotation quantizations of BFN would also have to identify the filtered algebras and their gluing maps.

Finally, to identify the defining ideal \(I_H(V)\) with the radical of Dedushenko's physical twisted trace, one must show that \(T_s(ab)\) annihilates the ideal and is nondegenerate on the quotient \cite[\S\S5--6]{Ded}. Agreement of central characters tests only part of this condition. Short star products and explicit three-dimensional traces give other information about the pairing \cite{BPR3d,ESShort,GHRWZ}.

\section*{Use of Artificial Intelligence}
OpenAI's GPT-5.6, GPT-6, and GPT-6.2 (Astra) were used extensively in the development of mathematical arguments, the construction and checking of proofs, and the preparation of the manuscript. Anthropic's Claude Opus 5.5 was used to review and refine the organization and exposition of the manuscript and to conduct independent AI-assisted mathematical reviews. The author formulated the research problems, directed the investigations, and reviewed the main statements and the resulting manuscript. The mathematical arguments were subjected to multiple AI-assisted reviews, but the author has not independently checked every proof in full.

\appendix
\bookmarksetup{startatroot}
\titleformat{\section}{\normalfont\Large\bfseries\raggedright\hyphenpenalty=10000}{Appendix \thesection.}{.5em}{}
\section{Affine Presentations and Central Reductions}\label{app:basic-affine}

\subsection{Low-rank PBW ideals}\label{app:basic-pbw}

We retain the form, Casimir and doubled filtration of
Section~\ref{subsec:three-affine}. Let \(\mathfrak m=U\mathfrak g\)
denote the augmentation ideal. For the minimum factor \(B\) of
\eqref{eq:basic-affine-blocks}, write \(J=\ker(U\to B)\). The two
projections give \(\ker(U\to A_s(V))=\mathfrak m\cap J\).

\begin{lemma}\label{lem:rank-one-pbw}
In \(\mathfrak{sl}_2\) take generators \(e,f,H_1\) with
\([H_1,e]=2e,\ [H_1,f]=-2f,\ [e,f]=H_1\). Then
\(\Omega=\tfrac12H_1^2+ef+fe\) and \(Q=\tfrac12H_1^2+2ef\) in \(S\).
For a nonintegral highest weight \(m\), measured on \(H_1\), the simple
highest-weight module has annihilator \((\Omega-c_m)\), where
\(c_m=m(m+2)/2\). For any scalar \(c\),
\(\operatorname{gr}(U/(\Omega-c))=S/(Q)\).
\end{lemma}
\begin{proof}
On the Verma string \(f^nv_m\) the coefficient of \(e\) for \(n>0\)
is \(n(m-n+1)\), which never vanishes. This proves simplicity. Modulo
\(\Omega-c_m\), the relations express both \(ef\) and \(fe\) as
polynomials in \(H_1\). Each adjoint weight component is therefore
represented by \(e^rP(H_1)\) or \(f^rP(H_1)\), \(r\ge0\).
If it annihilates the string, evaluation at all sufficiently large \(n\)
gives \(P(m-2n)=0\), so \(P=0\). Distinct components have distinct
weight shifts. Finally \(\Omega-c\) is central and its principal symbol
is a non-zero-divisor in the polynomial algebra \(S\). The initial ideal
is exactly \((Q)\), and this irreducible quadric defines the nilpotent
cone, equivalently the surface \(\mathbb C^2/\{\pm1\}\).
\end{proof}

At \(k=-4/3\) this gives \(J=(\Omega+4/9)\). This generator has
nonzero augmentation, so \(\mathfrak m\cap J=(\Omega+4/9)\mathfrak m\).
Thus the three elements \(x(\Omega+4/9)\), \(x=e,H_1,f\), present the
kernel for the full Zhu algebra.

\begin{lemma}\label{lem:basic-a2}
For \(V=L_{-3/2}(\mathfrak{sl}_3)\) the current presentation is
\(A_s(V)=U/(\operatorname{sym}W)\) and \(J=J_3\).
The initial ideal of \(J_3\) is generated by the \(2\times2\) minors of
a traceless \(3\times3\) matrix. The selected filtered algebra is also
the scalar-torus invariant Weyl algebra on \(\mathbb C^3\) specialized at
Euler operator \(-3/2\).
\end{lemma}
\begin{proof}
Use matrix units \(E_{ij}\), \(h_i=E_{ii}-E_{i+1,i+1}\),
\(e_i=E_{i,i+1}\) and \(e_\theta=[e_2,e_1]=-E_{13}\).
The defining relation of \cite[Proposition~4.4]{Per} becomes
\[
 v'=\tfrac13(h_1-h_2)e_\theta-e_2e_1+\tfrac12e_\theta .
\]
Its final summand gives precisely the correction that symmetrizes
\(-e_2e_1\). Under the trace pairing its quadratic symbol is a highest
weight entry, up to sign, of
\((X^2)_0=X^2-\tfrac13\operatorname{tr}(X^2)\mathbf1_3\) for the
generic traceless matrix \(X\). The entries span the adjoint summand
\(W\). Taking adjoint translates gives the asserted presentation.
In the product of the vacuum factor and the single nonvacuum factor
from \cite[Lemma~3.3 and Theorem~3.4]{AvE}, \(\Omega+3/2\) vanishes
on the latter and is invertible on the former. Its preimage ideal in
\(U\) is therefore \(J_3=(v',\Omega+3/2)\), the annihilator of the
simple highest-weight module of weight \(-\rho/2\). In shifted diagonal
coordinates the nonvacuum character is represented by
\((1/2,0,-1/2)\). The cubic central generator with Harish--Chandra
polynomial \(\sum_i x_i^3\) vanishes here and at the vacuum parameter
\((1,0,-1)\).

The initial ideal contains \(W\) and \(Q=\operatorname{tr}(X^2)\).
The identity \(\operatorname{adj}(X)=X^2-\tfrac12\operatorname{tr}(X^2)\mathbf1_3\)
identifies their span with the signed minors. The quotient by the minors
on the trace hyperplane is a domain. Indeed, rank-one matrices have
coordinates \(x_i y_j\), the generators of the invariant ring for the
torus acting with weights \(1,-1\) on the two triples \(x,y\).
Swapping column indices by a minor straightens monomials with the same
row and column multiplicities, so the minors give all relations.
Trace imposes the invariant equation \(\sum_i x_i y_i=0\), an irreducible
quadric. Taking the weight-zero part commutes with this principal
quotient. The resulting domain is the coordinate ring of
\(Y_{\mathfrak{sl}_3}\), since a nonzero traceless rank-one matrix is
nilpotent of Jordan type \((2,1)\).

To identify the filtered quotient, set \(M_{ij}=x_i\partial_j\) in
\(D(\mathbb C^3)\), \(\mathrm{Eu}=\sum_i M_{ii}\) and
\(\widehat X_{ij}=M_{ij}-\delta_{ij}\mathrm{Eu}/3\). Give \(x_i,\partial_i\)
Bernstein degree one. Invariants for the scalar torus are generated by
\(M_{ij}\), by induction on the length of a normally ordered invariant
monomial. The Euler operator is central in the invariants and its regular
symbol is \(\sum_i x_i y_i\), where \(y_i=\sigma(\partial_i)\).
Thus \(D(\mathbb C^3)^{\mathbb C^\times}/(\mathrm{Eu}-a)\) has the determinantal
ring above as its associated graded for every \(a\in\mathbb C\).

Under the current map \(E_{ij}-\delta_{ij}\mathbf1_3/3\mapsto\widehat
X_{ij}\), direct reordering on \(\mathrm{Eu}=a\) gives
\begin{equation}\label{eq:basic-euler}
 \Omega\longmapsto\tfrac23 a(a+3),\qquad
 \bigl(\operatorname{sym}\widehat X^2\bigr)_0
       =\bigl(\tfrac a3+\tfrac12\bigr)\widehat X .
\end{equation}
Here each quadratic matrix entry is symmetrized in its two factors.
Indeed \(\sum_jM_{ij}M_{jl}=(\mathrm{Eu}+2)M_{il}\), and symmetrizing subtracts
\(\tfrac12\sum_j[M_{ij},M_{jl}]=\tfrac32\widehat X_{il}\).
At \(a=-3/2\) the adjoint relation vanishes and the Casimir equals
\(-3/2\). We obtain filtered maps
\[
 S/(W,Q)\ \twoheadrightarrow\ \operatorname{gr}(U/J_3)
 \ \longrightarrow\
 \operatorname{gr}\bigl(D(\mathbb C^3)^{\mathbb C^\times}/(\mathrm{Eu}+3/2)\bigr).
\]
The composite fixes the matrix coordinates \(x_i y_j\) on the trace
hyperplane. Both maps are isomorphisms, and induction on degree gives the
filtered isomorphism. The symmetric moment is \(\mathrm{Eu}+3/2\). Its zero level
is fixed by Fourier transform, which sends \(\mathrm{Eu}\) to \(-\mathrm{Eu}-3\).
\end{proof}

In type \(D_4\) let \(W\subset S^2(\mathfrak g)\) be the sum of the
three \(35\)-dimensional summands complementary to \(\mathbb C Q\) and
the irreducible summand of highest weight \(2\theta\).
Then \(\mathfrak m\cap J_{\rm Jos}=(\operatorname{sym}W)\),
\(J_{\rm Jos}=(\operatorname{sym}W,\Omega+8)\) and
\(\operatorname{gr}J_{\rm Jos}=(W,Q)\)
\cite[\S2, Proposition~2.2 and Theorem~3.1]{AMor}.
In particular the PBW quotient is the coordinate ring of
\(Y_{\mathfrak{so}_8}\) as a scheme.

\begin{corollary}\label{cor:basic-full-symbols}
Let \(W=0\) in type \(A_1\) and take \(W\) as above in types \(A_2,D_4\).
With \(S_+\) the ideal of positive-degree polynomials, the three full
algebras of \eqref{eq:basic-affine-blocks} satisfy
\[
 \operatorname{gr}A_s(V)= S/\big((W)+S_+Q\big),\qquad
 \operatorname{gr}\mathcal Q(V)=S/(W,Q).
\]
\end{corollary}
\begin{proof}
The PBW relations kill \(W\), and \(S_+Q\) vanishes by
Theorem~\ref{thm:selection}. The resulting surjection is an isomorphism
modulo \(Q\) by the three PBW calculations. Its source ideal \((Q)\)
has dimension at most one and maps nontrivially, proving injectivity.
\end{proof}

\subsection{The energy of the flowed vacuum}\label{app:basic-flow}

\begin{lemma}\label{lem:basic-vacuum-flow}
Fix the finite Borel \(\mathfrak b=\mathfrak h\oplus
\bigoplus_{\alpha>0}\mathfrak g_\alpha\). Let \(\nu\) be a minuscule
coweight dominant for this Borel, for one of the affine
algebras of Sections~\ref{subsec:three-affine} and
\ref{subsec:two-central-characters}. Thus \(\alpha(\nu)\in\{0,\pm1\}\)
for every root \(\alpha\). In the integral spectral flow with
\(L'_0=L_0+\nu_0+\tfrac k2(\nu,\nu)\), the vacuum generates a simple
positive-energy module of lowest conformal weight \(k(\nu,\nu)/2\).
\end{lemma}
\begin{proof}
Li's \(\Delta\)-operator shifts \(E_{\alpha,n}\) to \(E_{\alpha,n+\alpha(\nu)}\)
and a Cartan zero mode \(H_0\) to \(H_0+k(\nu,H)\)
\cite[Proposition~2.7 and \S\S2.4--2.5, arXiv v2]{LLY}.
Integrality gives the identity field twist, and the inverse shift
\(-\nu\) preserves simplicity. In a vacuum spanning monomial each
creation mode of index \(-n<0\) contributes \(n+\alpha(\nu)\ge0\)
for a root or \(n\) for a Cartan mode to \(L_0+\nu_0\).
The original vacuum attains relative degree zero. For \(\alpha>0\)
its new raising operator is \(E'_{\alpha,0}=E_{\alpha,\alpha(\nu)}\).
The index is \(0\) or \(1\), so this operator kills the vacuum.
The shifted Cartan action gives the weight \(H\mapsto k(\nu,H)\).
Thus the vacuum is a highest-weight vector for the stated finite Borel
in this choice of spectral flow.
\end{proof}
For the fundamental coweight of \(A_1\), either fundamental coweight
of \(A_2\), and a coweight at an outer node of \(D_4\), the squared
norms are \(1/2,2/3,1\), respectively (the corresponding diagonal
entries of the inverse Cartan matrices). In the three rows of
\eqref{eq:basic-affine-blocks} this yields \(-1/3,-1/2,-1\).
At \(k=-8/5\) the same \(A_1\) coweight gives \(-2/5\).

\subsection{The half-canonical action on the Grassmannian}\label{app:half-chart}

\begin{lemma}\label{lem:half-chart}
Put \(a=m+1,\ s=m,\ n=a+s\), and let \(\varpi_a\) be the
\(a\)-th fundamental weight of \(\mathfrak{sl}_n\). The kernel of the
half-canonical infinitesimal action on \(\operatorname{Gr}(a,n)\) is
the annihilator of \(L_{\mathfrak{sl}_n}(-n\varpi_a/2)\). This is
\(J_{-\rho/2}\).
\end{lemma}
\begin{proof}
Write the open chart of subspaces transverse to the last \(s\)
coordinates as graphs of \(Z\in\operatorname{Mat}_{s,a}\). For
\(u=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)\)
of trace zero, the action on functions by inverse pullback and the
corresponding action on local half-densities are
\[
 v_u(Z)=-C-DZ+ZA+ZBZ,\qquad
 \Phi(u)=v_u+\tfrac12\operatorname{div}v_u .
\]
The entries of \(v_u(Z)\) are the coefficients of the vector field.
Let \(\mathcal D\) be the Weyl algebra of this chart, and let
\(\mathbf v_0\) be the cyclic vector of the left module
\(\Delta_0=\mathcal D/\sum_{ij}\mathcal D Z_{ij}\).
For the upper block parabolic \(C=0\), the vector field vanishes at
zero and its divergence there is \(s\operatorname{tr}A-a\operatorname{tr}D
=n\operatorname{tr}A\). In flattened coordinates
\(Z_i\partial_j\mathbf v_0=-\delta_{ij}\mathbf v_0\). Thus
\(\Phi(u)\mathbf v_0=-(n/2)\operatorname{tr}(A)\mathbf v_0\).
The lower-left block acts by the independent constant partial
derivatives with a minus sign. PBW identifies \(\Delta_0\) with the
scalar generalized Verma module of highest weight
\(\lambda=-n\varpi_a/2\) for the upper triangular Borel.

This module is simple. A nonzero submodule contains a highest-weight
vector since it lies in category \(\mathcal O\). Its weight \(\gamma\)
differs from \(\lambda\) by a root-lattice element and
\(\gamma+\rho\) is a permutation of \(\lambda+\rho\) by the common
central character. The two blocks of diagonal coordinates of
\(\lambda+\rho\) have distinct residues modulo \(\mathbb Z\), since
the shift across them is \(n/2\) modulo \(\mathbb Z\).
Root-lattice congruence forces the permutation to preserve the two
blocks. Local finiteness for the Levi forces \(\gamma\) to be dominant
within each block. Their original entries are already strictly
decreasing after the \(\rho\)-shift, so \(\gamma=\lambda\).
Its one-dimensional highest line generates \(\Delta_0\).

The Weyl algebra is simple, hence acts faithfully on \(\Delta_0\).
Restriction of a global finite-order operator to the dense chart is
injective, since the sheaf of operators of bounded order is locally
free. Consequently \(\ker\Phi=J_\lambda\). Per\v se's singleton label
\(\{a\}\) yields this \(\lambda\) among the admissible highest weights
\cite[Proposition~5.3 and Theorem~5.4]{Per}. With
\((\varpi_a,\varpi_a)=as/n\) and \((\rho,\varpi_a)=as/2\), the
Sugawara scalar is \(-as/4=h_{\min}\). Uniqueness of the primitive
factor at this minimum in Theorem~\ref{thm:odd} gives the stated
annihilator.
\end{proof}

\subsection{The conformal class in the Dynkin BRST complex}\label{app:dynkin-constant}

We compute the three contributions to \eqref{eq:ndw-stress} in the Dynkin conformal structure
\(x=h_f/2\) of Section~\ref{subsec:dynkin-ramond}, before passing to
cohomology. All conformal weights and Zhu products below refer to this
BRST stress tensor. The conformal vector of the complex is the sum of the
affine Sugawara vector improved by \(\partial x\), the charged stress vector and the neutral
stress vector \cite[(1.60), (1.62), (1.64) and \S5]{DSK}, \cite{KWTwist}. Use the Hamiltonian Zhu comparison of
\cite[\S\S5--8]{AraW}, with the affine current of grade \(j\)
assigned weight \(1-j\). In the affine factor it takes \([u]\) to
\(u+k(x,u)\mathbf1\). Indeed the extra term in the Zhu commutator
of \(u\in\mathfrak g_j\) with \(v\) is \(-jk(u,v)\), and
\((x,[u,v])=j(u,v)\). This identification preserves the
positive-grade constraints.

Choose dual homogeneous bases \(u_i,u^i\) of grades \(j_i,-j_i\).
The normal-order correction is
\[
 [\,{:}u_i u^i{:}\,]=[u_i]*[u^i]
 -(1-j_i)\big[[u_i,u^i]_{\mathfrak g}\big]
 -\binom{1-j_i}{2}k(u_i,u^i)\mathbf1 .
\]
Here the outer brackets in the middle term take a Zhu class.
Summing uses \(\sum_i j_i[u_i,u^i]=2h^\vee x\) and
\(\sum_i j_i^2=2h^\vee\|x\|^2\), the adjoint trace identities.
Under the affine identification the Sugawara vector therefore maps
to \(\Omega/(2\kappa)+x+k\|x\|^2/2\). The improvement
\([\partial x]=-[x]\) removes \(x+k\|x\|^2\), leaving
\(\Omega/(2\kappa)-k\|x\|^2/2\).

For each basis vector of positive Dynkin grade \(j\), take the charged odd pair \(b_1,c_1\) of weights
\(\Delta(b_1)=j,\ \Delta(c_1)=1-j\), with
\(b_{1(0)}c_1=\mathbf1\). Put \(P=[b_1]*[c_1]\).
Equations~\eqref{eq:products} and \eqref{eq:bracket} give
\[
 [\,{:}\partial b_1\,c_1{:}\,]=-jP+\tbinom{j+1}{2},\qquad
 [\,{:}b_1\,\partial c_1{:}\,]=-(1-j)P-\tbinom j2 .
\]
The charged conformal vector
\((1-j){:}\partial b_1\,c_1{:}-j{:}b_1\,\partial c_1{:}\) thus gives
the charged stress scalar \(j(1-j)/2\). For a neutral pair
\(\beta,\gamma\) choose \(\beta_{(0)}\gamma=\mathbf1\).
They are even, of weights \(1/2,1/2\), with stress vector
\(({:}\beta\partial\gamma{:}-{:}\partial\beta\,\gamma{:})/2\).
The two normally ordered terms have the same nonscalar part and
constants \(1/8,3/8\), respectively. The neutral stress scalar is
therefore \(-1/8\) per pair, giving \(-d_x/16\) in total.
Adding all terms gives \(\Omega/(2\kappa)+\delta_x\) in the finite complex.
The central affine term maps to \(\Omega_f/(2\kappa)\) in cohomology.
This proves the identity of algebra elements used in
Proposition~\ref{prop:dynkin-class}.

\subsection{The subregular ladder and its ordered products}\label{app:subregular-ladder}

Keep \(p=N+1,\ k=-N^2/p\) and the symmetric conformal vector of
Section~\ref{subsec:subregular-kleinian}. The level of the current \(J\) is
\(k_J=(N-1)k/N+N-2=-2/p\). Fehily's integral conformal vector
is \(\omega_I=\omega+a\partial J\), \(a=(N-2)/2\), assigning weights
\(1,N-1\) to \(G^+,G^-\). Under Li flow by \(+a\), the operators
of the symmetric structure become \(J_0+k_J a\) and
\(L_0+aJ_0+k_J a^2/2\). Hence the transported integral Hamiltonian
is \(L_0-k_J a^2/2\). This identifies the integral minimum
\(-(N-1)/p\) with the symmetric minimum \(-N^2/(4p)\).
On a state of charge \(r_0\) one adds \(2ar_0\) to its integral
doubled degree to recover its Dynkin degree. The positive current modes
in Li's \(\Delta\)-operator lower degree and preserve charge. These comparisons
use the charge decomposition of vertex states and impose no
semisimplicity condition on the charge operator of an arbitrary
lowest-energy space \cite[\S5]{AraW}, \cite[\S2 and Appendix~A]{Feh}.

\begin{lemma}\label{lem:bp-ladder}
The minimum quotient has a lowest-energy-space representation with
basis \(v_j\) for \(j\ge0\), on which
\begin{equation}\label{eq:bp-ladder}
 Jv_j=(j+N/p)v_j,\qquad Ev_j=v_{j+1},\qquad
 Fv_j=j\prod_{i=1}^{N-1}(j+i/p)v_{j-1},
 \quad Fv_0=0 ,
\end{equation}
where the lowering formula is for \(j\ge1\).
\end{lemma}
\begin{proof}
Apply Li flow to the simple vacuum with parameter \(-l\), \(l=N/2\), in the
symmetric structure. The shifted operators are
\(J'_0=J_0-k_J l\), \(L'_0=L_0-lJ_0+k_J l^2/2\), and the charged
fields acquire \(z^{\mp l}\). Their monodromy is the Hamiltonian twist.
Every strong-generator monomial of charge \(r_0\) has weight at least
\(l|r_0|\), since neutral generators have positive weights and
derivatives raise weight. The lower bound \(k_J l^2/2=-N^2/(4p)\)
is attained by the vacuum. Equality in \(L_0-lJ_0\ge0\) leaves only
the undifferentiated powers
\(v_j=(G^+_{(-1)})^j\mathbf1_V\), here with \(\mathbf1_V\) the
vacuum of \(\mathcal B_p\). Fehily's simple embedding sends these
vectors to lattice states \(e^{jc}\) for an isotropic lattice vector
\(c\). Its nonvanishing criterion applies since
\(i(k+N-1)=-i/p\) for \(1\le i<N\)
\cite[Theorem~5.3 and Corollary~5.4]{Feh}.
Their distinct shifted charges \(j+N/p\) give independence. The
opposite Li flow is inverse, so the flowed module is simple.

The new physical zero modes of \(G^+,G^-\) are the old state modes
\(G^+_{(-1)},G^-_{(N-1)}\). Fehily's formula for the second mode,
in the rank convention \(n=N-1\), gives
\[
 [G^-]v_j=(-1)^N j\prod_{i=1}^{N-1}\big(i(k+N-1)-j\big)v_{j-1}
          =-j\prod_{i=1}^{N-1}(j+i/p)v_{j-1}
\]
for \(j\ge1\), and zero at the vacuum \cite[(5.9)]{Feh}.
Taking \(F=-[G^-]\) proves \eqref{eq:bp-ladder}.
At the endpoint \(N=2\) the same computation uses only the affine
currents \(G^+=e,\ G^-=f,\ J=h/2\). The commutator
\([f_{(1)},e_{(-1)}]=k-h_{(0)}\) gives
\(f_{(1)}v_j=j(k-j+1)v_{j-1}=-j(j+1/3)v_{j-1}\).
This also proves \(v_j\ne0\) inductively.
\end{proof}

At \(p=4\) the weight-three vacuum null gives a check of the current
origin directly in the full Ramond algebra. Write \(g=[G^-]=-F\),
\(C=3t/4+15/64\), and let \(\mathcal C_3=Eg+gE+2J^3+(1-2C)J\)
be the cubic central element in the conventions of
\cite[Lemma~3.20, (3.14)]{FKR}. Applying \eqref{eq:products} to the
singular vector of \cite[Lemma~6.1]{AKbp}, with the symmetric stress
tensor, gives
\[
 0=Eg+J^3-\tfrac32J^2-(\tfrac5{32}+\tfrac32t)J
          +\tfrac38t+\tfrac{15}{128},\qquad [E,g]=3J^2-C .
\]
In particular the coefficients in the Zhu product of \(G^+\) with
\(G^-\) beyond the normal product are
\(\binom{3/2}{j}=3/2,3/8,-1/16\) for \(j=1,2,3\).
Eliminating \(gE\) gives \(\mathcal C_3=\tfrac32J(t+9/16)\).
At \(t=-9/16\) the cubic central element vanishes and
\(EF=(J-1/4)(J-1/2)(J-3/4)\), in agreement with \eqref{eq:bp-gwa}.

\bookmarksetup{startatroot}
\section{Free-Field Realizations and Ramond Modules of the Rank-One S-Fold}
\label{app:sf-free}

\subsection{The free-field image and its vacuum flow}\label{app:sf-image}

Write \(b,c\) for the odd elementary ghosts \(b_{\rm gh},c_{\rm gh}\)
in the free-field formulas below. The even pair satisfies
\(\beta_{(0)}\gamma=-\mathbf1\), and \(b_{(0)}c=\mathbf1\).
In expressions in elementary jets we use right-nested normal products.
A prime denotes translation. In the basis of \cite[v1 PDF (3.32)]{N3GNPZ},
the weights of \((\beta,\gamma,b,c)\) are \((3/2,-1/2,2,-1)\) and
their charges are \((3,-3,2,-2)\). The fields of Section~\ref{sec:n3odd}
are given by
\begin{align*}
 J&=3\beta\gamma+2bc,& T&=-2bc'-b'c-\tfrac32\beta\gamma'-\tfrac12\beta'\gamma,\\
 G&=\gamma b,& \widetilde G&=3\beta c'+2\beta'c,\qquad W=\beta,\quad P_+=b .
\end{align*}
The antichiral field in these conventions is
\begin{equation}\label{eq:sf-antighost}
 \begin{aligned}
 \widetilde W={}&\beta^2\gamma^3+2\beta\gamma^2bc-4\beta\gamma'\gamma
 -\tfrac43\gamma bc'+\tfrac23\gamma b'c\\
 &+\tfrac23\beta'\gamma^2-\tfrac83\gamma'bc+\tfrac{10}{9}\gamma'' .
 \end{aligned}
\end{equation}
In \cite[v1 PDF (3.32)]{N3GNPZ} the second term
is printed with a single \(\gamma\), giving weight two and charge zero.
The additional \(\gamma\) gives weight \(3/2\) and charge \(-3\).
In the \(W,\widetilde W\) simple pole the term
\(-(JJ)/3\) contributes \(-4\beta\gamma bc\), while contraction with
\(\beta\) differentiates that term of \(\widetilde W\) by
\(-\partial/\partial\gamma\). For an independent check on all eight
coefficients one can use the field
\begin{align*}
 P_-={}&-\tfrac83bc''c-3\beta^2\gamma^2 c'+4\beta\gamma bc'c
 +4\beta\gamma c''+4\beta\gamma'c'+\tfrac23b'c'c\\
 &-2\beta'\beta\gamma^2c+\tfrac83\beta'\gamma'c
 -\tfrac23\beta''\gamma c-\tfrac{10}{9}c''' .
\end{align*}
The double pole \(G_{(1)}P_-\) has coefficients
\[
 (-3,-6,12,4,-2,-2,8,-10/3)
\]
in the order of \eqref{eq:sf-antighost}, giving the field
\(-3\widetilde W\) of \cite[v1 PDF (3.31)]{N3GNPZ}. To compute these double-pole coefficients,
contract elementary jets of orders \(i,j\) with coefficient
\((-1)^i(i+j)!\,C_{uv}\), where \(C_{uv}=u_{(0)}v\) is read as a scalar.
For each set of contractions keep the Taylor degree
\(\sum(i+j+1)-2\) on the uncontracted left factors, with the Koszul
sign for the paired odd fields. For a normal product the required Taylor
degree is \(\sum(i+j+1)\). This gives
\((JP_+)=3\beta\gamma b+2b'\) and \((GW)=\beta\gamma b+b'\)
and verifies the charged null used in the text.
The component singular products in \cite[v1 PDF (3.30)--(3.31)]{N3GNPZ} express all poles in
differential normal products of the eight fields. Successive Wick
expansion lowers the total weight on each singular product, giving
strong generation in the free-field image.

\begin{lemma}\label{lem:sf-flow}
The vacuum flow by \(-J/2\) has purely even lowest-energy space
\(U=\mathbb C[\beta]\) at \(-5/8\). Its charged zero modes raise
\(\beta^n\) with coefficient one and lower it with coefficient
\(n(n+1/3)(n+2/3)\). The free-field image is simple.
On the flowed ambient lowest-energy space \(o_s(P_+)c=\mathbf1\).
\end{lemma}
\begin{proof}
The current is primary of weight one and level \(-5\). Li's \(\Delta\)-operator
\(\Delta(-J/2,z)\) multiplies a \(J\)-primary field of charge \(q\)
by \(z^{-q/2}\) \cite{ASLi,LLY}. For flow parameter \(\varepsilon=-1/2\)
the shifts are \(J_0\mapsto J_0-5\varepsilon\) and
\(L_0\mapsto L_0+\varepsilon J_0-5\varepsilon^2/2\). Its monodromy
on \(V\) is \(s\). Charges are integral and semisimple.
For \(a\in V\), use the restricted ambient field
\(Y_{\rm amb}(\Delta(-J/2,z)a,z)\). The original ambient \(L_0\)
is unbounded below, as the powers of \(\gamma\) show. On elementary
jets the improved degree \(L_0-J_0/2\) starts at \(0,1,1,0\)
on \(\beta,\gamma,b,c\), respectively, and translation raises it
by one. Every \(J_n\) with \(n>0\) preserves charge and lowers this
degree by \(n\). Thus the positive-mode exponential truncates on
each state, and the opposite shift on \(V\) gives the inverse twist. The shifted
energy is the improved degree minus \(5/8\). The ambient lowest-energy space
\(\mathbb C[\beta]\otimes\Lambda(c)\) carries the Zhu zero modes
of \(V\), with \(o_s(P_+)=b_{(0)}\) and \(b_{(0)}c=\mathbf1\). In the flowed vacuum of
\(V\) the lowest-energy space is \(\mathbb C[\beta]\), since only \(\beta\)
among its strong generators has improved degree zero.
Put \(v_n=\beta^n\) for \(n\ge0\). These vectors are independent by
free-field PBW, and \(jv_n=(3n+5/2)v_n,\ xv_n=v_{n+1},\ yv_0=0\).
Charge gives \(yv_n=c_n v_{n-1}\) for \(n>0\). From
\eqref{eq:sf-brackets} at \(t=-5/8\),
\[
 c_{n+1}-c_n=(3n+5/2)^2/3+5/36,\qquad c_0=0 .
\]
The claimed cubic in \(n\) has this first difference and initial value.
All lowering coefficients for \(n>0\) are nonzero. Interpolation
in \(j\) isolates any one charge in a vector of finite support.
The two ladders then generate \(U\), proving its simplicity.

Take a nonzero vector in a vertex ideal of the free-field image.
Collect the PBW monomials by their multi-indices in the
\(\gamma,c\) jets. Choose an index maximal for the componentwise
order among those with nonzero coefficient. The modes \(W_{(m)}=\beta_{(m)}\) and \((P_+)_{(m)}=b_{(m)}\), for \(m\ge0\), differentiate in \(\gamma^{(m)}\) and \(c^{(m)}\), respectively, with factors \(\pm m!\).
Differentiating with this index kills every other term and retains
its nonzero coefficient in the \(\beta,b\) jets. If \(b^{(m)}\)
is the highest odd jet present, only \(c'\) in
\(\widetilde G=3\beta c'+2\beta'c\) can contract to order \(m+2\).
Thus \(\widetilde G_{(m+1)}\) acts by the odd derivative in
\(b^{(m)}\) times \(-3(m+1)!\beta\). The coefficient of that odd
jet is nonzero and multiplication by the even variable \(\beta\)
is injective. Repeat at the next occupied order. For the highest
remaining \(\beta^{(m)}\), \(m>0\), \(J_{(m)}\) acts by
\(3m!\beta\,\partial/\partial\beta^{(m)}\). Applying it as many
times as the largest exponent retains the top coefficient and
removes that variable. Interpolation in \(J_0\) now isolates
a nonzero multiple of a single \(\beta^n\).
The antichiral field \(\widetilde W\) is
\(J\)-primary of charge \(-3\). Indeed its simple charge pole is
\(-3\widetilde W\), and \(J_{(m)}\widetilde W\) for \(m\ge1\)
has weight \(3/2-m\). Strong generation gives \(V_{1/2}=0\) and
no negative weights. Thus Li flow multiplies its field by \(z^{3/2}\).
The coefficient of \(z^{-3/2}\) in the flowed field is the coefficient
of \(z^{-3}\) in the original field, namely \(\widetilde W_{(2)}\).
This mode preserves the ideal, and its coefficients on \(U\) bring
\(\beta^n\) to a nonzero
multiple of the vacuum. The ideal is the entire image.
\end{proof}

\subsection{A Ramond module with two momentum states}\label{app:sf-momenta}

\begin{lemma}\label{lem:sf-momenta}
There exists a simple positive-energy Hamiltonian Ramond module for
\(V\) with lowest conformal weight \(-7/24\). Its lowest-energy
space consists of an even line of charge \(-1/2\) and an odd line
of charge \(1/2\).
\end{lemma}
\begin{proof}
Use three bosons \(\chi,\phi,\sigma\) with logarithmic pairing
\(\operatorname{diag}(1,-1,1)\). Set \(\alpha=\chi+\phi\),
\(D=\partial\chi,\ S=\partial\sigma,\ K=D-2\partial\phi-3S\).
Colons here mean complete free-boson normal ordering. Bosonize by
\[
 \beta=e^\alpha,\qquad \gamma={:}D e^{-\alpha}{:},\qquad
 b=e^{-\sigma},\quad c=e^\sigma .
\]
The elementary residues are \(-1\) and \(1\) as above. The regular
coefficients give \((\beta\gamma)=-\partial\phi\), \((bc)=-S\).
The two contractions in the \(\gamma,\gamma\) double pole cancel.
The current and the stress tensor of \cite[v1 PDF (3.85)--(3.87)]{N3GNPZ}
take the form
\[
 J=-3\partial\phi-2S,\qquad T=\tfrac12{:}\big(D^2-(\partial\phi)^2+S^2\big){:}
     -\tfrac12\partial D+\partial^2\phi+\tfrac32\partial S .
\]
Thus on \(e^\lambda\) with \(\lambda=r\chi+s'\phi+u\sigma\) the charge
is \(q=3s'-2u\) and \(2h=r^2-(s')^2+u^2+r+2s'-3u\).
Put \(d=r-s'\), \(k_\lambda=r+2s'-3u\). Choose \(v_\pm=e^{\lambda_\pm}\)
with momenta
\[
 \begin{array}{c|rrr|rrrr}
 &r&s'&u&d&k_\lambda&q&h\\ \hline
 v_-&-2/3&-1/6&0&-1/2&-1&-1/2&-7/24\\
 v_+&1/3&5/6&1&-1/2&-1&1/2&-7/24
 \end{array}
\]
They differ by \(\alpha+\sigma\). Take the direct sum of full
three-boson Fock spaces over the coset
\(\lambda_-+\mathbb Z\alpha+\mathbb Z\sigma\), with \(v_-\) even.
For \(\mu=m\alpha+t'\sigma\) its parity is \(t'\bmod 2\). The
lattice cocycle commutator is
\((-1)^{(\mu,\nu)+p(\mu)p(\nu)}=1\), so take unit cocycle. The
creation and annihilation exponentials for \(\mu,\nu\) contribute
\((1-w/z)^{(\mu,\nu)}\), and commuting the zero mode past a momentum
translation gives \(z^{(\mu,\nu)}\). On \(e^\lambda\), the two ordered exponential products are
expansions, with the lattice parity sign, of
\[
 (z-w)^{(\mu,\nu)}z^{(\mu,\lambda)}w^{(\nu,\lambda)}
 \exp\!\left(\sum_{j>0}
       \frac{\mu_{-j}z^j+\nu_{-j}w^j}{j}\right)
       e^{\lambda+\mu+\nu}.
\]
Put \(z=w+x\) and expand
\((w+x)^{(\mu,\lambda)}=w^{(\mu,\lambda)}
\sum_{j\ge0}\binom{(\mu,\lambda)}j(x/w)^j\).
In the iterate, the zero modes give the same binomial
factor and the oscillator descendants of the first exponential
supply \(\sum_{j>0}\mu_{-j}((w+x)^j-w^j)/j\) in the exponent.
Commuting a Heisenberg mode through an exponential contributes
\([H_n,Y(e^\mu,z)]=(H,\mu)z^nY(e^\mu,z)\). This identity and the
Heisenberg commutators extend the equality to oscillator inputs
and normally ordered derivatives by induction. Lower truncation
holds on each fixed state. Since \((\mu,\lambda)\equiv-m/2\bmod\mathbb Z\), the signs on
\((\beta,\gamma,b,c)\) are \((-,-,+,+)\). Restriction therefore
gives a weak Hamiltonian Ramond module for \(V\).

For the antichiral field write \(D_i,K_i,S_i\) for creation modes with
index \(-i,\ i>0\). In state notation \eqref{eq:sf-antighost} gives
\begin{equation}\label{eq:sf-boson}
 9\widetilde W=F e^{-\alpha},\qquad
 F=D_1K_1^2-D_1K_2-2D_2K_1+2D_3 .
\end{equation}
We now describe the coefficient extraction, including the normal-ordering terms.
In \(e^\mu(z)P e^\lambda\), replace \(H_i\) in an oscillator
polynomial \(P\) by \(H_i-(H,\mu)z^{-i}\) for each current \(H\),
then multiply by \(z^{(\mu,\lambda)}\exp(\sum_{i>0}\mu_{-i}z^i/i)
e^{\mu+\lambda}\). Denote this expression by \(E_\mu(P)\). In
\({:}D e^\mu{:}\) it becomes
\[
 D_-(z)E_\mu(P)+E_\mu\!\left(rP/z+
 \sum_{i>0}i z^{-i-1}(\partial_{D_i}+\partial_{K_i})P\right),
 \qquad D_-(z)=\sum_{i>0}D_i z^{i-1}.
\]
Prepending a ghost jet of order \(l\) in a right-nested product takes
\(l![z^l]\) of the elementary field. Let \(A_i\) be the creation mode of \(\partial\alpha\) at index \(-i\). Put \(K_i^0=3D_i-2A_i=K_i+3S_i\) and
write \(F(H)=D_1H_1^2-D_1H_2-2D_2H_1+2D_3\), so \(F=F(K)\).
In \(9\widetilde W\) the four terms without \(b,c\) give \(F(K^0)\), with
\[
 C_0=F(K^0)-F(K)=6D_1K_1S_1+9D_1S_1^2-3D_1S_2-6D_2S_1.
\]
Suppress subscripts \(1\) and the common \(e^{-\alpha}\).
In the order \(\beta\gamma^2bc,\gamma bc',\gamma b'c,\gamma'bc\)
the four weighted contributions to \(9\widetilde W\) are
\[
 \begin{gathered}
 36ADS-18D^2S-18D_2S,\qquad 6DS^2+6DS_2,\\
 3DS^2-3DS_2,\qquad -24ADS+24D_2S .
 \end{gathered}
\]
Their sum is \(-C_0\) on substituting \(K=3D-2A-3S\).
In field notation this gives
\(9\widetilde W={:}(DK^2-D\partial K-2(\partial D)K+\partial^2D)e^{-\alpha}{:}\).

Use integer physical modes \(H_n\) with powers \(z^{-n-\Delta_H}\)
for a homogeneous field \(H\). The fields \(G,\widetilde G\) have exponential
momenta \(-\alpha-\sigma,\alpha+\sigma\) and current factors
\(D,2\partial\alpha+3S\). Their leading possible coefficients on
\(e^\lambda\) are \(r z^{-d-u-1}\) and \((2d+3u)z^{d+u-1}\).
Every positive mode vanishes on \(E=\mathbb C v_-\oplus\mathbb C v_+\),
and their zero modes satisfy
\[
 G_0v_+=v_-/3,\quad G_0v_-=0,\qquad
 \widetilde G_0v_-=-v_+,\quad \widetilde G_0v_+=0 .
\]
In \eqref{eq:sf-boson} the contractions of \(D_i,K_i\) with a momentum
state are \((-1)^{i-1}z^{-i}\) times \(r,k_\lambda\), respectively.
Before multiplication by the creation exponential, the terms of orders
three and two are
\[
 z^{-3}r(k_\lambda+1)(k_\lambda+2)
 +z^{-2}(k_\lambda+1)(k_\lambda D_1+2rK_1).
\]
Both vanish for \(k_\lambda=-1\). The factor \(z^{-d}=z^{1/2}\)
then gives \(\widetilde W(z)v_\pm=O(z^{-1/2})\), so even the physical
zero mode vanishes. The powers \(z^d,z^{-u}\) give the same zero- and
positive-mode vanishing for \(W,P_+\). The only pole of
\(\widetilde G,\widetilde W\) is \(P_-\) at order one
\cite[v1 PDF (3.30)]{N3GNPZ}, giving \((P_-)_n=[\widetilde G_0,\widetilde W_n]\).
Thus \((P_-)_n E=0\) for \(n\ge0\). Positive modes of \(J,T\) kill the
two exponential primaries and their zero modes act diagonally.

Consider the \(V\)-submodule generated by \(E\).
For allowed state-mode indices \(r,s\), put
\(\varepsilon=(-1)^{p(a)p(b)}\). The twisted Borcherds identity
\cite[Definition~2.19, (2.47)--(2.49)]{DSK} at product index \(-1\) gives
\[
\begin{aligned}
(a_{(-1)}b)^M_{(r+s)}
={}&\sum_{j\ge0}\bigl(a^M_{(r-1-j)}b^M_{(s+j)}
 +\varepsilon b^M_{(s-1-j)}a^M_{(r+j)}\bigr)\\
&-\sum_{j\ge1}\binom rj(a_{(j-1)}b)^M_{(r+s-j)} .
\end{aligned}
\]
Fix the vector \(m\) obtained after applying the modes to the right of this product. The two sums of ordered products truncate
by lower truncation of \(b^M_{(s+j)}\) and \(a^M_{(r+j)}\),
respectively. The correction sum truncates in \(V\), and its states
have weight \(\Delta_a+\Delta_b-j\). Expanding a nested normal
product reduces its length at the same weight. A derivative mode
is a scalar multiple of a mode of its underlying state.
For strong-generator words use integer physical indices and order
the three groups as negative, zero, positive. Induct on the sum of
doubled generator weights and then on the number of inversions
between groups. An adjacent interchange removes one inversion.
Each supercommutator contains modes of \(a_{(i)}b\), \(i\ge0\),
of weight \(\Delta_a+\Delta_b-i-1\), so its finite expansion on
that vector decreases the first induction parameter. The resulting
ordered words span the submodule generated by \(E\). Positive
modes annihilate \(E\), zero modes preserve it and each negative
mode raises energy by a positive integer. Its spectrum lies in \(-7/24+\mathbb Z_{\ge0}\), with lowest-energy space \(E\). The two charges and the displayed
odd arrows make \(E\) simple. Every submodule is energy graded by
interpolation in the diagonal \(L_0\). Every proper submodule has zero
intersection with \(E\), since \(E\) generates. Their sum still has
zero lowest-energy component. The quotient by this sum is simple with the stated
lowest-energy space.
\end{proof}

\subsection{Odd products and the symbol kernel}\label{app:sf-symbols}

The correction from \((G\widetilde G)\) in Theorem~\ref{thm:sf-weyl}
can also be checked with the fields \(P_\pm\).
For a first field of weight two only the simple and double poles
contribute to \eqref{eq:bracket}. In \cite[v1 PDF (3.31)]{N3GNPZ} these are
\[
 \tfrac23(G\widetilde G)-\tfrac23(JT)-\tfrac13(J\partial J)
       +\tfrac43\partial T+\tfrac13\partial^2J,\qquad
 2T-\tfrac13(JJ)+\tfrac43\partial J .
\]
Using \([(JT)]=jt\) and \([(J\partial J)]=-j^2\), their sum in \(B\) is
\(\tfrac23[(G\widetilde G)]-\tfrac23jt-\tfrac23t-\tfrac23j
=(t+5/8)(1/3-2j/3)=0\), in agreement with the vanishing odd classes.

\begin{lemma}\label{lem:sf-nil}
In \(R_V\), \(\bar T^4=0\) and \(N^8=0\) for the ideal of
Corollary~\ref{cor:sf-kernel}. The ideal generated by the four odd
symbols does not contain \(\bar T\).
\end{lemma}
\begin{proof}
In this proof let \(j,a,\tilde a,p,x,y,\tau\) denote the \(C_2\)
classes of \(J,G,\widetilde G,P_+,W,\widetilde W,T\), respectively.
Here braces are the super-Poisson bracket. Derivatives vanish and
\(\tau\) is Poisson central since \(T_{(0)}=\partial\).
The charged null vector reads \(jp=3ax\). The simple poles give
\(\{\tilde a,a\}=-\tau,\ \{\tilde a,j\}=-\tilde a,\ \{a,x\}=p\) and
\(\{\tilde a,p\}=\{a,p\}=\{\tilde a,x\}=0\). In particular
\(\widetilde G_{(0)}P_+=-\partial W\) by \cite[v1 PDF (3.31)]{N3GNPZ}.
Bracketing the null with \(\tilde a\) yields \(\tilde a p=3\tau x\).
Bracketing this with \(a\) yields \(-\tau p=3\tau p\).
Thus \(\tau p=0\), whence \(\tau^2x=0\). Bracketing with \(y\) gives
\(\tau^2(2\tau-j^2)=0\). Bracketing again with \(\tilde a\) gives
\(\tau^2j\tilde a=0\). Multiplying these identities by \(\tilde a\)
and \(j\), respectively, yields \(\tau^3\tilde a=0\). The bracket
with \(a\) gives \(\tau^4=0\). Each of the four odd generators squares
to zero, so every product of eight of the five generators vanishes.

The even part of the odd-generated ideal starts at weight at least
three. At weight two, \(C_2(V)\cap V_2=\mathbb C\partial J\) by
strong generation and \(V_1=\mathbb C J\).
Now \(L_1\partial J=2J,\ L_1T=0,\ L_2T=-15\mathbf1/2\), so
\(\tau\ne0\) and lies outside that ideal.
\end{proof}

The nilpotence bound above concerns the intrinsic \(C_2\)-algebra of the free-field image. The ring used for the index in \cite[(5.8)--(5.10)]{SuperPoint} also retains odd and nilpotent elements before reduction. The common reduced surface alone does not identify the two superalgebras.

\bookmarksetup{startatroot}
\section{Relative BRST Complexes and Reduction in Stages}\label{app:a1-technical}

\subsection{Moment maps for trinion chains}
Let \(S\) be the direct sum of the trinion spaces in a chain with
\(b\) external legs, and \(\mathfrak a\) the sum of the internal
\(\mathfrak{sl}_2\)'s. Write \(W=\operatorname{Weyl}(S)\) and
\(I=W\widehat\mu(\mathfrak a)\). Use the shell of the simultaneous classical moment map as in Section~\ref{subsec:gluing-reduction}.
\begin{proposition}\label{prop:tree-pbw}
For a linear chain of $m=b-2\ge1$ trinions with $n=m-1$ internal edges,
the moment map to $(\mathfrak{sl}_2^*)^n$ is flat. Its scheme zero fiber is an
integral complete intersection. With its Bernstein quotient filtration,
\[
 B_b=D(\mathbb{C}^{4(b-2)})///_q\mathrm{SL}_2^{\,b-3},
 \qquad \operatorname{gr} B_b=\mathbb{C}[W_{\mathrm{SL}_2}^b],\qquad \dim W_{\mathrm{SL}_2}^b=2b+2 .
\]
The isomorphism respects the degree $-2$ Poisson bracket.
\end{proposition}
\begin{proof}
The Gram factorization, flatness, generic integrality and regular-sequence proof are given in Lemma~\ref{sphere:chain}. Its Koszul computation also identifies the quotient symbols with their scheme structure. Here is a direct dimension check on a free chart.

For the quotient dimension, take a nonzero two-column minor at the
first terminal trinion. At each interior trinion contract the external
leg against $e_+^*+e_-^*$ and require the resulting two-by-two matrix
to be invertible. These conditions define an invariant principal open
meeting the alternating-coefficient tensors in the proof of Lemma~\ref{sphere:chain}. On it the first frame can be put uniquely
in the form $\operatorname{diag}(1,d)$ by the first $\mathrm{SL}_2$, where $d$ is
its determinant. Having fixed that factor, put the next invertible
matrix in the same normal form using the next factor, and continue.
All transformations are regular on this open, using inverses of the
chosen determinants. This gives a product of $\mathrm{SL}_2^n$ and a slice,
so localization of the affine invariant quotient has dimension
$8m-6n=2b+2$. The case $n=0$ is immediate.

The degree drop of two for Weyl commutators induces the reduced Poisson bracket on these symbols. The Satake/flavor group convention and the opposition at the seam are fixed in Lemma~\ref{sphere:chain}.
\end{proof}

\subsection{The normalized four-port currents}\label{app:a1-normalization}
In the notation of Section~\ref{subsec:a1-four}, let \(g\) be the
orthogonal direct sum form on \(D=A\perp B\). Write \(Q=Q_\Gamma\).
For any
$x,y\in D$ the quadratic
$\Lambda(x,y)=x_+\odot y_- -x_-\odot y_+$
acts on $z_\pm$ by $(g(x,z)y-g(y,z)x)_\pm$. The skew endomorphisms
so obtained give the oscillator comoment for $\mathfrak{so}(D)$ by
\eqref{eq:glue-moment}; symmetrized quadratics have no scalar cocycle.
For $x,x'\in A$ and $y,y'\in B$ the bracket is consequently
\[
 [\Lambda(x,y),\Lambda(x',y')]=g(x,x')\Lambda(y,y')+g(y,y')\Lambda(x,x').
\]
On a doublet define $S(u,v)w=\epsilon(u,w)v+\epsilon(v,w)u$.
The skew map $\Lambda(a\otimes b,a'\otimes b')$ restricts on its block to
\[
 \tfrac12\big(\epsilon(b,b')S(a,a')\otimes 1+
                  \epsilon(a,a')1\otimes S(b,b')\big).
\]
This follows by applying both sides to a decomposable vector and using
$\epsilon(a,a')w=\epsilon(a,w)a'-\epsilon(a',w)a$.
Writing $\epsilon_i(u,v)=\epsilon_i(u_i,v_i)$, we obtain
\begin{align}
 [\widehat\mu_i(t),\widehat\mu_j(s)]
    &=\delta_{ij}\widehat\mu_i([t,s]),&
 [\widehat\mu_i(t),Q(u)]&=Q(u_1,\ldots,tu_i,\ldots,u_4),\nonumber\\
 [Q(u),Q(v)]&=\tfrac12\sum_{i=1}^4
       \Big(\prod_{j\ne i}\epsilon_j(u,v)\Big)
            \widehat\mu_i(S(u_i,v_i)). \label{eq:a1-qq}
\end{align}
These formulas hold before the gauge quotient. In particular all four
coefficients have sign $+$ in each split.

Define $\mathfrak d=\bigoplus_i\mathfrak{sl}(F_i)\oplus\bigotimes_i F_i$ with
these brackets. For each split the block actions and
$u\mapsto \Lambda(x,y)$ identify it with $\mathfrak{so}(D)$ because the block maps span
$\mathfrak{so}(A)\oplus\mathfrak{so}(B)$ and the sixteen cross terms span $A\otimes B$.
The map between two oscillator Lie algebras is the identity on these
\emph{labeled abstract} summands, with coefficient $+1$ on the specified
four-tensor. In $D_4$ terms the vector module in the first split restricts
as $(12)\oplus(34)$, with $(ij)=F_i\otimes F_j$. The other two
eight-dimensional modules restrict as $(13)\oplus(24)$ and
$(14)\oplus(23)$. Indeed the two half-spin modules for a sum of two
orthogonal four-spaces are the same- and opposite-chirality sums of
tensor products of their two-dimensional half-spin modules. Thus changing
the vector pairing implements the usual triality on the three module
types. For example, choose the first factor of each ordered block to be
its positive half-spin doublet. Pullback from $(13|24)$ to $(12|34)$
then interchanges the named vector and positive half-spin types and fixes
the negative half-spin type, as their labeled restrictions show.
The ordered cross term in \eqref{eq:a1-qmark} fixes the sign of \(Q\)
in the marked lift. Equation~\eqref{eq:a1-qq} verifies that the lift
preserves the brackets of the cross-term currents.
At no point is $F_2$ identified with $F_3$ as an external action.

Independently replace the quadratics by Wick bilinears in the
symplectic-boson VOA. Denote the resulting relative classes by
$J_i(t),Q^{\rm ch}_\Gamma(u)$. They are horizontal and gauge invariant.
A mixed gauge--flavor double contraction is a mixed trace and vanishes. A gauge-current summand can meet only one factor of a cross tensor.
The remaining simple gauge poles are the infinitesimal action, zero on
the contraction. These are relative cocycles. Single Wick
contractions give \eqref{eq:a1-qq} with the chiral fields on its
right. For $U,V\in\mathfrak{so}(D)$ the double pole is
$-\operatorname{tr}_{H\otimes D}(UV)/2=-\operatorname{tr}_\Lambda(UV)$.
In particular the coefficients for two moments are
$-2\delta_{ij}\operatorname{tr}_{F_i}(ts)$ (when $i=j$), for a moment and a cross
tensor zero, and for two cross tensors
\begin{equation}\label{eq:a1-qdbl}
       2\prod_{i=1}^4\epsilon_i(u_i,v_i)\,\mathbf{1} .
\end{equation}
In the last formula the two surviving Wick pairings each have
coefficient $+1$. Thus the affine level is $-2$ in the long-root
normalization $(U,V)=\operatorname{tr}_\Lambda(UV)/2$. The diagonal gauge level before
cohomology is $-4$ and the adjoint ghosts contribute $+4$.

There is now a universal affine map into $V_4^\Gamma$. The
nondegenerate double pole implies the twenty-eight classes are
independent in cohomology, since the vacuum survives.
Theorems~10.11 and A.2 of \cite{AraClass} give the graded simple
affine algebra $L_{-2}(D_4)$, generated by its 28-dimensional weight-one
space. Thus this particular universal map is onto and factors through
the unique simple graded quotient, giving
$\alpha_\Gamma:L_{-2}(\mathfrak d)\xrightarrow{\sim}V_4^\Gamma$.
Its Sugawara vector is the cohomological stress vector because both give the
primary weight-one OPE on every generating current. Their difference
commutes with all currents and belongs to the commutant of the whole
simple affine algebra in itself, which in positive weight is zero
(in the Sugawara vacuum module an affine invariant has Sugawara weight
zero). Equivalently these are the conformal gradings of
\cite[Proposition~10.7, Appendix~A]{AraClass}.
Thus \(\alpha_\Gamma\) preserves the Hamiltonian twist.

\subsection{The two stage isomorphisms}\label{app:a1-stages}
Use $L=F_1F_2H$, $M=HF_3K$, $R'=KF_4F_5$, where juxtaposition of
doublets here denotes tensor product. Write $W=\operatorname{Weyl}(L\oplus M\oplus R')$.
For $P=H,K$ abbreviate $G_P=SL(P)$, $\mathfrak g_P=\mathfrak{sl}(P)$.
For the chiral construction adjoin the two full $bc$ systems of
weights $(1,0)$ and ghost numbers $(-1,1)$. At each edge impose the
joint kernels of $b^P_{a,(0)}$ and the total current zero modes
$\{d_P,b^P_{a,(0)}\}$. Equivalently take the invariants of matter
tensored with the two small ghost systems generated by $b,\partial c$.
Here $d_P$ is the residue of
$\,{:}c^aJ^{P,\rm mat}_a{:}-f_{ab}{}^d{:}c^ac^bb_d{:}/2$ at that
edge. The two differentials anticommute because the $H,K$ actions commute,
their mixed trace on $M$ is zero, and the ghost systems are independent.

For the chiral stage map, first form the relative
complex $C_H$ of $\mathrm{Sb}(L\oplus M)$ for $G_H$. The residual
$K$-currents are horizontal $d_H$-cycles of degree zero. For a complex
$D$ carrying these currents set
\[
 {\cal C}_K(D)=
 (D\otimes\mathrm{Sb}(R')\otimes\mathrm{Gh}_{\rm small}(\mathfrak g_K))^{G_K}
\]
with the internal and $K$ differentials. Let $C_H^{\le0}$ be the
truncation with $\ker(d_H:C_H^0\to C_H^1)$ in degree zero,
all negative degrees and no positive degree. It is a differential
vertex subalgebra carrying the residual currents. The inclusion $i$ and
the quotient $p$ give the zigzag
\[
 {\cal C}_K(C_H)\ \xleftarrow{\ i\ }\ {\cal C}_K(C_H^{\le0})
           \ \xrightarrow{\ p\ }\ {\cal C}_K(H^0(C_H)).
\]
The first total complex computes the simultaneous relative reduction
since the actions commute. On $H$-cohomology both arrows are
isomorphisms by \cite[Theorem~10.11]{AraClass} for two trinions (puncture counts $(3,3)$) and exact
$G_K$-invariants. The spectral sequence taking $d_H$ first converges
weight by weight because all small ghost creation fields have positive weight,
so there are finitely many ghost bidegrees in each weight. The two
arrows therefore induce vertex algebra isomorphisms on total $H^0$.
The target is the successive relative reduction of the four-punctured sphere with the remaining trinion.
Define $\Phi_{\rm st}=H^0(p)H^0(i)^{-1}$. This formula also identifies the
image of any bidegree $(0,0)$ representative closed for both differentials. Its image is the $K$-class of its coefficientwise $H$-class.
The total stress is such a representative and becomes
$T_4^{(H)}+T_{R'}+T_{\rm gh,K}$ at the second stage. The external
currents have the same property. Hence $\Phi_{\rm st}$ is conformal and
intertwines the external currents and the Hamiltonian twists.

Independently, put $I_{P}^{\rm mom}=W\widehat\mu_P(\mathfrak g_P)$ (left ideal).
Every simultaneous invariant coset has a joint invariant lift $w$,
also in its given filtered piece. Send it to the class of $[w]_H$
at the $K$ stage. To see that this gives an isomorphism, right
multiplication by $\widehat\mu_K$ on $W/I_{H}^{\rm mom}$ is well defined since
the two sets of moments commute. The invariant image of
\[
 (W/I_{H}^{\rm mom})\otimes\mathfrak g_K\longrightarrow W/I_{H}^{\rm mom},\qquad
 [w]\otimes t\longmapsto [w\widehat\mu_K(t)]
\]
under $G_H$ is exactly the left ideal generated by the residual moments
in $(W/I_{H}^{\rm mom})^{G_H}$ because invariants are exact and $\mathfrak g_K$ is
$G_H$-trivial. Taking $G_K$-invariants identifies the two quotients.
Invariant lifts normalize each relevant left ideal on the right, which
gives multiplicativity. Exactness in each filtered piece gives strictness
in both directions for the image filtrations. This constructs
\[
 \phi_{\rm st}:B_5^{\rm sim}\xrightarrow{\sim}
 B_5^{\rm st}=(B_4^{(H)}\otimes\operatorname{Weyl}(R'))///_qG_K .
\]
In particular the residual moment before the second quotient is the
image of $\widehat\mu_K^M$ plus $\widehat\mu_K^{R'}$.

For the successive comparison take \(U=V_4^{(H)}\otimes\mathrm{Sb}(R')\)
and the full \(K\)-ghosts. The Hamiltonian Zhu tensor-product identity in
Section~\ref{subsec:gluing-cocycles} gives the ambient algebra
\(A_s(V_4^{(H)})\otimes\operatorname{Weyl}(R')\otimes\operatorname{Cl}(b_a,c^a)\).
Project its first factor from \(\mathbb C\times U(\mathfrak d)/J_{\rm Jos}\)
to the Joseph quotient. This is the \(K\)-equivariant projection of
Theorem~\ref{thm:selection}, and \(\rho_4\) identifies its residual
\(K\)-current with the class of \(\widehat\mu_K^M\). The projected
diagonal moment is \([J_K^{(4)}]\otimes1+1\otimes\widehat\mu_K^{R'}\).
Lemma~\ref{lem:gluing-projection} takes staged relative cocycles to the
finite reduction of this projected matter algebra. Its hypotheses use
the rational \(K\)-action, equivariance of the projection and preservation
of the moments. All hold for the simple affine first factor.
The stress maps to \(-1-1/2\). Composing with the reduction of
\(\rho_4\otimes\rho_3\), where \(\rho_3\) is the trinion Weyl
identification, gives the filtered comparison at this scalar.
Conformality of \(\Phi_{\rm st}\) and Theorem~\ref{thm:five-glue}
identify its source with \(\mathcal Q(V_5^{\rm st})\).

For each \(K\)-basis vector,
\(Q^{(H)}_{123,k}=\sum_{h,h'}\epsilon_{hh'}L_{12,h}M_{h',3,k}\).
The OPE with the last trinion field is regular, so the Zhu projection
of their normal product is the ordinary ordered product, with the
remaining coefficient \(\epsilon_{kk'}\). This proves the normalization
in \eqref{eq:a1-xmark} on staged representatives. The same argument
leaves an \(H\)-port open when \(K\) is reduced first.

\bookmarksetup{startatroot}
\section{Five-Puncture Relations and Lowest Energies}\label{app:five-proof}
Write \(R=R_{V_5}\), \(w=\bar\omega_5\), and
\(\mathscr R=\mathbb C[W_{\mathrm{SL}_2}^5]\). Polynomial degrees are doubled
conformal weights. The surjection \eqref{eq:five-preliminary-surjection}
kills \(w\) and gives \(R/(w)\twoheadrightarrow\mathscr R\).
\subsection{A presentation in degrees four, five and six}
Use $\epsilon(e_+,e_-)=1$. On tensor-valued points of the classical
shell form the symmetric tensor $G_i\in\operatorname{Sym}^2 F_i$ by contracting two
copies of the incident trinion in its two other slots with $\epsilon$, with no factor of $1/2$. Regard $G_i$ as a symmetric matrix and set
\[
 A_i=-G_i\epsilon,\qquad c_i=\tfrac12\operatorname{tr}(A_i^2),\qquad c=c_1.
\]
The entries of \(A_i\) are linear coordinates on the \(i\)-th moment.
\(c_i\) is its quadratic Casimir. We use the same linear coordinates
for the currents. One has \(A_i^2=c_i\,1_2\). The tensor \(X\)
uses $\epsilon_H(L,M)\epsilon_K(M,R')$ in that order. For an even subset
$I$ of the five legs define $P_I(X^2)$ by contracting the two copies of
$X$ with $\epsilon$ on each leg in $I$ and symmetrizing each remaining
pair with $(1+\tau)/2$. This is a tensor in
$\bigotimes_{i\notin I}\operatorname{Sym}^2 F_i$. Superscript $(i)$ means action in
slot $i$ of $X$.

\begin{proposition}\label{prop:five-presentation}
In the polynomial algebra $P=\mathbb{C}[G_1,\ldots,G_5,X]$ the kernel of the
map to $\mathscr R$ is generated by the components of the following
multiplets.
\begin{align}
 c_i-c_1&=0 &&(2\le i\le5),                                      \label{eq:five-q4}\\
 (A_i^{(i)}-A_1^{(1)})X&=0 &&(2\le i\le5),                      \label{eq:five-q5}\\
 P_I(X^2)&=\tfrac14\bigotimes_{i\notin I}G_i &&(|I|=2),          \label{eq:five-q6a}\\
 P_I(X^2)&=c\,G_j &&(I=\{1,\ldots,5\}\setminus\{j\}).          \label{eq:five-q6b}
\end{align}
Thus degree four has four scalars, degree five has four copies of the
fivefold doublet, and the new degree-six equations consist of ten
products of three triplets and five single triplets.
\end{proposition}
\begin{proof}
Take normalized eigenframes $u_i,v_i$ with
$\epsilon(u_i,v_i)=1$. The following family occurs on the quotient for
every $a,s\in\mathbb{C}^\times$. It is given by
\begin{equation}
 A_i u_i=a u_i,\quad A_i v_i=-a v_i,\qquad
 X=s\,u_1\otimes\cdots\otimes u_5+
              a^3s^{-1}v_1\otimes\cdots\otimes v_5 .
 \label{eq:five-eigen}
\end{equation}
Indeed take each tensor to be $p_B e_+^{\otimes3}+q_B e_-^{\otimes3}$
for $B=L,M,R'$, with $p_Lq_L=p_{R'}q_{R'}=a$ and $p_Mq_M=-a$.
The internal moments sum to zero. Use $(e_-,-e_+)$ as the ordered
frame at leg three. The two coefficients of $X$ become
$-p_Lq_Mp_{R'}$ and $q_Lp_Mq_{R'}$ with product $a^3$, and the first can be
chosen freely. External $\mathrm{SL}_2^5$ translates realize every frame.
The family of regular semisimple moment tuples has dimension eleven
(one common Casimir and five two-dimensional conjugacy classes).
For fixed frames the $s$-parameter supplies a further dimension.
Since $\mathscr R$ is an integral twelve-dimensional ring generated by
these coordinates, the family is dense. In these frames
$G_i=2a\,u_i\odot v_i$, with $\odot$ the averaged symmetric product.
The two mixed terms of $X^2$ give $2a^3\bigotimes_{i\notin I}
(u_i\odot v_i)$ for even nonempty $I$. This proves every displayed
equation in $\mathscr R$.

Completeness requires control at zero Casimir. Filter the quotient
of $P$ by the displayed equations by \emph{number of $X$'s}. All $A_i$
have auxiliary filtration zero. Let \(P_0\) be the quotient of \(P\) by \eqref{eq:five-q4}, \eqref{eq:five-q5} and \(P_I(X^2)=0\) for \(|I|=2,4\). The graded ring is a quotient of \(P_0\). The latter equations are precisely the quadratic Segre equations. Indeed in $\operatorname{Sym}^2(\bigotimes_i F_i)$
the antisymmetric slots occur in even subsets and the Cartan summand
has none. Swapping one leg between two copies generates the kernel of
separate symmetrization, since in a product of $m$ copies transpositions can
sort the indices independently on each leg. Thus imposing these
quadrics presents the diagonal subalgebra of five polynomial doublets,
in every $X$-degree $m$.

To compute the pieces of $P_0$ including the mixed equations, put $S_0=\mathbb{C}[A_i,c]/(c_i-c:1\le i\le5)$.
The piece $m=0$ is $S_0$. For $m>0$ introduce a scalar $a$ and five
column vectors $u_i$, and put
\[
 E_i=\mathbb{C}[a,A_i,u_i]/(c_i-a^2,\,(A_i-a1_2)u_i),\qquad
 E=E_1\otimes_{\mathbb{C}[a]}\cdots\otimes_{\mathbb{C}[a]}E_5 .
\]
The multigrading counts the entries of each $u_i$, with $A_i,a$ of
multidegree zero. There is a natural identification of $S_0$-modules
\begin{equation}
        (P_0)_m\ \simeq\ E_{(m,m,m,m,m)}\qquad(m>0),\qquad
               X\longmapsto \bigotimes_i u_i .
 \label{eq:five-incidence}
\end{equation}
Before the mixed equations a multihomogeneous monomial
is a product of $m$ linear coordinates of each $u_i$. An
\emph{insertion} replaces one coordinate $\ell(u_i)$ by $\ell(A_i u_i)$.
Modulo \eqref{eq:five-q5} all single insertions in a monomial agree:
for occurrences on different legs group the selected occurrences into
one Segre factor. Compare occurrences on the same leg through another
leg. This defines an operator on monomials independent of ordering.
It descends to a linear $S_0$-operator on the quotient. Indeed, on a mixed
relation between two legs use an insertion on a third leg, which gives
a linear combination of the same relations. Two applications may be
taken in the same occurrence, so the square of the operator is $c$.
The inverse in \eqref{eq:five-incidence} sends $a^j$ times a monomial
to its $j$-fold insertion. It respects $a^2=c$ and every homogeneous
multiple of $(A_i-a1_2)u_i$, by the freedom of choosing the occurrence.
This proves the identification, including possible torsion at $c=0$.

The matrices $A_i-a1_2$ have four independent entries when the
coordinate $a$ is included. Their determinant and their action on
$u_i$ are, up to signs, the three two-row minors of the matrix formed
by appending the row $(u_i^2,-u_i^1)$ to $A_i-a1_2$ (superscripts here
denote the two coordinates). Hence $E_i$ is the domain of rank-at-most-one
$3$-by-$2$ matrices, the affine Segre cone. It is torsion-free and flat
over $\mathbb{C}[a]$. At $a\ne0$ its fiber parametrizes a semisimple matrix of
specified eigenvalues together with a vector in its $+a$ eigenline.
This line bundle over the smooth irreducible quadric is geometrically
integral also at the generic point of the base. Thus $E$ is flat over
$\mathbb{C}[a]$ with geometrically integral generic fiber, and is a domain.
Likewise $S_0$ is a domain because each single-matrix algebra is flat over
$\mathbb{C}[c]$, and its generic Casimir quadric is geometrically integral.
The open set $a\ne0,\ u_i\ne0$ is dense in $\operatorname{Spec}E$.

Now evaluate a polynomial of $X$-degree at most $m$ on
\eqref{eq:five-eigen}. If $m>0$, the coefficient of $s^m$ evaluates
its leading class in \eqref{eq:five-incidence} on $(a,A_i,u_i)$.
All nonzero $+a$ eigenvectors are allowed, since one can scale their
opposite eigenvectors to determinant one. A relation on the shell
therefore has zero leading class in $P_0$. At $m=0$ use density of
regular semisimple tuples in $\operatorname{Spec}S_0$. Equivalently
$P_0\to\operatorname{gr}_{\# X}\mathscr R$ is injective, since a leading term that can be
represented with fewer $X$'s has zero coefficient in this test.
Together with the two surjections from $P_0$ through the graded
presentation this proves completeness by induction on $m$. This step
precludes extra equations or components supported at vanishing Casimir.
\end{proof}

We will need the dimensions of $\mathscr R$ at doubled degrees four,
five and six. They are $116,352,863$. In degree four subtract four
from $\dim\operatorname{Sym}^2\mathbb{C}^{15}=120$. In degree five each $A_i^{(i)}X$ gives
the doublet summand of the $i$th triplet times its doublet, so the four
differences are independent, leaving $15\cdot32-4\cdot32=352$.
In degree six the moment cubics contribute $\binom{17}{3}-4\cdot15=620$ because the four Casimir differences form a regular sequence (equidimensional
quadric fiber product in the polynomial ring, or successive flat base
change). The $X^2$ term adds $3^5=243$ by separate symmetrization. The common-eigenvalue description and the symplectic
quotient also occur in \cite[\S4, especially (4.57)--(4.58)]{DGClass};
the incidence argument above proves the defining ideal on the entire
affine scheme. These counts also follow from
classical invariant integration for the regular shell and agree with
the genus-zero expression in \cite[(7.1)]{HMClass}.

With $z$ denoting doubled degree, the incidence
presentation gives the Hilbert series
\[
 \frac{(1-z^4)^4}{(1-z^2)^{15}}
 + (1-z^2)^4\sum_{m\ge1}z^{3m}
       \left(\sum_{p\ge0}(p+1)(p+m+1)z^{2p}\right)^5 .
\]
Indeed one rank-one determinantal factor at row degrees $(p,m)$
has dimension $(p+1)(p+m+1)$ by distributing $p$ entries among the first
two rows and taking the symmetric column tensor of degree $p+m$.
Flat tensoring over the common $a$ accounts for $(1-z^2)^4$.
Weyl integration of the Koszul character of the moment fiber gives the same
graded dimensions by extracting the constant term in \(h,k\) of
\[
 \frac{(1-h^2)(1-k^2)
 \displaystyle\prod_{\xi=h,k}\prod_{j=-1}^1(1-z^2\xi^{2j})}
 {\displaystyle
 \prod_{\xi=h,k}\prod_{\delta=\pm1}(1-z\xi^\delta)^4
 \prod_{\delta,\eta=\pm1}(1-zh^\delta k^\eta)^2}.
\]
There is no generator of degree one. Both expansions give
\[
\begin{array}{c|rrrrrrr}
d&0&1&2&3&4&5&6\\ \hline
\dim\mathscr R_d&1&0&15&32&116&352&863\\[2pt]
d&7&8&9&10&11&12&\\ \hline
\dim\mathscr R_d&2112&4854&10176&20851&40736&76009&
\end{array}
\]

\subsection{Strong generators and the degree bounds}
\paragraph{Graded dimensions used below.}
For doubled degree counted by $z$ write $v_d=\dim(V_5)_{d/2}$.
At trivial flavor fugacities the algebraic graded-dimension formula
\cite[Proposition~10.5]{AraClass}, specialized to five $\mathrm{SL}_2$ punctures, is
\begin{equation}
 \sum_{d\ge0}v_d z^d=
 \prod_{n\ge1}(1-z^{2n})^{-15}
 \sum_{\ell\ge0}(\ell+1)^5 z^{3\ell}
  \left(\frac{\prod_{n\ge1}(1-z^{2n})}{1-z^{2(\ell+1)}}\right)^3 .
 \label{eq:five-small-character}
\end{equation}
Each affine Weyl module contributes its ordinary $(\ell+1)$-dimensional
horizontal top and one PBW oscillator per current at each positive
mode number. Only $\ell=0,1,2$ enter through degree six. Expansion gives
\[
\begin{array}{c|rrrrrrr}
d&0&1&2&3&4&5&6\\ \hline
v_d&1&0&15&32&132&384&1115\\
\dim\mathscr R_d&1&0&15&32&116&352&863
\end{array}
\]
For example at $d=6$ the current oscillator count is
$680+225+15-3\cdot15-3=872$ from $\ell=0$, plus $3^5$ from $\ell=2$.
The flavor types used in Lemma~\ref{lem:five-bounds} follow from the current and tensor representations and the weight-two spanning argument in the proof of Lemma~\ref{lem:five-strong}.

\begin{lemma}\label{lem:five-strong}
The fifteen external currents, the thirty-two components of \(X\),
and the stress tensor \(T\) strongly generate \(V_5\).
\end{lemma}
\begin{proof}
Strong generation follows from Lemma~\ref{sphere:gens}. For the marked five-point normalization, the following double-pole coefficient is also useful; compare \cite[Conjectures~5.1--5.2 and (5.31)]{BNFree}.
For the four external indices \(\alpha=(a,b,c,d)\), the component
\(X_{\alpha,+}\) of highest weight at the fifth leg has regular OPE with \(J_5^e\)
and improved weight one. Write its terms with coefficients
$\epsilon_{hl}\epsilon_{kr}L_{abh}M_{lck}R'_{rd+}$.
Fields from distinct trinions have regular OPE. A double contraction
pairs two of the three types \(L(z)L(w)\), \(M(z)M(w)\), \(R'(z)R'(w)\).
Only the first two types together contribute, since \(\epsilon_{++}=0\) kills
every contraction of the right trinion, including the triple contraction.
In the surviving term the two sums, in the order $z$ versus $w$, are
\[
 \sum_{h,l,h',l'}\epsilon_{hl}\epsilon_{h'l'}
      \epsilon_{hh'}\epsilon_{ll'}=2,\qquad
 \sum_{k,k'}\epsilon_{kr}\epsilon_{k'r'}\epsilon_{kk'}=\epsilon_{rr'} .
\]
For $(d,d')=(+,-)$ the remaining normal product is the determinant
$R'_{+++}R'_{--+}-R'_{-++}R'_{+-+}$ with normal ordering understood.
This equals $J_5^e$ for $e(e_-)=e_+$ since its simple pole replaces the
last minus label by plus. Reversing $d,d'$ reverses the sign. The
double-pole coefficient is therefore $+2\,\epsilon_{aa'}\epsilon_{bb'}
\epsilon_{cc'}\epsilon_{dd'}J_5^e$ in these oscillator coordinates.
No derivative of a triple contraction contributes. Since $d_{\rm DS}b
=J_5^e-1$ in the chosen character, this product is a nonzero scalar in
the closed algebra. The sixteen components of the resulting fourfold tensor and the twelve surviving currents give the four-point current decomposition.
\paragraph{The weight-two space.}
At weight two, choose quadratic current states lifting a basis of the
\(116\)-dimensional classical degree-four component of Proposition~\ref{prop:five-presentation}.
Their images form a basis under \eqref{eq:five-preliminary-surjection},
so these lifts are independent. The fifteen independent \(\partial J\) and
$T$ have zero classical image. The former are five triplets and $T$
is a nonzero singlet (the central charge is $-24$). Thus these $132$
states span the full weight-two space. Independence of translations at
positive weights follows from the conformal $\mathfrak{sl}_2$ relations and
positive energy. Indeed, if $L_{-1}v=0$ and $L_1^p v\ne0$ is the last
nonzero iterate, then $[L_{-1},L_1^{p+1}]v=-(p+1)(2\Delta-p)L_1^p v$
forces $2\Delta=p$, whereas $\Delta-p\ge0$. For $\Delta>0$ these
conditions are incompatible.
In particular the indicated weight-two flavor types exhaust this weight. Strong generation identifies the first arrow of \eqref{eq:five-sandwich} after killing \(w\).
\end{proof}

\begin{lemma}\label{lem:five-bounds}
In doubled degrees \(4,5,6\) the dimensions of \(R/(w)\) are at most
\(116,352,863\), respectively. In each of these degrees its map onto
\(\mathscr R\) is an isomorphism.
\end{lemma}
\begin{proof}
Put $C=R/(w)$. The surjection $C\to\mathscr R$ gives a lower bound
in each degree. To get an upper bound in degrees four through six,
we exhibit subspaces of $(V_5)_{d/2}$ killed in $C$.
In degree four the space $\partial(V_5)_1+\mathbb{C} T$ has dimension $16$.
In degree five $\partial(V_5)_{3/2}$ has dimension $32$. Hence
$\dim C_4\le116$ and $\dim C_5\le352$.

In degree six the following independence calculation matters. Write
$\mathfrak l=\bigoplus_{i=1}^5\mathfrak{sl}(F_i)$ for the $15$ currents, and
write $J^a_{-n}$ for the usual weight-one modes. In weight three take
\begin{align*}
 &\partial(V_5)_2,\\
 &W(a,b)=(J^a_{-2}J^b_{-1}-J^b_{-2}J^a_{-1})\mathbf{1},
        \qquad a\wedge b\in\bigwedge^2\mathfrak l,\\
 &L_{-2}J^a,\qquad a\in\mathfrak l.
\end{align*}
The first two families are in $C_2(V_5)$, and the last family represents
$w\,\bar J^a$. Their successive dimensions modulo the preceding
families are $132,105,15$, respectively. 

In the notation \(F=D^{\otimes_Z5}\) of Lemma~\ref{sphere:gens}, one has
\((V_5)_2=F_2\oplus\mathbb C L_{-2}\mathbf1\). The first positive
even label starts at weight three; at that weight only the direct
inclusion \(F_3\oplus L_{-2}F_1\oplus\mathbb C L_{-3}\mathbf1
\subset (V_5)_3\) is needed. The odd labels contribute no weight-two
states. In the fivefold universal vacuum tensor product, order PBW
words leg by leg and within each leg by increasing mode and basis
index \(e,h,f\). The weight-three space has dimension \(920\).
The degree-three central identifications \(R\) are spanned by the
four derivatives of the quadratic center differences and the products
of those four differences with the fifteen currents, hence by \(64\) vectors. The rational
PBW matrices for \(R,\ R+\partial F_2,\ R+\partial F_2+W\)
use lifts before imposing the center relations. Here \(W\) denotes
the span of the displayed \(W(a,b)\). With
\([e,f]=h,\ (e,f)=1,\ (h,h)=2,\ k=-2\), these matrices have ranks modulo \(1000003\)
of \(64,195,300\), respectively.
The accompanying supplemental code constructs the three matrices in this PBW basis and reproduces the stated modular ranks. Their coefficients are defined over
\(\mathbb Z[1/2]\). These are lower bounds in characteristic zero.
The \(135\) weight-two current PBW monomials satisfy four independent
quadratic center identifications, so the derivative image has dimension
at most \(131\) modulo \(R\). There are only \(\binom{15}2=105\)
antisymmetric products \(W\). The upper bounds thus agree with all
three modular ranks. Adding the independent stress derivative and
the \(15\) vectors \(L_{-2}F_1\) gives \(132+105+15\). The upper bound is therefore
\[
                 \dim C_6\le1115-132-105-15=863 .
\]
The table gives equality in all three degrees. As the maps preserve
the flavor action and are surjective, $C_d\to\mathscr R_d$ is an
isomorphism in each of the defining degrees. In particular every
component of \eqref{eq:five-q4}--\eqref{eq:five-q6b} is already zero
in $C$, with exactly the indicated lower-$X$ terms. These are relations
in the actual quotient of the VOA $C_2$-algebra. The argument establishes
them by linear independence of descendants and stress products, without
lifting a matter moment equation across BRST. More precisely, the equal quadratic critical central fields of
\cite[(79)--(80), Proposition~10.10]{AraClass} give the Casimir differences
already in $R$ (the quadratic invariant is fixed by the puncture
involution). The mixed relations also hold in $R$ because
$(w)_5=wR_1=0$ in doubled grading. For the same reason of flavor type,
the $|I|=2$ relations already hold in $R$ since the space
$(w)_6=wR_2$ contains only single triplets. For $|I|=4$ the discrepancy
in $R$ can be a multiple of $w\,\bar J_j$ and the specialization
kills it. These conclusions do not require explicit normally ordered
null representatives in the unquotiented VOA.
\end{proof}

\subsection{Associated graded support of the other central fibers}
\begin{lemma}\label{lem:five-support}
For \(a\notin\{-3/2,-1/2\}\), a nonzero central fiber
\(N_a=A_s(V_5)/(t_5-a)\) has \((\operatorname{gr}N_a)_{\rm red}=\mathbb C\)
and is finite-dimensional.
\end{lemma}
\begin{proof}
Write \(H_i=\operatorname{Wh}_i\). Lemma~\ref{sphere:leg} gives
\begin{equation}\label{eq:glue-close}
 A_4\twoheadrightarrow H_i(A_5),\quad t_4\longmapsto[t_5]+1/2,
 \qquad A_4/(t_4-a-1/2)\twoheadrightarrow H_i(A_5/(t_5-a)).
\end{equation}
The second arrow is obtained by taking the cokernel of central multiplication.

For \(a\notin\{-3/2,-1/2\}\) all closures of \(N=N_a\) vanish by \eqref{eq:glue-close} and the four-point spectrum. In the proof of Lemma~\ref{sphere:finite} take \(P=N\). Its right annihilator is zero, so that proof makes \(N\) itself finite-dimensional. Its connected nonnegative associated graded algebra consequently reduces to \(\mathbb C\).
\end{proof}

\subsection{Two principal closures of a Ramond module}
Let $M$ be a simple Hamiltonian Ramond module generated by a nonzero
finite-dimensional lowest-energy space $E=M_a$. Fix distinct punctures $i,j$, write
$x_i=h_i/2$, $x_j=h_j/2$ for the standard principal grading elements,
and use the same letters for their horizontal zero modes. As a
representation of the two horizontal $\mathfrak{sl}_2$'s, $E$ is completely
reducible. Put
\begin{equation}
 d=\max\{(\ell+m)/2:\ E_\ell\boxtimes E_m
                   \text{ occurs in }E\},
 \qquad E_\ell=\operatorname{Sym}^\ell\mathbb{C}^2 .
 \label{eq:five-bottom-charge}
\end{equation}
Thus $d$ is the greatest eigenvalue of $x_i+x_j$ on $E$.

We take the two \emph{chiral} principal DS cohomologies in succession.
The two DS ghost vacua have conformal weight zero. The Hamiltonian on the iterated complex is
\begin{equation}
 L^{(3)}_0=L^{(5)}_0-x_i-x_j+L^{\rm gh,i}_0+L^{\rm gh,j}_0 .
 \label{eq:five-bottom-improved}
\end{equation}
\begin{lemma}\label{lem:five-closure-bottom}
The iterated cohomology carries the trinion Ramond twist and has nonzero lowest space in degree \(a-d\); its degrees belong to \(a-d+\tfrac12\mathbb Z_{\ge0}\).
\end{lemma}
\begin{proof}
This is Lemma~\ref{sphere:two} at \(b=5\), with charge \eqref{eq:five-bottom-charge} and Hamiltonian \eqref{eq:five-bottom-improved}. In particular the one-leg Li transport does not enter the two-module closures.
\end{proof}

The surviving least-energy space is a unital module for the trinion
Ramond Zhu algebra (take its energy congruence class if necessary).
The trinion stress is \(-1/2\) on this entire algebra. Thus \(a-d=-1/2\)
and \(a\in-1/2+\tfrac12\mathbb Z_{\ge0}\) for every finite-dimensional
lowest-energy space.

\bookmarksetup{startatroot}
\section{Geometry and Period of the Argyres--Seiberg Reductions}\label{app:as-geometry}

\subsection{Invariant generators and the moment fibers}\label{app:as-relations}
Write \(J=J_{\rm Jos}\) for the exceptional Joseph ideal here and in
Appendix~\ref{app:as-chiral}. A triple subscript \(J=(l,m,n)\)
always refers to flavor indices.
For the color space \(\mathbb C^3\) and flavor space \(\mathbb C^6\)
use the coordinates of Section~\ref{subsec:as-finite}. Weight labels
\(\varpi_i\) in this presentation are the fundamental weights of
\(\mathfrak{sl}_6\).
Classically, the $SL_3$ first fundamental theorem gives the mesons
$m=xy$ and the two triples $b,\tilde b$. Put $u=\operatorname{tr} m$. The defining
ideal is generated by the following tensors.
\begin{itemize}
\item In degree four, $m^2=um/3$ (the singlet and the adjoint).
\item In degree five, $m^{[i}{}_s b^{jkl]}=0$ and
$m^i{}_l b^{ljk}=ub^{ijk}/3$, with the two dual equations for
$\tilde b$. For each baryon charge the independent types are
$\varpi_1+\varpi_2$, $\varpi_4+\varpi_5$ and $\varpi_3$ of $SL_6$.
\item In degree six, the two pure Pl\"ucker relations (an adjoint at
each of charges $\pm6$), and $b^I\tilde b_J=\det m^I{}_J$ on triples.
The latter have neutral types $0,\varpi_1+\varpi_5,\varpi_2+\varpi_4,2\varpi_3$.
\end{itemize}
Here determinant ordering is classical. Before imposing the moment
condition, the relations are the ordinary vector--covector $SL_3$ second
fundamental theorem (straightening pairings and alternating triples).
The four-minors follow by expanding a determinant and using a mixed
Laplace relation after replacing the three-minors. For completeness,
taking invariants in the moment ideal amounts, by reductivity, to
pairing the traceless color matrix with all equivariant matrix
covariants. Polarize with one marked vector and one marked covector and
apply the first fundamental theorem. Pairing them together gives trace
zero. Pairing each with matter gives the matrix-square equation, while
one pairing and one triple give the contracted mixed equation or its
dual. With both in triples the product of the two color epsilon tensors
reduces to pairings. Further contractions multiply these by invariants.
This proves generation of the relation ideal on the shell.
Equivalently, \cite[Proposition~6.2]{ASADS} gives the invariant moment
ideal in the ambient invariant ring by the matrix family and its two
charged companions; the ambient determinantal and incidence relations
are already imposed there. The irreducible
form appears in \cite[(4.18)--(4.27)]{ASGNT}.

In these formulas brackets on indices denote alternation. More explicitly
the incidence relation with four upper indices has the lower-index dual
\(m^s{}_{[i}\tilde b_{jkl]}=0\), and the contracted equation has dual
\(m^s{}_i\tilde b_{sjk}=u\tilde b_{ijk}/3\).
The pure Pl\"ucker equations are
\(b^{a_1a_2[j_1}b^{j_2j_3j_4]}=0\) and their lower-index counterparts.
Thus the presentation includes the relations inherited from the
unreduced invariant ring and the additional invariant moment equations.
On the right one eliminates $Z$ by the diagonal moment equation.
The $\mathrm{SL}_2$ first fundamental theorem and the classical Joseph relation
\cite[(5.29)]{ASGNT} eliminate the paired $YY$'s. One is left with $X,(v\widetilde v)$,
$(Yv),(Y\widetilde v)$ as in \cite[(5.30)]{ASGNT}. The classical marking sends
\((H,T,B,\widetilde B)\) to
\((X,-3(v\widetilde v),\mathrm i(Yv),\mathrm i(Y\widetilde v))\).
Gaiotto, Neitzke and Tachikawa compare the brackets and relations under this marking \cite[\S6]{ASGNT}. For the mixed relation they obtain proportionality in the \(2\varpi_3\) component \cite[(6.7)--(6.10)]{ASGNT}.
Use the brackets and the lowering convention of \cite[(5.2)--(5.6), (A.4)]{ASGNT}, with \(\epsilon_{12}=\epsilon_{123456}=1,\ \epsilon^{12}=-1\).
Let \(\xi\in\mathfrak e_6^*\) be the root covector whose only nonzero coordinate is \(\xi(Z_{22})=1\). For each \((I,n)\) in the following order replace
\(\xi\) by \(\xi\circ\exp(n\,\mathrm{ad}\,Y^I_2)\):
\[
 (123,2),(456,1),(156,1),(246,-2),
 (345,3),(126,1),(145,-1),(356,2).
\]
The initial point lies on the minimal orbit in simply-laced
type \(E_6\), and each update stays on that orbit. Writing \(Y=Y^I_2\), the root strings give \((\mathrm{ad}\,Y)^3=0\).
At each step all coordinates \(a\) take the values
\(\xi(a)+n\xi([Y,a])+\tfrac12n^2\xi([Y,[Y,a]])\) from the preceding point.
The resulting values are
\[
 (Z_{11},Z_{12},Z_{22})=(-14,-5/2,1),\quad
 Y^{123}=(12,-1),\quad
 (X^i{}_j)_{i=1,2,3;\,j=4,5,6}=
 \begin{pmatrix}6&0&-4\\0&5&0\\2&0&1\end{pmatrix}.
\]
Take \(v=(2,1)\), \(\widetilde v=(7,-1)\). Then
\(v_{(a}\widetilde v_{b)}=-Z_{ab}\), \((v\widetilde v)=9\),
and \(Y_{456}=Y^{123}\). The contraction is \((uv)=u_2v_1-u_1v_2\). With \(d=(Yv)\),
\(\widetilde d=(Y\widetilde v)\) and
\(m=X-\tfrac12(v\widetilde v)I_6\), one obtains
\[
 -d^{123}\widetilde d_{456}=-(-14)(5)=70
   =\det (m^i{}_j)_{i=1,2,3;\,j=4,5,6}.
\]
This disjoint-index entry has no trace contractions and lies in the
\(2\varpi_3\) component. Its nonzero value fixes the coefficient
for the marking \((b,\tilde b)\mapsto
(\mathrm i d,\mathrm i\tilde d)\).
The relations and brackets now give a graded Poisson surjection from
the left coordinate ring to the right. The dimension and domain
checks below give injectivity.

\begin{lemma}\label{lem:as-shell}
Both scheme-theoretic zero fibers are integral and cut out by regular
sequences in their respective ambient spaces. Their dimensions are $28$
and $23$ respectively. The invariant quotients have
dimension $20$ on each side.
\end{lemma}
\begin{proof}
On the left let $Q:\mathbb C^6\to\mathbb C^3$, $P:\mathbb C^3\to\mathbb C^6$ and impose
$QP=(\operatorname{tr} QP)I_3/3$. Over surjective $Q$ these eight independent linear
conditions on $P$ give a smooth irreducible vector bundle of total
dimension $28$. At rank $r<3$ the scalar must vanish. The stratum has
dimension $r(9-r)+3(6-r)$, giving $26,23,18$ in descending rank.
Eight equations in a smooth $36$-fold give dimension at least $28$ for
each component. Thus there is just the component meeting the bundle.
The expected codimension gives a complete intersection. Cohen--Macaulayness
and generic smoothness imply reducedness. Localizing at any nonzero
three-minor of $Q$ gives a geometric free quotient with dimension $20$.

On the right the minimal orbit closure $Y_{\mathfrak e_6}$ has dimension $22$.
Its homogeneous coordinate ring in ordinary cone degree is
$\bigoplus_{n\ge0}V(n\theta)^*$ with Cartan multiplication. The
punctured cone is the nonzero line bundle for $-\theta$ on $E_6/P_2$.
It is normal by the section-ring description. The total line bundle
resolves the vertex, and $H^{j}(E_6/P_2,\mathcal O(n\theta))=0$ for
$n\ge0,j>0$ by homogeneous line-bundle vanishing. Thus the ring is
Cohen--Macaulay (rational singularities). Its class group is
$\operatorname{Pic}(E_6/P_2)/\mathbb Z\theta=0$ since the missing vertex
has codimension $22$, and $\theta=\varpi_2$ generates the Picard group.
In particular the ring is factorial. For the projection
$\nu:Y_{\mathfrak e_6}\to\mathfrak{sl}_2^*$ the three degree-one coordinates are independent.
Two independent ones are nonassociate irreducibles in this positively
graded factorial ring. Hence $\dim\nu^{-1}(0)\le20$.

Identify $\mathfrak{sl}_2^*$ with traceless matrices by trace duality and put
$s_0=\operatorname{tr}(\nu^2)/2$. This function is nonzero. Embed the chosen root
$\mathfrak{sl}_2$ as the upper block of a root $\mathfrak{sl}_3$ (conjugate roots if
necessary). The rank-one square-zero matrix
$(1,0,1)^{\rm t}(1,0,-1)$ lies in the $E_6$ minimal orbit and its
projection has diagonal entries $1/2,-1/2$. Moreover $s_0$ has no square
root in $\mathbb C(Y_{\mathfrak e_6})$. Any such root is integral, hence regular, and comparing
least and greatest degrees shows that it is linear. The connected
$SL_6\times \mathrm{SL}_2$ would fix it since it fixes its square. The restriction
of the $78$ has constituents $(35,1),(20,2),(1,3)$ and no fixed vector.
This proves the assertion.

Write the moment map of the hypermultiplet as $q p-(pq)I_2/2$, using column $q$
and row $p$ in trace-dual coordinates. Fixing the negative value of
$\nu$ makes $qp=-\nu+uI_2/2$, $u=pq$, and imposes $u^2=4s_0$.
Over $s_0\ne0$ this double cover is integral by the nonsquare test.
For each point of the cover the prescribed rank-one matrix has
factorizations forming a $\mathbb C^\times$-torsor, locally trivial on its
nonzero entries. This gives one irreducible generically smooth open
of dimension $23$.
Indeed \(p q\ne0\) implies \(q\notin\ker p\). The differential
\((a,b)\mapsto ap+qb\) has the one-dimensional kernel
\(\mathbb C(q,-p)\). Its image consists of matrices carrying
\(\ker p\) into \(\mathbb Cq\), so it excludes \(I_2\).
Traceless projection therefore maps it onto \(\mathfrak{sl}_2^*\).
The exceptional factor is on its smooth nonzero orbit here, and the
three moment equations have independent differentials. Over a nonzero nilpotent value the rank-one
factorizations have dimension one, giving total dimension at most
$21+1$. Over $\nu=0$ the alternatives $p=0$ or $q=0$ have dimension
two, giving at most $20+2$. Every component of three equations in
the $26$-dimensional Cohen--Macaulay ambient space has dimension at
least $23$. As on the left, this proves regular sequence, irreducibility
and reducedness. On $u\ne0$, the two columns $q$ and the symplectic dual
of $p$ form a basis. Fixed determinant gives a free transitive $\mathrm{SL}_2$
action on such bases, with a section on this open. The geometric
quotient there has dimension $23-3=20$.
\end{proof}

\begin{proposition}\label{prop:as-pbw}
With the indicated filtrations, $\operatorname{gr} B_i=\mathbb C[\mu_i^{-1}(0)]^{G_i}$
as graded Poisson algebras, including the scheme structure.
\end{proposition}
\begin{proof}
Use the right action on the ambient algebra by right multiplication with
the quantum moments to compute coinvariants using the Lie algebra
homology complex. Give $\bigwedge^j\mathfrak g$ filtration shift $2j$.
The leading differential is the commutative Koszul differential because bracket
terms have lower degree. The lemma makes this complex exact in positive
degree. The bounded-below exhaustive filtration in each homological
degree therefore computes the leading ideal as the classical moment
ideal. Taking rational reductive invariants is exact in each filtration
step and associated quotient. Commutators induce the given Poisson
bracket. This uses the scheme result for $\operatorname{gr}(U(\mathfrak e_6)/J)$ before
forming the right tensor product.
\end{proof}

For example, let \(U\) be the standard color representation, let
\(S_L=6(U\oplus U^*)\), and let \(g\) be a torus element of \(SL_3\).
The Koszul character and Weyl integration give the Hilbert series on the left as
\[
 \operatorname{CT}_g\!
 \left(\prod_{\alpha>0}(1-g^\alpha)
       \frac{\det(1-z^2\operatorname{Ad}(g))}
            {\det(1-z\,g|_{S_L})}\right).
\]
Here \(\operatorname{CT}_g\) extracts the constant term in the two torus
variables. With standard weights \((1,0),(0,1),(-1,-1)\), expansion
through degree six gives \(1+36z^2+40z^3+630z^4+1120z^5+7525z^6\)
modulo \(z^7\).

\subsection{The period and the lift of the marking}\label{app:as-period}
Let $F$ be the open set of rank-three maps $\mathbb C^6\to\mathbb C^3$. Its quotient
by $SL_3$ is the space of nonzero decomposable three-forms, with local
trivializations over the nonzero minors. On $\mathcal X$, the rank-$Q$-three
open $U$ is $T^*(F/SL_3)$ by cotangent descent at moment zero. There
is a second such smooth symplectic chart for rank-$P$-three. The
complement of their union has dimension at most $16$. Indeed both
baryons vanish there, and $PQ$ is square-zero of rank at most two.
The square-zero rank-$r$ orbit in $\mathfrak{sl}_6$ has dimension
$2r(6-r)$. The invariant generators ensure that the meson separates
points on that closed locus. In the rank-$P$-three chart the additional
locus with rank $Q\le2$ has dimension at most $26-8=18$, by the
shell computation and freeness. In particular $\mathcal X_{\rm reg}\setminus U$
has complex codimension at least two.

The left shell has
rational singularities by \cite[Theorem~6.11]{ASHSS} with six copies of the
standard and \(n=3\). Its affine good quotient by \(SL_3\) has rational
singularities by Boutot's theorem \cite{ASBout}, as also follows from \cite[Theorem~4.3]{GrebQuot}. The symplectic forms on the two charts agree on their overlap
by Hamiltonian descent. The form extends on $\mathcal X_{\rm reg}$ by extension
of regular forms across codimension at least two on a smooth variety.
The extended form is closed by density. Its top exterior power is nonzero everywhere since its zero set
cannot be supported in codimension at least two. Rationality gives
Cohen--Macaulayness, and the top form trivializes the reflexive canonical
sheaf on the normal affine quotient. Thus $\mathcal X$ is Gorenstein with rational
singularities and a symplectic smooth locus. Namikawa's criterion gives
symplectic singularities (the criterion is \cite[Theorem~6]{ASNam}, also used in
\cite[proof of Theorem~5.2]{ASHSS}). The cone action is positive. Its
singular locus has codimension at least four, so there are no
codimension-two symplectic leaves.

Deleting a closed complex subvariety of codimension $\ge2$ from a
smooth manifold leaves $H^2(-,\mathbb C)$ unchanged, by transversality to a
Whitney stratification (relative homology vanishes through degree three).
The complement of $F$ in $\mathbb C^{18}$ has complex codimension four. The
same transversality argument on spheres and bounding disks makes $F$
simply connected with $\pi_2(F)=0$. The bundle $SL_3\to F\to F/SL_3$
and the connectedness and simple connectedness of $SL_3$ give the same
vanishing of $\pi_1,\pi_2$ for the base. The cotangent bundle retracts
onto that base, so \(H^2(\mathcal X_{\rm reg},\mathbb C)=H^2(U,\mathbb C)=0\).
For a \(\mathbb Q\)-factorial terminalization \(\widetilde{\mathcal X}\to \mathcal X\), write
\(\mathfrak P_{\mathcal X}=H^2(\widetilde{\mathcal X}_{\rm reg},\mathbb C)\) for Losev's
space of periods. The Namikawa--Weyl group \(W_{\mathcal X}\) acts on this space,
with orbits parametrizing filtered quantizations in the conventions of
\cite[\S3.1, Theorem~3.4]{ASLo}. By \cite[Lemma~2.8]{ASLo},
\(\mathfrak P_{\mathcal X}\) is the direct sum of \(H^2(\mathcal X_{\rm reg},\mathbb C)\)
and the monodromy-invariant Cartan spaces of the codimension-two
leaves. There are no such leaves here. Thus \(\mathfrak P_{\mathcal X}=0\)
and both quantizations have zero period.
Let \(m:\mathbb C[\mathcal X_L]\to\mathbb C[\mathcal X_R]\) denote the
Poisson marking of \cite[\S6]{ASGNT}. Write \(\sigma_i:\operatorname{gr}B_i
\to\mathbb C[\mathcal X_i]\) for the PBW identifications. The pairs
\((B_L,\sigma_L)\) and \((B_R,m^{-1}\circ\sigma_R)\) quantize the same
positively graded Poisson ring. Its bracket has degree \(-2\) and its
degree-one space is zero. Since the period space vanishes,
by \cite[\S3.1, Theorem~3.4]{ASLo} the two pairs are isomorphic:
\(\sigma_R\operatorname{gr}(\phi)\sigma_L^{-1}=m\).
Uniqueness of the lift follows from the generator argument below.

To fix its action on operators we record several exact left identities.
Put \(S_N=\operatorname{tr}N\) and take the trace of the ordered square. Then
\begin{align}
 [N^i{}_j,N^k{}_l]&=\delta^i_l N^k{}_j-\delta^k_jN^i{}_l,&
 (N^2)^i{}_j&=(S_N/3-3)N^i{}_j,\notag\\
 \operatorname{tr} H^2&=T^2/6-27/2, &
 B^{ljk}N^i{}_l&=B^{ijk}S_N/3,\qquad
 N^i{}_l B^{ljk}=B^{ijk}(S_N/3-4).                    \label{eq:as-order}
\end{align}
For the square, commute the middle $y_l^a$ past $x_b^l$ in
$\sum_{a,b,l}x_a^iy_l^ax_b^ly_j^b$, giving $-6N^i{}_j$.
Moving the color matrix $\sum_l x_b^ly_l^a$ to the right of $y_j^b$
adds $3N^i{}_j$. Its traceless part on the right dies in the left
ideal, and its trace gives $N^i{}_j S_N/3$. For the mixed equation put the
same color matrix at the far right with both other $x$'s to its left.
The difference of the two orders is $-4 B^{ijk}$ by the fundamental
action on the three slots. In general $[N^i{}_j,B]$ replaces each
upper $j$-contracted slot with $i$ with a minus sign, and
$[N^i{}_j,\widetilde B]$ acts dually on its lower slots with a plus sign.
Thus $-\operatorname{ad} T$ has charges $3,-3$. Alternation gives
$B^{[ijk}N^{l]}{}_s=0$ and its Fourier dual (the symplectic interchange
$x\mapsto y,\ y\mapsto-x$ exchanges the two sets of equations).
Same-sign baryons commute and satisfy the ordinary Pl\"ucker identities.

For uniqueness, a filtered automorphism of $B_L$ fixing the symbols fixes
$H$ since $F_1B_L=\mathbb C$ and $\mathfrak{sl}_6$ has no characters. It commutes with
the $\mathfrak{sl}_6$ action. The difference on either baryon would be a copy of
$\bigwedge^3\mathbb C^6$ in $F_2B_L$, whose only flavor types are
trivial and adjoint. The change of $T$ can only be an additive scalar, and \eqref{eq:as-order}
forces it to be zero, since $T$ has nonconstant symbol. The lifts generate the algebra by Proposition~\ref{prop:as-pbw}. This proves uniqueness for a
fixed marking. For the inter-frame map the same reasoning fixes $H\mapsto X$
and the baryon lifts. To fix the possible additive shift for the abelian
moment, use the complex-linear filtered anti-automorphism sending every
Weyl generator to $\mathrm{i}$ times itself and each Lie generator to its
negative. Denote the resulting maps in the two frames by \(\iota_L,\iota_R\). The principal anti-automorphism preserves the symmetrized \(\mathbf{650}\)
and the quadratic Casimir. In \(U/J_W=\mathbb C\times U/J_{\rm Jos}\)
the Casimir is zero on the augmentation and \(-36\) on the Joseph
factor. Its two spectral idempotents are fixed, so the
anti-automorphism preserves \(J_{\rm Jos}\). Each negates the quantum
moments. Each interchanges left and right moment ideals. Their intersections
with invariants agree. Indeed, lift an invariant sum to an invariant tensor
$\sum a_i\otimes \xi_i$ by exactness and use
$\sum[\widehat\mu(\xi_i),a_i]=0$. This invariant vector is a sum
of infinitesimal action terms, which have zero invariant projection
in a rational reductive module. Thus the anti-automorphism descends.
Its graded action multiplies a symbol of degree $d$ by $\mathrm{i}^d$.
The map \(\iota_R\phi_{\rm AS}\iota_L^{-1}\) has the same marking as \(\phi_{\rm AS}\) and therefore equals it. Both symmetric abelian moments are
odd under these anti-automorphisms, which kills the possible scalar shift.
The resulting formulas are
\begin{equation}\label{eq:as-mark}
 H^i{}_j\longmapsto X^i{}_j,\quad T\longmapsto -3E,\quad
 B^{ijk}\longmapsto {\rm i}(Y^{ijk}v),\quad
 \widetilde B_{ijk}\longmapsto {\rm i}(Y_{ijk}\widetilde v).
\end{equation}
The two phases are those of the fixed classical marking (their product
is $-1$). With these lifts every ordered relation above holds for the
right operators modulo the Joseph and diagonal moment ideals, by the
proved homomorphism. For example $\operatorname{tr} X^2=(3/2)E^2-27/2$. This gives
the implication of the quantum Joseph relations for the composite
operators without assuming a termwise substitution of classical Joseph
identities in the enveloping algebra. The integrated flavor action
intertwines since the moment commutators do. On the finite algebras its
kernel in $SL_6\times\mathbb C^\times$ is
$\{(\zeta I,t):\zeta^6=1,\;(\zeta t)^3=1\}$ since the adjoint forces the
first element to be central, and the two triples impose the indicated
condition. Such elements already act as gauge transformations on the
elementary left fields. On the right the exceptional doublets acquire
$\zeta^3=\pm1$ and the hyper doublets acquire $t^{\pm3}=\zeta^3$,
which is a gauge center. This identifies the same faithful quotient
on ghost-zero cohomology since the moment and baryon classes survive.

\bookmarksetup{startatroot}
\section{Characters, Central Relations and Baryon Products}\label{app:as-chiral}

\subsection{Strong generators and the vacuum character}\label{sec:as-characters}
Set $W=\operatorname{Hom}(\mathbb C^6,\mathbb C^3)$, $G=SL_3$,
$P=\mathbb C[T^*W]^G$ and $C=\mathrm{Sb}(T^*W)^{\mathfrak{sl}_3[t]}$.
Apply \cite[Theorems~5.4, 5.6 and \S6.1]{ASADS} with $(n,M,N)=(3,6,0)$.
The matter level is $-6$. On the full-rank locus each orbit is free
and closed, being a nonzero fiber of the exterior product of the rows,
and the complement has codimension four, also for the dual.
The relative cohomology is concentrated in degree zero, $V_L$ is
simple, and the ghost-free cocycles give a surjection $C\to V_L$.
The mesons and the two families of determinants strongly generate \(C\)
\cite[Theorem~4.1]{ASLS}.
Inclusion induces a graded surjection \(R_C\to P\): the images of the
mesons and determinants generate by invariant theory. The graded
presentation in \cite[Theorem~4.1, Corollary~4.2]{ASLS} gives equal
Hilbert functions, so the inclusion-induced map is an isomorphism. Consequently these fields
strongly generate $V_L$. We always measure their weights by the
symmetric conformal vector.

Gadde et al.\ obtained the \(E_6\) superconformal index by inverting the index relation supplied by duality \cite[\S3 and Appendix~B]{E6Index}. To compare ordinary characters of the two specified vertex algebras one must also control the cohomological degrees on each side.

\paragraph{Vanishing and ordinary vacuum characters.}
By \cite[Theorem~A.3, Proposition~10.10 and its proof]{AraClass} the exceptional affine
algebra is the $SL_3$ trinion, semijective for each of its three
critical $\widehat{\mathfrak{sl}}_3$ actions.
In this trinion the cofree assertion also follows directly from
the free assertion in \cite[Proposition~10.10]{AraClass}.
The simple affine vacuum \(L_{-3}(\mathfrak e_6)\) has its
nondegenerate graded invariant form (the radical in the universal
vacuum is its maximal proper graded ideal). A primary current has
transpose \(J_n^t=-J_{-n}\). Taking the restricted dual degree by
degree therefore turns the free negative-loop module into the
cofree positive-loop module for the same leg. PBW restriction and
the coproduct with antipode apply to the root subalgebra and diagonal
matter action as below. The trinion grading agrees with
the Sugawara grading on the generating weight-one currents.
Conjugate the gauged root $\mathfrak{sl}_2$ into one of the three regular
$\mathfrak{sl}_3$'s, where $\mathbf3$ restricts as $\mathbf2+\mathbf1$.
Freeness over the negative nonconstant loops \(t^{-1}\mathfrak{sl}_3[t^{-1}]\),
as in the proof of \cite[Proposition~6.4]{AraClass}, restricts to the root
subalgebra by ordering a PBW basis. Graded cofreeness over the positive
loops restricts by the same argument on restricted duals.
Tensoring the boson factor with diagonal action preserves these
properties. Indeed, on a free factor the coproduct identifies the
regular tensor action with the diagonal action by
$u\otimes e\otimes m\mapsto\sum(u_{(1)}\otimes e)\otimes u_{(2)}m$,
with inverse using the antipode. Dualize degree by degree on the
positive side. Each conformal degree is finite, the horizontal
action is locally finite and the matter level is $-4=-2h^\vee$.
The relative vanishing criterion \cite[Proposition~3.4]{AraClass} therefore
gives $H^j_{\rm rel}=0$ on the right for $j\ne0$ (one may separate
the two grading cosets). On the left this vanishing was proved above.
The two relative Euler characters now compute the ordinary vacuum
characters of $V_L,V_R$.

To evaluate the characters, specialize the external flavor variables
to one after gluing. For the Laurent expansions take \(0<Q=q^{1/2}<1\).
Use \(c=(q;q)_\infty\),
$(u;p)_\infty=\prod_{j\ge0}(1-up^j)$ and
$\theta(u;p)=(u;p)_\infty(p/u;p)_\infty$. Put
$K_n(x)=\prod_{j\ge1}\det_{\mathrm{Ad}_{SL_n}}(1-q^jx)^{-1}$.
In the \(SL_3\) character expansion let \(x,y\) be diagonal torus elements
with entries \(x_i,y_i\), and let \(\chi_\lambda\) be the irreducible
character with Dynkin labels \(\lambda=(a,b)\). Put \(A=a+1,\ B=b+1\),
$\mathcal L=(A,B,A+B)$ with multiplicities and
$d_\lambda=AB(A+B)/2$. For one free bifundamental the expansion is
\begin{align*}
 F(x,y)&=\prod_{i,j=1}^3\theta(Qx_i/y_j;q)^{-1}\\
 &=K_3(x)K_3(y)\sum_\lambda
       a_\lambda\chi_\lambda(x)\chi_\lambda(y^{-1}),
 &a_\lambda&=\frac{Q^{a+b}}
 {\theta(Q;q)\prod_{m\in\mathcal L}(1+Q^m)} .
\end{align*}
Set $g(u)=\sum_{k\in\mathbb Z}u^k/(1+q^k)
=c^2\theta(-u;q)/(\theta(-1;q)\theta(u;q))$ on $q<|u|<1$.
The last equality follows by Laurent expansion of the theta ratio,
using its pole at $1$ and quasi-periodicity. With
$\Delta(x)=\prod_{i<j}(x_i-x_j)$, the Frobenius determinant
\cite[Corollary~4.7]{ASRS} gives
\[
 \frac{F(x,y)}{K_3(x)K_3(y)}
 =\frac{\theta(-1;q)}{c^2 Q^3\theta(-Q^3;q)}
   \frac{\det[g(Qx_i/y_j)]}{\Delta(x)\Delta(y^{-1})}.
\]
Expand by Cauchy--Binet. The descending exponents are
$(A+B,B,0)+k(1,1,1)$, and the Weyl alternants give the two characters.
For $r=(Q^{A+B},Q^B,1)$ the remaining sum is
\[
 \sum_{k\in\mathbb Z}\frac{Q^{3k}\prod_i r_i}
                         {\prod_i(1+r_i^2Q^{2k})}
       =g(Q)\frac{\prod_i r_i}{\prod_{i<j}(r_i+r_j)} .
\]
Indeed the coefficients on $X/(1+r_i^2X^2)$ in the partial fractions
of $X^3/\prod_i(1+r_i^2X^2)$ are
$-r_i^2/\prod_{j\ne i}(r_i^2-r_j^2)$, and summing each term at
$X=Q^k$ contributes the corresponding coefficient times $g(Q)/r_i$.
This gives $a_\lambda$ above. Gluing two copies cancels the ghost
factor $K_3(x)^{-2}$ and character orthogonality gives
$\operatorname{ch}V_L=K_3(1)^2\sum_\lambda d_\lambda^2 a_\lambda^2$.

For the right use the trinion formula \cite[Proposition~10.5, (3)]{AraClass},
restricting the third leg to $\operatorname{diag}(z,1,z^{-1})$.
The branching of its adjoint is $\mathrm{Ad}_2+2\mathbf2+\mathbf1$.
Combining this leg with the bosons, ghosts and Weyl measure gives
\begin{align*}
 \operatorname{ch} V_R&=K_3(1)^2\sum_\lambda d_\lambda^2 C_\lambda I_\lambda,
 & C_\lambda&=\frac{q^{a+b}c^2}{\prod_{m\in\mathcal L}(1-q^m)},\\
 I_\lambda&=\frac12\operatorname{CT}_z
 \frac{(z^2;q)_\infty(z^{-2};q)_\infty}
 {(Qz;Q)_\infty^2(Q/z;Q)_\infty^2}\,
 \chi_\lambda(z,1,z^{-1}).
\end{align*}
For $D_m=z^m-z^{-m}$ the character is
$(D_{A+B}-D_A-D_B)/(D_2-2D_1)$. The product preceding it equals
$(D_2-2D_1)\theta(-z;Q)/\theta(z;Q)$. Cancel the denominator
and take the Laurent constant term on $Q<|z|<1$, where the
theta-ratio expansion is the one used above with base $Q$.
The canceled integrand is regular at $z=1$. For
$s_m=(1-Q^m)/(1+Q^m)$ this gives
\[
 I_\lambda=\frac{(-Q;Q)_\infty^2}{(Q;Q)_\infty^2}
             (s_A+s_B-s_{A+B})
 =\frac{(-Q;Q)_\infty^2}{(Q;Q)_\infty^2}\prod_{m\in\mathcal L}s_m .
\]
Here $s_{A+B}(1+s_As_B)=s_A+s_B$.
Using $(Q;Q)_\infty=c(Q;q)_\infty$ and
$(-Q;Q)_\infty=c/(Q;Q)_\infty$ gives $C_\lambda I_\lambda=a_\lambda^2$
term by term. Hence $\operatorname{ch}V_R=\operatorname{ch}V_L$ in every
degree. The identity extends across the removable Weyl-denominator zeros,
and expansion at \(Q=0\) gives the graded dimension identity.

In particular, writing the series in $Q=q^{1/2}$ gives
\begin{equation}\label{eq:as-small-char}
 \operatorname{ch}V_i
  =1+36Q^2+40Q^3+667Q^4+O(Q^5),\qquad i=L,R .
\end{equation}
The coefficient \(667\) is the dimension in conformal weight two
(doubled degree four).

\subsection{The singular baryon products and the conformal map}\label{sec:as-direct-ope}
For the fields \(u^I,v_J,\mathcal M\) of Section~\ref{subsec:as-compatibility},
the mixed singular products in the two frames are
\begin{equation}\label{eq:as-explicit-poles}
\begin{aligned}
 u^I_{(2)}v_J&=6\Delta_{IJ}\mathbf1,\\
 C_{2,IJ}(\mathcal M)\coloneqq u^I_{(1)}v_J
    &=36\operatorname{Alt}_{I,J}(\delta^i_l\delta^j_m\mathcal M^k{}_n),\\
 C_{1,IJ}(\mathcal M)\coloneqq u^I_{(0)}v_J
    &=18\operatorname{Alt}_{I,J}(\delta^i_l:\mathcal M^j{}_m\mathcal M^k{}_n:)
                     +\tfrac12\partial C_{2,IJ}(\mathcal M).
\end{aligned}
\end{equation}
Normal ordering here is the vertex \((-1)\)-product and the derivative
is at the second insertion.
Pair $\mathsf H$ with $X$ in the fixed flavor basis and $\mathsf T$ with
$-3\mathsf e$. The traceless currents have level $-3$ in both frames.
The two hyper pairs give $\mathsf e$ level $-2$, so the trace currents
have level $-18$. The finite $XY$ bracket of
\cite[(5.4)]{ASGNT} gives the same action on the upper three-form as
the $xy$ contraction on the left determinant. Lowering the flavor
indices gives the dual action on the antideterminant. On these two
multiplets $\mathsf T_{(0)}$ has eigenvalues $-3,+3$, while
$\mathsf e_{(0)}$ has eigenvalues $+1,-1$ on their proposed partners.
All four multiplets are affine primary for these flavor currents.
A left meson can contract only once with a pure determinant. On the
right $X$ is orthogonal to $Y$ in the invariant form and the hyper
current can contract only with the hyper field in the dressed baryon.

\paragraph{The mixed triple pole.}
For $I=J=(1,2,3)$, the triple pole on the left comes from full Wick
contraction. Each flavor contracts with itself, leaving the color
factor $\epsilon^{abc}\epsilon_{abc}=3!$.
For the other frame normalize the invariant form $(\, ,\,)_0$ of
$\mathfrak e_6$ by squared long-root length two. The gauged root
$\mathfrak{sl}_2$ has index one with $e=Z_{11}$, $f=-Z_{22}$ and $h=-2Z_{12}$,
so $(Z_{11},Z_{22})_0=-1$. The finite Lie brackets in
\cite[(5.2)--(5.6)]{ASGNT} give
\[
 [Y^{123}_1,Y^{456}_1]=Z_{11},\qquad [Y^{456}_1,Z_{22}]=Y^{456}_2 .
\]
Invariance gives $(Y^{123}_1,Y^{456}_2)_0=-1$. Since
$Y_{123,\gamma}=-Y^{456}_\gamma$, $\mathfrak{sl}_2$ equivariance fixes
$(Y^{123}_\alpha,Y_{123,\gamma})_0=\epsilon_{\alpha\gamma}$.
The affine double pole is $-3$ times this pairing. Its product with
the independent hyper simple pole gives the full triple pole
\begin{equation}\label{eq:as-triple-poles}
 \mathsf B^{123}_{(2)}\widetilde{\mathsf B}_{123}=6\mathbf1,\qquad
 \mathsf D^{123}_{(2)}\widetilde{\mathsf D}_{123}
 =-3\epsilon^{\alpha\beta}\epsilon^{\gamma\delta}
       \epsilon_{\alpha\gamma}\epsilon_{\beta\delta}\mathbf1=-6\mathbf1 .
\end{equation}
The vacuum survives in both relative cohomologies. For each charge
the three-forms span an irreducible flavor representation. Their images
are nonzero by \eqref{eq:as-triple-poles}, and the invariant pairing
between opposite charges is unique up to a scalar. This one component
therefore determines the whole mixed triple pole. Reversing the fields
is fixed by skew symmetry. In the same-charge product the vacuum
coefficient vanishes by charge conservation.

Writing the proposed charged pairs as $(\mathsf B^I,a\mathsf D^I)$ and
$(\widetilde{\mathsf B}_J,b\widetilde{\mathsf D}_J)$,
the triple poles agree exactly when $ab=-1$. The right hyper scaling
$(v,\widetilde v)\mapsto(sv,s^{-1}\widetilde v)$ preserves the stress,
the diagonal moment and the ghosts. It acts on the two coefficients by
$(a,b)\mapsto(sa,s^{-1}b)$. We choose $a=b=\mathrm{i}$ as in
\eqref{eq:as-field-mark}. At this stage they specify pairs of states.
Their extension to a vertex algebra map will follow from the lower poles.

\begin{lemma}[Detection in conformal weight two]\label{lem:as-weight-two}
Let $\mathcal U=V^{-3}(\mathfrak{sl}_6)\otimes\mathrm{Heis}_{-18}$ be the universal
affine flavor algebra for the above currents, graded by current mode
degree. In each frame its degree-one space maps isomorphically to
$(V_i)_1$. Both maps $\mathcal U_2\to(V_i)_2$ are surjective with
the same $35$-dimensional kernel. On $(V_i)_2$ the vacuum
coefficients of $j_{(2)}$ and $j_{(1)}j'_{(1)}$, for all flavor
currents $j,j'$, separate states. Denote their common kernel on the
universal space $\mathcal U_2$ by $K$.
\end{lemma}
\begin{proof}
The level form on the 36 currents is nondegenerate, and
$\dim(V_i)_1=36$ by \eqref{eq:as-small-char}. Thus $j_{(1)}$ detects
every weight-one state. PBW gives
$\dim\mathcal U_2=36+\binom{37}{2}=702$.
For $u\in K$, $j_{(2)}u=0$ and
$j_{(1)}u=0$ for every $j$, the latter by weight-one detection.
All higher positive modes kill $u$ by degree.

In the Heisenberg vacuum factor the positive modes act as nonzero
multiples of the derivatives with respect to the corresponding
creation modes. Their common kernel consists of constants. Thus $u$
lies in the $\mathfrak{sl}_6$ vacuum factor. There the $2$-mode of $j$ kills
each symmetrized pair of $(-1)$-modes by invariance of the level
form, and on $a_{(-2)}\mathbf1$ gives twice the level pairing with $a$.
Consequently $K$ lies in the symmetrized copy of $\operatorname{Sym}^2(\mathfrak{sl}_6)$
and is stable under the zero modes.

On a vector killed by all positive modes the affine Sugawara formula
in $V^{-3}(\mathfrak{sl}_6)$ gives $L_0^{\rm Sug}=\Omega_{\mathfrak{sl}_6}/(2(k+h^\vee))$.
Here the universal current grading is two, so the required Casimir
eigenvalue is $4(-3+6)=12$. The finite-dimensional decomposition and
the eigenvalues $(\mu,\mu+2\rho)$ are
\[
\begin{array}{c|rrrr}
 \mu\ \text{in }\operatorname{Sym}^2(\mathfrak{sl}_6)&0&\theta&\varpi_2+\varpi_4&2\theta\\ \hline
 \text{multiplicity}&1&1&1&1\\
 (\mu,\mu+2\rho)&0&12&20&28 .
\end{array}
\]
For example, decompose the symmetric square of
$\mathrm{End}(\mathbb C^6)=\mathbb C\oplus\mathfrak{sl}_6$ using the symmetric and alternating
squares of $\mathbb C^6$ and its dual. Only the adjoint summand can contribute
to $K$, giving $\dim K\le35$.
The kernel of either map $\mathcal U_2\to(V_i)_2$ lies in $K$ since the
map preserves current products and the vacuum. Each kernel has
dimension at least $702-667=35$ by \eqref{eq:as-small-char}. Both
kernels therefore equal $K$, both maps exhaust $(V_i)_2$, and the
induced tests on $\mathcal U_2/K$ are injective.
\end{proof}

\paragraph{The left double and simple poles.}
Write $L(A)=\operatorname{Alt}_{I,J}(\delta^i_l\delta^j_m A^k{}_n)$ and
$P(A)=\operatorname{Alt}_{I,J}(\delta^i_l:A^j{}_m A^k{}_n:)$ for fixed
$I,J$. In the product of the two color determinants, each contraction
of $x_a^i(z)$ with $y_j^b(w)$ gives $\delta^i_j\delta_a^b/(z-w)$.
There are $\binom32^2\,2!=18$ ways to contract two pairs. The two
color epsilons contribute $\epsilon^{abc}\epsilon_{abf}=2\delta^c_f$
in the representative term. Alternation supplies the signs of the other
terms. Expanding the remaining $x(z)y(w)$ at $w$ gives $36L(\mathsf M)$
in the double pole and $36L(U)$ in the simple pole, where
\[
 U^i{}_j=\sum_a:\partial x_a^i\,y_j^a:,\qquad
 V^i{}_j=\sum_a:x_a^i\,\partial y_j^a:,\qquad
 \partial\mathsf M=U+V .
\]

For one contracted pair there are nine choices of positions. The two
terms of $\epsilon^{abc}\epsilon_{aef}
=\delta^b_e\delta^c_f-\delta^b_f\delta^c_e$ contribute equally after
alternating the remaining lower flavors. Their total contribution is
$18\operatorname{Alt}_{I,J}(\delta^i_l Q^{jk}_{mn})$, where
$Q^{jk}_{mn}=\sum_{a,b}:x_a^j y_m^a x_b^k y_n^b:_{\mathrm{free}}$
orders all four elementary fields together. Taking the regular constant
term of $\mathsf M^j{}_m(z)\mathsf M^k{}_n(w)$ gives
\[
 :\mathsf M^j{}_m\mathsf M^k{}_n:
   =Q^{jk}_{mn}+\delta^j_n V^k{}_m-\delta^k_m U^j{}_n .
\]
The first cross-contraction leaves $y_m(z)$ to be differentiated, and
the reversed $y_m(z)x^k(w)$ contraction gives the minus sign of the
second term containing $U$. Exchanging $m,n$ in the $V$ term and
$j,k$ in the $U$ term gives
$\operatorname{Alt}_{I,J}(\delta^i_l Q^{jk}_{mn})=P(\mathsf M)+L(V)-L(U)$.
After adding the Taylor term, the simple pole is therefore
\[
 36L(U)+18\bigl(P(\mathsf M)+L(V)-L(U)\bigr)
   =18P(\mathsf M)+\tfrac12\partial\bigl(36L(\mathsf M)\bigr).
\]
The mesons and the two determinants are relative cocycles. Their
products and translations descend to $V_L$, proving
\eqref{eq:as-explicit-poles} there.

\paragraph{Determination of the right residues in every flavor component.}
Let $u,v$ be charged generators in either frame with the normalization of
\eqref{eq:as-explicit-poles}. For any flavor current $j$ and $m>0$,
affine primarity and the mode commutator give
\begin{equation}\label{eq:as-ward-poles}
 j_{(m)}(u_{(n)}v)=(j_{(0)}u)_{(m+n)}v .
\end{equation}
Let $b^I$ and $\tilde b_J$ be the basis elements of $\bigwedge^3\mathbb C^6$
and its dual, and let $\rho(j)$ denote the horizontal action. In each
frame $E_{ab}=-\mathcal M^a{}_b$ acts on the upper three-form by replacing $e_b$
with $e_a$ in each slot. By \eqref{eq:as-triple-poles} and flavor
invariance the normalized pairing is
$\mathcal B(b^I,\tilde b_J)=6\det(\delta^{I_a}_{J_b})_{a,b=1}^3$.
For the actual residues $c_2=u^I_{(1)}v_J$ and $c_1=u^I_{(0)}v_J$,
applying \eqref{eq:as-ward-poles} once or twice gives
\[
 \begin{aligned}
 j_{(1)}c_2=j_{(2)}c_1 &= \mathcal B(\rho(j)b^I,\tilde b_J)\mathbf1,\\
 j_{(1)}j'_{(1)}c_1 &= \mathcal B(\rho(j)\rho(j')b^I,\tilde b_J)\mathbf1 .
 \end{aligned}
\]
These scalars agree for the two frames. The meson expressions on the
right-hand side of \eqref{eq:as-explicit-poles} are images of fixed
states in $\mathcal U$. Commuting the same positive modes through those
states gives identical vacuum coefficients under either current map.
The left Wick calculation thus gives all the required tests for their
right images. Nondegeneracy of the weight-one level form identifies
$c_2$ with $36L(\mathcal M)$ on the right. By Lemma~\ref{lem:as-weight-two} the
two families of weight-two tests separate states in $(V_R)_2$, so
$c_1=18P(\mathcal M)+\tfrac12\partial c_2$ there as well. This proves the
residue formulas directly in each relative cohomology.

To exhibit the trace contribution on the right, put
$d=\det(\delta^{I_a}_{J_b})_{a,b=1}^3/6$. Substituting
$\mathcal M=X-\tfrac12 I_6\mathsf e$ and using regularity of the $X,\mathsf e$
product gives
\[
\begin{aligned}
 c_2 &=36L(X)-18d\,\mathsf e,\\
 c_1 &=18\bigl(P(X)+L(\partial X)-:\mathsf e L(X):
               +\tfrac14 d:\mathsf e\mathsf e:
               -\tfrac12d\,\partial\mathsf e\bigr).
\end{aligned}
\]
For the unscaled pair $\mathsf D^I,\widetilde{\mathsf D}_J$ each
coefficient acquires the factor $-1$ from undoing the two phases.
For example, $I=123,\ J=124$ gives $C_{2,IJ}=2\mathcal M^3{}_4$ and hence the
term $+\partial\mathcal M^3{}_4$ in $C_{1,IJ}$. For $I=123,\ J=145$ the
double pole vanishes and the simple pole is
$:\mathcal M^2{}_4\mathcal M^3{}_5:-:\mathcal M^2{}_5\mathcal M^3{}_4:$. For disjoint triples all three
coefficients vanish.

Antisymmetry gives every other ordering and
forces zero for repeated indices. For equal charges the horizontal
action preserves charge and every triple-pole test vanishes. The same
detection argument kills both lower poles. Higher poles vanish by
weight and the reverse products follow by skew symmetry. This accounts
for the singular products of all the proposed generators.

\paragraph{Extension to the full relative cohomologies.}
Let $U\subset V_L\times V_R$ be the vertex algebra generated by the
diagonal vacuum and the pairs in \eqref{eq:as-field-mark}. Each singular
product of two pairs is a linear combination of derivatives and normally
ordered products of the pairs, with the same coefficients in each frame.
Wick expansion and quasi-associativity extend this closure to iterated
normally ordered monomials by induction on total weight, since a singular
product lowers the sum of the two input weights. Thus the pairs strongly
generate $U$ and $U_0=\mathbb C(\mathbf1,\mathbf1)$. Every proper graded ideal has
zero component in weight zero. Their sum is the unique maximal proper
graded ideal. Projection $p_L$ surjects onto the simple $V_L$ by left
strong generation, so $\ker p_L$ equals that maximal ideal. The unital
right projection has proper graded kernel, giving
$V_R\supseteq p_R(U)\twoheadrightarrow V_L$.
The vacuum character identity of \S\ref{sec:as-characters} gives
equal finite dimensions at the two ends in every weight. The inclusion is an equality and the surjection is an isomorphism. The inverse of the resulting map $V_R\to V_L$ is the
graded vertex algebra isomorphism $\Phi_{\rm AS}$ of \eqref{eq:as-field-mark}.
It is unique on the specified strong generators.

The flavor currents are Virasoro primary of weight one for the symmetric
stress. Each determinant is a product of mutually regular weight-$1/2$
primaries, and on the right the exceptional current and hyper field
belong to independent factors. These charged generators are primary of
weight $3/2$. Hence $\Phi_{\rm AS}(\omega_L)-\omega_R$ has regular OPE with
every strong generator and is central by Wick expansion and skew
symmetry. Centrality forces its right $L_0$ eigenvalue to vanish,
whereas $\Phi_{\rm AS}$ preserves the grading and the difference has weight two.
It follows that $\Phi_{\rm AS}(\omega_L)=\omega_R$.

\subsection{The central cubic and its three Ramond modules}\label{app:as-cubic}
Use the symmetric Hamiltonian on \(C\) and put \(A_L=A_{s_L,L_0^L}(V_L)\).
Inclusion into the symplectic bosons induces a filtered map
\(\iota:A_s(C)\to D(W)^G\), with the Bernstein filtration on the target.
The composite \(R_C\twoheadrightarrow\operatorname{gr}A_s(C)
\xrightarrow{\operatorname{gr}\iota}\operatorname{gr}D(W)^G=P\)
is the inclusion-induced isomorphism proved in \S\ref{sec:as-characters}.
The first arrow is surjective, so both arrows are isomorphisms.
Filtered induction makes \(\iota\) a strict isomorphism. The ghost-free
projection \(p:C\twoheadrightarrow V_L\) of \S\ref{sec:as-characters}
preserves this Hamiltonian. It gives a surjection onto the full Zhu algebra,
\[
 \psi=A_s(p)\circ\iota^{-1}:D(W)^G\twoheadrightarrow A_L .
\]
Define $\mathcal J_{ij}=[\mathsf M^j{}_i]$, $K=\mathcal J-\tfrac32I_6$,
\(S=\operatorname{tr}K,\ b_0=S/3+3\) and \(\tau=t_L+9/4\).
In the polynomial realization \(x=\partial_y\) let
\(\gamma:U(\mathfrak{gl}_6)\to D(W)^G\) send \(E_{ij}\) to
\(\sum_a y_i^a\partial_{y_j^a}\). Then \(K_{ij}=\psi(\gamma(E_{ij}))\);
the shift \(3/2\) removes the symmetric ordering constant for three colors.
The current relation in \(V_L\) from \cite[Theorem~6.6, (6.13)]{ASADS},
with the stress convention of \cite[(5.9), (5.13)]{ASADS}, gives in
\(\operatorname{Mat}_6(A_L)\)
\[
 \mathcal J^2-(\operatorname{tr}(\mathcal J)/3+3)\mathcal J
    =(t_L-\operatorname{tr}(\mathcal J)/2)I_6,\qquad
 K^2-b_0K=\tau I_6 .
\]
Indeed for weight-one currents $[:uv:]=[v]*[u]$ and
$[\partial u]=-[u]$. Here the stress tensor of the asymmetric free-field convention has Zhu class \(t_L-\operatorname{tr}(\mathcal J)/2\). The transpose is needed for the standard
$\mathfrak{gl}_6$ commutator.

Let \(\mathcal D(z)\in Z(U(\mathfrak{gl}_6))[z]\) be the monic
polynomial whose Harish--Chandra value at highest weight
\(\lambda=(\lambda_1,\ldots,\lambda_6)\) is
\(\prod_{i=1}^6(z-\lambda_i-6+i)\). Apply \(\gamma\) and then \(\psi\)
coefficientwise, writing \(D(z)=\psi(\gamma(\mathcal D(z)))\).
The polynomial representation of \(D(W)\) is faithful. Its Cauchy
decomposition for six flavors and three colors contains only partitions
with \(\lambda_4=\lambda_5=\lambda_6=0\). Hence
\(\gamma(\mathcal D(j))=0\) in \(D(W)^G\) for \(j=0,1,2\), and applying
\(\psi\) gives \(D(0)=D(1)=D(2)=0\) in \(A_L\).
There \(S\) commutes with all meson entries and \(\tau\) is central.
The Perelomov--Popov formula \cite[(1.1)]{ASJLM} gives
$1-\operatorname{tr}(zI_6-K)^{-1}=D(z-1)/D(z)$ by partial fractions. Indeed, for \(\ell_i=\lambda_i+6-i\), the
\(i\)-th residue of the trace is
\(\prod_{j\ne i}(\ell_i-\ell_j-1)/(\ell_i-\ell_j)\), the residue of
\(1-D(z-1)/D(z)\). Injectivity of the Harish--Chandra map gives the
identity coefficientwise before applying the oscillator realization. For $f(z)=z^2-b_0z-\tau$ the matrix relation
gives $(zI_6-K)^{-1}=((z-b_0)I_6+K)/f(z)$, whence
\[
 \frac{D(z-1)}{D(z)}=\frac{f(z-3)}{f(z)},\qquad
 D(z)=f(z)f(z-1)f(z-2).
\]
The quotient by the proposed monic product is a translation-invariant
Laurent series $1+O(z^{-1})$ and hence is $1$ in characteristic zero,
even over a nonreduced coefficient ring. Indeed a first nonzero
term \(c_m z^{-m}\) would contribute \(m c_m z^{-m-1}\) to the
difference. For \(u_0=f(-1)\), \(v_0=f(1)\) one has
\(u_0+v_0=2(1-\tau)\) and \(f(\mp2)=2f(\mp1)+2+\tau\).
Eliminating \(b_0\) now yields
\[
 0=D(0)+4D(1)+D(2)=-6\tau(\tau-1)(\tau-2).
\]
This identity holds in the full \(A_L\), before specialization of \(t_L\).

The three roots occur on flows of the simple vacuum. For the diagonal
current with coefficients $\eta$, the shifted energy under Li's \(\Delta\)-operator is $L_0+j_{\eta(0)}-\frac32\sum_i\eta_i^2$ by its level
$-3\sum_i\eta_i^2$ \cite[Proposition~2.1 and \S3]{ASLi}.
\[
\begin{array}{c|c|c}
 \eta & \{\mathrm{wt}+\mathrm{charge}\text{ on the generators}\}
      & \text{lowest conformal weight}\\ \hline
 (1/2,\ldots,1/2)&\{0,1,3\}&-9/4\\
 (-5/6,1/6,1/6,1/6,1/6,1/6)&\{0,1,2\}&-5/4\\
 (1/6,\ldots,1/6)&\{1,2\}&-1/4
\end{array}
\]
For \(j_\eta=\sum_i\eta_i\mathsf M^i{}_i\) the meson charges are differences of two \(\eta_i\), and the baryon charges are signed sums of three distinct entries. The charges of the currents are integral and those of the determinants
are half-odd integers, giving the Hamiltonian twist on strong generators.
Derivatives increase energy and normally ordered products add degrees.
The vacuum therefore attains each indicated minimum and invertibility
of the flow preserves simplicity. In the first flow all powers of one
negative-charge determinant have shifted energy equal to the lowest energy.
Their symbols are nonzero at a pure $x$ full-rank point of the shell
and their original weights are distinct. This lowest-energy space is infinite-dimensional. Conversely the square-free central identity gives
polynomial projections onto its three eigenspaces on every lowest-energy space. On a simple module just one projection is nonzero. Twisted Zhu induction
\cite[Theorem~2.30]{DSK} and the three flows therefore determine all
lowest conformal weights of simple Ramond modules, allowing lowest-energy
spaces of arbitrary dimension.

\subsection{Ordered products in the two reductions}\label{app:as-ordered}
For a commutative polynomial \(f\) in \(x,y\), let \(\mathrm N(f)\) place all \(x\)'s
before all $y$'s in each monomial. On triples,
$B^I\widetilde B_J=\mathrm N(\det(m^I{}_J))$ by the color epsilon identity.
The same normal symbol on a four-minor vanishes. In particular this
notation specifies all ordering corrections without a noncommutative
determinant convention. In normal-symbol coordinates multiplication is
\[
 \mathrm N(f)\mathrm N(g)=
 \sum_{\alpha\ge0}\frac{(-1)^{|\alpha|}}{\alpha!}
 \mathrm N\bigl((\partial_y^\alpha f)(\partial_x^\alpha g)\bigr) .
\]
Applying it to the reverse product gives the mixed commutator
\[
 \sum_{1\le|\alpha|\le3}(-1)^{|\alpha|+1}\mathrm N\bigl(
(\partial_x^\alpha b^I)(\partial_y^\alpha\tilde b_J)\bigr)/\alpha! .
\]
This includes the scalar triple contraction. These formulas also specify
how to express any invariant normal polynomial in generators by
replacing its leading commutative expression and descending in degree.

For fixed \(I,J\) abbreviate \(\Delta=\Delta_{IJ}\).
For a matrix \(F\) with entries in the associative algebra under consideration set
\[
 Q(F)=18\operatorname{Alt}_{I,J}(\delta^i_l\,F^j{}_m\odot F^k{}_n),
 \qquad A(F)=18\operatorname{Alt}_{I,J}(\delta^i_l\delta^j_m F^k{}_n).
\]
Here the factor \(18\) is included in both abbreviations, and \(\odot\) denotes the symmetrized associative product. Expansion in any $t$ commuting with the entries of $F$ gives
$Q(F-tI_6)=Q(F)-2tA(F)+3t^2\Delta$. Scalars multiply the unit.

\paragraph{From the three poles to the Zhu commutator.}
The baryons have even vertex parity and weight $3/2$. The three
binomial coefficients in \eqref{eq:bracket} are $1,1/2,-1/8$. Hence
\eqref{eq:as-explicit-poles} gives, with $C_r=C_{r,IJ}(\mathcal M)$,
\[
 [\operatorname{cl}(u^I),\operatorname{cl}(v_J)]
 =\operatorname{cl}(C_1)+\tfrac12\operatorname{cl}(C_2)
    -\tfrac18(6\Delta)\mathbf1 .
\]
The current $C_2$ has weight one, so
$\operatorname{cl}(\partial C_2)=-\operatorname{cl}(C_2)$. This cancels
the linear term against the derivative in $C_1$. For currents $a,b$,
\eqref{eq:products} gives $\operatorname{cl}(:ab:)
=\operatorname{cl}(a)*\operatorname{cl}(b)-\operatorname{cl}(a_{(0)}b)$.
Exchanging the two remaining upper indices and the two remaining lower
indices has positive sign. Thus the alternation averages the two Zhu
orders and kills the Lie bracket $a_{(0)}b$. This proves
\eqref{eq:as-zhu-commutator} before specializing the stress class.

\paragraph{Left reduction.}
Let $Q_{\rm n}(N)$ place all $x$'s before all $y$'s in the quartic
polynomial $Q$ of the classical bilinears $N^i{}_j=\sum_a x_a^iy_j^a$.
Expand the commutator of the two color determinants in this order using
$[x_a^i,y_j^b]=\delta^i_j\delta_a^b$. The uncontracted terms cancel.
One contraction has nine choices, and the two terms in the contracted
color minor add after flavor alternation. Two contractions have
$\binom32^2 2!=18$ choices, color coefficient $2$, and a minus sign.
Full contraction has color coefficient $3!$ and flavor determinant
$\Delta$. Thus the Weyl algebra gives
\[
 [B^I,\widetilde B_J]=Q_{\rm n}(N)-2A(N)+6\Delta\mathbf1 .
\]
In the ordered product $N^j{}_m N^k{}_n$, moving the middle $y$ past
the next $x$ also produces $-\delta^k_m N^j{}_n$. Its alternation,
including the factor $18$, gives $+A(N)$. Consequently
$Q(N)=Q_{\rm n}(N)+A(N)$. The shift $t=3/2$ now gives
\[
 Q(N-\tfrac32I_6)-\tfrac34\Delta
 =Q_{\rm n}(N)-2A(N)+(\tfrac{27}{4}-\tfrac34)\Delta .
\]
The finite left identity already holds in the ambient Weyl algebra.

\paragraph{The quadratic relation in the Joseph quotient.}
On the right abbreviate $Y_a=Y^I_a$, $Y'_c=Y_{J,c}$, and for symmetric
gauge tensors write $(S,T)=\epsilon^{ab}\epsilon^{cd}S_{ac}T_{bd}$,
keeping the indicated order. Put $S_Z=(Z,Z)$ and
$W=\epsilon^{ac}(Y_a\odot Y'_c)$. Lowering the second flavor triple in
the finite Lie bracket \cite[(5.6), Appendix~A]{ASGNT} gives
\[
 [Y_a,Y'_c]=-\epsilon_{ac}A(X)-\Delta Z_{ac}.
\]
Indeed, for increasing $J$ with increasing complement $K$ the lowering
contributes $\epsilon_{KJ}$ and the $Z$ coefficient is
$\epsilon_{KJ}\epsilon^{IK}=-\Delta$. For the $X$ coefficient the
two cyclic sums in \cite[(5.6)]{ASGNT} give $-\epsilon_{ac}$ times the cofactor sum
\[
 A(X)=\sum_{r,s=1}^3(-1)^{r+s}
   \det(\delta^{I_a}_{J_b})_{a\ne r,\,b\ne s}\,X^{I_r}{}_{J_s}.
\]
In this contraction one uses $\operatorname{tr} X=0$ to combine the complementary
diagonal sums. In particular $A(X)=X^1{}_1+X^2{}_2+X^3{}_3$ for
$I=J=123$. Lowering in \cite[(5.6)]{ASGNT} retains the gauge tensor $\epsilon_{ac}$
on the $X$ term that is missing from the printed formula \cite[(5.7)]{ASGNT}.

Write a subscript $\mathrm{cl}$ for the same expressions in the symmetric
algebra. The classical identity \cite[(5.29)]{ASGNT} puts
\[
 R=W_{\rm cl}-Q_{\rm cl}(X)+\tfrac12\Delta(S_Z)_{\rm cl}
\]
in the quadratic ideal of the minimal orbit closure. In
$\operatorname{Sym}^2\mathfrak e_6=\mathbf{2430}\oplus\mathbf{650}\oplus\mathbf1$
this ideal is $\mathbf{650}\oplus\mathbf1$. PBW symmetrization kills the
$\mathbf{650}$ in the Joseph quotient, and the invariant Casimir acts
by $-36$ there, as in \eqref{eq:as-exceptional} and
\cite[\S2, Proposition~2.2]{AMor}. To determine the scalar projection of $R$,
contract each quadratic monomial $ab$ with the invariant form
$\ell_0(ab)=(a,b)_0$ used in the triple-pole calculation. The finite Lie
brackets there give $(Y_a,Y'_c)_0=\epsilon_{ac}\Delta$. On the gauge
subalgebra $(Z_{11},Z_{22})_0=-1$ and $(Z_{12},Z_{12})_0=1/2$.
On the flavor subalgebra the form is
$(X^i{}_j,X^k{}_l)_0=\delta^i_l\delta^k_j-\delta^i_j\delta^k_l/6$.
It follows that
\[
 \ell_0(W_{\rm cl})=-2\Delta,\qquad
 \ell_0(Q_{\rm cl}(X))=-\tfrac72\Delta,\qquad
 \ell_0((S_Z)_{\rm cl})=-3 .
\]
For the middle contraction, the three principal two-minors for
$I=J=123$ each give $-1/6-1$. Flavor invariance extends this value by the
unique pairing of the three-forms. Thus
$\ell_0(R)=(-2+7/2-3/2)\Delta=0$. Since $\ell_0$ is nonzero on the unique
invariant line, $R$ lies in the $\mathbf{650}$. Its PBW symmetrization
therefore gives the exact relation
\[
 W=Q(X)-\tfrac12\Delta S_Z \qquad\text{in }U(\mathfrak e_6)/J.
\]

\paragraph{Right reduction.}
Write $w_d=\widetilde v_d$, so $[v_b,w_d]=\epsilon_{bd}$, and set
$h_{bd}=(v_b\odot w_d+v_d\odot w_b)/2$, $E=\epsilon^{bd}v_b\odot w_d$,
$S_h=(h,h)$. Expanding the two dressed generators with their phases
in the tensor product of the Joseph quotient with the two Weyl pairs gives
\begin{align*}
 [\mathrm iD^I,\mathrm i\widetilde D_J]
 &=-\epsilon^{ab}\epsilon^{cd}
 \bigl([Y_a,Y'_c](v_b\odot w_d)+(Y_a\odot Y'_c)[v_b,w_d]\bigr)\\
 &=W-EA(X)+\Delta(Z,h).
\end{align*}
The sign of $W$ uses $\epsilon^{ab}\epsilon^{cd}\epsilon_{bd}
=-\epsilon^{ac}$. The diagonal moment is $\mu=Z+h$. Both $(Z,\mu)$
and $(h,\mu)$ have the moment on the right and hence belong to the
left moment ideal. Since $Z$ commutes with $h$, this gives
$(Z,h)=-S_h$ and $S_Z=S_h$ for these invariant contractions in $B_R$.

In the Weyl realization $v_b=t_b$, $p^b=\partial_b$,
$w_1=\partial_2$, $w_2=-\partial_1$, put $n_b=t_b\partial_b$. Then
\[
 h_{11}=t_1\partial_2,\qquad h_{22}=-t_2\partial_1,\qquad
 h_{12}=(n_2-n_1)/2,\qquad E=n_1+n_2+1 .
\]
Multiplying the differential operators gives
$S_h=2h_{11}\odot h_{22}-2h_{12}^2=-\tfrac12(E^2-1)$.
Substitution in the reduced commutator gives
\begin{align*}
 [\mathrm iD^I,\mathrm i\widetilde D_J]
 &=Q(X)-EA(X)-\tfrac32\Delta S_h\\
 &=Q(X)-EA(X)+\tfrac34\Delta(E^2-1)
  =Q(X-\tfrac12 EI_6)-\tfrac34\Delta .
\end{align*}
This proves the right finite identity from its defining relations. The
Joseph relation contributes zero scalar shift. The constant in the last
line comes from the Weyl ordering of the doublet moment.

\paragraph{All flavor components.}
For either finite meson matrix $F$ in \eqref{eq:as-zhu-commutator}
write $K_{ab,cd}=F^a{}_c\odot F^b{}_d-F^a{}_d\odot F^b{}_c$.
The simultaneous flavor permutations of increasing triples, with the
signs of the induced reorderings, give the following four cases.
\begin{center}
\begin{tabular}{ccl r}
\toprule
$|I\cap J|$ & $(I,J)$ & Commutator at the representative & Pairs\\
\midrule
0 & $(123,456)$ & $0$ & 20\\
1 & $(123,145)$ & $K_{23,45}$ & 180\\
2 & $(123,124)$ & $K_{23,24}+K_{13,14}$ & 180\\
3 & $(123,123)$ & $K_{23,23}+K_{13,13}+K_{12,12}-3/4$ & 20\\
\bottomrule
\end{tabular}
\end{center}
Antisymmetry determines the other orderings and gives zero whenever
a triple contains a repeated index. The table exhausts the \(20^2\)
pairs of increasing triples.
Thus the two calculations give \eqref{eq:as-zhu-commutator} directly in the two finite reductions for all flavor components.

\bookmarksetup{startatroot}
\Needspace{6\baselineskip}
\phantomsection


\addcontentsline{toc}{section}{\refname}
\begin{thebibliography}{99}

\bibitem{BLL}
C.~Beem, M.~Lemos, P.~Liendo, W.~Peelaers, L.~Rastelli and B.~C.~van Rees,
\emph{Infinite chiral symmetry in four dimensions},
\href{https://doi.org/10.1007/s00220-014-2272-x}{Commun. Math. Phys. \textbf{336} (2015), 1359--1433},
\arx{1312.5344v3}.

\bibitem{BR}
C.~Beem and L.~Rastelli,
\emph{Vertex operator algebras, Higgs branches, and modular differential equations},
\href{https://doi.org/10.1007/jhep08(2018)114}{JHEP \textbf{08} (2018), 114},
\arx{1707.07679v4}.

\bibitem{DSK}
A.~De Sole and V.~G.~Kac,
\emph{Finite vs.\ affine $W$-algebras},
\href{https://doi.org/10.1007/s11537-006-0505-2}{Jpn. J. Math. \textbf{1} (2006), 137--261},
\arx{math-ph/0511055v3}.
Theorem numbering follows the cited arXiv version.

\bibitem{Ded}
M.~Dedushenko,
\emph{From VOAs to short star products in SCFT},
\href{https://doi.org/10.1007/s00220-021-04066-2}{Commun. Math. Phys. \textbf{384} (2021), 245--277},
\arx{1911.05741v3}.

\bibitem{PanPeelaers}
Y.~Pan and W.~Peelaers,
\emph{Deformation quantizations from vertex operator algebras},
\href{https://doi.org/10.1007/jhep06(2020)127}{JHEP \textbf{06} (2020), 127},
\arx{1911.09631v3}.

\bibitem{DW}
M.~Dedushenko and Y.~Wang,
\emph{4d/2d \(\rightarrow\) 3d/1d: A song of protected operator algebras},
\href{https://doi.org/10.4310/ATMP.2022.v26.n7.a2}{Adv. Theor. Math. Phys. \textbf{26} (2022), 2011--2075},
\arx{1912.01006v2}.
Equation numbering follows the v2 PDF.

\bibitem{AvE}
T.~Arakawa and J.~van Ekeren,
\emph{Rationality and fusion rules of exceptional $W$-algebras},
\href{https://doi.org/10.4171/jems/1250}{J. Eur. Math. Soc. \textbf{25} (2023), 2763--2813},
\arx{1905.11473v2}.

\bibitem{AvEM}
T.~Arakawa, J.~van Ekeren and A.~Moreau,
\emph{On the nilpotent orbits arising from admissible affine vertex algebras},
\href{https://doi.org/10.1112/plms.12467}{Proc. Lond. Math. Soc. \textbf{125} (2022), 681--699},
\arx{2010.08429v2}.

\bibitem{GG}
W.~L.~Gan and V.~Ginzburg,
\emph{Quantization of Slodowy slices},
\href{https://doi.org/10.1155/s107379280210609x}{Int. Math. Res. Not. \textbf{2002} (2002), 243--255},
\arx{math/0105225v3}.

\bibitem{Pre}
A.~Premet,
\emph{Special transverse slices and their enveloping algebras},
\href{https://doi.org/10.1006/aima.2001.2063}{Adv. Math. \textbf{170} (2002), 1--55}.

\bibitem{ACET}
F.~Ambrosio, G.~Carnovale, F.~Esposito and L.~Topley,
\emph{Universal filtered quantizations of nilpotent Slodowy slices},
\href{https://doi.org/10.4171/jncg/544}{J. Noncommut. Geom. \textbf{18} (2024), 1--35},
\arx{2005.07599}.
Numbering follows the published version.

\bibitem{AYPeriods}
T.~Arakawa and W.~Yan,
\emph{Polynomial twisted periods and affine vertex algebras},
\arx{2611.20659v1}.

\bibitem{N3NT}
T.~Nishinaka and Y.~Tachikawa,
\emph{On 4d rank-one $\mathcal N=3$ superconformal field theories},
\href{https://doi.org/10.1007/jhep09(2016)116}{JHEP \textbf{09} (2016), 116},
\arx{1602.01503v1}.

\bibitem{BMR}
F.~Bonetti, C.~Meneghelli and L.~Rastelli,
\emph{VOAs labelled by complex reflection groups and 4d SCFTs},
\href{https://doi.org/10.1007/jhep05(2019)155}{JHEP \textbf{05} (2019), 155},
\arx{1810.03612v2}.

\bibitem{MTAone}
G.~W.~Moore and Y.~Tachikawa,
\emph{On 2d TQFTs whose values are holomorphic symplectic varieties},
\href{https://doi.org/10.1090/pspum/085/1379}{Proc. Sympos. Pure Math. \textbf{85} (2012), 191~ff.},
\arx{1106.5698v2}.

\bibitem{BFNClass}
A.~Braverman, M.~Finkelberg and H.~Nakajima,
\emph{Ring objects in the equivariant derived Satake category arising from Coulomb branches},
\href{https://doi.org/10.4310/ATMP.2019.v23.n2.a1}{Adv. Theor. Math. Phys. \textbf{23} (2019), 253--344},
\arx{1706.02112v6}.
The erratum to Proposition~5.20 appears at the end of v6 and in \emph{Line bundles on Coulomb branches}, \href{https://doi.org/10.4310/ATMP.2021.v25.n4.a2}{Adv. Theor. Math. Phys. \textbf{25} (2021), p.~992}.

\bibitem{AraClass}
T.~Arakawa,
\emph{Chiral algebras of class $\mathcal S$ and Moore--Tachikawa symplectic varieties},
\arx{1811.01577v2}.

\bibitem{YanClass}
S.~Yanagida,
\emph{Derived gluing construction of chiral algebras},
\href{https://doi.org/10.1007/s11005-021-01394-1}{Lett. Math. Phys. \textbf{111} (2021), 51},
\arx{2004.10055v1}.

\bibitem{ASOrig}
P.~C.~Argyres and N.~Seiberg,
\emph{S-duality in $\mathcal N=2$ supersymmetric gauge theories},
\href{https://doi.org/10.1088/1126-6708/2007/12/088}{JHEP \textbf{12} (2007), 088},
\arx{0711.0054v3}.

\bibitem{MN}
J.~A.~Minahan and D.~Nemeschansky,
\emph{An \(\mathcal N=2\) superconformal fixed point with \(E_6\) global symmetry},
\href{https://doi.org/10.1016/s0550-3213(96)00552-4}{Nucl. Phys. B \textbf{482} (1996), 142--152},
\arx{hep-th/9608047v1}.

\bibitem{ASCh}
C.~Beem, W.~Peelaers, L.~Rastelli and B.~C.~van Rees,
\emph{Chiral algebras of class $\mathcal S$},
\href{https://doi.org/10.1007/jhep05(2015)020}{JHEP \textbf{05} (2015), 020},
\arx{1408.6522v2}.

\bibitem{ASGNT}
D.~Gaiotto, A.~Neitzke and Y.~Tachikawa,
\emph{Argyres--Seiberg duality and the Higgs branch},
\href{https://doi.org/10.1007/s00220-009-0938-6}{Commun. Math. Phys. \textbf{294} (2010), 389--410},
\arx{0810.4541v2}.

\bibitem{ASLo}
I.~Losev,
\emph{Deformations of symplectic singularities and Orbit method for semisimple Lie algebras},
\href{https://doi.org/10.1007/s00029-021-00754-y}{Selecta Math. (N.S.) \textbf{28} (2022), 30},
\arx{1605.00592v4}.

\bibitem{RidGhost} D.~Ridout, \emph{\(\widehat{\mathfrak{sl}}(2)_{-1/2}\): a case study}, \arx{0810.3532}.

\bibitem{AMTriplet} D.~Adamovi\'c and A.~Milas, \emph{On the triplet vertex algebra \(\mathcal W(p)\)}, \arx{0707.1857}.

\bibitem{ACFerm} D.~Adamovi\'c and A.~\v{C}eperi\'c, \emph{On Zhu's algebra and \(C_2\)-algebra for symplectic fermion vertex algebra \(SF(d)^+\)}, \arx{2005.13842}.

\bibitem{AraAV} T.~Arakawa, \emph{Associated varieties of modules over Kac--Moody algebras and \(C_2\)-cofiniteness of \(W\)-algebras}, \arx{1004.1554}.

\bibitem{SXY}
J.~Song, D.~Xie and W.~Yan,
\emph{Vertex operator algebras of Argyres--Douglas theories from M5-branes},
\href{https://doi.org/10.1007/jhep12(2017)123}{JHEP \textbf{12} (2017), 123},
\arx{1706.01607v2}.

\bibitem{AdM}
D.~Adamovi\'c and A.~Milas,
\emph{Vertex operator algebras associated to modular invariant representations for $A_1^{(1)}$},
\href{https://doi.org/10.4310/MRL.1995.v2.n5.a4}{Math. Res. Lett. \textbf{2} (1995), 563--575},
\arx{q-alg/9509025v1}.

\bibitem{Per}
O.~Per\v se,
\emph{Vertex operator algebras associated to certain admissible modules for affine Lie algebras of type $A$},
\href{https://doi.org/10.3336/gm.43.1.05}{Glas. Mat. Ser. III \textbf{43} (2008), 41--57},
\arx{0707.4129}.
Numbering follows the published version.

\bibitem{AMor}
T.~Arakawa and A.~Moreau,
\emph{Joseph ideals and lisse minimal $W$-algebras},
\href{https://doi.org/10.1017/s1474748016000025}{J. Inst. Math. Jussieu \textbf{17} (2018), 397--417},
\arx{1506.00710v3}.

\bibitem{Min3d}
C.-M.~Chang, M.~Fluder, Y.-H.~Lin, S.-H.~Shao and Y.~Wang,
\emph{3d \(\mathcal N=4\) bootstrap and mirror symmetry},
\href{https://doi.org/10.21468/scipostphys.10.4.097}{SciPost Phys. \textbf{10} (2021), 097},
\arx{1910.03600v3}.

\bibitem{AraW}
T.~Arakawa,
\emph{Rationality of $W$-algebras: principal nilpotent cases},
\href{https://doi.org/10.4007/annals.2015.182.2.4}{Ann. of Math. (2) \textbf{182} (2015), 565--604},
\arx{1211.7124v3}.

\bibitem{ADFree}
T.~Arakawa and X.~Dai,
\emph{Classical freeness of affine vertex algebras of \(\mathfrak{sl}_2\) at boundary admissible levels},
\arx{2609.33348v1}.

\bibitem{AdamNfour} D.~Adamovi\'c, \emph{A realization of certain modules for the \(N=4\) superconformal algebra and the affine Lie algebra \(A_2^{(1)}\)}, \arx{1407.1527}.

\bibitem{ACGY}
D.~Adamovi\'c, T.~Creutzig, N.~Genra and J.~Yang,
\emph{The vertex algebras $\mathcal R^{(p)}$ and $\mathcal V^{(p)}$},
\href{https://doi.org/10.1007/s00220-021-03950-1}{Commun. Math. Phys. \textbf{383} (2021), 1207--1241},
\arx{2001.08048v1}.

\bibitem{CGLNfour} T.~Creutzig, D.~Gaiotto and A.~Linshaw, \emph{S-duality for the large \(N=4\) superconformal algebra}, \arx{1804.09821}.

\bibitem{FSSWeyl} M.~A.~Farinati, A.~Solotar and M.~Su\'arez-\'Alvarez, \emph{Hochschild homology and cohomology of generalized Weyl algebras}, \arx{math/0109025}.

\bibitem{XYY}
D.~Xie, W.~Yan and S.-T.~Yau,
\emph{Chiral algebra of the Argyres--Douglas theory from M5 branes},
\href{https://doi.org/10.1103/physrevd.103.065003}{Phys. Rev. D \textbf{103} (2021), 065003},
\arx{1604.02155v1}.

\bibitem{Wey}
J.~Weyman,
\emph{Two results on equations of nilpotent orbits},
\href{https://doi.org/10.1090/S1056-3911-02-00335-1}{J. Algebraic Geom. \textbf{11} (2002), 791--800},
\arx{math/0006232v1}.

\bibitem{KP}
H.~Kraft and C.~Procesi,
\emph{Closures of conjugacy classes of matrices are normal},
\href{https://doi.org/10.1007/bf01389764}{Invent. Math. \textbf{53} (1979), 227--247}.

\bibitem{Bry}
R.~Brylinski,
\emph{Equivariant deformation quantization for the cotangent bundle of a flag manifold},
\href{https://doi.org/10.5802/aif.1905}{Ann. Inst. Fourier (Grenoble) \textbf{52} (2002), 881--897},
\arx{math/0010258v1}.

\bibitem{Coll}
T.~Arakawa, J.~van Ekeren and A.~Moreau,
\emph{Singularities of nilpotent Slodowy slices and collapsing levels of $W$-algebras},
\href{https://doi.org/10.1017/fms.2024.81}{Forum Math. Sigma \textbf{12} (2024), e95},
\arx{2102.13462v3}.
Numbering follows the published version.

\bibitem{KLSPotential}
M.~J.~Kang, C.~Lawrie and J.~Song,
\emph{One ring to rule them all: syzygy maximization for Argyres--Douglas},
\arx{2610.33151v1}.

\bibitem{GenraTwisted}
N.~Genra,
\emph{Twisted Zhu algebras},
\arx{2409.09656v1}.

\bibitem{DufloPrim}
M.~Duflo,
\emph{Construction of primitive ideals in an enveloping algebra},
\href{https://www.mathnet.ru/eng/mat675}{Matematika \textbf{17} (1973), no.~3, 36--51}.
Russian translation.

\bibitem{LNS}
M.~Lehn, Y.~Namikawa and C.~Sorger,
\emph{Slodowy slices and universal Poisson deformations},
\href{https://doi.org/10.1112/s0010437x11005550}{Compos. Math. \textbf{148} (2012), 121--144},
\arx{1002.4107v3}.

\bibitem{Urod}
T.~Arakawa, T.~Creutzig and B.~Feigin,
\emph{Urod algebras and translation of $W$-algebras},
\href{https://doi.org/10.1017/fms.2022.15}{Forum Math. Sigma \textbf{10} (2022), e33},
\arx{2010.02427v1}.

\bibitem{EK}
A.~G.~Elashvili and V.~G.~Kac,
\emph{Classification of good gradings of simple Lie algebras},
\href{https://doi.org/10.1090/trans2/213/05}{Amer. Math. Soc. Transl. (2) \textbf{213} (2005), 85--104},
\arx{math-ph/0312030v2}.

\bibitem{AraMin}
T.~Arakawa,
\emph{Representation theory of superconformal algebras and the Kac--Roan--Wakimoto conjecture},
\href{https://doi.org/10.1215/s0012-7094-05-13032-0}{Duke Math. J. \textbf{130} (2005), 435--478},
\arx{math-ph/0405015v3}.

\bibitem{JiangIndices}
H.~Jiang,
\emph{Infinite Index Identities for Argyres--Douglas Theories and Graded Vector Space Isomorphisms for VOAs},
\arx{2611.18198v1}.
Equation numbering follows the v1 PDF.

\bibitem{Feh}
Z.~Fehily,
\emph{Subregular $W$-algebras of type $A$},
\href{https://doi.org/10.1142/s0219199722500493}{Commun. Contemp. Math. \textbf{25} (2023), 2250049},
\arx{2111.05536v2}.

\bibitem{SuperPoint}
D.~Annamalai, H.~Hur, T.~Hussel, M.~J.~Kang, C.~Lawrie and J.~Song,
\emph{The index from a super-point},
\arx{2611.28204v1}.

\bibitem{N3GNPZ}
Z.~Guo, S.~Nawata, Y.~Pan and Q.~Zhang,
\emph{Rank-one 4d $\mathcal N=3$ SCFTs: Schur index, VOA modules, and modularity},
\arx{2609.10685v1}.
Equation numbers for this reference follow the v1 PDF.

\bibitem{ASLi}
H.~Li,
\emph{Twisted modules and pseudo-endomorphisms},
\href{https://doi.org/10.1142/S1005386712000156}{Algebra Colloq. \textbf{19} (2012), 219--236},
\arx{1004.0864v1}.

\bibitem{LLY}
B.~Li, H.~Li and W.~Yan,
\emph{Spectral flow, twisted modules and MLDE of quasi-lisse vertex algebras},
\href{https://doi.org/10.4171/prims/62-2-5}{Publ. Res. Inst. Math. Sci. \textbf{62} (2026), 415--454},
\arx{2304.09681v2}.

\bibitem{DPY}
M.~Dedushenko, S.~S.~Pufu and R.~Yacoby,
\emph{A one-dimensional theory for Higgs branch operators},
\href{https://doi.org/10.1007/JHEP03(2018)138}{JHEP \textbf{03} (2018), 138},
\arx{1610.00740v2}.

\bibitem{BGUnitary}
C.~Beem and N.~Garner,
\emph{On the semi-infinite cohomology of graded-unitary vertex algebras},
\href{https://doi.org/10.1016/j.jalgebra.2026.03.022}{J. Algebra \textbf{698} (2026), 172--223},
\arx{2509.10364v1}.

\bibitem{GaiottoN2}
D.~Gaiotto,
\emph{\(\mathcal N=2\) dualities},
\href{https://doi.org/10.1007/jhep08(2012)034}{JHEP \textbf{08} (2012), 034},
\arx{0904.2715v1}.

\bibitem{BryKP}
R.~Brylinski,
\emph{Dixmier algebras for classical complex nilpotent orbits via Kraft--Procesi models I},
\arx{math/0201103v2}.

\bibitem{WeylClass}
H.~Weyl,
\emph{The Classical Groups: Their Invariants and Representations},
2nd ed. with supplement, Princeton University Press (1946).
See Chapter~VI, \S1.

\bibitem{ProcesiFFT}
C.~Procesi,
\emph{The invariant theory of \(n\times n\) matrices},
\href{https://doi.org/10.1016/0001-8708(76)90027-x}{Adv. Math. \textbf{19} (1976), 306--381}.

\bibitem{FGOpers} E.~Frenkel and D.~Gaitsgory, \emph{Weyl modules and opers without monodromy}, \arx{0706.3725}.

\bibitem{GJStages}
N.~Genra and T.~Juillard,
\emph{Reduction by stages for affine \(W\)-algebras},
\arx{2501.04501v3}.

\bibitem{ASADS}
T.~Arakawa, X.~Dai and B.~Song,
\emph{Faithful localization of vertex algebra modules},
\arx{2610.34953v1}.
Numbering follows the v1 PDF.

\bibitem{ASLS}
A.~R.~Linshaw and B.~Song,
\emph{Cosets of free field algebras via arc spaces},
\href{https://doi.org/10.1093/imrn/rnac367}{Int. Math. Res. Not. \textbf{2024} (2024), 47--114},
\arx{2109.09050v4}.

\bibitem{ASJLM}
N.~Jing, M.~Liu and A.~Molev,
\emph{Eigenvalues of quantum Gelfand invariants},
\href{https://doi.org/10.1063/5.0211081}{J. Math. Phys. \textbf{65} (2024), 061703},
\arx{2312.13815v4}.

\bibitem{BPR3d}
C.~Beem, W.~Peelaers and L.~Rastelli,
\emph{Deformation quantization and superconformal symmetry in three dimensions},
\href{https://doi.org/10.1007/s00220-017-2845-6}{Commun. Math. Phys. \textbf{354} (2017), 345--392},
\arx{1601.05378v2}.

\bibitem{ESShort}
P.~Etingof and D.~Stryker,
\emph{Short star-products for filtered quantizations, I},
\href{https://doi.org/10.3842/sigma.2020.014}{SIGMA \textbf{16} (2020), 014},
\arx{1909.13588v6}.

\bibitem{GHRWZ}
D.~Gaiotto, J.~Hilburn, J.~Redondo-Yuste, B.~Webster and Z.~Zhou,
\emph{Twisted traces on abelian quantum Higgs and Coulomb branches},
\href{https://doi.org/10.1007/s00220-025-05379-2}{Commun. Math. Phys. \textbf{406} (2025), 202},
\arx{2308.15198v3}.

\bibitem{KWTwist}
V.~G.~Kac and M.~Wakimoto,
\emph{Quantum reduction in the twisted case},
\href{https://doi.org/10.1007/3-7643-7341-5_3}{Progr. Math. \textbf{237} (2005), 89--131},
\arx{math-ph/0404049v1}.

\bibitem{FKR}
Z.~Fehily, K.~Kawasetsu and D.~Ridout,
\emph{Classifying relaxed highest-weight modules for admissible-level Bershadsky--Polyakov algebras},
\href{https://doi.org/10.1007/s00220-021-04008-y}{Commun. Math. Phys. \textbf{385} (2021), 859--904},
\arx{2007.03917v2}.

\bibitem{AKbp}
D.~Adamovi\'c and A.~Kontrec,
\emph{Classification of irreducible modules for Bershadsky--Polyakov algebra at certain levels},
\href{https://doi.org/10.1142/s0219498821501024}{J. Algebra Appl. \textbf{20} (2021), 2150102},
\arx{1910.13781v1}.

\bibitem{DGClass}
T.~Dimofte and N.~Garner,
\emph{Coulomb branches of star-shaped quivers},
\href{https://doi.org/10.1007/jhep02(2019)004}{JHEP \textbf{02} (2019), 004},
\arx{1808.05226v2}.

\bibitem{HMClass}
A.~Hanany and N.~Mekareeya,
\emph{Tri-vertices and $SU(2)$'s},
\href{https://doi.org/10.1007/jhep02(2011)069}{JHEP \textbf{02} (2011), 069},
\arx{1012.2119v1}.

\bibitem{BNFree}
C.~Beem and S.~Nair,
\emph{Free field realisation and the chiral universal centraliser},
\href{https://doi.org/10.1007/s00023-023-01305-1}{Ann. Henri Poincar\'e \textbf{24} (2023), 4343--4404},
\arx{2208.09343v2}.

\bibitem{ASHSS}
H.-C.~Herbig, G.~W.~Schwarz and C.~Seaton,
\emph{When does the zero fiber of the moment map have rational singularities?},
\href{https://doi.org/10.2140/gt.2024.28.3475}{Geom. Topol. \textbf{28} (2024), 3475--3510},
\arx{2108.07306v4}.

\bibitem{ASBout}
J.-F.~Boutot,
\emph{Singularit\'es rationnelles et quotients par les groupes r\'eductifs},
\href{https://doi.org/10.1007/bf01405091}{Invent. Math. \textbf{88} (1987), 65--68}.

\bibitem{GrebQuot}
D.~Greb,
\emph{Rational singularities and quotients by holomorphic group actions},
\href{https://doi.org/10.2422/2036-2145.2011.2.07}{Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{10} (2011), 413--426},
\arx{0906.4623}.
Numbering follows the published version.

\bibitem{ASNam}
Y.~Namikawa,
\emph{Extension of 2-forms and symplectic varieties},
\href{https://doi.org/10.1515/crll.2001.070}{J. Reine Angew. Math. \textbf{539} (2001), 123--147},
\arx{math/0010114v3}.

\bibitem{E6Index}
A.~Gadde, L.~Rastelli, S.~S.~Razamat and W.~Yan,
\emph{The superconformal index of the \(E_6\) SCFT},
\href{https://doi.org/10.1007/jhep08(2010)107}{JHEP \textbf{08} (2010), 107},
\arx{1003.4244v1}.

\bibitem{ASRS}
H.~Rosengren and M.~Schlosser,
\emph{Elliptic determinant evaluations and the Macdonald identities for affine root systems},
\href{https://doi.org/10.1112/s0010437x0600203x}{Compos. Math. \textbf{142} (2006), 937--961},
\arx{math/0505213v2}.
\bibitem{BorhoBrylinskiII}
W.~Borho and J.-L.~Brylinski,
\emph{Differential operators on homogeneous spaces. II. Relative enveloping algebras},
\href{https://doi.org/10.24033/bsmf.2117}{Bull. Soc. Math. France \textbf{117} (1989), 167--210}.

\bibitem{BNInverse}
D.~Butson and S.~Nair,
\emph{Inverse Hamiltonian reduction in type \(A\) and generalized slices in the affine Grassmannian},
\arx{2503.19882v2}.

\bibitem{AMDoubletCheck}
D.~Adamovi\'c and A.~Milas,
\emph{The doublet vertex operator superalgebras \(\mathcal A(p)\) and \(\mathcal A_{2,p}\)},
\href{https://doi.org/10.1090/conm/602/12028}{Contemp. Math. \textbf{602} (2013), 23--38}.

\end{thebibliography}
\end{document}